\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{tildewide}{02DC}
\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{mathtools,amssymb,booktabs,enumitem}
\usepackage{microtype}
\usepackage{flafter}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,plotmarks}
\definecolor{plum}{RGB}{135,54,151}
\definecolor{ink}{RGB}{42,48,60}
\tikzset{
  elliptic/.style={draw=sea,line width=1.15pt},
  saddle/.style={draw=brick,line width=1.05pt,dash pattern=on 4pt off 2.1pt},
  fast/.style={draw=ink,line width=1.65pt,line cap=round},
  cutmark/.pic={\draw[thin,fill=white] (0,2.6pt)--(2.6pt,0)--(0,-2.6pt)--(-2.6pt,0)--cycle;},
  slowturn/.pic={\fill[ink] (0,0) circle (1.7pt);},
  reflected/.style={draw=black!48,very thin},
  foldlevel/.style={draw=black!72,densely dotted,thin},
  dimline/.style={{Bar[width=4pt]}-{Bar[width=4pt]},black!78,thin}
}
\definecolor{sea}{RGB}{0,105,125}
\definecolor{brick}{RGB}{180,60,27}
\definecolor{blue}{RGB}{28,73,155}
\usepackage[colorlinks,linkcolor=blue,citecolor=sea,urlcolor=blue,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={From singular Turing bifurcation to spatial canards with several slow species},pdfauthor={Haibo Lu},
 pdfsubject={Stationary reaction-diffusion systems, simple folds and singular Turing bifurcations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem*{mainthm}{Main result}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\arabic*}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\p}{\partial}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\partproof}[1]{\par\smallskip\noindent\textup{(#1)}\enspace}
\begin{document}
% BEGIN paper/intro.tex
\title[From Turing bifurcation to spatial canards]{From singular Turing bifurcation to spatial canards with several slow species}
\author{Haibo Lu}
\address{Shanghai Institute of Technology (SIT)}
\date{}
\begin{abstract}
When does a branch of small Turing patterns lead to a stationary
wave that follows both sides of a fold for positive limiting
distances? For reaction--diffusion systems on the line with one fast
species and any fixed finite number of slow species, we give
sufficient conditions for such a path of nonconstant periodic waves.
We keep the small positive diffusivity of the fast species fixed
while varying the period and specified kinetic parameters. We continue a pulse as it opens
into two fronts and a slow arc as it touches the fold at a reflection
and develops two crossings. If a terminal family of simple matches
covers a neighborhood of the limiting threshold, the path can return
to the original kinetic parameter. We prove this return for an open
class of coupled systems with a single kinetic control.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can we follow nonconstant stationary waves from a Turing
bifurcation to a long wave with sharp fronts and a slow passage
through a fold? Vo, Doelman and Kaper \cite[\S12.3]{VDK} asked
about folded singularities, canards and spike formation in
systems with several species, in particular the model of Brown,
Derks, van Heijster and Lloyd \cite{Brown}.

We consider smooth reaction--diffusion systems on the line
\begin{equation}\label{eq:pde}
 u_t=\delta^2 u_{xx}+F(u,v;\lambda,\delta),\qquad
 v_t=D v_{xx}+G(u,v;\lambda,\delta),
 \qquad u\in\R,\quad v\in\R^m ,
\end{equation}
with $D$ constant symmetric positive definite, $m\ge1$ fixed
and $0<\delta\ll1$. Fast and slow refer to space in the stationary
equations. On $F=0$ the frozen fast equation has saddles for
$F_u<0$ and centers for $F_u>0$. At $\delta=0$ a slow arc
satisfies $F=0$ and $v_{xx}=-D^{-1}G$. A regular crossing is
a simple zero of $F_u$ along a differentiable arc at a quadratic
fold with $F_v\ne0$. A \emph{spatial canard} here is a periodic
stationary family converging with one derivative on the slow
portions, including at least one regular crossing, and following
prescribed fast layers at the saddle ends
(Definition~\ref{def:shadow}).

\subsection{Connecting the two length scales}

We keep $\delta$ fixed along each path. Theorem~\ref{thm:connect}
gives a sufficient test for reaching a prescribed canard.
In the following application of Theorem~\ref{thm:cubicpath},
openness is in the $C^\infty$ topology on compact neighborhoods
of the states and parameters used, up to $\delta=0$.

\begin{mainthm}
For every $m\ge2$ there are open sets of smooth reactions in
\eqref{eq:pde} with scalar $\lambda$ for which the following
holds for every sufficiently small $\delta>0$. A continuous
path of nonconstant even stationary waves issues from the
first Turing threshold and reaches a periodic spatial canard
at the same kinetic parameter. The period starts at order
$\sqrt\delta$ and ends with a strictly positive limit.
The limiting canard has two fast fronts and two regular
crossings in a period. All $m$ slow species can act on the
fast species through distinct diffusion lengths.
\end{mainthm}

At onset the critical cosine is a linear mode. At the critical period
the nearby nonlinear waves have a different parameter value
by \eqref{eq:localsign}. The homogeneous state is their
limit. The return to the exact threshold concerns the other end
of the path.

For instance, in the cubic system \eqref{eq:Brown} take
\[
 F=u-u^3-A v_1-\sum_{i=2}^m b_i w_i-C .
\]
Each slow species relaxes to $u$, with diffusion length $1$ for
$v_1$ and distinct lengths $d_i>1$ for the $w_i$. Fix a small
negative bias $C$, then sufficiently small negative coefficients
$b_i$ (activating feedback), and finally a sufficiently small
$\delta>0$. Only $A$ varies among the kinetic coefficients.
We can keep $A>0$, so the response of the slow species has
$m$ distinct poles with nonzero residues
(Section~\ref{sec:example}.1).

Figure~\ref{fig:connect} starts at the branch from the first
Turing threshold $A_T(\delta)$ of the positive state.
Both $A$ and the period $\mathcal P$ may turn. The reduced terminal
match is simple at each prescribed $A$ on an interval about
$\lim_{\delta\to0} A_T(\delta)$. Hence the terminal family contains
a wave at $A_T(\delta)$ for every small $\delta$. This interval
condition is additional to Theorem~\ref{thm:connect}.

The panels show $u$ in order of continuation. In (a) the cosine
indicates the leading oscillation. In (b)--(g) the slow pieces,
contact and crossings refer to the limiting profile $u_0$.
Solid and dashed slow segments indicate the elliptic
($F_u>0$) and saddle ($F_u<0$) sheets, respectively.
We exaggerate the widths of the fast layers. The half-period $L$ is fixed
from (c) to (d). The distance $\theta L$ from the cut to the right
reflection grows from $\delta T$, for large fixed fast time $T$,
to $\theta_*L$ with $\theta_*>0$ independent of $\delta$.
Here $r_f=1/\sqrt3$.

\begin{figure}[!htbp]
\centering
% BEGIN paper/connection-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,inner sep=1.4pt]
  % Each small panel represents a half-period in the same orientation;
  % the final panel shows the full period [-P/2, P/2].
  \newcommand{\framehalf}[2]{%
    \node[font=\footnotesize\bfseries] at (1.52,1.34) {#1};
    \draw[reflected] (0,-1.04)--(0,1.10) (3.04,-1.04)--(3.04,1.10);
    \draw[foldlevel] (0,.565)--(3.04,.565);
    \node at (1.52,-1.34) {#2};}
  \node[anchor=west] at (-.15,2.67)
      {Fixed $\delta>0,\ C<0,\ b_i<0$ \quad Vary $A$ and $\mathcal P$
       \quad $x$ increases to the right};
  % Legend row, spaced cleanly across the figure width.
  \draw[elliptic] (-.10,2.04)--(.52,2.04);
  \node[right] at (.60,2.04) {elliptic};
  \draw[saddle] (2.05,2.04)--(2.70,2.04);
  \node[right] at (2.78,2.04) {saddle};
  \draw[fast] (4.10,2.04)--(4.70,2.04);
  \node[right] at (4.78,2.04) {fast};
  \pic at (5.92,2.04) {cutmark};
  \node[right] at (6.05,2.04) {cut};
  \pic at (7.05,2.04) {slowturn};
  \node[right] at (7.19,2.04) {slow crossing};
  \draw[fill=white] (9.78,2.04) circle (2.2pt);
  \node[right] at (9.92,2.04) {contact};
  \draw[foldlevel] (11.58,2.04)--(12.22,2.04);
  \node[right] at (12.30,2.04) {$u=r_f$};
  % (a) Onset and (b) localized pulse.
  \framehalf{(a) Near onset}{$\mathcal P\asymp\sqrt\delta$}
  \draw[blue,line width=1pt] plot[domain=0:3.04,samples=31]
      (\x,{.26+.105*cos(180*\x/3.04)});
  \node at (1.52,-.32) {$A\to A_T(\delta)$};
  \node at (1.52,-.80) {Thm.~\ref{thm:LS}};
  \draw[->,black!60,thick] (3.15,.03)--(3.56,.03);
  \begin{scope}[shift={(3.67,0)}]
    \framehalf{(b) Pulse$^*$}{$\mathcal P=2L$}
    \draw[saddle] (0,.82)--(2.08,.82);
    \draw[fast] (2.08,.82)..controls (2.78,.82) and (2.66,.055).. (3.04,.055);
    \node[align=center] at (1.5,-.32) {fast excursion};
    \node at (1.5,-.80) {Thm.~\ref{thm:pulse}};
  \end{scope}
  \draw[->,black!60,thick] (6.82,.03)--(7.23,.03);
  % (c)-(d) The two ends of the opening problem.
  \begin{scope}[shift={(7.34,0)}]
    \framehalf{(c) Finite turn$^*$}{$\theta=\delta T/L$}
    \draw[saddle] (0,.96)--(1.72,.96);
    \draw[fast] (1.72,.96)..controls (2.23,.96) and (2.21,.56)..(2.33,0)
       ..controls (2.46,-.6) and (2.49,-.89).. (3.04,-.89);
    \pic at (2.33,0) {cutmark};
    \draw[dimline] (2.33,.185)--(3.04,.185);
    \node[above,font=\footnotesize,inner sep=.8pt] at (2.70,.210) {$\delta T$};
    \node at (1.03,-.57) {finite $T$};
  \end{scope}
  \draw[->,black!60,thick] (10.49,.03)--(10.90,.03);
  \begin{scope}[shift={(11.01,0)}]
    \framehalf{(d) Two arcs$^*$}{$\theta=\theta_*>0$}
    \draw[saddle] (0,.9)..controls (.73,.9) and (1.33,.97)..(1.69,.97)
      (2.22,-.97)..controls (2.45,-.97) and (2.82,-.94)..(3.04,-.94);
    \draw[fast] (1.69,.97)..controls (1.93,.97) and (1.88,.66)..(1.96,0)
       ..controls (2.04,-.66) and (2,-.97)..(2.22,-.97);
    \pic at (1.96,0) {cutmark};
    \node at (.81,-.56) {front};
  \end{scope}
  % Regime brackets aligned with the exact panels they connect.
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (7.38,-1.65)--(14.01,-1.65);
  \node at (10.7,-2.06) {Fixed $\mathcal P=2L$ in Theorem~\ref{thm:opening}};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (3.71,-2.28)--(10.34,-2.28);
  \node at (7.02,-2.69) {(b)--(c) \ Homoclinic limit in Theorem~\ref{thm:connect}};
  % (e) Incoming saddle arc, (f) quadratic contact, (g) outgoing pair.
  \begin{scope}[shift={(0,-4.65)}]
    \framehalf{(e) Incoming$^*$}{$u_0(0)>r_f$}
    \draw[saddle] (0,.755)..controls (.92,.755) and (1.46,.895)..(1.94,.97)
      (2.4,-.97)..controls (2.56,-.89) and (2.8,-.77)..(3.04,-.77);
    \draw[fast] (1.94,.97)..controls (2.14,.97) and (2.11,.59)..(2.17,0)
       ..controls (2.23,-.59) and (2.21,-.97)..(2.4,-.97);
    \pic at (2.17,0) {cutmark};
    \node at (.91,-.55) {saddle};
  \end{scope}
  \draw[->,black!60,thick] (3.15,-4.62)--(3.56,-4.62);
  \begin{scope}[shift={(3.67,-4.65)}]
    \framehalf{(f) Contact}{$u_0(0)=r_f$}
    \draw[saddle] (0,.565)..controls (.98,.565) and (1.51,.811)..(2.01,.97)
      (2.47,-.97)..controls (2.69,-.84) and (2.8,-.77)..(3.04,-.77);
    \draw[fast] (2.01,.97)..controls (2.21,.97) and (2.18,.59)..(2.24,0)
       ..controls (2.30,-.59) and (2.28,-.97)..(2.47,-.97);
    \pic at (2.24,0) {cutmark};
    \draw[fill=white] (0,.565) circle (2.2pt);
    \node at (.98,-.55) {Thm.~\ref{thm:contact}};
  \end{scope}
  \draw[->,black!60,thick] (6.82,-4.62)--(7.23,-4.62);
  \begin{scope}[shift={(10.7,-4.65)}]
    \node[font=\footnotesize\bfseries] at (0,1.34) {(g) After contact$^*$ to terminal return};
    \draw[foldlevel] (-3.35,.565)--(3.35,.565);
    \foreach \s in {-1,1}{
      \begin{scope}[xscale=\s]
        \draw[reflected] (3.35,-1.04)--(3.35,1.1);
        \draw[elliptic] (0,.246)..controls (.43,.246) and (.85,.386)..(1.24,.565);
        \draw[saddle] (1.24,.565)..controls (1.61,.735) and (1.96,.91)..(2.21,.97)
            (2.69,-.97)..controls (2.96,-.78) and (3.14,-.751)..(3.35,-.751);
        \draw[fast] (2.21,.97)..controls (2.41,.97) and (2.39,.59)..(2.45,0)
            ..controls (2.51,-.59) and (2.49,-.97)..(2.69,-.97);
        \pic at (1.24,.565) {slowturn};
        \pic at (2.45,0) {cutmark};
      \end{scope}}
    \draw[reflected] (0,-.45)--(0,1.1);
    \node[below] at (0,-.47) {End at $A=A_T(\delta)$};
    \node at (0,-1.34) {$[-\mathcal P/2,\mathcal P/2]$, \ Thm.~\ref{thm:cubicpath}(2)};
  \end{scope}
  \node at (7.02,-6.58)
   {$^*$\,Joint on a common graph of exact waves (Theorem~\ref{thm:matching})};
\end{tikzpicture}%
% END paper/connection-figure.tex
\caption{Schematic continuation in the biased cubic, with independently
rescaled half-periods in (a)--(f) and a full period in (g).}\label{fig:connect}
\end{figure}

\par\noindent\textbf{How two families meet.}\enspace
At each star in Figure~\ref{fig:connect} two constructions give
waves close to the same reduced profile. How do we join the
\emph{exact} waves at fixed $\delta$? We align the layers at
transverse cuts, use the same physical equations and boundary conditions, and
release the conditions fixing the allowed free parameters or
lengths. Once both waves are regular shadows of a simple
reduced match, they lie on one local graph by
Theorem~\ref{thm:matching}(3)--(4). We can interpolate the free data and
the small oscillatory data on the elliptic intervals while solving
the matching equations (Section~\ref{sub:join}). The period
and the rescaled profiles $(u,v)(\mathcal P\,\cdot)$ in
$C^2(\R/\mathbb Z)$ then vary continuously.

For this argument each slow interval must have positive limiting
length. Any crossings must be simple and separated from each other
and the ends. Two transitions violate these requirements. We fix
regular joints on either side of each transition before taking
$\delta$ small and use a uniform construction in between.

\par\noindent\textbf{Opening the pulse.}\enspace
We continue the local branch of Theorem~\ref{thm:LS}
first to a shorter wavelength, then to a localized fast
excursion of period $2L$ on a nearly constant saddle
background (Theorem~\ref{thm:pulse}). Its change of sign
of $F_u$ takes place on the fast scale. Farther along the
frozen homoclinics the point of zero fast momentum approaches
a second saddle.
We cut at $u=0$ and keep the small half-period $L$ fixed.
In Theorem~\ref{thm:opening} the short side grows from
$\delta T$, with $T$ large and fixed, to a fixed fraction
of $L$. We match the actual slow fluxes and signed fast
slopes of two mixed boundary problems. At the short end,
as $\delta\to0$, the frozen orbit turns after fast time
$T$ at energy strictly below the second saddle height.
This gives an overlap with the pulses \emph{before}
equality of heights. Here the common graph uses a
half homoclinic at the short reflection. At the other end
of the opening it uses two saddle arcs of positive length.
The equal-height and vector mean conditions
arise in a different limit, $L\to0$, $\delta/L\to0$ with
both fractions tending to positive values, under the
convergence assumptions of Section~\ref{sec:maxwell}.1.

\par\noindent\textbf{Crossings at a reflection.}\enspace
In the next family the positive slow arc approaches
$u=r_f$ at its reflection. At quadratic contact the crossing speed $(F_u)_x$
vanishes. Beyond contact, even reflection gives two
simple crossings with an elliptic segment between them. The opposite slow
arc remains on a saddle sheet. For a fixed outgoing
member the elliptic segment has positive limiting length.

Theorem~\ref{thm:contact} treats one or several such contacts.
We require a simple zero of the finite matching equations and the
positive upper curvature root with strictly positive polynomial
derivative in \eqref{eq:rootcontact}--\eqref{eq:etacontact}.
We recover the squared speed by integrating from two different
points, the fold and the reflection. A weighted curvature estimate
leads to three inner limits. We use Fourier analysis for the even
fourth-order equation with positive leading coefficient and treat
the two degenerate limits separately. The choice between the two
linear conditions in \eqref{eq:pins} supplies a right inverse.
We drop these auxiliary conditions before solving for the profiles.

With $C=0$ fixed, odd symmetry permits division of the
fast matching equation by $1-2\theta$ after matching
the slow fluxes. Only the last opening wave, already odd
across the cut, and the next symmetric arc need the common
quarter problem. The symmetric family encounters both folds
and acquires four crossings. When $C$ can vary as well,
we can solve the undivided equation for $C$. This permits
continuation under symmetry-breaking changes
(Theorem~\ref{thm:twocontacts}).

The sign of the feedback matters for the endpoint. At zero bias and fixed small
positive $b_i$, Corollary~\ref{cor:positiveno} excludes a
regular limiting canard at the first Turing threshold of
the positive state. Zeros of $F_u$ on diffusive profiles
can coalesce in the limit. In a quadratic system,
Proposition~\ref{prop:globalno} excludes regular periodic
canard returns at every parameter despite onset and a pulse.

\subsection{The return through separated folds}

Differentiating $F=0$ along a slow arc gives $F_vq=0$ at a fold,
where $q=v_x$ can be nonzero. In the cubic of
Theorem~\ref{thm:cubicpath} each $(w_i)_x$ is strictly
negative at the positive crossing when we travel from the
reflection to the cut. For a regular crossing we
also need
\[
 \Delta=(F_{uv}q)^2-F_{uu}\big(F_{vv}[q,q]+F_v H\big)>0,
 \qquad H=-D^{-1}G .
\]
At a simple fold, $F_vq=0$ and $\Delta>0$ give exactly two
regular germs, with $(F_u)_x=\pm\sqrt{\Delta}$
(Proposition~\ref{prop:germs}). For separated crossings we
match slow positions and velocities and fast layer slopes,
with one additional compatibility condition per crossing.

Theorem~\ref{thm:matching} gives persistence at a simple
zero and describes all regular shadows of
Definition~\ref{def:shadow} solving the same physical
problem. These have convergent data, $C^1$ convergence of
$v$ throughout each interval and of $u$ on compact sets
away from saddle ends, including the crossings.
They also satisfy the uniform approximation by the slow
profile and its layers in \eqref{eq:shadow} after alignment.
This converse applies at the ordinary joints. We obtain
existence through contact without a corresponding
classification there.

We measure the small oscillations by $F$ at a reflected
elliptic end and by $F$ and $\delta F_x$ at one point of
each full elliptic interval. Theorem~\ref{thm:phase} computes their leading
effect by linear transmission with a principal value and a
point mass at each turn. At a simple matching zero, if $u_{xx}$ stays bounded
on compact slow portions, the finite matching data differ by
$O(\delta^{5/2})$ from those selected by setting the observation
increments to zero.

In the cubic with $m\ge2$, fix $A$ in a compact subinterval
of $(2/3,8/9)$, distinct $d_i>1$ and sufficiently small
$b=(b_2,\ldots,b_m)$.
Near the symmetric four-crossing return at $C=0$ consider
the two reflected arcs with their common $u=0$ cut. Orient
both towards the cut and reverse the sign of the states and
bias on the negative arc. Put $h_0=\delta/\ell$ for limiting
quarter length $\ell$.

For bounded curvature the bias and the offset from the selected
period are $O(h_0^{5/2})$. At this scale their leading terms
use the difference and sum, respectively, of the two scaled
increments of $F$ at the reflections \eqref{eq:width}.
The coefficients are linearly independent first harmonics of
one angle $S/\delta+\theta$ with fixed $S>0$ and $\theta$. At angles tending to a zero
of either harmonic the corresponding offset is $o(h_0^{5/2})$.
Away from both zero sets we can prescribe both offsets on
the $h_0^{5/2}$ scale. Theorem~\ref{thm:width} treats sufficiently
large $d_i$. Corollary~\ref{cor:widthpath} extends the result
to all fixed distinct $d_i>1$ and joins these waves to onset
with $A,C$ and the period free along the path.

The matching equations also describe a quadratic fold of
the return, distinct from the fold of $F=0$. We resolve the
loss of solutions on the scale of the oscillatory displacement
in Theorem~\ref{thm:split}. At fixed kinetics in a polynomial
system with a diffusing gain we obtain at least
$c\delta^{-1/4+\beta/2}$ different least periods for every
small $\delta$ and fixed $0<\beta<1/2$, with the same fast
curvature at the positive reflection (Theorem~\ref{thm:gain}).
The separation of these branches is local in the matching
problem.

\subsection{Relation to earlier results}

The geometric studies of the van der Pol PDE \cite{VDK}
and the Brusselator \cite{JDKV} concern two scalar components,
as does the general analysis in \cite{JKV}.
For a nondegenerate fold Jencks, Kaper and Vo
\cite[Definitions 1.1--1.4, Theorems 1.1--1.2]{JKV}
obtain spatial and maximal spatial canards for small positive
diffusion ratio and nonnegative unfolding parameter in their
normalization. With a transversely passing equilibrium and
a subcritical or supercritical Turing bifurcation they obtain
periodic canards on families from that bifurcation. Their
local variational analysis already uses the inhomogeneous
Airy equation \cite[Appendix C]{JKV}. We use it to transmit
two real data through a crossing to the global matching
equations. Our terminal waves must follow prescribed arcs
of positive limiting lengths. Shrinking patterns and the
general maximal-canard problem fall outside that definition.

Brown et al.\ \cite[\S\S2,6, Theorems 1--3]{Brown} describe
a pulse and then two fronts in the transition from onset
to large periodic patterns. Their numerical continuation
varies a kinetic coefficient at fixed length. In their
asymptotic regime the secondary weight and bias are of
order $\varepsilon$, and their length is a half-period
\cite[Assumption~1 and (6)]{Brown}. Their slow equation
\cite[(7)]{Brown} is restricted to the outer sheets.
We use their model with additional slow species, allow fixed
nonzero secondary feedback as $\delta\to0$ and continue
through the creation of slow crossings. At zero secondary
feedback and zero bias the extra half-period beyond their
outer-sheet bound is twice the distance from a reflection
to the fold, as shown in \eqref{eq:Browncomparison}.

The higher-dimensional theory of Wechselberger
\cite[Assumptions 1--2 and Theorem 2.2]{W} uses a reduction
to one critical fast direction. At our fold the fast
linearization is
$\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$.
Both eigenvalues vanish and an entire adjacent sheet is
elliptic. This is why the spatial problem requires estimates
through turning points.

For arbitrary numbers of species there are general instability
criteria \cite{VC} and fifth-order normal form calculations
\cite{VCnf}. Here a singular diffusion limit at an equilibrium
fold selects the wavenumber. Under a transverse passage of the equilibrium and stability of every finite
mode at the limiting fold, the first nonzero large-wavenumber
feedback moment and its unfolding determine the threshold.
Generically the squared wavenumber is asymptotic to
$\sqrt{-F_vD^{-1}G_u}/\delta$. Several slow species allow
cancellations, leading to the alternative balances in
Table~\ref{tab:scales}. In these regimes the local
bifurcation is uniformly subcritical. The small waves have a
positive temporal eigenvalue for perturbations of their own
period (Theorem~\ref{thm:LS}). The continuation to long waves
concerns stationary solutions.

\par\noindent\textbf{Organization.}\enspace
Sections~\ref{sec:fold}--\ref{sec:transfer} pass from a single
crossing to a return, prove Theorem~\ref{thm:matching} and compute the
effect of the elliptic oscillations. Sections~\ref{sec:onset}--\ref{sec:connection}
connect two length scales. After locating onset and giving an
obstruction to closure by slow arcs alone, we construct a pulse,
open it into two fronts and pass through contact. In
Section~\ref{sec:connection} we join the families and show why
a global hypothesis is needed.

Sections~\ref{sec:example}--\ref{sec:boundary} verify the tests
in the cubic and examine the role of the feedback sign.
Sections~\ref{sec:selection} and \ref{sec:gain} use the phase
calculation for selection and multiplicity.
Section~\ref{sec:discussion} gives open questions.
Appendices~\ref{sec:airy} and \ref{sec:contactoperator} supply
the Airy normalization and the integral estimates at contact.

For the connection itself, one can read the tests in
Sections~\ref{sec:fold}--\ref{sec:matching}, then the joining
argument in Section~\ref{sec:connection}. The model and arcs in
Sections~\ref{sec:example}.1--\ref{sec:example}.2 introduce the
application in Theorem~\ref{thm:cubicpath}.

\par\noindent\textbf{Conventions and notation.}\enspace
All reactions are $C^\infty$ on neighborhoods of the compact
sets under consideration, smoothly up to $\delta=0$.
Vectors are columns and derivatives of scalar functions are rows.
Parameter arguments are suppressed when fixed. Period means
a spatial period, with minimality stated separately. All limits
of small positive diffusion are for fixed finite $m$.
% END paper/intro.tex
% BEGIN paper/fold.tex
\section{Crossing slopes at a fold}\label{sec:fold}

A slow trajectory can be tangent to the projection of a fold even when
several of its components have nonzero velocity. We first determine
what replaces the turning of a single inhibitor. The stationary equations and
their reduced equations are
\begin{equation}\label{eq:steady}
 \delta^2 u_{xx}+F(u,v)=0,\qquad v_{xx}=H(u,v),\qquad H=-D^{-1}G,
\end{equation}
and
\begin{equation}\label{eq:reduced}
 F(u,v)=0,\qquad v_x=q,\qquad q_x=H(u,v),
\end{equation}
respectively. We evaluate the reactions at the given $\delta$ in
\eqref{eq:steady} and at zero diffusion in \eqref{eq:reduced}.
We use $a=F_u$ and $B=F_v$, a row.
For frozen $v$ the fast equation in $x/\delta$ has eigenvalues
$\pm\sqrt{-a}$ at a root. We call the parts $a<0$ and $a>0$ of
$F=0$ the saddle and elliptic sheets, respectively. The latter
has a local potential minimum in the fast equation.

\begin{definition}\label{def:fold}
A simple fold satisfies $F=a=0$, $F_{uu}\ne0$ and $B\ne0$.
A folded point of \eqref{eq:reduced} is a simple fold with $Bq=0$.
A regular crossing is a solution of \eqref{eq:reduced} with
$u\in C^1$ through a simple fold at which $a_x\ne0$.
\end{definition}

The following number depends on the velocity as well as the state.
All derivatives on its right are evaluated at the fold.
\begin{equation}\label{eq:Delta}
 \Delta=(F_{uv}q)^2-F_{uu}\big(F_{vv}[q,q]+BH\big).
\end{equation}

\begin{proposition}\label{prop:germs}
A regular crossing requires $Bq=0$ and $\Delta>0$.
Through each folded point with $\Delta>0$ there are exactly two
regular crossing germs, both smooth, with
\begin{equation}\label{eq:slopes}
 u_x=\frac{-F_{uv}q\pm\sqrt{\Delta}}{F_{uu}},
 \qquad a_x=\pm\sqrt{\Delta}.
\end{equation}
They depend smoothly on the folded point and parameters, locally
for each choice of sign. If $\Delta<0$ there is no differentiable
passage. If $\Delta=0$ every differentiable passage has $a_x=0$.
\end{proposition}

\begin{proof}
Differentiation gives $a u_x+Bq=0$. At the fold a second-order
Taylor expansion with $u(x)=u(0)+x u_x(0)+o(x)$ gives
\[
 F_{uu}u_x^2+2F_{uv}q\,u_x+F_{vv}[q,q]+BH=0 .
\]
This proves necessity, including the assertions at $\Delta\le0$.

For sufficiency we solve $F_u(y(v),v)=0$ and use Taylor's integral
formula at $y(v)$. In a smooth coordinate $z$ with $z_u>0$ we have
\begin{equation}\label{eq:foldcoord}
 F=\nu(z^2-K(v)),\qquad \nu=\sgn F_{uu},\qquad u=\psi(z,v).
\end{equation}
Indeed, $z$ is $u-y(v)$ times the square root of the absolute
quadratic coefficient in that formula. At the data $v_0,q_0$,
$K=K_v q_0=0$. The second derivative of $K$ along $v$ there is
\[
  K_{vv}[q_0,q_0]+K_v H
 =-\nu\big(F_{vv}[q_0,q_0]-(F_{uv}q_0)^2/F_{uu}+BH\big)
 =\Delta/|F_{uu}|.
\]
We set $z=xw$ and let $v_w$ solve
$v''=H(\psi(xw,v),v)$ with $(v,v')(0)=(v_0,q_0)$.
Integrating $(K(v_w))''$ twice and dividing $z^2=K(v_w)$
by $x^2$ gives the fixed point equation on $|x|\le b$,
\begin{equation}\label{eq:germfp}
 w(x)=\pm\left(\int_0^1(1-t)
      (K(v_w))''(tx)\dd t\right)^{1/2}.
\end{equation}
The integrand uses only $v_w,v_w',xw$ and smooth functions of these.
On a fixed ball about the signed root at zero, the right side has
Lipschitz constant $O(b)$ in the uniform norm by integration of the
initial value problem. It maps this ball into itself for small $b$.
Any differentiable crossing gives a continuous $w$ with one of these
values at zero.

For each fixed integer $j\ge1$, we rescale $x=bX$. In $C^j([-1,1])$ the
dependence of $bXw$ on $w$ has norm $O_j(b)$. The integral equations
for $v_w,v_w'$ have factors $b$ in these variables. They give the
same contraction estimate in $C^j$ on a fixed ball, possibly after
reducing $b$. The fixed points agree by continuous uniqueness and
extend smoothly off zero by the ordinary equations. Differentiation
of the contraction, or the convergent geometric series for its
linear inverse, gives smooth dependence. Finally $a_x=2\nu z_u w$
at the fold, proving \eqref{eq:slopes}.
\end{proof}

One can also read \eqref{eq:Delta} from the desingularized vector
field on $F=0$,
\begin{equation}\label{eq:desing}
 \dot u=-Bq,\qquad \dot v=a q,\qquad\dot q=aH,\qquad \dot x=a .
\end{equation}
The functions $(a,Bq)$ are independent transverse coordinates
there, by $F_{uu}\ne0$ and $B\ne0$. The folded set has dimension
$2m-2$. On its two-dimensional normal quotient the linearization is
\[
 \begin{pmatrix}
 F_{uv}q&-F_{uu}\\ F_{vv}[q,q]+BH&-F_{uv}q
 \end{pmatrix}.
\]
Thus $\Delta>0$ is precisely the normal saddle condition. Reversing
$x$ maps $q$ to $-q$ and interchanges the two orientations. Only
$q=0$ is fixed by this reversal on the folded set. In particular,
for the two-scalar form $F=-v-u^2+\cdots$,
$H=-\lambda/2+\cdots$ at the origin in \cite[(1.3), (1.5)]{JKV},
one obtains $q=0$, $\Delta=\lambda$ and slopes
$\pm\sqrt{\lambda}/2$. Corollary~\ref{cor:local} realizes each regular
germ at positive diffusion by Theorem~\ref{thm:matching}.

\subsection{Equilibria at a fold}\label{sub:equilibrium}

To compare this geometry with diffusion-driven instability, suppose
$F=G=0$ at a simple fold and the kinetic Jacobian is invertible.
Let equilibria $(u_e,v_e)$ vary transversely, so that $a_e=F_u(u_e,v_e)$
is a parameter. At each parameter project the equilibrium onto
$F=F_u=0$ by keeping $m-1$ transverse slow coordinates fixed and
adjusting $u$ and a slow coordinate on which $B$ is nonzero.
Write $(u_f,v_f)$ for the result. Set
\begin{equation}\label{eq:gamma}
 \gamma=B H_u=-B D^{-1}G_u
\end{equation}
at the original equilibrium fold. Expanding the two defining
equations gives
\begin{equation}\label{eq:project}
 u_f-u_e=-a_e/F_{uu}+O(a_e^2),\qquad v_f-v_e=O(a_e^2),
 \qquad \Delta(u_f,v_f,0)=\gamma a_e+O(a_e^2).
\end{equation}
In particular, the leading coefficient is independent of the
specified projection. At the meeting of the equilibrium and folded
sets the matrix on the normal quotient following
\eqref{eq:desing} is nonzero and nilpotent. For $m=1$ with
$\gamma>0$ this recovers the exchange at the reversible folded
saddle-node of type II. The normal eigenvalues pass from a real pair to an
imaginary pair as $\Delta$ changes from positive to negative
\cite[\S5, Table~1, (5.4), (5.6)]{VDK},
\cite[\S3.4, (3.13), Appendix F.2]{JKV}.
For $m>1$ the other
folded points remain relevant. For example, if $\gamma=0$ and
$BH_v$ is nonzero on $\ker B$, variation of $v_f$ tangent to the
fold at fixed parameters changes $\Delta$ to first order even at
$q=0$. Indeed, its directional derivative in this case is
$-F_{uu}BH_v\,\mathrm dv_f$. Section~\ref{sec:onset} relates this
case to cancellations in the dispersion relation.
% END paper/fold.tex
% BEGIN paper/matching.tex
\section{A finite matching problem for periodic canards}\label{sec:matching}

The sign in \eqref{eq:slopes} selects one of the two local
germs through a folded point with $\Delta>0$.
To continue it around a period
we have to match the slow position and velocity, the fast transitions
and the oscillations on the elliptic intervals. We describe the test
on one oriented interval first. Its data and output are finite even
if the wavelength on an elliptic interval tends to zero.

\subsection{Slow arcs and end conditions}

On an oriented interval of length $\ell>0$ we use $s\in[0,1]$
and set $h=\delta/\ell$. With primes denoting $s$ derivatives,
the equations are
\begin{equation}\label{eq:edge}
 h^2u''+F(u,v;\lambda,\delta)=0,\qquad
 v''=\ell^2 H(u,v;\lambda,\delta).
\end{equation}
Here $\lambda$ can include any freely varied reaction parameters.
In the chosen orientation the fast momentum is $\delta u_x=hu'$
and the slow velocity is $v'/\ell$.

\begin{definition}\label{def:arc}
A reference arc is a smooth solution $(u_0,v_0)$ of \eqref{eq:edge}
at $\delta=0$. All zeros of $a(s)=F_u(u_0,v_0)$ lie in the interior,
are simple and are regular crossings. The right endpoint is on a
saddle sheet. A left endpoint on an elliptic sheet is either open
or a reflection point with $v_0'(0)=0$. At every saddle endpoint
$e\in\{0,1\}$ specify a half-line solution
\begin{equation}\label{eq:layer}
 Y_e''+F(Y_e,v_0(e);\lambda,0)=0,\qquad
 Y_e(+\infty)=u_0(e),\qquad y=|s-e|/h
\end{equation}
where primes on $Y_e$ mean $y$ derivatives. Use one of the following
boundary conditions, also imposed on $u$ at positive $h$.
\begin{itemize}
 \item For a prescribed value use $Y_e(0)=c_e$, $u(e)=c_e$.
 If $Y_e$ is nonconstant require $Y_e'(0)\ne0$.
 \item For a reflection use $Y_e'(0)=0$, $u'(e)=0$.
\end{itemize}
Constant layers are allowed in both cases.
\end{definition}

Definition~\ref{def:arc} allows intervals with no crossings.
Each limit in \eqref{eq:layer} is approached exponentially by the
energy integral and $a(e)<0$. The derivative of a nonconstant layer
spans the decaying solutions of its scalar variational equation.
At a nonconstant Neumann layer $Y_e''(0)\ne0$ by uniqueness. Thus the required
homogeneous condition never holds for a nonzero decaying variation.
For a constant layer the decaying solution is a single exponential.
These facts apply also to an ordinary cut through a saddle arc,
with $c_e$ varied in the matching problem.

We use the finite data
\[
 z=(v(0),v'(0),\ell,\lambda,(c_e)_e)
\]
or smooth coordinates for a specified subfamily. At a reflected
elliptic left end set $v'(0)=0$ identically. At a saddle reflection
one may fix this velocity or impose it in the final matching.
The convention for $v(0),v'(0)$ is to prescribe the actual data,
including any boundary corrections. We fix one observation point $b$ in the $s$ coordinate
on each component of $\{a>0\}$, taking $b=0$ if the component
meets the left end. For any
profile let
\begin{equation}\label{eq:obs}
 \mathcal{O}_b(u,v)=(F(u,v),h(F(u,v))')(b).
\end{equation}
At a reflected elliptic end retain only the first component and
impose $u'(0)=0$. At an open elliptic end use both components.
Thus there are two numbers per interior elliptic interval and one
per reflected half interval, as illustrated in Figure~\ref{fig:interval}.
The arrows show propagation from an observation towards a
turning point, a simple zero of $a=F_u$. The local coordinate
$t$ in \eqref{eq:WKB} increases in the reverse direction,
from that zero to the observation.

\begin{figure}[!htbp]
\centering
% BEGIN paper/interval-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
 \foreach \y in {0,1.55}{
   \draw[black!45,thin] (0,\y-.19)--(0,\y+.19) (11.8,\y-.19)--(11.8,\y+.19);
 }
 \draw[elliptic] (0,1.55)--(3.6,1.55);
 \draw[saddle] (3.6,1.55)--(11.8,1.55);
 \draw[->,thick] (.24,1.74)--(3.39,1.74);
 \draw[saddle] (0,0)--(2.45,0) (9.35,0)--(11.8,0);
 \draw[elliptic] (2.45,0)--(9.35,0);
 \draw[->,thick] (5.40,.19)--(2.67,.19);
 \draw[->,thick] (5.82,.19)--(9.13,.19);
 \foreach \x/\y in {3.6/1.55,2.45/0,9.35/0}{\pic at (\x,\y) {slowturn};}
 \foreach \x/\y in {0/1.55,5.6/0}{\fill[blue] (\x-.075,\y-.075) rectangle (\x+.075,\y+.075);}
 \node[above right] at (-.27,1.84) {Reflection};
 \node[below] at (0,1.45) {$F\ (b=0)$};
 \node[above] at (3.6,1.84) {$s_1$};
 \node[above left] at (11.98,1.84) {Saddle end};
 \node[below] at (1.8,1.45) {$a>0$};
 \node[below] at (7.6,1.45) {$a<0$};
 \node[below] at (1.1,-.08) {$a<0$};
 \node[below] at (2.45,-.08) {$s_1$};
 \node[below] at (5.6,-.08) {$(F,hF')$ at $b$};
 \node[below] at (9.35,-.08) {$s_2$};
 \node[below] at (10.7,-.08) {$a<0$};
 \node[above] at (5.6,.22) {$a>0$};
\end{tikzpicture}%
% END paper/interval-figure.tex
\caption{One observation at a reflection and a pair in the
interior, propagated to the simple crossings.}\label{fig:interval}
\end{figure}

\subsection{The reduced matching equations}

To define a smooth shooting map even at data which miss a fold,
we temporarily allow a scalar forcing near each crossing. Write
$s_j$ for the crossings in increasing order, $1\le j\le K$.
Take smooth $\chi_j$ between zero and one supported on small
disjoint intervals about $s_j$, equal to one on smaller intervals
and zero near the observations and ends. Solve
\begin{equation}\label{eq:aux}
 h^2u''+F(u,v;\lambda,\delta)+\sum_{j=1}^K\sigma_j\chi_j=0,\qquad
 v''=\ell^2 H(u,v;\lambda,\delta)
\end{equation}
with the data just specified. We solve for the $K$ numbers
$\sigma_j$ and require $\sigma=0$ in the final test.

\begin{construction}\label{con:matching}
At $h=0$ solve \eqref{eq:aux} on the continued crossing germs with
the initial slow data in $z$. Use the continued layers
\eqref{eq:layer} at the resulting saddle ends. Output the coefficients
$\sigma$, the slow end data $(v,v'/\ell)$ and the fast data $(u,hu')$
at saddle ends. For the latter use $(Y_e(0),(1-2e)Y_e'(0))$.
We denote this list by $T_0(z)$. Existence, uniqueness near the
specified arcs and a variational test for its derivative are given
in Lemma~\ref{lem:outer}. At $h>0$ the same output convention uses
the actual endpoint values.
\end{construction}

For a periodic construction take finitely many such intervals.
At an interior cut prescribe the same $c$ on both sides, match
$v,v'/\ell$ and $hu'$ with signs for the orientations, and set all
$\sigma_j=0$. A cut through an ordinary saddle arc uses $c$ as an
unknown. At a fast front one may fix a transverse level $c$ to locate
the cut. Matching the signed layer slopes includes the usual equal
area condition
\[
 \int_{u_-}^{u_+}F(u,v;\lambda,0)\dd u=0
\]
for limiting roots $u_\pm$ at a common $v$, by integration against
$Y'$. Existence of the specified half orbits is part of the test.
At a reflection we impose zero slow velocity as well as the fast
Neumann condition. One can close a circle by matching across the
last cut or extend a path between reflections by even reflection.
With an odd reaction one can also use an odd reflection at $u=v=0$.
More generally, if both reaction and diffusion commute with a diagonal
sign matrix $S$, reflection followed by $S$ is a symmetry.
The fixed point conditions on $Y=(u,v)$ are $Y=SY$ and $Y'=-SY'$.
A path between two elliptic ends can be divided at any intervening
saddle point and the two intervals oriented towards the cut.

Write $M_0(z)$ for the resulting residuals, with all interval data
combined into $z$. More generally we allow smooth finite equations
on the data and outputs, including gauges to fix translation,
retaining $\sigma=0$. They must imply the stated matching when used
for periodic solutions. A square system has a \emph{simple zero} if
$D_z M_0$ is invertible there. In counting unknowns one must include
one scalar compatibility condition per crossing, in addition to the
slow matching and the fast slope at each internal cut. For example,
a reflected half interval with one crossing, a half front at the
other end and an odd reflection there has $m$ free initial positions
and a length. It requires $\sigma=0$ and $m$ terminal slow values.
For several crossings the lengths alone need not suffice.

\begin{definition}\label{def:shadow}
A regular shadow of the given arcs and layers is a family or sequence
as $\delta\downarrow0$ with data tending to the reference data,
$v\to v_0$ in $C^1[0,1]$ on each interval and $u\to u_0$ in $C^1$
on every compact subinterval away from the saddle endpoints.
This includes the crossings and any elliptic end. In addition,
uniformly on each interval,
\begin{equation}\label{eq:shadow}
 u(s)-u_0(s)-\sum_e\big(Y_e(|s-e|/h)-u_0(e)\big)\longrightarrow0 .
\end{equation}
The sum is over the saddle ends. We call the shadow a periodic
spatial canard if it solves the stationary PDE periodically and
has at least one crossing. We say the curvature is bounded if
$u''$ stays bounded on each of the indicated compact subintervals.
\end{definition}

Thus $v$ converges with its derivative even in the end layers.
For $u$ only the uniform approximation \eqref{eq:shadow} extends
to the saddle ends. At a crossing the slow motion persists on both
sides for positive limiting lengths and can include rapid
oscillations of small derivative.
We fix cut locations by their fast levels when comparing profiles
with layers. In particular \eqref{eq:shadow} does not ask a shifted
thin front to be uniformly close before alignment.

\subsection{Persistence, continuation and the converse}

The observation reference in the theorem is a smooth choice with
a full expansion. Its coefficients are determined by ordinary
linear equations. Different smooth realizations of that expansion
have the same algebraic predictions.

\begin{theorem}\label{thm:matching}
For any finite set of reference arcs of Definition~\ref{def:arc}
one can choose the supports in \eqref{eq:aux} sufficiently small
so that the following statements hold on a fixed neighborhood of
the data, for every sufficiently small $\delta>0$.
\begin{enumerate}
\item There are solutions $(u_*,v_*,\sigma_*)$ of \eqref{eq:aux}
with the prescribed endpoints and initial slow data. Their outputs
$T_\delta^*(z)$ are smooth up to $\delta=0$, with value $T_0(z)$.
The profiles have expansions to all orders in powers of $h$ with
exponentially decreasing end corrections, as in
\eqref{eq:series}. On compact slow subintervals the expansions
hold with all spatial derivatives.
\item For all sufficiently small vectors $\zeta=(\zeta_b)_b$ there
is a locally unique solution near this choice with
\begin{equation}\label{eq:station}
 \mathcal{O}_b(u,v)=\mathcal{O}_b(u_*,v_*)+h\zeta_b .
\end{equation}
The output $T_\delta(z,\zeta)$ is smooth for $\delta>0$. Uniformly,
\begin{align}
 |T_\delta-T_\delta^*|&\le C h^{3/2}|\zeta|,
 &\quad |D_z(T_\delta-T_\delta^*)|&\le C h^{1/2}|\zeta|,\label{eq:upper}\\
 \norm{u-u_*}_\infty&\le C h^{5/6}|\zeta|,
 &\norm{u'-u_*'}_\infty&\le C|\zeta| .\label{eq:fastupper}
\end{align}
Local uniqueness is in a ball of radius $c h^{3/2}$ in the
weighted norm \eqref{eq:N}. For a reflected elliptic end the
omitted derivative in \eqref{eq:station} is zero.
\item Replace $T_0$ by $T_\delta$ in the matching equations to obtain
$M_\delta(z,\zeta)$. Every zero approaching the given data with
$\zeta=o(1)$ gives a regular shadow. Conversely, every regular shadow
solving the given problem lies in this description for small $\delta$,
with $\zeta=o(1)$. Bounded curvature is equivalent to
$\zeta=O(\delta)$.
\item At a simple zero $z_0$ there is, for each sufficiently small
$\zeta$, a unique nearby zero $z_\delta(\zeta)$. The selected zero
$z_\delta^*=z_\delta(0)$ extends smoothly to $z_0$. We have
\begin{equation}\label{eq:zbound}
 z_\delta(\zeta)=z_\delta^*+O(\delta^{3/2}|\zeta|).
\end{equation}
The conclusions are uniform on compact families where the hypotheses
hold. In particular the zero persists under small smooth perturbations
preserving the types of boundary conditions and the available variables.
\end{enumerate}
\end{theorem}

On a circle with at least one crossing there is a saddle arc on
which to make an ordinary cut. Every exact match is $C^2$ at the
cuts by \eqref{eq:edge} and then smooth. It gives a time-independent
solution on the line and on the corresponding periodic domain.
No nonresonance restriction on the sequence of diffusivities occurs
in Theorem~\ref{thm:matching}. In \eqref{eq:globalphase}
we compute the leading term of the difference bounded in
\eqref{eq:zbound}, including its possible zeros.

Here are two consequences concerning passage and loss of closure.
The first uses a free local boundary, so that no global return
assumption is involved.

\begin{corollary}\label{cor:local}
Each regular germ in Proposition~\ref{prop:germs} is the limit on
a fixed neighborhood of the crossing of actual solutions of
\eqref{eq:steady} for all small $\delta>0$, at the given reaction
parameters. Convergence can be taken in every $C^j$ there.
\end{corollary}

\begin{proof}
We orient the arc from the elliptic side, with an open left endpoint,
and end a little beyond the crossing on the saddle side. We
prescribe the endpoint value of a constant reference layer and
vary the initial slow position along a direction $n$
with $Bn=1$ at the crossing. The resulting scalar equation
$\sigma=0$ has nonzero derivative for a short interval. Indeed, if
$\dot\sigma=0$, its slow variation $V$ satisfies
$aU=-BV$, $V''=\ell^2(H_u U+H_v V)$ and $V(0)=n$, $V'(0)=0$.
We place the crossing at $s=1/2$. Since
$|a|\ge c\ell|s-1/2|$, double integration on the left gives
$\|V-n\|_\infty\le C\ell\|V\|_\infty$ there, contradicting
$B V(1/2)=0$ for small $\ell$. We apply
Theorem~\ref{thm:matching} at $\zeta=0$ and restrict the
solutions to an interior interval.
\end{proof}

For a loss of rank we give both a continuation result and an
exclusion with an explicit scale. Here and below comparison of
shadows means that the limiting arcs and layer alignments are fixed.

\begin{corollary}\label{cor:loss}
Allow an additional scalar $\tau$ in $M_0(z,\tau)$. At a zero
suppose $D_zM_0$ has one-dimensional kernel and cokernel,
spanned by $e$ and $l$ (a row), with
\[
 lM_{0,\tau}\ne0,\qquad l D_z^2 M_0[e,e]\ne0 .
\]
The selected equations have a smooth fold at $\tau_\delta^*$
with the usual two and zero nearby solutions on opposite sides.
In the coordinate oriented towards the side with zero solutions,
every regular shadow on that side satisfies
$\tau-\tau_\delta^*=o(\delta^{3/2})$, and one with bounded curvature
satisfies $\tau-\tau_\delta^*=O(\delta^{5/2})$.
\end{corollary}

\begin{proof}
At $\zeta=0$ we solve the range equations by the implicit
function theorem on a complement of $\R e$. For the remaining scalar equation
$g(t,\tau,\delta)=0$ in the kernel coordinate $t$, we have
$g_\tau g_{tt}\ne0$ and $g_t=0$ at the original point.
Solving first for $\tau$ and then for its critical point gives the
asserted fold. In the orientation of the statement the
selected equation has two nearby solutions for $\tau<\tau_\delta^*$
and none for $\tau>\tau_\delta^*$. The scalar residual on the
missing side, in absolute
value, is bounded below by $c(\tau-\tau_\delta^*)$ near the fold.
A perturbation of all the equations by $O(\delta^{3/2}|\zeta|)$
changes the complementary solution and the scalar residual by at
most this order, by \eqref{eq:upper}. Theorem~\ref{thm:matching}(3) gives the two bounds.
\end{proof}
% END paper/matching.tex
% BEGIN paper/expansion.tex
\section{The reduced map and the smooth approximation}\label{sec:expansion}

The forcing coefficients in \eqref{eq:aux} allow independent
variation of the initial slow data without losing the turns.
We first prove this at zero diffusion, then use the same linear
problem at each order of a smooth approximation.

\subsection{A triangular variational problem}

Along the reference arc put
\[
 B=F_v,\qquad C=\ell^2H_u,\qquad E=\ell^2 H_v .
\]
The linearized problem for the slow arc, with smooth right sides
$f,g$, is
\begin{equation}\label{eq:outerlin}
 aU+B V+\sum_j\chi_j\Sigma_j=f,\qquad
 V''=CU+EV+g,\qquad (V,V')(0)=(v_i,q_i).
\end{equation}
The first equation determines $U$ by division at ordinary points.
At a zero of $a$ the numerator must vanish.

\begin{lemma}\label{lem:outer}
For sufficiently small fixed supports in \eqref{eq:aux},
\eqref{eq:outerlin} has exactly one smooth solution $(U,V,\Sigma)$.
For zero data uniqueness holds already for continuous $V,V'$ and
$U\in L^\infty$ satisfying the equations almost everywhere, with
$V'$ absolutely continuous. Construction~\ref{con:matching} then gives
a smooth reduced map near the reference data. Its derivative can
be computed from \eqref{eq:outerlin} and the differentiated
half-line problems.
\end{lemma}

\begin{proof}
We first prove uniqueness in the weak class. A count of
the data on either side of each crossing then gives linear
solvability and the derivative needed for nonlinear continuation.

\step{Step 1. Uniqueness}
In the homogeneous problem $U,V$ vanish up to the first support.
Suppose inductively that the data entering the support of
$\chi_j$ are zero. Let $b$ be the length of this support
to the left of $s_j$.
For $s\le s_j$, the kernel $s-t$ of double integration satisfies
$(s-t)/|a(t)|\le C_0$ for $t\le s$. It follows that
\[
 \norm{V}_\infty\le C_1 b(\norm{V}_\infty+|\Sigma_j|),
 \qquad \Sigma_j=-B(s_j)V(s_j).
\]
The second identity follows by boundedness of $U$. The constants
are independent of $b$ because $|\chi_j|\le1$. For small $b$ we conclude
that $\Sigma_j=0$ and $V,V'$ vanish up to the crossing. On the right, with
$M=\sup_{0<r<b}|V(s_j+r)|/r$, division and integration give
$M\le C_2 b M$, hence $M=0$ for small $b$.
Ordinary uniqueness then extends the zero solution up to the next
support. This proves the induction step.

\step{Step 2. Linear existence}
For fixed $\Sigma$, near a crossing set $t=s-s_j$ and choose
$V_j,V_j'$ subject only to $B_j V_j+\Sigma_j=f_j$, where a
subscript $j$ denotes evaluation at $s_j$. Write
$V=V_j+tW$, $W(0)=V'_j$. The quotient defining $U$ has a
smooth numerator after cancellation of $t$, affine in $W$.
The equation
\[
 W(t)=V'_j + t\int_0^1(1-r)(CU+EV+g)(s_j+rt)\dd r
\]
is contractive on a short interval on both sides. Rescaling as in
\eqref{eq:germfp} gives smoothness. We cut the arc at ordinary
points on either side of each crossing. A crossing piece has $2m-1$
independent data for fixed $\Sigma$, an ordinary piece has $2m$.
Matching $V,V'$ at the cuts and prescribing the left data gives
a square linear system after inclusion of the $K$ unknowns
$\Sigma_j$. It is injective by Step 1 and hence solvable.

\step{Step 3. Nonlinear continuation}
Near each crossing the added term is constant in $s$.
For fixed $\sigma$ the equations for the folded data are
$F+\sigma_j=F_u=Bv'=0$ there. Their differentials are independent
by the simple fold conditions. The data have dimension $2m-2$,
and the crossing position contributes one further variable.
Proposition~\ref{prop:germs}, with $H$ replaced by $\ell^2H$,
gives smooth crossing pieces. Ordinary integration includes the
parts where $\chi_j$ changes. At ordinary cuts we
match $v,v'$ on the same local root of the algebraic equation.
A kernel vector of this square system gives a homogeneous
solution of \eqref{eq:outerlin}. If that solution vanishes, the
variation of the crossing position vanishes by simplicity of the
zero of $a$, and all the folded data variations vanish as well.
Thus the implicit function theorem applies.

At a saddle end, the energy integral gives a smooth curve of
initial data converging to the specified root. Locally at the
root the decaying slope is $-(Y-u_0(e))$ times a smooth positive
square root. We continue this curve back for bounded time along
the chosen half orbit. As shown after Definition~\ref{def:arc},
no nonzero decaying variation satisfies the homogeneous boundary
condition. Hence the intersection is transverse.
This continues the half orbit smoothly, with exponential decay
of its difference from the new root, also after any fixed number
of parameter derivatives with a slightly smaller exponent.
\end{proof}

In particular, invertibility of $D_zM_0$ can be checked without
choosing a particular forcing. Keep $\Sigma=0$ in
\eqref{eq:outerlin}, include the variations of lengths and kinetic
parameters, and impose the differentiated matching conditions.
For a square system a trivial kernel is necessary and sufficient.
Each $\sigma_j=0$ contributes a separate residual in addition to
the fast slope conditions at interior cuts. The count alone gives
no rank conclusion.

\subsection{End corrections to all orders}

We specify the approximation used for the observations. In this
subsection keep $z$ fixed and expand $\delta=\ell h$. Use cutoffs
$\beta_e$ equal to one near the saddle endpoints with disjoint
supports away from turns and observations. We seek
\begin{equation}\label{eq:series}
 \begin{split}
 (u^a,v^a)&\sim\sum_{n\ge0}h^n
 \left((u_n,v_n)(s)+\sum_e\beta_e(s)(P_{en},Q_{en})(|s-e|/h)\right),\\
 \sigma^a&\sim\sum_{n\ge0}h^n\sigma_n .
 \end{split}
\end{equation}
The leading outer solution is the continued reduced arc of
Lemma~\ref{lem:outer}, including its forcing. Take
$P_{e0}=Y_e-u_0(e)$ and $Q_{e0}=Q_{e1}=0$.

\begin{lemma}\label{lem:approx}
All coefficients of \eqref{eq:series} are uniquely determined by
\eqref{eq:aux}, the slow initial data and the endpoint conditions,
without specifying observations. The inner coefficients and their
derivatives decrease exponentially. There are smooth realizations
for $h>0$ whose equation and boundary residuals are $O(h^n)$ for
every $n$, also after any fixed number of spatial and parameter
derivatives, including $h$ derivatives. Hereafter we call such
residuals flat.
\end{lemma}

\begin{proof}
Suppose the outer and fast inner terms are known through order
$n-1$ and the slow inner terms through order $n$, with $n\ge1$.
We compute one more slow inner term before solving the order-$n$
outer and fast problems, then realize the series by smooth cutoffs.

\step{Step 1. Slow inner terms}
We substitute $s=e+(1-2e)hy$ and expand the outer terms there.
After subtraction of the outer slow equation the coefficient of
$h^{n-1}$ gives
\[
 Q_{e,n+1}''=
 [h^{n-1}]\ell^2\big(H(\text{outer}+\text{inner})
                         -H(\text{outer})\big).
\]
The notation $[h^j]$ denotes an ordinary Taylor coefficient at
fixed $y$. Every term on the right contains a decreasing inner
factor or a difference decaying at that rate. Polynomial factors
in $y$ preserve exponential decay with a reduced exponent.
Integrating twice from infinity gives the unique decreasing
solution. This order is needed because the initial velocity
contains one factor $h^{-1}$.

\step{Step 2. Outer terms}
At order $h^n$ the outer equations have the form
\eqref{eq:outerlin}. In the first right side the diffusion
contribution is $-u_{n-2}''$ with negative indices interpreted as
zero. The initial values for $v_n,v_n'$ are $-Q_{0n}(0)$ and
$-Q_{0,n+1}'(0)$ at a saddle left end, and both zero otherwise.
Lemma~\ref{lem:outer} gives $(u_n,v_n,\sigma_n)$. At a reflected
elliptic end the outer Taylor series in $s$ are even there.
Indeed the leading ordinary solution is even, and at each order
the linear equations near zero have even coefficients and forcing
and zero initial velocity. This supplies the fast Neumann condition.

\step{Step 3. Fast inner terms}
Subtracting the fast outer equation at order $h^n$ gives
\[
 P_{en}''+F_u(Y_e,v_0(e);\lambda,0)P_{en}=f_{en}(y),
\]
where the right side is known and exponentially decreasing by the
same subtraction as in Step 1. For fixed Dirichlet values the
condition is $P_{en}(0)=-u_n(e)$. For Neumann data it is
$P_{en}'(0)=-(1-2e)u_{n-1}'(e)$. The homogeneous equation has a
solution asymptotic to a nonzero multiple of $\exp(-\sqrt{-a(e)}y)$,
as seen from $Y_e'$ or the constant coefficient equation.
An independent solution grows at the opposite rate by reduction
of order on a tail. Variation of constants, integrating the
coefficient of the growing solution from infinity, gives a
decreasing particular solution. Adding the decaying solution
enforces the boundary condition uniquely. This proves the recursion
and, by differentiation, the assertions with parameters.

\step{Step 4. Realization}
We multiply the $n$th term for $n\ge1$ by
$\psi(h/h_n)$ with $\psi=1$ on $[0,1/2]$ and zero on $[1,\infty)$.
We choose $h_n\downarrow0$ successively. A derivative of total order
$j$ of a term, including its cutoff, is bounded by
$C_{nj}h^{n-j}$ on its support. This follows from exponential
decay in $y$ and $h\asymp h_n$ on derivatives of $\psi$.
We take $h_n$ small enough that the bound is at most $2^{-n}h^{n/2}$ for
$j\le n/4$. Thus for each fixed derivative and order one can work
with a finite sum with an error of higher order. Taylor's formula
for the outer functions at the ends has remainders bounded by
powers of $hy$ multiplied, after subtraction, by a decreasing
factor. Derivatives of $\beta_e$ on inner terms give flat errors.
Consequently the coefficient cancellations imply the claimed
residual bounds. This works uniformly on a compact neighborhood
of the data.
\end{proof}
% END paper/expansion.tex
% BEGIN paper/linear.tex
\section{A uniform inverse across the elliptic intervals}\label{sec:linear}

The limit of the formal construction is singular in two different
ways. Near a saddle end the coefficient of the fast variation can
change by order one in a distance $h$. On the elliptic intervals
a homogeneous solution can oscillate on that scale throughout.
We prescribe both observations on each full elliptic interval to
control these oscillations.

\subsection{Weights and data}

We linearize at the smooth approximation or at a smooth profile
with the same leading behavior. Suppressing $h$ on the coefficients,
we consider
\begin{equation}\label{eq:linear}
 \begin{split}
 h^2U''+aU&=P+r,\qquad P=-BV-\sum_j\chi_j\Sigma_j,\\
 V''&=CU+EV+k .
 \end{split}
\end{equation}
On compact slow subintervals the coefficients and their first two
derivatives are uniformly bounded and they converge in $C^1$ to
the corresponding reduced coefficients. Near a saddle end they
are bounded, converge on the $h$ scale to the layer coefficients,
and $a\le-c<0$ between $Mh$ and a fixed small distance from the
end for some fixed $M$. In the layer limit the scalar operator
with the given end condition has no bounded kernel. We take $h$
small enough that near each original crossing there is just one
zero $s_j(h)$ of $a$, with $|a'|$ bounded below there. Zeros inside
end layers are not counted. Put
\[
 \rho=h^{2/3},\qquad
 w(s)=\min\{1,\rho+\min_j|s-s_j(h)|\},\qquad L_w=1+|\log w|,
\]
using $w=1$ in the absence of crossings. Use the norm
\begin{equation}\label{eq:N}
 \begin{split}
 N_h={}&|\Sigma|+\norm{V}_\infty+\norm{V'/L_w}_\infty\\
       &+\sqrt h\left(\norm{w^{1/4}U}_\infty+
                           \norm{w^{-1/4}hU'}_\infty\right).
 \end{split}
\end{equation}
We take $r,k$ continuous. The endpoint data $b_0$ comprise
$V(0),V'(0)$ and $U(e)$ or
$hU'(e)$ at each saddle end. At observations prescribe
\begin{equation}\label{eq:linobs}
 j_b=\big(aU+BV,\ h(aU+BV)'\big)(b).
\end{equation}
At a reflected elliptic left end we use $hU'(0)=0$ and the first
component, with $V'(0)=0$ and $a'(0)=B'(0)=0$. This is equivalent
to taking the second component zero. We use $j$ for all these data.

\begin{proposition}\label{prop:inverse}
For sufficiently small $h$ the linear problem
\eqref{eq:linear}--\eqref{eq:linobs} has a unique solution.
For some fixed $d>0$, with $I_e=\{|s-e|\le d\}$ at each saddle
end, it satisfies
\begin{equation}\label{eq:inverse}
 N_h+\sum_e\norm{(|U|+|hU'|)}_{L^\infty(I_e)}
 \le C_0\left(h^{-1/2}\norm{w^{1/2} r}_\infty+
      \norm{k}_\infty+|b_0|+\sqrt h\,|j|\right).
\end{equation}
The same constant works on sufficiently small compact neighborhoods
of the reference data.
\end{proposition}

We give the estimates for a normalized sequence. They will also
identify the weak limit caused by the observations. Throughout the
linear proof we can suppose
\begin{equation}\label{eq:normal}
 N_h\le1,\qquad
 h^{-1/2}\norm{w^{1/2}r}_\infty+\norm{k}_\infty+|b_0|=o(1),
 \qquad \sqrt h\,|j|=O(1).
\end{equation}
The bounds on $r$ imply $\|r\|_\infty=o(h^{1/6})$.
Constants in estimates below are independent of the sequence.

\subsection{Saddle ends and the slow derivative}\label{sub:end}

We first isolate the part of the proof that only needs bounded
coefficients in the layers and one derivative on the slow arcs.
At a saddle end there is the stronger estimate
\begin{equation}\label{eq:end}
 \sup_{I_e}(|U|+|hU'|)
 \le C\big(\norm{V}_\infty+\norm{r}_\infty+|b_0|
              +\e^{-c_1/h} h^{-1/2}\big)
\end{equation}
under \eqref{eq:normal}. For the unnormalized version multiply
the last term by $N_h$. To see this, take the left end and choose
$3d$ inside its saddle neighborhood, before any forcing support.
On $[Mh,3d]$, comparison for $h^2\p_s^2+a$ bounds $|U|$
by a constant times $\|V\|_\infty+\|r\|_\infty$ plus the absolute
boundary values times decaying exponentials from each end.
This follows by testing a positive maximum of the excess over the
barrier with exponents $\sqrt c/h$. In particular the value at $2d$
has the stated bound. On $[0,2d]$ a larger maximum, unbounded
relative to the data and this right value, would after normalization
occur within $Mh$ of zero by the same comparison. Rescaling by $h$
and passing to a subsequence gives a nonzero bounded homogeneous
layer solution with the homogeneous boundary condition.
This contradicts the kernel hypothesis in
Section~\ref{sec:linear}.1, verified after Definition~\ref{def:arc}. The derivative estimate follows
by integrating the equation on intervals of length $h$ and using
the mean value theorem. Reversal gives the other end.

Near a crossing use $t=|s-s_j(h)|$ separately on each side.
For $\rho\le t_1<t_2$ in this neighborhood, integration by parts
in the fast equation gives
\begin{equation}\label{eq:primitive}
 \int_{t_1}^{t_2} C U\dd t
 =\int_{t_1}^{t_2} C(P+r)/a\dd t
       -h^2[(C/a)U_t]_{t_1}^{t_2}
       +h^2\int_{t_1}^{t_2}(C/a)_t U_t\dd t .
\end{equation}
By \eqref{eq:N} the two derivative terms in \eqref{eq:primitive}
are $O(\sqrt h\,t_1^{-3/4})$. The contribution of $Cr/a$ tends
to zero by the bound $\sqrt h\int_\rho^1t^{-3/2}\dd t=O(h^{1/6})$.
For $t\le\rho$ the integral of $|U|$ is bounded by
$C\rho h^{-1/2}\rho^{-1/4}=C$. On a fixed interval away from
turns and layers \eqref{eq:primitive} holds with $O(\sqrt h)$
error besides the term in $r$. Thus $|V'(s_1)-V'(s_2)|$ is bounded uniformly
for all pairs of points in such an interval. The bound on $V$ and the mean value theorem
then bound $V'$ on a fixed interval in each regular component.
We integrate towards each crossing using \eqref{eq:primitive}
and $|a|\ge c t$. Together with \eqref{eq:end} at the ends, this gives
\begin{equation}\label{eq:slowder}
 \norm{V'/L_w}_\infty\le
 C\left(\norm{V}_\infty+|\Sigma|+
      \sqrt h\,\norm{w^{1/4}U}_\infty+
      \sqrt h\,\norm{w^{-1/4}hU'}_\infty\right)+o(1).
\end{equation}
In particular $V$ is equicontinuous, with modulus bounded by
$C t(1+|\log t|)$ for small distances $t$. After passage to a
subsequence $V$ converges uniformly, and $V'$ converges locally
uniformly off the crossings, including the ends. On compact regular pieces the error in
\eqref{eq:primitive} is uniformly $o(1)$. At saddle ends the
slow row of \eqref{eq:linear} gives $V''=CU+EV+k=O(1)$ by
\eqref{eq:normal} and \eqref{eq:end}.

\subsection{Propagation from the observations}\label{sub:propagate}

We orient a coordinate $t$ from each turn into its elliptic interval,
so $s=s_j(h)+\epsilon t$ with $\epsilon=\pm1$ and $a>0$ for
$0<t\le t_b$, where $t_b$ is the distance to the observation.
There $a\asymp t$. Define
\begin{equation}\label{eq:WKB}
 Z=\sqrt h
 \binom{a^{1/4}(U-P/a)}{a^{-1/4}h U_t},\quad
 \Phi(t)=\int_0^t\sqrt{a(r)}\dd r,\quad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R(\theta)=\exp(\theta J).
\end{equation}
For $t\ge\rho$, $Z$ is bounded. The choice of the second coordinate
avoids differentiating $P$ twice. Direct differentiation gives
\begin{equation}\label{eq:Z}
 Z_t=\frac{\sqrt a}{h}JZ+\frac{a_t}{4a}D_0 Z+f,\quad
 D_0=\diag(1,-1),\quad
 f=\binom{-\sqrt h\,a^{1/4}(P/a)_t}{h^{-1/2}a^{-1/4}r}.
\end{equation}
By \eqref{eq:slowder}, the two components of $f$ are bounded by
$C\sqrt h\,t^{-7/4}$ and $o(1)t^{-3/4}$, respectively.
For $t\ge T\rho$ with $T$ a sufficiently large constant we claim
\begin{equation}\label{eq:phase}
 Z(t)=R((\Phi(t)-\Phi(t_b))/h)Z(t_b)
       +O(\sqrt h\,t^{-3/4})+o(1).
\end{equation}

For the converse in Section~\ref{sec:nonlinear}.2 we also
need to treat coefficients with less regularity.
Suppose $a_t=b_1+b_2$, where $b_1$ is uniformly Lipschitz and $b_2$
is bounded. Write $K_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Since $JK_0-K_0J=2D_0$, the substitution
\[
 Z=(I+S)W,\qquad S=-\frac{h b_1}{8a^{3/2}}K_0
\]
cancels the term $b_1 D_0/(4a)$ in the equation for $W$.
On $t\ge T\rho$ the inverse of $I+S$ is bounded,
$|S|\le Ch t^{-3/2}$ and $|S_t|\le Ch t^{-5/2}$.
Thus
\[
 W_t=\big((\sqrt a/h)J+E_1\big)W+(I+S)^{-1}f,\qquad
 E_1=(I+S)^{-1}\left(\frac{b_2}{4a}D_0+
                         \frac{a_t}{4a}D_0 S-S_t\right).
\]
In particular $|E_1|$ is bounded by
\begin{equation}\label{eq:remZ}
 Ch t^{-5/2}+C|b_2|/t .
\end{equation}
For $b_1=a_t$, $b_2=0$, we integrate after rotation by $R(-\Phi/h)$.
The integral of the first term of \eqref{eq:remZ} is $O(h t^{-3/2})$,
which is $O(\sqrt h\,t^{-3/4})$ in this range. Integration of $f$
and reversal of the substitution prove \eqref{eq:phase}.
At the observation, \eqref{eq:linobs} and the support convention give
\begin{equation}\label{eq:incoming}
 Z(t_b)=\sqrt h
 \binom{a(b)^{-3/4}j_{b,1}}{\epsilon a(b)^{-5/4}j_{b,2}}+o(1).
\end{equation}
For the second component the extra terms before multiplication by
$\sqrt h$ are $O(h(|U|+|V|+|V'|))=O(\sqrt h)$ there.

\subsection{The turning point and the weak limit}\label{sub:weak}

The slow derivative is affected by the integral of the fast
variation through the turn. The pointwise outer quotient cannot
by itself determine that integral. In the following argument
subscripts $0$ on coefficients denote their slow limits, and
$P_0=-B_0 V_0-\sum\chi_j\Sigma_{0j}$ uses the uniform limit
$V_0$ and the limiting $\Sigma_0$. Set
$\kappa_j=|a_0'(s_j)|$. Take a subsequence so the rotated vectors
\begin{equation}\label{eq:rotvec}
 R(-\Phi(t_b)/h)Z(t_b)\longrightarrow (c_1,c_2)^t
\end{equation}
converge at every turn. In formulas concerning one turn write
$\kappa=\kappa_j$.

\begin{lemma}\label{lem:weak}
Under \eqref{eq:normal} the following limits hold along this
subsequence. At each crossing define $p_j,d_j$ by
\begin{equation}\label{eq:pd}
 p_j=\sqrt{\frac{\kappa}{2\pi}}(c_2-c_1),\qquad
 d_j=\sqrt{\frac{\pi}{2\kappa}}(c_1+c_2).
\end{equation}
Then $P_0(s_j)=p_j$, and against $C^1$ test functions on the interval
\begin{equation}\label{eq:distlim}
 U\rightharpoonup
  \pv\frac{P_0}{a_0}+\sum_j d_j\,\delta_{s_j}.
\end{equation}
Here $\delta_{s_j}$ is unit point mass, and the principal value
deletes equal distances in $s$ on the two sides of each turn.
In particular the limiting slow equation is
\begin{equation}\label{eq:transmission}
 V_0''=C_0\left(\pv\frac{P_0}{a_0}+\sum_j d_j\,\delta_{s_j}\right)
           +E_0 V_0,\qquad V_0(0)=V_0'(0)=0 .
\end{equation}
\end{lemma}

\begin{proof}
We determine the forcing and the mass from the inner limit.
We then test the outer quotient on both sides of the turn to
identify the principal value.

\step{Step 1. Inner equation}
In the signed coordinate of \eqref{eq:WKB}, define
$Y_h(T)=\rho U(s_j(h)+\epsilon\rho T)$. The bounds
\eqref{eq:N} control $Y_h,Y_h'$ on compact intervals. The equation
controls $Y_h''$, and the limit solves
\begin{equation}\label{eq:Airy}
 Y''+\kappa T Y=P_0(s_j).
\end{equation}
It is bounded on the whole line since
$|Y_h|\le C(1+|T|)^{-1/4}$ in this neighborhood. For fixed large
$T>0$, $\Phi(\rho T)/h\to\frac23\sqrt\kappa\,T^{3/2}=:\phi(T)$.
Taking the limit in \eqref{eq:phase} gives
\begin{equation}\label{eq:Ytail}
 \binom{(\kappa T)^{1/4}Y}{(\kappa T)^{-1/4}Y'}
 =R(\phi(T))\binom{c_1}{c_2}+O(T^{-3/4}) .
\end{equation}
The removed quotient in the first component is itself
$O(T^{-3/4})$. Lemma~\ref{lem:airy} proves that the forcing in
\eqref{eq:Airy} is $p_j$, that the solution is unique, and that
$\lim_{T\to\infty}\int_{-T}^T Y=d_j$.

\step{Step 2. Outer integral}
We use \eqref{eq:primitive} with a $C^1$ test function $\psi$
in place of $C$.
On deleting $|s-s_j(h)|<T\rho$ the error in replacing $U$ by
$P/a$ is at most $C T^{-3/4}+o(1)$ away from the end layers.
The quotient times the test function, in the signed coordinate
$t$, is its pole
$\psi(s_j(h))P(s_j(h))/(a_t(0)t)$ plus a function bounded by
$C(1+|\log|t||)$, by \eqref{eq:slowder} and the uniform second
derivative bound for $a$. On a small symmetric interval the
pole integrates to zero. The remaining integrable bound and
ordinary convergence away from the turns give precisely the
principal value in \eqref{eq:distlim}. Inside the deleted interval
the integral tends to $\psi(s_j)\int_{-T}^T Y$.
We may also remove arbitrarily short fixed end neighborhoods
before taking the limit by \eqref{eq:end}. Letting $T$ increase
proves \eqref{eq:distlim}. The proof works for convergent $C^1$
test functions on compact slow pieces, including the coefficient
$C$. Integration of the slow equation proves
\eqref{eq:transmission}.
\end{proof}

\subsection{Exclusion of a kernel}\label{sub:exclude}

To finish the proof of Proposition~\ref{prop:inverse} we must
exclude concentration of the normalized variations at the turns
when the incoming waves vanish.

\begin{proof}[Proof of Proposition~\ref{prop:inverse}]
If the estimate for $N_h$ failed, there would be a sequence with
$N_h=1$ and right side tending to zero. Then all the vectors in
\eqref{eq:rotvec} tend to zero. By Lemma~\ref{lem:weak} we have
$p_j=d_j=0$. The numerator of the principal value vanishes at
each crossing, so the quotient is at worst logarithmic and locally
integrable. By \eqref{eq:transmission}, $V_0'$ is therefore
continuous. Now $P_0$ is $C^1$, so $P_0/a_0$ is bounded.
Lemma~\ref{lem:outer} now gives $V_0=0$, $\Sigma_0=0$.
The rescaled limits $Y$ also vanish by Lemma~\ref{lem:airy}.

The two weighted fast terms in \eqref{eq:N} tend to zero for
bounded $|t|/\rho$ by inner convergence, and on the elliptic
side for $t/\rho\to\infty$ by \eqref{eq:phase} and
$\sqrt h\,a^{-3/4}=o(1)$ there. On the saddle side suppose a
weighted maximum persists at distances $t_h$ with
$t_h/\rho\to\infty$, outside the end neighborhoods. Write
$A=|a(s_h)|\asymp w(s_h)$ at such points. In distance
$h/\sqrt A$ about $s_h$ the functions $\sqrt h\,A^{1/4}U$
are bounded on every fixed interval, with bounded first derivatives
in that distance. The relative variation of the coefficient is
$O(h A^{-3/2})=o(1)$ there. The rescaled forcing is
$\sqrt h A^{-3/4}(P+r)=o(1)$. A nonzero bounded entire
solution of $y''-y=0$ would result, which is impossible.
At the ends we use \eqref{eq:end}. Finally \eqref{eq:slowder}
contradicts $N_h=1$.

Estimate \eqref{eq:end} adds the asserted endpoint bounds.
At fixed $h>0$ solutions of the initial value equations are
parametrized by $2m+2$ initial numbers and $K$ coefficients
$\Sigma_j$. There are $2m$ slow conditions and $K+2$ fast ones,
counting all observations and endpoint data. The homogeneous
kernel is zero by the estimate, so the square linear system is
onto. All compactness arguments apply along converging subsequences
of parameters in a small closed neighborhood, proving uniformity.
\end{proof}
% END paper/linear.tex
% BEGIN paper/nonlinear.tex
\section{Exact solutions and completeness for regular shadows}\label{sec:nonlinear}

We prove Theorem~\ref{thm:matching} by correcting the approximate
profiles of Lemma~\ref{lem:approx} to solutions of \eqref{eq:aux}. The small parameter in the contraction is the size
of the normalized increments in \eqref{eq:station}. The converse
requires a further estimate because $C^1$ convergence alone gives
no uniform second derivative at a turn.

\subsection{Correction and parameter dependence}

We use the same contraction first to construct the smooth
reference and then to vary the observations. Write
$\|\cdot\|_{\mathcal D}$ for the sum on the right of
\eqref{eq:inverse} without its constant.

\partproof{1}
We fix the observation values
of the realization in Lemma~\ref{lem:approx}, with the reflected
boundary convention of \eqref{eq:linobs}. The Taylor remainder
$\mathcal Q$ of the equations and data satisfies, on a ball
$N_h\le r_0\le c h^{3/2}$,
\begin{equation}\label{eq:quad}
 \norm{\mathcal Q(X)-\mathcal Q(\widetilde X)}_{\mathcal D}
 \le C h^{-3/2} r_0 N_h(X-\widetilde X),
 \qquad X=(U,V,\Sigma).
\end{equation}
Indeed, $|U|\le h^{-1/2}w^{-1/4}N_h$, so the weighted fast
remainder costs at most $C h^{-3/2}N_h^2$. The slow equation
costs $C h^{-4/3}N_h^2$. At an observation $w$ is bounded
below, and $U,hU',V,hV'$ are bounded by $C h^{-1/2}N_h$.
The observation weight is $\sqrt h$. The difference estimate
follows by integrating the derivative of the quadratic remainder.
The initial and saddle boundary data are linear at fixed $z$.

We apply the inverse of Proposition~\ref{prop:inverse} to the
negative of the sum of the residual and the nonlinear remainder. This is a contraction for
$c$ sufficiently small on the stated ball in $C^1\times C^1$
with the finite variables adjoined, using $N_h$ for fixed $h$.
The solution is classical by the equations. The original residual
is flat, so the correction is flat. This gives the solution
denoted by a star in Theorem~\ref{thm:matching}. At positive $h$
the linearized inverse at this solution has the same estimate,
either by absorption or by Proposition~\ref{prop:inverse}.

For each fixed $h>0$ the finite system in the proof of
Proposition~\ref{prop:inverse} (Section~\ref{sub:exclude},
$2m+2+K$ unknowns) is smooth with invertible Jacobian.
After differentiation of the correction equation, the highest
parameter derivative has that same linear operator. All other
terms are derivatives of the flat residual, or contain a lower
derivative of the correction multiplied by factors bounded by
fixed powers of $h^{-1}$. Second spatial derivatives, including
those arising on differentiating $h^2$, can be eliminated by the
equations. The inverse loses at most a power of $h$. Induction
gives flatness of every fixed derivative, with higher spatial
derivatives obtained again from the equations. End outputs in
\eqref{eq:series} have ordinary smooth expansions since the
inner argument there is zero or off the cutoff.

\partproof{2}
Imposing \eqref{eq:station} changes the data by
$h^{3/2}|\zeta|$ in the residual norm. The same contraction about
the starred solution gives
\begin{equation}\label{eq:nonlinbounds}
 N_h(X)+\sum_e\|(|U|+|hU'|)\|_{L^\infty(I_e)}
      \le C h^{3/2}|\zeta|,\qquad
 X=(u-u_*,v-v_*,\sigma-\sigma_*).
\end{equation}
The fast bounds in \eqref{eq:fastupper} follow at once.
Absorption in \eqref{eq:quad} gives the same estimate with
$|\zeta|$ replaced by one for the first two $\zeta$ derivatives
of the correction. For the second derivative the additional
source is bounded by $C h^{-3/2}(h^{3/2})^2$.

For a derivative in $z$ at fixed $\delta$, the length may vary,
with $|\p_z h|\le C h$. The derivatives of the starred coefficients
are bounded, also at the ends, by \eqref{eq:series}, since a
derivative of the inner argument costs $O(y)$. In the fast equation
terms from a differentiated coefficient or diffusion have residual
norm at most $C h^{-1}N_h(X)$. For example,
\[
 h^{-1/2}\|w^{1/2}U\|_\infty\le h^{-1}N_h(X),\qquad
 h^2U''=-aU+P+O((|U|+|V|)^2).
\]
The differentiated slow equation and observations have the same
bound or a smaller one, and differentiating $h\zeta$ costs
$O(h^{3/2}|\zeta|)$ in the data norm. The equations here are
differences from the starred equations, so there is no source
independent of $X,\zeta$. Applying the inverse and absorbing the
linearization of $\mathcal Q$ gives \eqref{eq:nonlinbounds} for
$\p_z X$ with right side $C h^{1/2}|\zeta|$. This argument
estimates the differentiated functions in the original weights
at the given $z$ and does not differentiate a minimum defining
$w$. Since $L_w$ is bounded at the ends, these estimates
imply \eqref{eq:upper}.

For Theorem~\ref{thm:split} we also need the estimate
\begin{equation}\label{eq:secondz}
 \big|D_z^2(T_\delta-T_\delta^*)\big|
 \le C h^{-1/2}|\zeta| .
\end{equation}
In the twice differentiated equations the terms involving
coefficient derivatives have residual norm bounded by
\[
 C h^{-1}\big(N_h(X)+N_h(D_z X)\big).
\]
Here $h^2(D_z U)''$ is eliminated using the once differentiated
equation, and the second derivatives of the starred coefficients
remain bounded by \eqref{eq:series}. The extra quadratic term
costs $C h^{-3/2}N_h(D_z X)^2$, by the bilinear estimate in
\eqref{eq:quad}. Both bounds are $O(h^{-1/2}|\zeta|)$.
Absorption gives \eqref{eq:secondz}, including derivatives
of the end momenta by the $I_e$ term of \eqref{eq:nonlinbounds}
applied to the differentiated equations.

\subsection{Why small observations exhaust the regular shadows}

The forward implication uses the estimates just obtained.
The converse requires control of the oscillations and of a
possible pole at each crossing.

\partproof{3}
For zeros with the indicated data convergence and $\zeta=o(1)$,
\eqref{eq:series}, \eqref{eq:fastupper} and \eqref{eq:nonlinbounds}
give \eqref{eq:shadow} and
\[
 v\to v_0\text{ in }C^1[0,1],\qquad
 u\to u_0\text{ in }C^1(J_0)
\]
on each interval and every compact subinterval $J_0$ avoiding its
saddle ends. For the slow derivative we use
$h^{3/2}\|L_w\|_\infty=o(1)$.

Conversely, we must show that a regular shadow enters the
shrinking uniqueness ball. We subtract the starred solution at
the actual data $z$ of the shadow. The exact difference satisfies
\eqref{eq:linear} with $r=k=0$ and homogeneous endpoint data,
using averaged coefficients along the segment between the two
states. In particular
\[
 a=\int_0^1 F_u(u_*+\theta U,v_*+\theta V)\dd\theta
\]
and likewise for $B,C,E$. Here $U,V$ denote the unnormalized
differences for the moment. At the observations $F'=o(1)$ for
each solution by the reduced equation and $C^1$ convergence.
Also $F=o(h)$ there. Indeed, on a neighboring interval of length
$h$ the variation of $F$ is $o(h)$, and its average equals
$-h$ times the difference of the two endpoint derivatives of $u$,
which is $o(h)$. At an elliptic end the same one-sided argument
applies. Thus the observation difference $j$ is $o(h)$.

Suppose along a subsequence the norm $N$ of the difference satisfies
$R_0=N/h^{3/2}\ge c>0$, using the turns of the averaged coefficient.
We divide the difference by $N$ and henceforth denote the normalized
functions by $U,V,\Sigma$. The averaged coefficients converge in
$C^1$ on compact slow pieces. They satisfy the saddle end assumptions
by \eqref{eq:shadow}, including for the limit of the fast operator.
Thus \eqref{eq:end}--\eqref{eq:slowder} apply.
In \eqref{eq:incoming} both the original observation difference
and the extra terms in the second component before normalization
are $o(h)$, since the unscaled differences tend to zero in
$C^1$ there. Hence $|Z(t_b)|=\sqrt h\,o(h)/N=o(1)/R_0$.
We cannot assume $a_{tt}$ bounded.

\step{Step 1. Propagation with an averaged coefficient}
We split $a_t=b_1+b_2$ as in Section~\ref{sub:propagate},
using the oriented spatial coordinate $t$ of \eqref{eq:WKB}.
In $b_2$ we keep only the term containing $u_t-u_{*,t}$.
All the remaining terms are uniformly Lipschitz in $t$ since
$u_*$ has bounded second derivatives there, both first derivatives
are bounded, and both slow accelerations are bounded. For $t\ge\rho$
we have
\begin{equation}\label{eq:weakb}
 |b_2|\le\min\{o(1), C R_0 t^{1/4}\}
\end{equation}
by $C^1$ convergence and \eqref{eq:N}. With $Z=(I+S)W$ as in
Section~\ref{sub:propagate}, the matrix $E_1$ satisfies
\eqref{eq:remZ}. The homogeneous propagator for $W$ from $r$ to $t$,
$T\rho\le t\le r\le t_b$, is bounded by
\begin{equation}\label{eq:propweak}
 C_\epsilon\min\{(r/t)^\epsilon,(1+R_0)^{4\epsilon}\}
\end{equation}
for every fixed small $\epsilon>0$ and all sufficiently small $h$.
Indeed, the rotation has norm one. For the first estimate
we integrate \eqref{eq:remZ} using $C|b_2|<\epsilon$. For the
second we split at $(1+R_0)^{-4}$ and use the second bound in
\eqref{eq:weakb} below the split. Exponentiation gives
\eqref{eq:propweak}.

For $\epsilon<1/4$ the incoming contribution is bounded by
$o(1)(1+R_0)^{4\epsilon}/R_0=o(1)$ even if $R_0$ grows. For $f$ in \eqref{eq:Z} the second component
vanishes, and integration with $(r/t)^\epsilon$ gives
\[
 |Z(t)|\le o(1)+C\sqrt h\,t^{-3/4}.
\]
Consequently \eqref{eq:Ytail} holds with $c_1=c_2=0$ for every
rescaled limit. All these limits and $P_0(s_j)$ vanish by the
energy argument of Lemma~\ref{lem:airy}.

\step{Step 2. Removal of the pole without a second derivative bound}
In \eqref{eq:primitive} the $C^1$ test functions of Step~2
of Lemma~\ref{lem:weak} are uniformly Lipschitz on compact
slow pieces, and $P$ has modulus $C t(1+|\log t|)$ by
\eqref{eq:slowder}. For the central value $P(s_j(h))$ the
odd pole $P(s_j(h))/(a_t(0)t)$ integrates to zero over
symmetric truncations. A direct estimate of the remainder
from the splitting in Step~1 gives, in signed $t$,
\[
 |a(t)-a_t(0)t|\le C t^2+
 |t|\sup_{|y|\le |t|}\big(|b_2(y)|+|b_2(0)|\big).
\]
Since $b_2=o(1)$ alone allows a logarithmic loss, we compare
$a$ with the coefficient $a_*$ of the smooth selection.
On a fixed symmetric interval, $|a-a_*|\le C N/\rho$ by the
weighted norm of the difference. Since $a(0)=0$ in the signed
coordinate and $a_*$ has bounded second derivative, for
$\rho\le t\le t_0$,
\begin{equation}\label{eq:polebound}
 \left|\frac1{a(t)}+\frac1{a(-t)}\right|
 \le C\min\left\{\frac1t,\ 1+\frac{N}{\rho t^2}\right\}.
\end{equation}
Its integral is at most
$C(1+\min\{|\log\rho|,N/\rho^2\})$. The extra factor is harmless
because
\begin{equation}\label{eq:smallp}
 |P(s_j(h))|\le o(1)\rho^2/N+C\rho(1+|\log\rho|).
\end{equation}
To prove this, $Y_h(T)=\rho U(s_j(h)+\epsilon\rho T)$ has derivative
bounded by $o(1)\rho^2/N$ on $[-2,2]$ by $C^1$ convergence of the
original difference. Test
\[
 Y_h''+\rho^{-1}a(\rho T)Y_h=P(\rho T)
\]
against two nonnegative smooth functions of integral one supported
respectively in $(-2,-1)$ and $(1,2)$, using the signed coordinate.
Integration by parts bounds the second derivative term by
$o(1)\rho^2/N$. Replacing $Y_h$ by $Y_h(0)$ costs the same order,
and replacing $P$ by its central value costs
$C\rho(1+|\log\rho|)$ by \eqref{eq:slowder}. The two averages of
$a(\rho T)/\rho$ have opposite signs and are bounded away from zero.
Solving this $2\times2$ system proves \eqref{eq:smallp}.
Together with $P(s_j(h))\to0$, it follows that the constant
numerator times the integral in \eqref{eq:polebound} tends to zero.

For the remaining numerator we subtract its central value as
in Step~2 of the proof of Lemma~\ref{lem:weak}. We obtain \eqref{eq:transmission}
with $d_j=p_j=0$ under the weaker regularity. The argument of
Section~\ref{sub:exclude} gives a contradiction. Thus $N=o(h^{3/2})$.
To compare with the weights of the smooth solution, the zeros of
the two coefficients differ by $O(N/\rho)=o(\rho)$ by simplicity.
The two norms are therefore equivalent. Uniqueness in the
contraction ball proves the converse.

\step{Step 3. Curvature}
If $u''$ is bounded on compact slow intervals,
$F=-h^2u''=O(h^2)$ there. Also $F''$ is bounded, so difference
quotients over distance $h$ give $F'=O(h)$ at the observations.
The same bounds hold for the star, and \eqref{eq:station} gives
$\zeta=O(h)$. Conversely, if $|\zeta|\le C h$, then
\eqref{eq:nonlinbounds} gives $|U|\le C h^2 w^{-1/4}$
and $|V|+|\Sigma|\le C h^{5/2}$ for the unnormalized correction.
On compact slow intervals the starred coefficient satisfies
$|a|\le Cw$. The difference equation gives $|h^2 U''|\le C h^2$.

\partproof{4}
By \eqref{eq:upper}, $M_\delta\to M_0$ in $C^1_z$ uniformly
for $\zeta$ in a small ball. At a simple zero $z_0$ the map
$z\mapsto z-D_zM_0(z_0)^{-1}M_\delta(z,\zeta)$ is a contraction
on a small fixed ball about $z_0$. This proves
existence, uniqueness and \eqref{eq:zbound}. Smoothness of the
selected branch follows from part (1) and the ordinary implicit
function theorem. Continuation under smooth changes of the data
follows from the same argument and Lemma~\ref{lem:outer}. This
finishes the proof of Theorem~\ref{thm:matching}.

Consider a regular shadow solving the given problem. Suppose
that every spatial derivative of $u$ is uniformly bounded on
each compact slow subinterval. Then $|\zeta|=O(\delta^N)$ for
every fixed $N$. This estimate concerns the values along the
shadow, which may be only a sequence. It gives no bound on
derivatives with respect to $h$ or other parameters.

Indeed, let $U=u-u_*$ at the same data $z$. The cutoffs vanish
near each observation, so \eqref{eq:station} and \eqref{eq:aux} give
\[
 |\zeta_b|\le h(|U''(b)|+h|U'''(b)|).
\]
For each $j>3$ the right side is at most
$C_j h\|U\|_\infty^{1-3/j}$. This estimate follows by Taylor
interpolation on $j$ equally spaced points of spacing
$\|U\|_\infty^{1/j}$ on one side, using the bounded $j$th
derivative. By \eqref{eq:fastupper}, for each fixed $j>3$ this gives
$|\zeta_b|\le C_j h(h^{5/6}|\zeta|)^{1-3/j}$.
Since the finitely many lengths have positive limits, $h\asymp\delta$
on every interval. Taking the maximum and dividing when $|\zeta|>0$
gives $|\zeta|\le C'_j h^{11j/18-5/6}$ with arbitrarily large
exponent. At a simple zero, \eqref{eq:zbound} gives
$z_\delta(\zeta)-z_\delta^*=O(\delta^N)$ for every $N$.
The same estimate for the differences of the outputs and
profiles follows from \eqref{eq:upper}--\eqref{eq:fastupper},
\eqref{eq:nonlinbounds} and smooth dependence of the coefficients
in \eqref{eq:series} on $z$. In a layer, differentiation of the
argument $y=|s-e|/h$ with respect to length introduces a factor
$y/\ell$ multiplying an exponentially decreasing derivative.
Thus all such shadows have the same asymptotic coefficients,
independently of the smooth realization of the reference expansion.
% END paper/nonlinear.tex
% BEGIN paper/transfer.tex
\section{How the elliptic phase changes the return}\label{sec:transfer}

The first oscillatory displacement of an endpoint can be computed
without integrating an equation with frequency $1/h$. Each turn
contributes a value condition and a point mass. We describe the
linear computation before stating the resulting expansion.

\subsection{Transmission through one or several turns}

At the data $z$ let $a$ be the reduced coefficient and $a_*$
the smooth selected coefficient at positive $h$. The angle
accumulated between a turn and its observation is
\begin{equation}\label{eq:action}
 \Theta_j(z,\delta)=\frac1h\left|
   \int_{s_j^*(h)}^{b}\sqrt{a_*(s)}\dd s\right|,
 \qquad a_*(s_j^*(h))=0 .
\end{equation}
Only the part of the arc in the elliptic interval is used.
Because the zero is simple, $h\Theta_j$ is smooth at $h=0$.
Indeed the integrand is a square root of distance times a
smooth function in the coordinate based at the moving turn.
The orientation sign is $\epsilon_j=\sgn(b-s_j)$.

\begin{construction}\label{con:transmission}
For each turn take the vector
\begin{equation}\label{eq:rotate}
 \binom{c_{j1}}{c_{j2}}
 =R(-\Theta_j)
 \binom{a(b)^{-3/4}\zeta_{b,1}}
       {\epsilon_j a(b)^{-5/4}\zeta_{b,2}} .
\end{equation}
Use $\zeta_{b,2}=0$ at a reflected end. Define $p_j,d_j$
by \eqref{eq:pd} with $\kappa=|a'(s_j)|$. With $V(0)=V'(0)=0$, solve
\begin{equation}\label{eq:linearreturn}
 \begin{split}
 P&=-BV-\sum_j\chi_j\Sigma_j,\qquad P(s_j)=p_j,\\
 V''&=C\,\pv(P/a)+EV+\sum_j C(s_j)d_j\,\delta_{s_j}.
 \end{split}
\end{equation}
Output $\Sigma$, the slow endpoint variations $(V,V'/\ell)$,
and at each saddle end differentiate the layer output of
Construction~\ref{con:matching} with respect to the frozen slow
position in direction $V(e)$, keeping the fast boundary datum
fixed. Denote this linear output by $\mathcal L(z,\Theta)\zeta$.
\end{construction}

In \eqref{eq:linearreturn}, $V$ is continuous, $V'$ may grow
logarithmically and the second derivative is taken in the sense
of distributions. The two sides at a crossing refer to increasing
$s$, irrespective of the orientation of $t$ in \eqref{eq:WKB}.

\begin{lemma}\label{lem:transmit}
Construction~\ref{con:transmission} is well defined. The output
depends smoothly on the finite data and the independent angles.
\end{lemma}

\begin{proof}
At $s_j$ use $t=s-s_j$ in increasing $s$, $C_j=C(s_j)$ and
$A_j=C_j p_j/a'(s_j)$. For fixed $\Sigma$ the local form is
\begin{equation}\label{eq:log}
 V=V_j+A_j(t\log|t|-t)+D_jt+C_jd_j\,t_++t W(t),
 \qquad t_+=\max(t,0),\quad W(0)=0 .
\end{equation}
We choose $V_j$ subject to $P(s_j)=p_j$ in
\eqref{eq:linearreturn}, and $D_j$ freely. Subtracting
$A_j\,\pv(1/t)$ and the mass from the second derivative leaves
an ordinary equation for $(tW)''$. Its right side is a sum of
a function bounded by $C(1+|\log|t||)$ and a bounded smooth
matrix times $W$. This follows by subtracting the numerator at
zero before division. Twice integrating from zero and dividing
by $t$ is a contraction on continuous functions for small $|t|$.
The correction has $W=O(|t|(1+|\log|t||))$.
Conversely, for a solution with logarithmically bounded derivative,
the same subtraction gives an integrable remainder and hence
\eqref{eq:log}. Matching at regular cuts as in
Lemma~\ref{lem:outer} gives the same square homogeneous problem
for differences and hence unique solvability. Smooth
dependence follows from the contraction in the translated
coordinate, since the only nonsmooth terms in $t$ have fixed
positions. The endpoint operations are smooth by the layer
transversality.
\end{proof}

\subsection{The leading oscillatory term}

With $b$ fixed, a change of phase on one side of an elliptic
interval generally has a different effect from a change on the
other side. Equation \eqref{eq:rotate} uses the same pair of
observations for both, with opposite signs on the derivative.

\begin{theorem}\label{thm:phase}
Uniformly for $z$ near the reference data and small $\zeta$,
\begin{equation}\label{eq:Tout}
 T_\delta(z,\zeta)-T_\delta^*(z)=
 h^{3/2}\big(\mathcal L(z,\Theta)\zeta+
             o(1)|\zeta|+O(|\zeta|^2)\big).
\end{equation}
The remainder inside the parentheses has $\zeta$ derivative
$o(1)+O(|\zeta|)$. At a simple matching zero write $\mathcal B_i$
for the derivative of the final equations with respect to the
output of interval $i$, evaluated at $\delta=0,z=z_0$.
Then, writing $h_i=\delta/\ell_i(z_0)$, we have
\begin{equation}\label{eq:globalphase}
 \begin{split}
 z_\delta(\zeta)-z_\delta^*={}&
 -D_zM_0(z_0)^{-1}\sum_i h_i^{3/2}\mathcal B_i
      \mathcal L_i\big(z_0,\Theta_i(z_\delta^*,\delta)\big)\zeta_i\\
 &+\delta^{3/2}\big(o(1)|\zeta|+O(|\zeta|^2)\big)
 \end{split}
\end{equation}
with the same derivative convention. In particular, for
$\zeta_i=h_i\eta_i$ and bounded $\eta_i$ the scale is $\delta^{5/2}$
and the error is $o(\delta^{5/2})$ in $C^1_\eta$.
\end{theorem}

\begin{proof}
For \eqref{eq:Tout} it suffices to compute $D_\zeta T_\delta$
at $\zeta=0$. Indeed, the estimate for $D_\zeta^2 X$ in the
norm on the left of \eqref{eq:nonlinbounds}, proved just
after that inequality, gives $D_\zeta^2 T_\delta=O(h^{3/2})$.
We differentiate in a unit direction and divide the profile
variations by $h^{3/2}$. In \eqref{eq:linear} we have zero bulk and ordinary
boundary data and $\sqrt h\,j$ equal to the direction.
Proposition~\ref{prop:inverse} gives a bounded norm. Along every
convergent sequence of data and angles modulo $2\pi$,
Lemma~\ref{lem:weak} gives precisely \eqref{eq:rotate} and
\eqref{eq:linearreturn}. Lemma~\ref{lem:transmit} determines
the limiting $\Sigma,V$ uniquely. At each saddle end,
\eqref{eq:end} and rescaling give the bounded solution of
\[
 W''+F_u(Y_e,v_0(e)) W=-F_v(Y_e,v_0(e))V(e)
\]
with the homogeneous fast boundary condition. Differentiating
the layer with respect to $v_0(e)$ gives this solution by
uniqueness. This proves convergence of the output derivatives,
uniformly by the subsequence argument.

For the matched zero, we differentiate the finite equations in
$\zeta$. By \eqref{eq:upper}, the inverse of their $z$ derivative
converges uniformly to $D_zM_0(z_0)^{-1}$. By smoothness of
$h\Theta$ and \eqref{eq:zbound}, the difference between the
angles at $z_\delta(\zeta)$ and $z_\delta^*$ is
$O(\delta^{1/2}|\zeta|)$. Thus the differentiated equations
give the derivative asserted in \eqref{eq:globalphase}.
Integration along the line from zero to $\zeta$ proves the formula.
\end{proof}

To compute the angles on the selected branch through order one
we need the terms of orders zero and one in \eqref{eq:series}
and in the finite equations. The expansion is
\begin{equation}\label{eq:theta}
 \Theta_j(z_\delta^*,\delta)=S_j/\delta+\theta_j+O(\delta),
 \qquad S_j=\ell_i(z_0)\left|\int_{s_j}^b\sqrt{a(s)}\dd s\right|>0 .
\end{equation}
Here $S_j$ is the reduced action and $\theta_j$ is the derivative at zero of
$\delta\Theta_j(z_\delta^*,\delta)$. Discarding an order-$\delta$
change in the arc or length can therefore give the wrong leading
response.

At a matched zero the total variation of each source coefficient
is $\Sigma_j=\dot\sigma_j=0$. The cutoffs $\chi_j$ in
\eqref{eq:aux} are prescribed. To use \eqref{eq:globalphase}
directly, we add the ordinary variations induced by the free
data to the response in \eqref{eq:linearreturn} and impose
this zero total. The terms containing the cutoffs then vanish.
% END paper/transfer.tex
% BEGIN paper/foldresponse.tex
\subsection{Splitting of a fold of periodic returns}\label{sub:split}

At a simple return a data displacement $\Delta z$ changes the
angles by $O(|\Delta z|/\delta)$, since $\delta\Theta$ is
smooth. By \eqref{eq:zbound} the change is
$O(\delta^{1/2}|\zeta|)$. Near a quadratic fold of the
\emph{matching equations}, motion in the kernel direction
can change an angle by a full turn or more. This can produce
many local branches near the side of the fold on which the
selected return is absent.

We use the hypotheses of Corollary~\ref{cor:loss} at
$(z_0,\tau_0)$ and reverse its orientation of $\tau$.
The missing side is now below the selected minimum. Put
\begin{equation}\label{eq:foldconstants}
 k_0=-\frac{lD_z^2M_0[e,e]}{2l M_{0,\tau}}>0,\qquad
 L(\Theta)\eta=-\frac{1}{lM_{0,\tau}}\sum_i
 \ell_i^{-3/2} l\mathcal B_i\mathcal L_i(z_0,\tau_0,\Theta_i)\eta_i .
\end{equation}
The lengths and derivatives on the right are at the reduced zero.
Each component of $\Theta$ corresponds to one crossing. Denote
the selected critical point by $(z_c(\delta),\tau_c(\delta))$,
take a row $n$ with $ne=1$ and use $t=n(z-z_c(\delta))$.
Let $\Theta_c$ be the angles \eqref{eq:action} at that point and
$\omega_j=D_z S_j(z_0,\tau_0)e$, where $S_j$ is the reduced
action in \eqref{eq:theta} as a function of the data.

\begin{theorem}\label{thm:split}
The local matching set is a graph $(z,\tau)=(z,\tau)(t,\zeta,\delta)$.
For any positive $E=E(\delta)\to0$ put
$R=\delta^{3/4}\sqrt E$. Uniformly for bounded $y,\eta$,
\begin{equation}\label{eq:foldwindow}
 \frac{\tau(Ry,E\eta,\delta)-\tau_c(\delta)}{R^2}
   = k_0 y^2+L\big(\Theta_c+(R/\delta)y\omega\big)\eta+o(1).
\end{equation}
All nearby matches with $|\zeta|=O(E)$ and
$|\tau-\tau_c|=O(R^2)$ have $t=O(R)$.

If $E=o(\sqrt\delta)$ then at each such $\zeta=E\eta$ the
graph in $t$ has just one critical point in a fixed small
neighborhood. It is a nondegenerate minimum, with value
\begin{equation}\label{eq:foldmin}
 \tau_c(\delta)+R^2\big(L(\Theta_c)\eta+o(1)\big).
\end{equation}
In particular the minimum over $|\eta|\le1$ is
$\tau_c-R^2(\|L(\Theta_c)\|+o(1))$, using the Euclidean norm.

Suppose instead that $E/\sqrt\delta\to\infty$, that the only
observation is a reflected scalar, and that for its turn
$\omega\ne0$ and $L(\theta)$ is a nonzero first harmonic.
For every target $\tau_\delta=\tau_c(\delta)+o(R^2)$ the
local matching set at $\tau=\tau_\delta$ has at least
$c R/\delta$ distinct connected components meeting $\zeta=E$.
Components here are taken in the full local graph with
$|t|<t_0$, $|\zeta|<\zeta_0$ for sufficiently small fixed
$t_0,\zeta_0$. One may choose the intersection points with
$t$ values separated by at least $c\delta$.
\end{theorem}

\begin{proof}
We first include $\tau$ among the unknowns to recover a simple
zero. The resulting graph allows us to locate its minimum for
small observations and to separate components for larger ones.

\step{Step 1. The graph}
We append $n(z-z_c(\delta))=t$ to the matching system, with $\tau$
an unknown. The new derivative is invertible at the reduced zero.
Indeed, applying $l$ to a null variation gives $\dot\tau=0$,
and then $\dot z\in\R e$ and $n\dot z=0$. Thus
Theorem~\ref{thm:matching} applies uniformly for small $t$.
Write $\tau_*(t,\delta)$ for the selected graph. Its $t$ derivative
vanishes at $t=0$, and at $(t,\delta)=(0,0)$ the derivatives
of $(z_*,\tau_*)$ are $(e,0)$. A second differentiation and
application of $l$ give $\p_t^2\tau_*(0,0)=2k_0$.

Let $\Theta_*(t,\delta)$ denote the angles on this graph.
The $\tau$ component of \eqref{eq:globalphase} gives
\begin{equation}\label{eq:graphshift}
 \tau-\tau_*=\delta^{3/2}
 \big(L(\Theta_*(t,\delta))\zeta+
     (o(1)+O(|t|+|\zeta|))|\zeta|\big).
\end{equation}
In fact the last row of the inverse at zero acts on matching
residuals by $l/(lM_{0,\tau})$ and on the appended residual
by zero. The reduced derivative varies smoothly with $t$.
By smoothness of $\delta\Theta_*$,
\[
 \Theta_*(t,\delta)=\Theta_c+t\omega/\delta+O(|t|+t^2/\delta).
\]
For $t=O(R)$ the error tends to zero. Taylor expansion of
$\tau_*$ proves \eqref{eq:foldwindow}. Conversely,
$\tau_*-\tau_c\ge c_0t^2$ on a fixed neighborhood, so
\eqref{eq:graphshift} gives the claimed localization.

\step{Step 2. The minimum}
By implicit differentiation of the augmented system, the difference
from the selected graph has first and second $t$ derivatives
bounded by $C\delta^{1/2}|\zeta|$ and
$C\delta^{-1/2}|\zeta|$, respectively. Indeed the inverse
derivative matrices are bounded, and \eqref{eq:upper} and
\eqref{eq:secondz} apply to the equations including $\tau$.
In the second derivative formula the selected second derivative
of the equations varies by $O(\delta^{3/2}|\zeta|)$ from the
change in evaluation point. For $E=o(\sqrt\delta)$ strict convexity
persists and the minimum moves by $O(\delta^{1/2}E)=o(R)$ in $t$.
Since $R/\delta\to0$, \eqref{eq:foldwindow} gives
\eqref{eq:foldmin}. Uniformity gives the minimum over the ball.

\step{Step 3. Separate components}
Let $D_L=\max L>0$ and choose $0<a_1<a_2$ with
$k_0a_2^2<D_L/2$. Throughout $a_1R<t<a_2R$ we have
$\tau_*(t,\delta)>\tau_\delta$ for all small $\delta$.
Let $t_j,t_{j+1}$ be consecutive points in that interval
where $L(\Theta_c+t\omega/\delta)=D_L$. At either point the
angle error $O(R+R^2/\delta)$ in Step~1 tends to zero, so
\eqref{eq:graphshift} gives
\[
 \tau(t,\zeta,\delta)>\tau_\delta
       \qquad(0\le\zeta<\zeta_0).
\]
Halfway between them the harmonic equals $-D_L$, so
\eqref{eq:foldwindow} gives
$\tau((t_j+t_{j+1})/2,E,\delta)<\tau_\delta$.
Consequently the level set meets $\zeta=E$ in the strip
$t_j<t<t_{j+1}$. Its portion in this strip with $\zeta>0$
is relatively open and closed in the full local level set.
There are no solutions on the two vertical boundaries for
$\zeta\ge0$ or on the intervening segment of $\zeta=0$.
The spacing of the vertical boundaries is $2\pi\delta/|\omega|$.
Taking alternate intervals gives both the count and the separation.
\end{proof}

When $\omega\ne0$ the angular variation across the scale $R$
is of order one for $E\asymp\sqrt\delta$.
By Theorem~\ref{thm:matching}(3), bounded curvature is equivalent
to $|\zeta|=O(\delta)$, including $\zeta=0$. This is within
the regime of \eqref{eq:foldmin}. Section~\ref{sec:gain} realizes
the last conclusion of Theorem~\ref{thm:split} at fixed kinetics.
% END paper/foldresponse.tex
% BEGIN paper/onset.tex
\section{Singular Turing instability at the fold}\label{sec:onset}

Theorem~\ref{thm:matching} starts from prescribed slow arcs,
which may have no crossings. We now ask how a nonconstant
wave first arises near a homogeneous equilibrium.
The same quantity $\gamma$ that appears in \eqref{eq:project}
usually determines the scale of the instability.
With several slow species it can vanish even when the kinetic
Jacobian is invertible and stable. We allow cancellations and
perturbations of the feedback linear in $\delta$.

\subsection{A finite list of large-wavenumber balances}

Suppose the equilibrium at $\lambda=\delta=0$ is a simple fold of
$F$, and assume
\begin{equation}\label{eq:hurwitz}
 \begin{pmatrix}0&B\\G_u&G_v-rD\end{pmatrix}
 \text{ has spectrum in }\{\Re z<0\}
 \quad\text{for each finite }r\ge0
\end{equation}
at this point. We take one kinetic parameter with
$\p_\lambda F_u(u_e,v_e;\lambda,0)\ne0$ along the equilibrium
branch, where this derivative includes the change of equilibrium.
We use $a=F_u(u_e,v_e;\lambda,\delta)$ itself as parameter, possible
by \eqref{eq:hurwitz} at $r=0$ and transversality. All coefficients
in this section are evaluated at these equilibria. Let $J(r)$ denote the matrix in
\eqref{eq:hurwitz}. By continuity of its eigenvalues on compact
$r$ intervals, \eqref{eq:hurwitz} is equivalent to stability of
$J(0)$ together with
\[
 \det(\ii\omega I-J(r))\ne0\qquad (r\ge0,\ \omega\in\R).
\]

Define the scalar function and its moments
\begin{equation}\label{eq:moments}
 Q(r,a,\delta)=B(rI+H_v)^{-1}H_u,\qquad
 c_i(a,\delta)=B(-H_v)^{i-1}H_u,\quad i\ge1 .
\end{equation}
The inverse is needed only for large $r$. Let $k$ be the first
$i$ with $c_i(0,0)\ne0$, and $c=c_k(0,0)$. Among $i<k$ take
the first $j$ with $\p_\delta c_j(0,0)\ne0$ and denote this
derivative by $b$. If none exists put $j=\infty$ and omit the
term containing $b$. The derivative here is at fixed $a=0$.

\begin{theorem}\label{thm:turing}
Under \eqref{eq:hurwitz} and the transverse fold hypotheses,
$1\le k\le m$ and $c>0$. Use the scales $R_\delta,A_\delta$
and function $g$ in Table~\ref{tab:scales}.
The function $g$ has a unique nondegenerate minimum at $s_*>0$.
For all sufficiently small $\delta>0$ the first instability as
$a$ increases in a fixed neighborhood of zero is stationary,
at a unique squared wavenumber $r_T$ and parameter $a_T$, with
\begin{equation}\label{eq:crit}
 r_T/R_\delta\longrightarrow s_*,
 \qquad a_T/A_\delta\longrightarrow g(s_*) .
\end{equation}
The temporal eigenvalue is simple, crosses with positive speed
in $a$, and has a quadratic maximum in $r$ at threshold. In the
spatial system each of $\pm\ii\sqrt{r_T}$ has algebraic multiplicity
two and geometric multiplicity one, and there are no other imaginary
eigenvalues. For $k=1$,
\begin{equation}\label{eq:generic}
 r_T=\sqrt{\gamma}/\delta+O(1),\qquad
 a_T=2\delta\sqrt{\gamma}+O(\delta^2).
\end{equation}
\end{theorem}

\begin{table}
\caption{Scales for squared wavenumber and the fast derivative at onset.}\label{tab:scales}
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Condition & $R_\delta$ & $A_\delta$ & $g(s)$\\
\midrule
$k<2j+1$ & $\delta^{-2/(k+1)}$ & $\delta^{2k/(k+1)}$ & $s+c s^{-k}$\\
$k=2j+1$ & $\delta^{-2/(k+1)}$ & $\delta^{2k/(k+1)}$ & $s+c s^{-k}+b s^{-j}$\\
$k>2j+1,\ b>0$ & $\delta^{-1/(j+1)}$ & $\delta^{(2j+1)/(j+1)}$ & $s+b s^{-j}$\\
$k>2j+1,\ b<0$ & $\delta^{-1/(k-j)}$ & $\delta^{k/(k-j)}$ & $c s^{-k}+b s^{-j}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We reduce the large-wavenumber stability test to a scalar
inequality. Its equality curve admits an expansion whose
minimum determines the first instability.

\step{Step 1. Reduction of the dispersion relation}
For a Fourier mode of squared wavenumber $r$, the temporal
matrix has top left entry $a-\delta^2r$ and the other blocks of
\eqref{eq:hurwitz} at the new equilibrium. For large $r$ any
eigenvalue with $\Re z\ge0$ satisfies
\begin{equation}\label{eq:disp}
 z=a-\delta^2r-B(rI+H_v+zD^{-1})^{-1}H_u .
\end{equation}
The inverse is $O(r^{-1})$ uniformly in this half-plane, since
the Hermitian part of its argument is at least $(r-C)I$.
The derivative of the right side in $z$ is $O(r^{-2})$. Subtracting
the conjugate equation shows $z$ is real. On the nonnegative
axis the left side minus the right side is strictly increasing
to infinity. Hence an eigenvalue in that half-plane exists exactly
when
\begin{equation}\label{eq:stat}
 a-\delta^2 r-Q(r,a,\delta)\ge0 .
\end{equation}
At equality it is simple. At the original fold \eqref{eq:hurwitz}
therefore implies $Q(r,0,0)>0$ for all sufficiently large $r$.
The numerator of this rational function has degree at most $m-1$
over a monic denominator of degree $m$. Its expansion at infinity
gives the moments \eqref{eq:moments}, proving the assertions on
$k,c$.

\step{Step 2. The neutral curve}
Compact $r$ intervals remain stable near the given fold, by
continuity on compact sets. For large $r$ the $a$ derivative of
$a-\delta^2r-Q$ in \eqref{eq:stat} is $1+O(r^{-1})$.
When $\delta^2 r$ is small, equality defines a smooth curve
$a=\mathcal A(r,\delta)$. For large $r$ with $\delta^2r$ above a
fixed small cutoff, \eqref{eq:stat} fails in a smaller neighborhood
of $a=0$. As $r\to\infty$, $\delta\to0$, $\delta^2r\to0$,
\begin{equation}\label{eq:balance}
 \mathcal A=\delta^2 r+c r^{-k}+\delta b r^{-j}
       +o(\delta^2 r+r^{-k}+\delta|b|r^{-j}).
\end{equation}
The error has the same bound after one or two applications of
$r\p_r$. Indeed, the omitted terms of $Q(r,0,\delta)$ are
\[
 O(r^{-k-1}+\delta r^{-k}+\delta^2/r)
   +O(\delta r^{-j-1})
\]
with the last term absent for $j=\infty$. The change from $a=0$
costs $O(|a|/r)$. These estimates follow from the convergent
expansion of the matrix inverse for large $r$. Implicit
differentiation, dividing by $1-Q_a$, gives the derivative bounds.

\step{Step 3. Selection of the minimum}
We substitute $r=R_\delta s$ in \eqref{eq:balance} and divide by
$A_\delta$. The limit on positive compact $s$ intervals in $C^2$
is the corresponding $g$. For the second row the critical equation
is $y^2-j b y-kc=0$ with $y=s^{j+1}$, which has exactly one
positive simple root. The other rows have two terms and their
derivatives change sign once from negative to positive.
In the last row the minimum is negative, and in the second row
it can be zero. Formula \eqref{eq:crit} in the latter case means
$a_T=o(A_\delta)$.

To exclude other minima we examine $r\mathcal A_r$ outside
compact intervals in the scaled variable. When $s\to0$ the derivative $r\mathcal A_r$ is negative.
In the first, second and last rows $-kc r^{-k}$ dominates there.
In the third row the two negative derivative terms together
dominate $\delta^2r$. When $s\to\infty$ the derivative is positive.
In the first three rows $\delta^2r$ dominates, and in the last
row $\delta^2r+j|b|\delta r^{-j}$ dominates $kc r^{-k}$.
In each case the error in \eqref{eq:balance} is smaller than
the dominating sum. A competing neutral point with $a\to0$
must have $r\to\infty$ and $\delta^2r\to0$ by Step 2.
These facts give the unique minimum and \eqref{eq:crit}, and
exclude any earlier instability near the fold. They also show
that the neutral curve is increasing to the right of the minimum
as long as $r\to\infty$ and $\delta^2r\to0$.
For $k=1$ the scaled error is $O(\delta)$ in $C^2$ near
$s_*=\sqrt\gamma$, giving \eqref{eq:generic}.

Finally \eqref{eq:disp} gives positive crossing speed and the
quadratic maximum. The stationary determinant factors into the
nonzero slow determinant and $a-\delta^2r-Q(r,a,\delta)$
near $r_T$.
Substitution $r=-\nu^2$ for the spatial exponent $\nu$ preserves
the double zero at either nonzero imaginary root. The scalar
Schur complement gives geometric multiplicity one, and there are
no other neutral Fourier modes.
\end{proof}

For $k=1$ the projected folded points at the same $\delta$ as
onset satisfy $\Delta=2\delta\gamma^{3/2}+O(\delta^2)$ when
computed in the reduced equations with those frozen kinetics.
This follows by applying \eqref{eq:project} at each $\delta$.
If $k>1$ then $BH_v$ cannot vanish on $\ker B$ at the original
fold. Otherwise $BH_v$ would be a multiple of $B$ and all moments
would vanish. Thus both signs of $\Delta$ occur arbitrarily close
to the equilibrium fold by Section~\ref{sub:equilibrium}. The
large-wavenumber test alone does not select the local geometry
in the tangential directions.

For each $m$ we can attain the maximal order $k=m$.
Take unit slow diffusivities,
$F=a u+u^2-c v_m$ and
$G_i=v_{i-1}-v_i$ with $v_0=u$, $0<c<\pi/(2m)$.
At zero the feedback is $Q=c/(1+r)^m$.
A putative temporal eigenvalue in the closed right half-plane at
$a=\delta=0$ satisfies $z=-c/(1+r+z)^m$ and $|z|\le c$.
Then $m|\arg(1+r+z)|<\pi/2$, a contradiction.
Adding $-\delta b v_j$ to $F$ with $j<m$ realizes the indicated
lower moment with either sign. For a two-scalar comparison,
$F=v-u^3/3+u$, $G=\eps(\lambda-u)$, $D=1$ give
$a=1-\lambda^2$ and $Q=\eps/r$, hence exactly
$r_T=\sqrt\eps/\delta$, $a_T=2\delta\sqrt\eps$ in the stationary
calculation of \cite[\S2, (2.2)--(2.3)]{VDK}. Here the finite-mode hypothesis
\eqref{eq:hurwitz} fails at $r=0$. A stationary double root by
itself does not imply a first temporal instability.

\subsection{The direction of bifurcation}

For any of the balances the first higher harmonic is separated
on the scale $A_\delta$. The quadratic fold then determines the
sign of the bifurcation independently of the other nonlinearities.
We give the uniform local statement, since the radius of a
fixed-diffusion expansion need not persist in the singular limit.

\begin{theorem}\label{thm:LS}
Let $b_f=F_{uu}/2$ at the original fold, and put
$\Gamma=g(4s_*)-g(s_*)>0$. Under Theorem~\ref{thm:turing},
for all small $\delta>0$ there is an even branch of exact stationary
solutions of period $2\pi/\sqrt{r_T}$. With $y=\sqrt{r_T}x$ it
has fast component and parameter
\begin{align}
 u-u_e&=\frac{A_\delta}{b_f}
    \left(\xi\cos y+O_{H^2}(\xi^2)\right),\label{eq:localu}\\
 a&=a_T-A_\delta \xi^2
       \left(\frac{1}{2\Gamma}+o(1)+O(\xi^2)\right).\label{eq:localsign}
\end{align}
The cosine coefficient inside the parentheses is exactly $\xi$.
The interval $|\xi|<\xi_0$ is independent of $\delta$.
The bifurcation is subcritical. For $0<|\xi|<\xi_0$ the wave
has a positive temporal eigenvalue for perturbations of its own
period, given by
\begin{equation}\label{eq:localgrowth}
 z=A_\delta \xi^2\left(\Gamma^{-1}+o(1)+O(\xi^2)\right).
\end{equation}
\end{theorem}

\begin{proof}
Write $A=A_\delta$, $a=a_T+A t$ and scale both displacements
from the equilibrium by $A/b_f$. We work in the even $2\pi$-periodic
space $H^2$. Its norm controls the function and its first derivative
by Cauchy--Schwarz on the Fourier series. The product rule then
gives the algebra bound, and Taylor's formula gives smooth
composition with bounded derivatives on a sufficiently small
ball. After division by the displacement scale the nonlinear
remainders are $A$ times smooth maps with zero constant and
linear terms. With scaled fast component $U$ and zero slow displacement, the
fast quadratic term is
$A\,F_{uu}(u_e,v_e;\lambda,\delta)U^2/(2b_f)=A(1+o(1))U^2$.

The mean block of the linear stationary equations has a uniformly
bounded inverse by \eqref{eq:hurwitz}. For mode $n\ge1$ we solve the
slow row first. Its inverse is $O((n^2r_T)^{-1})$. On $n\ge2$
the remaining fast multiplier is
\[
 m_n=a-\delta^2 n^2r_T-Q(n^2r_T,a,\delta)\le-c_0 A
\]
for small $|t|$, with $m_2/A=-\Gamma+t+o(1)$.
For bounded $n$ this follows from the strict minimum. For growing
$n$ it follows from the increasing right
branch in Step~3 of the proof of Theorem~\ref{thm:turing} until
$\delta^2 n^2r_T$ is bounded away from zero, when diffusion gives
a fixed gap. The dependence of $m_n/A$ on $t$ has uniformly bounded
positive-order derivatives. The slow row at $n=1$ is solved with
the fast coefficient fixed at $\xi$.

Consequently the complement equations are a fixed point equation
whose nonlinear derivative is $O(|\xi|+\|\text{complement}\|_{H^2})$
after inversion. This follows mode by mode from the bounds just
given, since the factor $A$ cancels the worst inverse of
order $A^{-1}$. By contraction we obtain a unique small solution with uniformly bounded derivatives
through any fixed order in $(t,\xi)$. The linear slow first harmonic
is $O(\xi/r_T)$, the mean is $O(A\xi^2)$ and the fast second
harmonic at $t=0$ is
$\xi^2(1/(2\Gamma)+o(1))+O(\xi^3)$.
Here $\cos^2 y=(1+\cos(2y))/2$.
All remaining slow harmonics at quadratic order tend to zero
in the scaled variables.

We project the fast equation onto $\cos y$ and divide by $A\xi$.
The result extends smoothly to zero. It is even in $\xi$ by translation by $\pi$. Its derivative in $t$ at zero is $1+o(1)$ by
\eqref{eq:stat}. Its coefficient of $\xi^2$ at $t=0$ tends to
$1/(2\Gamma)$ since $2\cos y\cos(2y)=\cos y+\cos(3y)$.
The mean and slow quadratic corrections are $o(1)$ at this order,
and direct cubic terms carry a further factor $A$.
The implicit function theorem with the uniform bounds proves
\eqref{eq:localu}--\eqref{eq:localsign}. The Fourier equations
give classical smooth solutions by the differential equations.

For the temporal problem let $X$ denote the vector of scaled
displacements on the wave. Write the scaled stationary equations
as $\mathcal D X + A\mathcal N(X)=0$, using the equilibrium
linearization $\mathcal D$ in the original time units. Write
the fast cosine residual divided by $A$ after reduction as
$\xi B_1(t,\xi)$. For an eigenvalue $A s$ solve
\[
 (\mathcal D-A s I)Y+A D\mathcal N(X)Y=0
\]
in the even space, fixing the fast first cosine coefficient
of $Y$ at one. The complement inverse for $\mathcal D-A s I$
has norm at most $C/A$ for $|s|$ small by the same modal bounds.
The part coming from the prescribed coefficient in the first
slow row is $O(1/r_T)$ after inversion. Thus a geometric series
gives the complementary $Y$ with uniformly bounded derivatives
in $s,t,\xi$, since $\|D\mathcal N(X)\|\le C|\xi|$.

Let $J(s)$ be the remaining fast cosine residual divided by $A$.
With $(N_f,N_v)$ the first cosine coefficient of
$D\mathcal N(X)Y$, solving the first slow row gives
\[
 \begin{split}
 Q_s^*&=(r_T I+H_v+A sD^{-1})^{-1},\\
 J(s)&=(a-\delta^2r_T-B Q_s^* H_u)/A-s
               +N_f+B Q_s^*D^{-1}N_v .
 \end{split}
\]
The two nonlinear terms vanish at $\xi=0$ and have uniformly
bounded derivatives. They are even in $\xi$ by translation by
$\pi$ and renormalization of the cosine. Hence
$J'(s)=-1+O(r_T^{-2}+\xi^2)$. At $s=0$ the complementary
variation is the derivative in $\xi$ at fixed $t$. On the
branch $B_1=0$, so
\[
 J(0)=\xi\p_\xi B_1=\xi^2(\Gamma^{-1}+o(1)+O(\xi^2)).
\]
Solving $J(s)=0$ proves \eqref{eq:localgrowth}.
\end{proof}

For comparison, consider the Brusselator with feed $P>0$, parameter
$B_{\rm r}$ and $D=1$,
\[
 F=P-(B_{\rm r}+1)u+u^2v,\qquad G=B_{\rm r}u-u^2v .
\]
At $(u_e,v_e)=(P,B_{\rm r}/P)$ we have $a=B_{\rm r}-1$ and
$Q=P^2 B_{\rm r}/(r+P^2)$. At $a=\delta=0$ the trace and
determinant in \eqref{eq:hurwitz} are $-P^2-r$ and $P^2$.
The stationary neutral curve is
$B_{\rm r}=1+\delta^2P^2+\delta^2r+P^2/r$, giving exactly
$r_T=P/\delta$ and $B_{{\rm r},T}=(1+\delta P)^2$ as in
\cite[(2.1)]{JDKV}. Here $b_f=1/P$, $A_\delta=\delta$,
$g(s)=s+P^2/s$ and $\Gamma=9P/4$. For comparison with the
unpublished calculation \cite[Proposition~16.1, (16.1)--(16.2), pp.~106--107]{Lu},
take $P=1$. In its notation
\[
 \varepsilon=\delta,\quad k=\sqrt{r_T},\quad
 K=k\sqrt\varepsilon=1,\quad
 c_T=(B_{\rm r}-1)/\delta=a/\delta,\quad U_T=(u-1)/\delta .
\]
Since $b_f=1$, the fundamental cosine coefficient of $U_T$
is $\xi$ in \eqref{eq:localu}. With the same time variable,
the coefficients of $\xi^2$ in the displacement of $c_T$
and in $z/\delta$ tend respectively to $-2/9$ and $4/9$ by
\eqref{eq:localsign} and \eqref{eq:localgrowth}, in agreement
with that calculation.
% END paper/onset.tex
% BEGIN paper/obstruction.tex
\section{An obstruction to closing on slow arcs alone}\label{sec:obstruction}

Can a small pattern close by slow motion alone? Independently
of the continuation argument, we show that when $\gamma>0$
the same feedback that determines the scale in
\eqref{eq:generic} obstructs a small periodic return through the
fold. The estimate is uniform in the period.

\begin{theorem}\label{thm:obstruction}
Suppose \eqref{eq:hurwitz} holds at the equilibrium fold and
$\gamma>0$. In sufficiently small fixed neighborhoods of the
state and parameters there is no periodic reduced solution
consisting entirely of smooth slow arcs with $F_u$ taking both
signs. More quantitatively, let $(u,v)$ be a smooth periodic
solution of \eqref{eq:steady} in these neighborhoods, and set
\[
 M=\norm{u-u_e}_\infty+\norm{v-v_e}_\infty,\qquad
 a_e=F_u(u_e,v_e).
\]
If $F_u(u,v)$ takes both signs, then
\begin{equation}\label{eq:obstruction}
 M\le C\delta^2\norm{u_{xxxx}}_\infty,\qquad
 M\le C\left((a_e)_++\delta\sqrt{\norm{u_{xx}}_\infty}\right).
\end{equation}
Here $t_+=\max(t,0)$, and $C$ is independent of the period.
\end{theorem}

\begin{proof}
We first estimate the tangential slow components on the
whole line. A signed coordinate at the fold then reduces
both estimates to inequalities for its square.

\step{Step 1. The tangential slow components}
We evaluate $B,H_u,H_v$ at the current equilibrium and write
$U=u-u_e$, $V=v-v_e$, $E_2=\delta^2\|u_{xx}\|_\infty$.
The sign assumption gives $|a_e|\le C M$. Taylor expansion yields
\[
 BV=O(M^2+E_2),\qquad V''=H_u U+H_v V+O(M^2)
\]
in physical distance. Put $P=I-H_u B/(BH_u)$. On $\ker B$
the matrix $P H_v$ has no eigenvalue $-r$ with $r\ge0$.
Indeed, at the original fold such an eigenvector $Y$ would satisfy
$BY=0$ and $(H_v+rI)Y$ parallel to $H_u$, giving a kernel vector
in \eqref{eq:hurwitz}. The spectral exclusion persists by continuity,
identifying the nearby kernels by a smooth basis.
Thus the bounded solution operator of
$Z''-P H_v Z=f$ on this subspace has uniform supremum bound on
the whole line. To see this, write the equation as a first-order
system. Its matrix has no eigenvalues on the imaginary axis.
On the negative and positive spectral spaces we integrate the forcing
from $-\infty$ and $+\infty$, respectively. The two kernels
decay exponentially by Jordan form, and the bound persists for
small matrix changes by absorbing the perturbation into $f$.
Applying this to $Z=PV$ gives
\begin{equation}\label{eq:vcontrol}
 \norm V_\infty\le C(M^2+E_2),\qquad \norm{V'}_\infty\le C M .
\end{equation}
The second bound follows directly from $V''=O(M)$ by a unit
difference quotient on the periodic extension.

\step{Step 2. A signed fold coordinate}
Let $y(v)$ solve $F_u(y(v),v)=0$ at the current parameters,
as in the construction of \eqref{eq:foldcoord}.
Let $b_0=F_{uu}(y(v_e),v_e)$ and define the smooth signed
coordinate $w$ by
\[
 w^2=2b_0(F(u,v)-F(y(v),v)),\qquad
 \sgn w=\sgn F_u .
\]
Then $w_u=b_0$ at $(y(v_e),v_e)$, and
$w_e=w(u_e,v_e)=a_e+O(a_e^2)$. With
$Z=-2b_0 F(y(v),v)$ we have
\begin{equation}\label{eq:signed}
 \begin{split}
 w-w_e&=b_0U+O(M^2+E_2),\qquad |w^2-Z|\le C E_2,\\
 Z''&=-2\gamma_e(w-w_e)+O(M^2+E_2),\qquad \gamma_e=BH_u>0 .
 \end{split}
\end{equation}
Indeed, differentiation of the critical value uses $F_u(y(v),v)=0$,
and its Hessian term costs $O(M^2)$ by \eqref{eq:vcontrol}.
The derivative in $v$ at the critical value differs from $B$ by
$O(M)$. We also have $\|Z''\|_\infty\le C M$ directly.

\step{Step 3. A fourth derivative bound}
Set $E_4=\delta^2\|u_{xxxx}\|_\infty$ and
$K=M^2+E_2+E_4$. Since $w^2-Z=-2b_0\delta^2u_{xx}$,
\eqref{eq:signed} gives
$(w^2)''=-2\gamma_e(w-w_e)+O(K)$.
At a zero of $w$ the second derivative of $w^2$ is nonnegative,
so $w_e\ge-CK$. At the negative minimum of $w$ it is nonpositive,
so $\min w\ge w_e-CK$. Consequently $|w_e|+|\min w|\le C K$.
On a positive component $Y=w^2$ satisfies
\[
 Y''\le -c\sqrt Y+C K .
\]
On every increasing piece we multiply by $Y'$ and integrate from
its left endpoint, where $Y'=0$ and $Y''\ge0$. The starting
value is at most $C K^2$. This gives
$\frac{2c}{3}Y^{3/2}\le C K Y+C K^3$ there.
The same bound on the maximum follows by continuity, since the
positive component starts at zero. Thus $\|w\|_\infty\le C K$.
By \eqref{eq:vcontrol} and \eqref{eq:signed}, $M\le CK$.
For $\delta=0$ this rules out a nontrivial small reduced return.
For $\delta>0$, Taylor's formula at distance one on either
side gives $E_2\le C(\delta^2 M+E_4)$. Absorption yields the
first inequality of \eqref{eq:obstruction}.

\step{Step 4. A second derivative bound}
If the second inequality failed in arbitrarily small neighborhoods,
there would be a sequence with $M\to0$, $E_2=o(M^2)$ and
$(a_e)_+=o(M)$. After extraction $w_e/M\to b\le0$.
Recenter at any chosen point and set $t=(x-x_0)/\sqrt M$.
The functions $Z/M^2$ are bounded with bounded second derivatives
in $t$ by \eqref{eq:signed}. They have locally $C^1$ convergent
subsequences on $\R$. The functions $w/M$ also converge locally
uniformly after extraction. Indeed, their squares are uniformly
close to $Z/M^2$ and a change of sign requires an intervening
zero. This gives equicontinuity by the square-root modulus on
each side of zero. The limit $W$ satisfies
\[
 (W^2)''=-2\gamma(W-b).
\]
Centering first at a zero gives $b\ge0$, hence $b=0$.
Centering at the minimum shows that no strictly negative limiting
minimum is possible, since there $W^2$ would have a local maximum
and strictly positive second derivative. By \eqref{eq:vcontrol}
and \eqref{eq:signed}, $\|w\|_\infty/M$ stays bounded below.
Centering now at a positive maximum yields a limit with $W\ge0$ and
$W(0)>0$. But $W^2$ is then nonnegative and concave on the
whole line, hence constant, in contradiction with its equation.
\end{proof}

The first bound in \eqref{eq:obstruction} is consistent with
the length $\sqrt\delta$ in \eqref{eq:generic}. At that threshold $(a_e)_+=O(\delta)$.
Thus for the waves in Theorem~\ref{thm:obstruction} the
second inequality implies $\|u_{xx}\|_\infty\to\infty$
if $M/\delta\to\infty$. The obstruction does not apply to
a concatenation with a fast jump outside the equilibrium
neighborhood.
% END paper/obstruction.tex
% BEGIN paper/pulse.tex
\section{From the Turing branch to a pulse of positive limiting height}
\label{sec:pulse}

The local branch in Theorem~\ref{thm:LS} has a shrinking amplitude
scale. To follow it farther we allow the period to vary. Using only a
neighborhood of the equilibrium fold, we construct a pulse on
a nearly constant saddle background. The scalar oscillator
$V''-V+V^2=0$ with increasing
Neumann half-period also occurs at zero perturbation in the
Brusselator analysis \cite[\S16.3, (16.7), pp.~108--109]{Lu}. Here the mean constraint
has $m$ components.

\begin{theorem}\label{thm:pulse}
Under Theorem~\ref{thm:turing}, let $\alpha_0>0$ be sufficiently
small and then choose $L_0>0$ sufficiently small depending on
$\alpha_0$. For every small $\delta>0$ the nonconstant even
periodic solutions contain a continuous path issuing from the
Turing bifurcation and ending at a solution of period $2L_0$.
The parameter and period may both vary along the path.
At the endpoint the slow profile tends uniformly to the
equilibrium slow position at $\delta=0$, $a=-\alpha_0$, and the
fast profile tends to the corresponding scalar homoclinic on the
scale $X=\sqrt{\alpha_0}\,x/\delta$, centered at zero. More precisely
on $|x|\le L_0$,
\begin{equation}\label{eq:pulseend}
 u(x)=u_e(-\alpha_0,0)+\frac{\alpha_0}{b_f} W_{\alpha_0}(X)+o(1),
 \qquad
 W_{\alpha_0}(X)=\tfrac32\sech^2(X/2)+O(\alpha_0)
\end{equation}
uniformly. The limiting fast excursion visits both signs of $F_u$.
\end{theorem}

\begin{proof}
A shorter wavelength lets us eliminate the slow mean while
keeping the fast equation close to a scalar oscillator. We
follow the Neumann solutions of this oscillator to large
rescaled length and identify the limiting pulse.

\step{Step 1. Passage to a shorter wavelength}
We choose a large constant $K_1$, to be fixed below.
For small $\delta$ one has $K_1/\delta>r_T$.
On $r_T\le r\le K_1/\delta$ the neutral curve of
Theorem~\ref{thm:turing} has a simple even fundamental kernel,
transverse in $a$. The temporal problem at other wavenumbers need
not be stable on this curve. For the stationary problem at this
period, all higher harmonics have nonzero multipliers because
$\mathcal A(n^2r,\delta)>\mathcal A(r,\delta)$ as long as
$\delta^2 n^2r$ is small, with a fixed diffusion gap beyond.
Here one may argue by sequences as in Step 3 of the proof of
Theorem~\ref{thm:turing}. At fixed $\delta$ and each such $r$ we solve
the complement and divide the first cosine equation by the
amplitude, as in the proof of Theorem~\ref{thm:LS}. By compactness
there is a common positive range of small fundamental amplitudes
on this interval.
The local solutions agree on overlaps by uniqueness. Thus one
can leave the Turing point and reach the small branch at
$r=K_1/\delta$ without passing through a constant solution again.

\step{Step 2. Elimination of the vector mean}
For a half-period $L$ and a new parameter $\alpha>0$ we set
\[
 X=\sqrt\alpha\,x/\delta,\qquad R=\sqrt\alpha\,L/\delta,
 \qquad y=X/R,\qquad
 u=\hat u+\frac{\alpha}{b_f}W(X),\qquad
 v=\hat v+\alpha Z(y).
\]
We use $0\le X\le R$, $0\le y\le1$, with Neumann conditions.
We take $Z(0)=0$ and impose
$F(\hat u,\hat v)=0$, $F_u(\hat u,\hat v)=-\alpha$.
These two equations determine $\hat u$ and one normal coordinate
of $\hat v$, locally smoothly in $\alpha,\delta$ and
$\eta=(\lambda,\hat v_{\parallel})$ comprising the kinetic
parameter and the other $m-1$ coordinates. At the original fold
the derivative of $\hat H=H(\hat u,\hat v)$ in $\eta$ is
invertible. Indeed a null vector would be tangent to the branch
$F=G=0$ and would have zero derivative of $F_u$, contrary to
transversality unless it vanishes. Let $\eta_e$ solve $\hat H=0$.

For $W$ in a fixed bounded uniform ball, write $W$ as $W(Ry)$
when using the $y$ coordinate. With $\av f=\int_0^1 f(s)\dd s$, put
\[
 \mathcal H=\frac{H(\hat u+\alpha W/b_f,\hat v+\alpha Z)-\hat H}
                   {\alpha},\qquad
 \mathcal I f(y)=\int_0^y(y-s)(f(s)-\av f)\dd s .
\]
The slow equation and all its conditions are equivalent to
\begin{equation}\label{eq:mean}
 \hat H+\alpha\av{\mathcal H}=0,\qquad Z=L^2\mathcal I\mathcal H .
\end{equation}
The quotient $\mathcal H$ extends smoothly to $\alpha=0$ by
integration of the first derivative. Solving the first equation
near $\eta_e$ gives
$\eta-\eta_e=O(\alpha)$ with derivatives in $W,Z$ of the same
order. The second is a contraction for small $L^2$. Thus
$Z=O(L^2)$, also with any fixed number of derivatives in $W$.
The constants use only the uniform bound on $W$, independently
of $R$. These transformations are reversible for nonconstant
waves in the indicated neighborhoods, since $\hat v=v(0)$ and
the nearby saddle root at $\hat v$ fixes $\alpha$.

Set $\beta=L^2/\alpha$. Dividing the fast equation by
$\alpha^2/b_f$ gives exactly
\begin{equation}\label{eq:pertosc}
 W_{XX}-W+W^2+\mathcal R(W;\alpha,\delta,\beta)=0,\qquad
 W_X(0)=W_X(R)=0,
\end{equation}
where $\mathcal R$ and its first three derivatives as a map in
the uniform norm are bounded by $C(\alpha+\delta+\beta)$ on
the ball. To check this, the frozen-$\hat v$ terms have quadratic
coefficient $F_{uu}(\hat u,\hat v)/(2b_f)=1+O(\alpha+\delta)$
and cubic remainder $O(\alpha)$. The slow correction after division
costs $O(\|Z\|/\alpha)=O(\beta)$ by \eqref{eq:mean}.
On the fixed $y$ interval the dependence on
$\alpha,\delta,\beta$ is smooth through zero since $Z=L^2$
times a smooth function. For constant $W$ the slow correction
vanishes. At the root $W=0$ we have $a=-\alpha$. At the constant
root near $W=1$, Taylor expansion at $\hat u$ gives
$a=\alpha+O(\alpha^2)$.

\step{Step 3. The unperturbed Neumann family}
When we omit the perturbation $\mathcal R$, there is a
positive decreasing solution from a maximum at $0$ to a minimum
at $R$ for every $R>\pi$. Its energy integral is
\[
 W_X^2=\tfrac23(W-z_1)(W-z_2)(z_3-W),\qquad
 z_1<0<z_2<1<z_3 .
\]
The sum of roots is $3/2$ and the sum of pair products is zero.
Set $q=(z_3-z_2)/(z_3-z_1)$. The roots are determined by
$z_3-z_1=3/(2\sqrt{1-q+q^2})$ and the sum condition.
For $0<q<1$, $z_3=\frac12+(1+q)(z_3-z_1)/3$ increases
strictly from $1$ to $3/2$. Substitution
$W=z_3-(z_3-z_2)\sin^2 t$ gives
\[
 R(q)=2(1-q+q^2)^{1/4} K(q),\qquad
 K(q)=\int_0^{\pi/2}(1-q\sin^2 t)^{-1/2}\dd t .
\]
The logarithmic derivative of $K$ is at least $1/4$, since
it is the weighted average of
$\sin^2 t/(2(1-q\sin^2 t))$ with the increasing weight
$(1-q\sin^2 t)^{-1/2}$. The weighted average of $\sin^2 t$
is at least its unweighted average by pairing the two halves at
$t$ and $\pi/2-t$. Thus
$R'/R\ge q(1+q)/(4(1-q+q^2))>0$.
The integral diverges at $q=1$. Differentiating the left initial
value solution in $q$ gives a nonzero left Neumann variation
whose derivative at $R$ is $-W_{XX}(R)R'(q)\ne0$.
The Neumann linearization is therefore invertible.
As $R\to\infty$ these solutions converge uniformly on $[0,R]$
to $W_\infty=\frac32\sech^2(X/2)$, by continuous dependence
on compact intervals and monotonicity on the remaining tail.

\step{Step 4. A uniform path to large $R$}
For all large $R$ the scalar inverse of
$\p_X^2-1+2W$ with Neumann data at the unperturbed solution
is bounded from $C^0$ to $C^2$ independently of $R$.
Otherwise a sequence normalized to uniform norm one with
vanishing forcing has a nonzero bounded limit about a maximum
of its absolute value. If the maximum escapes to infinity the
limit solves $y''-y=0$ on the line or on a Neumann half-line.
Both cases are impossible. At bounded distance from zero the
decaying solution is spanned by $W_\infty'$ by reduction of order,
and $W_\infty''(0)\ne0$ excludes the Neumann condition.
The derivative bounds follow from the equations.
On compact subintervals of $\pi<R<\infty$ we use Step~3.

We first fix $L=\pi\sqrt{\delta/K_1}$ and increase $R$, so
\[
 \alpha=\delta K_1 R^2/\pi^2,\qquad
 \beta=\pi^4/(K_1^2R^2).
\]
On bounded $R$ intervals starting near $\pi$,
\eqref{eq:pertosc} is a smooth small perturbation on the fixed
$y$ interval for large $K_1$ followed by small $\delta$.
At $R=\pi$ the unperturbed constant root has a simple cosine
kernel, with multiplier $1-\pi^2/R^2$ crossing zero.
Solving the complement, then dividing the first cosine equation
by its amplitude, gives by the implicit function theorem a local
branch in that amplitude for the perturbed problem. The constant
root persists for all nearby $R$, which justifies the division.
We follow the positive amplitudes to a small fixed nonzero
value. At zero amplitude this branch is the simple fundamental
bifurcation of Step 1, by reversibility of the transformation and
uniqueness of the neutral parameter. At the fixed nonzero value it
lies in the continuation neighborhood of Step 3, by continuous
dependence and the same projection onto the first Neumann
cosine of \eqref{eq:pertosc} with $\mathcal R=0$. We extend
Step~1 along the local nonconstant branch if necessary.

On $R\ge\pi+\epsilon$ with $\epsilon>0$ small enough for overlap,
we use the uniform inverse just proved and a contraction for
\eqref{eq:pertosc} about the unperturbed profile. The nonlinear
derivative after inversion is bounded by a constant times the
ball radius plus $C(\alpha+\delta+\beta)$. We take the radius small,
then $K_1$ large, $\alpha_0$ small and $\delta$ small. This gives a
unique continued solution up to $\alpha=\alpha_0$. We next hold
$\alpha=\alpha_0$ fixed and increase $L$ to $L_0$ with
$L_0^2/\alpha_0$ small. The same contraction applies throughout,
and local uniqueness on the fixed $y$ interval gives continuity.
The unperturbed profiles have oscillation bounded below away
from $R=\pi$ and the local segment has nonzero cosine amplitude.

\step{Step 5. Identification of the limit}
At $\eta=\eta_e$ we freeze the slow position and solve the limiting
fast equation at $\delta=0$, $\alpha=\alpha_0$.
After the scaling of Step 2 it has a saddle at $W=0$ and a
turning point near $3/2$ on the zero-energy curve. The latter
root of the potential is simple. The energy integral gives an
even homoclinic with uniform exponential decay. On a fixed
initial interval its difference from $W_\infty$ is $O(\alpha_0)$
by smooth dependence. On the tail the decreasing energy equation
is $W'=-W(1+O(W))$ with smooth coefficients, so the same bound
is uniform by integration of the difference where the scalar
derivative is less than $-1/2$. Call this solution $W_{\alpha_0}$.

We form a trial profile by cutting $W_{\alpha_0}$ to zero
over the last unit interval at $R$. The cutoff error is
exponentially small. The mean absolute value of the trial
profile on $[0,R]$ is $O(1/R)$.
With $Z=0$ the averaged and integrated sources in
\eqref{eq:mean} differ from those at $W=0$ by $O(1/R)$,
using $\|\mathcal I f\|_\infty\le 2\av{|f|}$.
The contraction in Step 2 gives $Z=O(1/R)$ and
$\eta-\eta_e=O(1/R)$ at fixed $\alpha_0$. Thus the trial
residual in \eqref{eq:pertosc} tends to zero. The trial profile
lies in the uniform contraction ball by the $O(\alpha_0)$
comparison with $W_\infty$ and the uniform convergence in
Step~3, for small $\alpha_0$ and large $R$. The correction
therefore tends to zero, proving \eqref{eq:pulseend} and the
claimed slow limit. Along the frozen excursion
$F_u=\alpha_0(-1+2W_{\alpha_0}+O(\alpha_0))$, giving the sign
change.
\end{proof}

This sign change takes place on the fast scale. A periodic canard
in Definition~\ref{def:shadow} requires a regular crossing on the
slow scale. For the orientation in Figure~\ref{fig:connect}
we translate \eqref{eq:pulseend} by half a period, placing the
pulse at the right reflection.
% END paper/pulse.tex
% BEGIN paper/maxwell.tex
\section{Opening a pulse into two fronts}\label{sec:maxwell}

From (b) to (d) in Figure~\ref{fig:connect} the short excursion
of Theorem~\ref{thm:pulse} opens into a second slow arc.
As the turn approaches the other fast saddle, the time of
flight diverges at equal potential. We cut inside the transition
and solve on each side separately. With the small half-period
$L$ fixed we increase the short length from a large fixed multiple
of $\delta$ to a positive fraction of $L$.

\subsection{The two limiting tests}

We translate the fast state coordinate so that the cut level
is $u=0$. We use one scalar control $\mu$, which can parametrize a
curve of kinetic parameters. For a common slow cut value $v$
let $u_-<0<u_+$ be two smooth saddle roots at $\delta=0$.
Use
\begin{equation}\label{eq:potential}
 I(u)=\int_0^u F(s,v;\mu,0)\dd s,\qquad
 I_\pm=I(u_\pm),\qquad H_\pm=H(u_\pm,v;\mu,0).
\end{equation}
Suppose $I_\pm>0$ and $I(u)<I_\pm$ between zero and the
corresponding root. Then there are monotone fast half orbits
$Y_\pm$ from zero to $u_\pm$, with initial derivatives
$\pm\sqrt{2I_\pm}$. On each side we measure distance from
the cut towards the reflection. For the positive and negative
sides, respectively, write
$l_+=(1-\theta)L$ and $l_-=\theta L$.
The limiting equations for small $L$ are
\begin{equation}\label{eq:opening}
 N=(1-\theta)H_++\theta H_-=0,\qquad
 \mathcal M=I_+-I_-=0 .
\end{equation}
The first condition is the vector mean equation. The second
is the Maxwell condition, or equality of the two potentials.

Both conditions are necessary in the following joint limit.
Let $L\to0$, $\delta/L\to0$ with both fractions tending to
positive limits. Assume bounded profiles, parameters in a
compact set and convergence of the cut data. On each side
write $u^\delta_\pm(d)$ for the fast state at outward
physical distance $d$ from the cut. Assume
\[
 \frac1{l_\pm}\int_0^{l_\pm}|u^\delta_\pm(d)-u_\pm|\dd d\to0,
 \qquad u^\delta_\pm(\delta y)\to Y_\pm(y)
   \quad\text{locally uniformly for }y\ge0 .
\]
The Neumann conditions and bounded slow accelerations give
oscillation $O(L^2)$ in the slow positions. Integrating the
slow equations then gives $N=0$ in the limit. The fast
equation gives convergence of the slopes on compact fast
intervals, so equality of the signed momenta gives $\mathcal M=0$.

At equal lengths the two halves can agree by symmetry for
all $\mu$. To detect where an asymmetric family joins them
we divide the second equation by its symmetry factor.
The saddle and half-orbit conditions below include both
strict potential inequalities following \eqref{eq:potential}.

\begin{definition}\label{def:opening}
Suppose on $0\le\theta\le\theta_*\le1/2$, $\theta_*>0$,
there is a smooth curve $(v_*(\theta),\mu_*(\theta))$
satisfying \eqref{eq:opening} and the saddle and half-orbit
conditions of \eqref{eq:potential}. Require $D_v N$ invertible.
Write $v=\mathcal V(\theta,\mu)$ for the local solution of
$N=0$. Require a simple zero in $\mu$ along the curve of
\begin{equation}\label{eq:divM}
 \mathcal M(\mathcal V(\theta,\mu),\mu)/d(\theta).
\end{equation}
One may take $d=1$. Alternatively take $\theta_*=1/2$ and
$d=1-2\theta$ if the reactions are odd in $(u,v)$ for every
$\delta$, with opposite saddle branches and $v_*(1/2)=0$.
In this case use the smooth quotient at $1/2$.
\end{definition}

In the second case $\mathcal V(1/2,\mu)=0$ by oddness and
uniqueness. Thus the numerator of \eqref{eq:divM} vanishes
there. In either case, at $\theta=0$ we have a curve of
equilibria on the positive saddle sheet, parametrized by
$\mu$ near $\mu_*(0)$. We use $v=\mathcal V(0,\mu)$ on this
curve. Its Maxwell point is transverse by \eqref{eq:divM}.

\begin{theorem}\label{thm:opening}
Under Definition~\ref{def:opening}, take $L>0$ sufficiently
small and $T$ sufficiently large. For every sufficiently
small $\delta>0$ there is a continuous path of exact
nonconstant even solutions of \eqref{eq:steady} of period
$2L$, with control $\mu$ varying and a cut between Neumann
ends at distances $(1-\theta)L$ and $\theta L$, for
\[
 \delta T/L\le\theta\le\theta_* .
\]
The cut values and controls differ from the curve in
Definition~\ref{def:opening} by $O(L^2+1/T+\delta)$.
On compact subintervals of $0<\theta\le\theta_*$ the path
converges in its finite data, smoothly in $\theta$, to the
corresponding reduced saddle matches with these lengths.
For $d=1-2\theta$ its last wave is odd across the cut.

At $\theta=\delta T/L$ the path is a regular shadow of a
constant positive saddle equilibrium with a frozen homoclinic
at the negative reflection. Its limiting control $\mu_T$
is on the side $\mathcal M(\mathcal V(0,\mu_T),\mu_T)<0$,
and $\mu_T\to\mu_*(0)$ as $T\to\infty$. The time from the
cut to the turning point in the frozen problem is $T$.
\end{theorem}

\subsection{Uniform estimates down to a short negative interval}

For fixed $L,T$ the upper part of Figure~\ref{fig:opening}
shows the actual boundary problem. If $x_c=(1-\theta)L$,
write $y_+=(x_c-x)/\delta$ on the left and
$y_-=(x-x_c)/\delta$ on the right. In these outward
coordinates the two fast slopes at the cut must sum to
zero. Integrating the slow accelerations gives a weighted
sum of their averages, with the physical fractions as
weights. We denote these averages of the vector $H$ by
$N_\pm^\delta$. Neither calculation requires a conserved fast
energy along the diffusive wave.

\begin{figure}[!htbp]
\centering
% BEGIN paper/opening-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,inner sep=1.8pt]
 \node[font=\small\bfseries] at (7,3.39) {Fixed $L,T$ and $\delta>0$ \quad (spatial intervals)};
 \draw[dimline] (.25,2.82)--(8.65,2.82)
     node[midway,fill=white] {$l_+=(1-\theta)L$};
 \draw[dimline] (8.65,2.82)--(13.75,2.82)
     node[midway,fill=white] {$l_-=\theta L\ge\delta T$};
 \draw[reflected] (.25,1.52)--(.25,2.71) (13.75,1.52)--(13.75,2.71);
 \draw[thin] (.25,2.14)--(13.75,2.14);
 \pic at (8.65,2.14) {cutmark};
 \node[above] at (8.65,2.19) {$u=0,\ v$ common};
 \node[above right] at (.39,2.18) {Neumann};
 \node[above left] at (13.61,2.18) {Neumann};
 \draw[blue,->,thick] (8.46,1.67)--(3.03,1.67) node[midway,above] {$y_+,\quad u_{y_+}(0)>0$};
 \draw[blue,->,thick] (8.84,1.67)--(12.37,1.67) node[midway,above] {$y_-,\quad u_{y_-}(0)<0$};
 \node[below] at (.25,1.5) {$0$};
 \node[below] at (8.65,1.5) {$x_c$};
 \node[below] at (13.75,1.5) {$L$};
 \draw[black!75,-Stealth] (10.71,1.29)--(12.17,1.29) node[right] {$x$};
 \node at (6.98,.89)
   {$(1-\theta)N_+^\delta+\theta N_-^\delta=0\qquad
     u_{y_+}(0)+u_{y_-}(0)=0$};
 % The following axes are in (u,p), with p signed in physical order.
 \foreach \shift/\title in {3.25/Finite turn,10.64/Equal heights}{
   \begin{scope}[shift={(\shift,-2.06)}]
    \node[font=\small\bfseries] at (0,2.29) {\title};
    \draw[black!65,->,thin] (-2.92,0)--(2.94,0) node[right] {$u$};
    \draw[black!65,->,thin] (0,-1.44)--(0,1.66) node[above] {$p$};
   \end{scope}}
 \begin{scope}[shift={(3.25,-2.06)},x=2.46cm,y=1.74cm]
    % q=7/sqrt(50), p=(q-u)t/sqrt(2), (u+q)^2=.04+t^2.
    \pgfmathsetmacro{\q}{7/sqrt(50)}
    \pgfmathsetmacro{\ut}{.2-\q}
    \pgfmathsetmacro{\lt}{sqrt(3.88)}
    \pgfmathsetmacro{\pp}{\q*sqrt(.47)}
    \pgfmathsetmacro{\um}{(-\q-sqrt(1.06))/2}
    \draw[fast] plot[domain=-\lt:\lt,samples=121,variable=\t]
      ({sqrt(.04+\t*\t)-\q},{(2*\q-sqrt(.04+\t*\t))*\t/sqrt(2)});
    \foreach \s in {-1,1}{
      \pic at (0,\s*\pp) {cutmark};
      \draw[ink,line width=.8pt,-{Stealth[length=5.7pt,width=5.7pt]}]
        plot[domain={\s*1.51-.09}:{\s*1.51+.09},samples=7,variable=\t]
        ({sqrt(.04+\t*\t)-\q},{(2*\q-sqrt(.04+\t*\t))*\t/sqrt(2)});}
    \draw[fill=white] (\ut,0) circle (2.15pt);
    \node[below right] at (\ut+.035,-.018) {$u_t$};
    \foreach \v in {\um,\q}{\fill[ink] (\v,0) circle (1.8pt);}
    \node[below left] at (\um,-.02) {$u_-$};
    \node[below right] at (\q,-.02) {$q$};
    \node at (0,-1.04) {$I_+=I(u_t)<I_-$};
    \node at (0,-1.37) {$\theta L=\delta T,\quad \delta\to0$};
 \end{scope}
 \begin{scope}[shift={(10.64,-2.06)},x=2.46cm,y=1.74cm]
    \foreach \s in {-1,1}{
      \draw[fast] plot[domain=-1:1,samples=61,variable=\t]
                       (\t,{\s*(1-\t*\t)/sqrt(2)});
      \pic at (0,{\s/sqrt(2)}) {cutmark};
      \draw[ink,line width=.8pt,-{Stealth[length=5.7pt,width=5.7pt]}]
        plot[domain={.5-\s*.10}:{.5+\s*.10},samples=7,variable=\t]
                        (\t,{\s*(1-\t*\t)/sqrt(2)});
      \fill[ink] (\s,0) circle (1.8pt);}
    \node[below left] at (-1,-.02) {$-1$};
    \node[below right] at (1,-.02) {$1$};
    \node at (0,-1.04) {$I_+=I_-$};
    \node at (0,-1.37) {$L,\ \delta/L\to0,\quad \theta\to\theta_0\in(0,\theta_*]$};
 \end{scope}
\end{tikzpicture}%
% END paper/opening-figure.tex
\caption{The cut at positive diffusion (top) and frozen cubic
orbits with a finite turn or equal saddle heights (bottom).}\label{fig:opening}
\end{figure}

The lower panels show why the short end requires a separate
limit. There $p$ denotes the fast momentum in the direction
of increasing $x$. Diamonds mark $u=0$. Filled dots denote saddle equilibria and the open circle
denotes the finite turn. The lower branch travels from the positive
saddle towards the left in the $(u,p)$ plane, crossing the
cut at $p<0$. Reflection gives the upper branch. At fixed
$T$ the negative piece has fast length $T$ and ends at a
turn, as in \eqref{eq:finiteT}. In the joint limit of
Section~\ref{sec:maxwell}.1 we have $\delta/L\to0$ and both
fractions have positive limits, so $l_\pm/\delta\to\infty$.

For the drawing take the frozen cubic
$F(u)=u-u^3-(q-q^3)$, $u_+=q$. The energy integral gives
\[
 p^2=2(I_+-I(u))=(q-u)^2\big((u+q)^2/2-(1-q^2)\big).
\]
At $q=7/\sqrt{50}$ the simple left turn is $u_t=-q+1/5$,
strictly to the right of $u_-$. The fast time to it is
finite. At $q=1$ the root $-1$ is double and the orbit
approaches a saddle in infinite time.
Theorem~\ref{thm:opening} requires $T$ sufficiently large for
the uniform estimates.

\begin{proof}[Proof of Theorem~\ref{thm:opening}]
We first keep $v,\mu$ free. After solving on each side we
match the fluxes and identify the limit at the short end.

\step{Step 1. Half intervals}
For length $l\le L$ let $S=l/\delta\ge T$.
In fast distance $y$ on $[0,S]$ prescribe $u(0)=0$, $u_y(S)=0$.
The scalar inverse of
\[
 \p_y^2+F_u(Y_\pm(y),v;\mu,0)
\]
with zero left value and prescribed right derivative is
bounded from $C^0\times\R$ to $C^2$ independently of large
$S$ and nearby data. Otherwise we could normalize the uniform norm to one
with data tending to zero and take a limit about a point of
maximum modulus as $S\to\infty$. The equations give
the local derivative bounds. At a bounded distance from
zero a bounded solution is a multiple of $Y_\pm'$ and cannot
satisfy the homogeneous left condition. Far from zero the
limiting equation is the constant saddle equation on a line
or a Neumann half-line. Both exclude such a solution.
Solvability follows by linear initial value theory.

For the slow variable $V$ on this side the mixed conditions
are $V(0)=v$, $V_y(S)=0$, so
\begin{equation}\label{eq:openingV}
 V(y)=v-\delta^2\int_0^y\int_z^S
       H(u(q),V(q);\mu,\delta)\dd q\dd z .
\end{equation}
For $u$ near $Y_\pm$ this is a contraction in $V$, and
$V-v=O(l^2)$ with its derivatives in the fast profile and
the finite data $v,\mu$. We substitute $V$ into the fast equation.
At $Y_\pm$ the equation error and the right boundary error
are $O(l^2+\delta+\exp(-cS))$ for some $c>0$. After use of
the scalar inverse the nonlinear Lipschitz bound on a ball
of radius $r$ is $C(r+l^2+\delta)$. The contraction therefore
gives
\begin{equation}\label{eq:openingfast}
 \|u-Y_\pm\|_{C^2[0,S]}
      \le C(l^2+\delta+\exp(-cS)).
\end{equation}
The same bound holds for derivatives in $v,\mu$ up to any
fixed order, by differentiating the equations. The frozen
profiles have exponentially decreasing tails relative to
their roots, also with those derivatives by the scalar energy
equation. For $\delta>0$ dependence on lengths is smooth by
rescaling locally to the unit interval and using the
invertible linearization.

Define the two outputs on each side by
\[
 N_\pm^\delta=\frac1S\int_0^S H(u,V;\mu,\delta)\dd y,\qquad
 I_\pm^\delta=\tfrac12 u_y(0)^2 .
\]
By \eqref{eq:openingV}--\eqref{eq:openingfast},
\begin{equation}\label{eq:uniformopening}
 N_\pm^\delta=H_\pm+O(l^2+\delta+S^{-1}),\qquad
 I_\pm^\delta=I_\pm+O(l^2+\delta+\exp(-cS)),
\end{equation}
with the same data derivatives. The momentum signs are
unchanged.

\step{Step 2. Matching and division at symmetry}
For later differentiation in $\theta$ we also need the limit
on compact intervals of positive lengths. There the solutions
are those of Theorem~\ref{thm:matching} without crossings.
In normalized distance $s=d/l$ fix $V(0)=v$ and let $p=V_s(0)$.
Integrating the reduced equation on the saddle sheet twice gives
$D_p V_s(1)=I_m+O(l^2)$. Thus the far Neumann condition
determines $p$.
The selected solutions for fixed small lengths belong to
the uniqueness neighborhood in Step 1 by their expansions.
Thus the outputs converge smoothly in lengths and finite data
for $l>0$. The reduced outputs differ from $H_\pm,I_\pm$ by
$O(L^2)$ with derivatives in $\theta,v,\mu$ when the fractions
are bounded away from zero. In fact the reduced mixed problem
on the unit interval depends smoothly on $l^2$ and its
momentum at the cut is exactly the frozen one.

With lengths $l_\pm$ as in Section~\ref{sec:maxwell}.1, slow
derivative matching is exactly
\begin{equation}\label{eq:fluxmatch}
 (1-\theta)N_+^\delta+\theta N_-^\delta=0
\end{equation}
by \eqref{eq:openingV}. This determines $v$ near
$\mathcal V(\theta,\mu)$ by \eqref{eq:uniformopening} and
compactness. We substitute this $v$ into $I_+^\delta-I_-^\delta$.
Where $d$ is bounded away from zero, the resulting quotient
is close in $C^1_\mu$ to \eqref{eq:divM}. Near an endpoint
with $d=1-2\theta$ the new numerator vanishes identically
at $1/2$ by oddness, since the unique $v$ is then zero.
We divide by integrating its $\theta$ derivative from that
point. The positive-length convergence just proved gives
$C^1_\mu$ closeness here too, and smooth convergence in
$\theta$ to the divided reduced equations at fixed $L$.
For fixed $L$ the error relative to these reduced equations
is $O_L(\delta)$ there, so it can be bounded by $L^2$
by reducing the upper bound on $\delta$.

The implicit function theorem now gives the path and the
stated data estimate. Equality of the squared slopes imposes
the correct signed matching, since both coordinates point
away from the cut and the slopes have opposite signs.
Even reflection at the ends gives actual periodic solutions.
All have a transverse cut. At equal lengths in the divided
case the two solutions are related by odd reflection, by
uniqueness in Step 1. Thus it is the last wave at
$\theta=1/2$ that can be represented on an odd quarter.
The unequal intervals leading up to it use the full mixed
problems. In the divided case we need no rank assertion
for the undivided momentum equation at equal lengths.

\step{Step 3. Overlap with a frozen return}
At the lower endpoint keep $T$ fixed and let $\delta\to0$.
The negative side converges to the frozen mixed problem on
$[0,T]$ by Step 1. The positive side has limiting length $L$.
Its reduced flux must vanish by \eqref{eq:fluxmatch}.
The unique nearby root of that equation in $v$ is exactly
$\mathcal V(0,\mu)$, since the constant equilibrium solves
the reduced Neumann problem and $D_v H_+$ is invertible
there. The limiting outward slope at the positive cut is
$Y_+'(0)=\sqrt{2I_+}$. If $U_T$ is the
negative frozen solution, the remaining equation is therefore
\begin{equation}\label{eq:finiteT}
 I_+=\tfrac12 U_T'(0)^2= I(U_T(T))
 \quad\text{at } v=\mathcal V(0,\mu).
\end{equation}
It has a unique nearby solution $\mu_T$ tending to $\mu_*(0)$
by \eqref{eq:uniformopening} in the frozen limit and
transversality. This also proves convergence of the cut data
without extracting subsequences.

The point $U_T(T)$ is near $u_-$ and distinct from it, by
uniqueness of the fast initial value problem. The potential
has a strict local maximum at $u_-$, so $I_+<I_-$.
The negative orbit cannot pass through $u_-$. Its velocity
has no zero except at $T$, since it converges to the monotone
half orbit on bounded initial intervals as $T\to\infty$ and
has acceleration of fixed sign on the remaining tail near
the saddle. Joining it at zero to the positive half orbit
and reflecting at the turn gives the asserted homoclinic.

To apply Definition~\ref{def:shadow} we now measure distance
$L-x$ from the negative reflection, which was on the right
in Figure~\ref{fig:connect}(c). In the fast coordinate
$(L-x)/\delta$ the negative portion is $[0,T]$, and the
positive portion begins at $T$.
The positive-length expansion in Step 2 and convergence on
$[0,T]$ give the uniform composite approximation to the
homoclinic. Slow positions converge with one derivative by
\eqref{eq:openingV} on the short side and the positive-length
expansion on the other. Fast convergence with one derivative
on compact slow portions follows from the latter expansion.
These are the regular-shadow conditions with a Neumann
half orbit at the left.
\end{proof}
% END paper/maxwell.tex
% BEGIN paper/contact.tex
\section{Creation of two crossings at a reflection}\label{sec:contact}

Between the separated fronts of Figure~\ref{fig:connect}(e),
the slow arc lies on a saddle sheet. In (f) the arc meets the fold
at its left reflection. Here the crossing speed vanishes and
the reduced equations become singular. We derive the curvature
condition at the reflection and then use different origins of
integration for the fold and the reflection. This construction
allows us to treat both sides of contact in one persistence theorem.

\subsection{A necessary curvature and the choice of root}

Let $x$ measure physical distance from a Neumann end.
At a simple fold we orient the fast state and choose linear slow
coordinates $v=(p,w)$ so that $F_{uu}<0$, $F_p<0$. Changing the
sign of $u$ also changes the sign of its reaction. The slow
accelerations are transformed by the same linear map as the slow
states. At $\delta=0$ we can write $F=0$ as
\begin{equation}\label{eq:morsecontact}
 p=\psi(w,\lambda)-z^2,\qquad u=\mathcal U(z,w,\lambda),
 \qquad \mathcal U_z>0 .
\end{equation}
Indeed, we solve for $p$ and subtract its nondegenerate maximum
in $u$. Taylor's formula then gives the square in
\eqref{eq:morsecontact}. On this graph $a=F_u=2F_p z/\mathcal U_z$.
Write $(P,R)$ for $H$ in the new coordinates on this graph.
With $T=\psi_w R-P$ and $M=\psi_{ww}$ the reduced equations are
\begin{equation}\label{eq:zcontact}
 (z^2)_{xx}=T(z,w)+M(w)[w_x,w_x],\qquad w_{xx}=R(z,w).
\end{equation}
For a contact on the saddle sheet,
we seek $z(0)=0$, $w(0)=\omega$, $z_x(0)=w_x(0)=0$ and
$j=2z_{xx}(0)>0$.

\begin{proposition}\label{prop:contactroot}
For any such $C^2$ contact one must have, at $(0,\omega,\lambda)$,
\begin{equation}\label{eq:rootcontact}
 T=0,\qquad
 3j^2-T_z j-2T_w R-4M[R,R]=0.
\end{equation}
If $F_u=-\kappa_x x^2+o(x^2)$ along the arc, then
\begin{equation}\label{eq:etacontact}
 \kappa_x=-F_p j/(2\mathcal U_z)>0,\qquad
 \eta:=B H_u/\kappa_x=2T_z/j .
\end{equation}
A positive root is simple with positive polynomial derivative
precisely when $\eta<12$.
\end{proposition}

\begin{proof}
We substitute $z=jx^2/4+o(x^2)$ and $w=\omega+Rx^2/2+o(x^2)$ in
\eqref{eq:zcontact}. The constant and quadratic coefficients
give \eqref{eq:rootcontact}, since
$(z^2)_{xx}=3j^2 x^2/4+o(x^2)$. At the fold
$B=F_p(1,-\psi_w)$ and $T_z=-B H_u\mathcal U_z/F_p$.
This proves \eqref{eq:etacontact}. The derivative in $j$ is
$6j-T_z=j(12-\eta)/2$.
\end{proof}

In particular even a simple fold with $B H=0$ can fail the
curvature test. For $F=-p-u^2$ and $H=(-6u+3w,1+u)$ at the
origin, $z=u$, $T=6z-3w$. The polynomial is
$3j^2-6j+6$, which has no real root. We shall require a positive root with
$\eta<12$. This is the larger root when both are positive.

\subsection{Shooting past the fold}

We allow either sign of $z(0)=\beta$ and use $z$ as coordinate
away from the reflection. To continue one smooth family through
contact we extend the squared speed as a function $S$ on a
fixed interval about $z=0$. This extension is negative in the
shaded region $z<\beta$ of Figure~\ref{fig:contact}.

\begin{construction}\label{con:contact}
For data $(\beta,\omega,\lambda)$ near the contact define
$L=w_z$ and $S=(z-\beta)J$ by the following equations,
with $J$ positive. In the integrands $w$ denotes
$w(z)=\omega+\int_\beta^z L(y)\dd y$. Let
\begin{equation}\label{eq:contactQ}
\begin{aligned}
 Q(z)&=\int_0^1 t\,\big(T+M[L,L]S\big)(tz)\dd t,\qquad
 \sigma=2Q(\beta),\\
 J(z)&=\frac{Q(z)-Q(\beta)}{z-\beta},\\
 L(z)&=\frac{1}{\sqrt{J(z)}}\int_0^1
        \frac{R(y,w(y))}{\sqrt{t J(y)}}\dd t,
           \qquad y=\beta+t(z-\beta).
\end{aligned}
\end{equation}
Use the derivative in the divided difference at $\beta$.
Continue in $x\ge0$ from zero by
\begin{equation}\label{eq:contacttime}
 z=\beta+\rho^2,\qquad
 \rho_x=\tfrac12\sqrt{J(\beta+\rho^2)},\qquad \rho(0)=0 .
\end{equation}
Thus $S=z_x^2$ on the physical part $z\ge\beta$.
At a fixed small positive $x$ where all the arcs are on the
saddle sheet, continue with the ordinary reduced equations,
using the slow position and velocity there. Retain $\sigma$
as one matching residual. At the right saddle end use the
layer output of Construction~\ref{con:matching}.
\end{construction}

The two integrals in \eqref{eq:contactQ} have different
origins, as shown in Figure~\ref{fig:contact}. To compute
$Q$ at $z_*>0$ we integrate from the fold, even when
$0<\beta<z_*$ and the physical arc never visits $z=0$.
The integral for $L$ starts at the reflection $\beta$.

\begin{figure}[!htbp]
\centering
% BEGIN paper/contact-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,inner sep=1.5pt]
 \node[font=\small\bfseries] at (6.90,3.17)
      {Reduced half-arc \quad $z\ge\beta,\quad z_x^2=(z-\beta)J,\quad J>0$};
 \fill[black!12] (.03,2.51) rectangle (.54,2.81);
 \node[right] at (.65,2.66) {auxiliary $z<\beta$};
 \draw[elliptic] (4.03,2.66)--(4.66,2.66);
 \node[right] at (4.75,2.66) {elliptic};
 \draw[saddle] (6.63,2.66)--(7.30,2.66);
 \node[right] at (7.40,2.66) {saddle};
 \draw[fill=white] (9.39,2.66) circle (2pt);
 \node[right] at (9.55,2.66) {reflection};
 \pic at (11.94,2.66) {slowturn};
 \node[right] at (12.09,2.66) {crossing};
 \foreach \shift/\b/\sg in {2.21/.77/>,7.03/0/=,11.85/-.77/<}{
  \begin{scope}[shift={(\shift,0)}]
   \node at (0,2.08) {$\beta\sg 0$};
   \fill[black!12] (-1.71,-.15) rectangle (\b,1.78);
   \draw[reflected] (\b,-.23)--(\b,1.78) (1.49,-.23)--(1.49,1.78);
   \draw[foldlevel] (0,-.23)--(0,1.78);
   \node at (-1.98,1.39) {$Q$};
   \node at (-1.98,.81) {$L$};
   \draw[blue,thick,->] (0,1.39)--(1.49,1.39);
   \draw[plum,thick,->] (\b,.81)--(1.49,.81);
   \fill[blue] (0,1.39) circle (1.5pt);
   \fill[plum] (\b,.81) circle (1.5pt);
   \draw[black!55,thin,->] (-1.71,.17)--(1.92,.17) node[right] {$z$};
   \ifdim\b pt<0pt
    \draw[elliptic] (\b,.17)--(0,.17);
    \pic at (0,.17) {slowturn};
   \fi
   \draw[saddle] ({max(\b,0)},.17)--(1.69,.17);
   \draw[fill=white] (\b,.17) circle (2pt);
   \node[below] at (1.49,-.24) {$z_*$};
   \ifdim\b pt=0pt
     \node[below] at (0,-.24) {$0=\beta$};
   \else
     \node[below] at (0,-.24) {$0$};
     \node[below] at (\b,-.24) {$\beta$};
   \fi
  \end{scope}}
 \node[font=\small\bfseries] at (6.90,-1.18)
    {Positive diffusion \quad local leading term $F_u(x)\simeq\xi-\kappa_x x^2$};
 \foreach \shift/\h/\sg in {2.21/-.42/<,7.03/0/=,11.85/.42/>}{
   \begin{scope}[shift={(\shift,-2.83)}]
     \node at (0,1.10) {$\xi\sg 0$};
     \draw[reflected] (0,-1.47)--(0,.73);
     \draw[black!65,thin,->] (-1.85,0)--(1.85,0) node[right] {$x$};
     \draw[blue,line width=1.05pt] plot[domain=-1.59:1.59,samples=41]
        (\x,{\h-.42*\x*\x});
     \ifdim\h pt>0pt
       \foreach \d in {-1,1}{\draw[blue,fill=white] (\d-.054,-.054) rectangle (\d+.054,.054);}
       \node[fill=white] at (0,-1.27) {$\pm\sqrt{\xi/\kappa_x}$};
     \else
       \ifdim\h pt=0pt
         \draw[blue,fill=white] (-.054,-.054) rectangle (.054,.054);
       \fi
     \fi
   \end{scope}}
\end{tikzpicture}%
% END paper/contact-figure.tex
\caption{Integration from the fold and from the reflection,
and the local sign change on an even extension.}\label{fig:contact}
\end{figure}

We give the regularity result needed for both integrations.
Its proof in Appendix~\ref{sec:contactoperator} includes the
estimates for general smooth, nonanalytic reactions.

\begin{lemma}\label{lem:contactsolve}
At a root of \eqref{eq:rootcontact} with $j>0$ and $\eta<12$,
\eqref{eq:contactQ} has a smooth local family with
$J(0)=j$, $L(0)=2R/j$ at the contact data. The family is unique
near those functions on a sufficiently short fixed interval in a
sufficiently high finite $C^k$ norm. The construction is smooth
also in additional smooth finite parameters, and continuous
with any fixed number of derivatives under sufficiently smooth
changes of the reactions.
\end{lemma}

To see why the residual in \eqref{eq:contactQ} suffices,
differentiate $z^2 Q(z)$. Since $S=Q-Q(\beta)$, we have
\begin{equation}\label{eq:Scontact}
 z S_z+2S=T+M[L,L]S-\sigma,\qquad
 S L_z+\tfrac12 S_z L=R .
\end{equation}
For $z>\beta$ the equation for $L$ follows by integrating
$w_{xx}=R$ from the reflection with $\dd x/\dd z=1/\sqrt S$.
Differentiating the integral for $L$ in \eqref{eq:contactQ}
gives the same identity on both sides of $\beta$.
Hence \eqref{eq:zcontact} holds when $\sigma=0$. The solutions
in \eqref{eq:contacttime} are even in $x$ after taking the
square of the odd function $\rho$. For $\beta<0$ there is a
regular crossing, with $z_x=\sqrt{-\beta J(0)}$ at $z=0$.
As $\beta\uparrow0$ towards the contact data this speed tends
to zero since $J(0)\to j>0$. Thus the two ordinary joints
in Figure~\ref{fig:connect} bracketing the touch use fixed
nonzero values of $\beta$, one of each sign.
For $\beta>0$ the arc stays on the saddle sheet. At $\beta=0$
we have $\sigma=T(0,\omega,\lambda)$.

\subsection{A simultaneous matching test}

When several reflections reach folds at the same parameter,
their initial data may depend on one another. We include these
data in a single finite system.

\begin{definition}\label{def:contacttest}
Take $k\ge1$ arcs of Construction~\ref{con:contact}, all at
$\beta_i=0$, $\sigma_i=0$, with positive initial curvatures
$j_i$ satisfying $\eta_i<12$. Beyond the local construction
each arc stays on the saddle sheet up to its right end, at a
positive length $\ell_i$. Use an admissible right condition
of Definition~\ref{def:arc} and a Neumann reflection on the left.
Let $d$ denote finite real variables determining the lengths,
kinetics and prescribed right fast values smoothly. They may
also determine data for other arcs. The further equations are
smooth finite functions of $d$, $\delta$, the left positions
and the right outputs
\begin{equation}\label{eq:outcontact}
 (u_i(0),v_i(0)),\qquad
 (v_i(1),v_i'(1)/\ell_i,u_i(1),h_i u_i'(1)),\qquad
 h_i=\delta/\ell_i
\end{equation}
in normalized distance $s=x/\ell_i$. At zero diffusion take the
reduced and layer values. Other arcs may enter through the smooth
selected outputs of Theorem~\ref{thm:matching}, including all
their required matching equations.

Include in these further equations any constraints used to
parametrize the family, with parameter $t$ near $0$ in a
finite-dimensional space. The \emph{contact test} requires a
simple zero at $t=0$ of the square system consisting of
$\sigma_i=0$ and the further equations at $\delta=0$, in
\begin{equation}\label{eq:data-contact}
 ((\beta_i,\omega_i)_{i=1}^k,d).
\end{equation}
All data in this definition use the same physical kinetics
on matched arcs, expressed in their respective coordinates.
\end{definition}

For instance, one can prescribe $F_u(0)$, the value at a reflecting
end with the current kinetic and diffusion parameters. On the
reduced arc $F_u(0)=2F_p\beta/\mathcal U_z$, so its sign off
contact is opposite to that of $\beta$. At contact its first
variation is $(2F_p/\mathcal U_z)\dot\beta$ and hence vanishes
for variations tangent to $\beta=0$. At positive diffusion the
lower row of Figure~\ref{fig:contact} uses the prescribed value
$\xi=F_u(0)$. Open squares mark zeros of the leading parabola.
The next result gives the local zero count for the actual profile.

\begin{theorem}\label{thm:contact}
Suppose Definition~\ref{def:contacttest} holds. On a fixed
neighborhood of $t=0$, for every sufficiently small $\delta>0$,
there is a smooth family of solutions of \eqref{eq:edge} with
all the stated boundary and finite equations. The data and
outputs are smooth up to $\delta=0$ with the values given by
the reduced test. On the contact arcs the profiles have full
expansions in powers of $\delta$ with decreasing right end
corrections as in \eqref{eq:series}. Convergence with every
fixed number of derivatives holds off the right ends, uniformly
through contact, also after differentiation in $t$.

For any fixed $t$ with $\beta_i(t)<0$ in the reduced test, the
$i$th arc is a regular shadow with a crossing. If $F_u(0)=\xi$
is prescribed on this arc, then at positive diffusion the
function $F_u$ along the even extension has, near zero, no
zeros for $\xi<0$, a quadratic zero for $\xi=0$, and two
simple zeros for $\xi>0$. Their distances in $x$ from zero
are asymptotic to $\sqrt{\xi/\kappa_x}$ as
$(t,\delta)\to(0,0)$ with $\xi>0$.
\end{theorem}

A zero of $F_u$ on a diffusive profile need not satisfy $F=0$.
The crossing in Definition~\ref{def:shadow} belongs to the limiting
slow motion. As $\beta\uparrow0$ along the reduced family, the
crossing speed and the separation of the two reflected crossings
both tend to zero. For continuation we fix an outgoing reduced
member with $\beta<0$ before taking $\delta$ small.
% END paper/contact.tex
% BEGIN paper/lift.tex
\section{Uniform persistence through quadratic contact}\label{sec:lift}

The estimate in Proposition~\ref{prop:inverse} depends on the speed
of a simple crossing and its distance from the observation.
At contact both the speed and this distance vanish. To prove
Theorem~\ref{thm:contact} we construct smooth approximate solutions
and a right inverse with a polynomial bound throughout a neighborhood
of contact. In estimating the fast curvature we encounter a possible
loss of compactness at the reflection. We show that the corresponding
inner equation has at most one independent admissible solution.

\subsection{Construction of approximate solutions}

Starting with the reduced contact test, we compute the coefficients
at all orders without dividing by the crossing speed.

\begin{lemma}\label{lem:contactapprox}
Under Definition~\ref{def:contacttest} there are smooth
approximate solutions on a fixed neighborhood of $t=0$ with
the expansions of Theorem~\ref{thm:contact}. Their equation,
boundary and finite residuals are flat in $\delta$, with
derivatives. The approximate profiles are even near each left
end.
\end{lemma}

\begin{proof}
At leading order we solve the finite equations by the implicit
function theorem. The hypotheses of Lemma~\ref{lem:contactsolve}
hold in the initial neighborhoods. At higher orders we combine the initial
construction with ordinary continuation to the right layer
and then solve finite linear equations.

\step{Step 1. Restoring the fast diffusion near the reflection}
Write $\xi(u,w,\lambda)$ for the inverse $z$ coordinate in
\eqref{eq:morsecontact}, ignoring $p$. Through order $n$ we
replace the algebraic equation by
\begin{equation}\label{eq:modifyF}
 F(u,p,w;\lambda,\delta)+\delta^2 K(\xi(u,w,\lambda),\delta)=0,
 \qquad K=\sum_{r=0}^{n-2}\delta^r K_r .
\end{equation}
Use an empty sum if $n<2$. The coefficients may depend on $t$.
For this modified reaction we repeat \eqref{eq:morsecontact}
and Construction~\ref{con:contact}, with its own $z,\beta$.
This is legitimate for any finite sum by smooth dependence and
the strict fold inequalities. We choose the coefficient $K_r$
to equal the coefficient of $\delta^r$ in the physical
acceleration $u_{xx}$ at fixed $\xi$.

For the lower-order outer solution, write
$\widetilde u(z)=\mathcal U(z,w(z),\lambda)$ in its modified
coordinates. Both
\begin{equation}\label{eq:accelcontact}
 S\widetilde u_{zz}+\tfrac12 S_z\widetilde u_z,\qquad
 z\longmapsto \xi(\widetilde u(z),w(z),\lambda)
\end{equation}
are smooth across the fold and reflection. The first expression
is $u_{xx}$ on the physical interval, and the second map is the
identity at leading order. We express the acceleration as
a function of $\xi$ by Taylor inversion. At order $r$ only coefficients
through $r$ of the solution and $K$ through $r-2$ are used.
Thus $K_{n-2}$ is known before solving order $n$. This recursion
uses derivatives on the fixed $z$ interval of
Lemma~\ref{lem:contactsolve}, including values below $\beta$.
Equivalently the formal inversions at the identity can be
performed at each $z$ by differentiation there. One can extend
each finite collection of coefficients smoothly slightly beyond
the ends for \eqref{eq:modifyF}. The resulting coefficients
on the interval are independent of this extension.
Consequently \eqref{eq:modifyF} gives the fast differential
equation through order $n$. The slow equation holds to that
order when $\sigma$ vanishes through the same order, by
\eqref{eq:Scontact}.

\step{Step 2. The saddle portion and the end corrections}
At a common interior section beyond the initial neighborhood
of the fold, use the slow position and velocity as data for
ordinary continuation of the outer series. On this part $a<0$.
At each order the fast equation determines $u_n$ algebraically
in terms of $v_n$, the new data and known terms. Substitution
gives a regular linear slow initial value problem. Where the
two constructions overlap their coefficients agree when the
contact residuals vanish. We can do the calculation first at
arbitrary finite data by switching to the ordinary equations
at the specified section. Any discrepancy in the jets due
to a nonzero residual disappears on solving the finite equations.

Use $y=(1-s)/h$ at the right end. The two inner recursions
of Lemma~\ref{lem:approx} apply with the Taylor coefficients
of the length and kinetics included. In particular the slow
inner displacement begins at order two. Its velocity correction
of order $n$ uses the slow inner equation through order $n-1$
on the right side, so it is known from lower orders.
The new data enter the fast momentum at order $n$ by
differentiation of the frozen half orbit. Indeed the only new
terms in its inner equation and boundary datum are the first
variations of the frozen slow position, the kinetic parameters
and the prescribed fast datum. The decreasing solution of this
linear equation is unique. The outer contribution $h u'(1)$
to the fast momentum starts at order one.

\step{Step 3. Finite equations}
Thus at every order $n\ge1$ the coefficients of
\eqref{eq:data-contact} solve the linearization of the reduced
test, with a known right side. This includes the initial
residuals from \eqref{eq:contactQ}. The linearization is
invertible uniformly after shrinking the $t$ neighborhood.
We obtain smooth coefficients at all orders. Use the cutoffs
of Lemma~\ref{lem:approx} in $\delta$, keeping the end
corrections away from $s=0$. The same differentiated Taylor
estimates give flat residuals. Evenness at the left follows
from \eqref{eq:contacttime}.
\end{proof}

\subsection{The linear problem and two auxiliary conditions}\label{sub:linearcontact}

To correct the approximate profiles we first solve the linear
problem. Primes denote $s$ derivatives. On one contact arc we
omit the index and write the linearization at the approximate solution as
\begin{equation}\label{eq:lincontact}
 \begin{aligned}
 h^2 U''+aU&=-BV+P_d\dot d+r=:P_*,\\
 V''&=C U+ E V+Q_d\dot d+f .
 \end{aligned}
\end{equation}
Here $U,V$ vary $u,v$, $a=F_u$, $B=F_v$,
$C=\ell^2 H_u$, $E=\ell^2 H_v$. In particular
$P_d\dot d=2h^2 u''\dot\ell/\ell-F_\lambda\dot\lambda$,
$Q_d\dot d=2\ell H\dot\ell+\ell^2 H_\lambda\dot\lambda$,
with the approximate profiles on the right. The equations
include $U'(0)=V'(0)=0$ and the linearized right and finite
conditions. Right Neumann data are measured as $hU'(1)$,
including any variation of $h$ in the boundary equation.

We use the fixed Hilbert spaces
\[
 U\in H^7(0,1),\quad V\in H^5(0,1),\qquad
 r\in H^5(0,1),\quad f\in H^3(0,1)
\]
with the odd derivatives at zero vanishing through orders
$5,3,3,1$, respectively. These are exactly the indicated
reflection conditions together with consequences of
\eqref{eq:lincontact} and parity of the coefficients.
We include the finite variables and residuals with their Euclidean
norms and denote the resulting operator by $\mathcal A$.
The reduced $\beta_i$ and $\omega_i$ are now encoded in the left
positions. No extra equation has yet been imposed there.

\begin{proposition}\label{prop:contactinverse}
Uniformly near $(t,\delta)=(0,0)$ for $\delta>0$, $\mathcal A$
has a smooth right inverse of norm $O(\delta^{-N})$ for some
fixed $N$. Each fixed derivative in $t,\delta$ has a polynomial
bound in $1/\delta$.
\end{proposition}

In Sections~\ref{sub:linearcontact}--\ref{sec:lift}.5 we prove
Proposition~\ref{prop:contactinverse} by establishing
\eqref{eq:contactestimate} and then constructing the smooth right
inverse \eqref{eq:rightcontact}. For the estimate we put $Y=U''$
and impose on each contact arc one of two auxiliary conditions
\begin{equation}\label{eq:pins}
 Y(0)=0\qquad\text{or}\qquad
 g:=h^2Y''(0)+a(0)Y(0)=0 .
\end{equation}
For any set of choices the resulting problem is square.
In fact the $m+1$ free initial positions per arc replace the $m$
variables $(\beta,\omega)$, the right fast condition replaces
$\sigma=0$, and \eqref{eq:pins} accounts for the extra initial
position. Once the forcing is fixed, the second expression
in \eqref{eq:pins} can be evaluated by differentiating
\eqref{eq:lincontact} twice. Linear initial value theory
therefore gives solvability for arbitrary residuals as soon as
the homogeneous problem with these conditions is injective.

Let $\kappa=\ell^2\kappa_x$ at the limiting contact on each
arc, so that the limiting $a(s)=-\kappa s^2+O(s^4)$ and
$B(0)C(0)=\eta\kappa$ there. Choose on that arc
\begin{equation}\label{eq:nucontact}
 0<\nu<2,\qquad \sigma_*:=1+\nu/2,\qquad
 (\sigma_*+1)(\sigma_*+2)>\eta .
\end{equation}
This is possible exactly for $\eta<12$. With $M_*>1$ large
and $s_0>0$ small, set
\begin{equation}\label{eq:weightscontact}
 \epsilon=(h+|a(0)|)^{1/2},\qquad
 W(s)=(s^2+M_*^2\epsilon^2)^{-\nu/2},\qquad
 N_0^2=\int_0^{s_0}s W(s)Y(s)^2\dd s .
\end{equation}
We claim that at each nearby $(t,\delta)$ with $\delta>0$ we
can choose one condition in \eqref{eq:pins} per arc so that,
with $C_*$ independent of the point,
\begin{equation}\label{eq:contactestimate}
 |\dot d|+\sum_i\big(\|U_i\|_\infty+\|V_i\|_{C^1}+N_{0,i}\big)
   \le C_*\|\text{residuals of }\mathcal A\|.
\end{equation}
If the claim fails, along a single sequence tending to $(0,0)$
we can take, for each of the finitely many choices, solutions
with left side one and right side tending to zero. Pass to
subsequences simultaneously. On each arc write
\[
 b=\lim h/\epsilon^2,\qquad c=\lim a(0)/\epsilon^2,
 \qquad b+|c|=1 .
\]
We shall choose one of the normalized sequences for which
all inner limits vanish.

\subsection{The only possible defect at the reflection}

For clarity, subscript zero on a varying coefficient in this
subsection means evaluation at $s=0$. Uniformly on $[0,s_0]$
the coefficients in \eqref{eq:lincontact} are smooth and even
at zero with bounded derivatives. We have $V'=O(s)$ and
$V-V(0)=O(s^2)$. Put $\bar U=U-U(0)$. Twice differentiating
$P_*-aU(0)$, then integrating from zero, gives
\begin{equation}\label{eq:primitivecontact}
 h^2 Y + a\bar U
 =h^2Y(0)+\tfrac12g s^2
       -B_0 C_0\int_0^s(s-y)\bar U(y)\dd y+O(s^4).
\end{equation}
Indeed the second derivative is $g-B_0 C_0\bar U+O(s^2)$,
using $V''$ from \eqref{eq:lincontact}. The remainders use
only bounded $U$ and the $C^4,C^2$ bounds for $r,f$.

Rescale with
\[
 Z(y)=\epsilon^{-\sigma_*}\bar U(\epsilon y),\qquad
 b_\epsilon=h/\epsilon^2,\quad c_\epsilon=a_0/\epsilon^2,
 \qquad G_*=\epsilon^{-\sigma_*}g .
\]
The limits $b,c$ of $b_\epsilon,c_\epsilon$ on each arc are
common to all the auxiliary boundary choices in \eqref{eq:pins}.
Primes on $Z$ refer to $y$. Since $2\sigma_*=2+\nu$, the bound
$N_0\le1$ becomes
\begin{equation}\label{eq:Zestimate}
 \int_0^{s_0/\epsilon} y(y^2+M_*^2)^{-\nu/2}|Z''|^2\dd y\le1 .
\end{equation}
By Cauchy--Schwarz the difference $Z'(y)-Z'(1)$ is bounded
by $C\sqrt{|\log y|}$ for $0<y\le1$ and $C y^{\nu/2}$ for
$1\le y\le s_0/\epsilon$. Equation \eqref{eq:primitivecontact}
becomes
\begin{equation}\label{eq:innerprimitive}
 \begin{split}
 b_\epsilon^2 Z''+\frac{a(\epsilon y)}{\epsilon^2}Z
    &= b_\epsilon^2 Z''(0)+\tfrac12 G_* y^2
       -B_0 C_0\int_0^y(y-z)Z(z)\dd z\\
    &\hspace{12mm}{}+O(\epsilon^{2-\sigma_*}y^4).
 \end{split}
\end{equation}

We claim $|Z'(1)|+|G_*|+|b_\epsilon^2 Z''(0)|$ is bounded.
Otherwise divide by this sum and take limits. By
\eqref{eq:Zestimate}, $Z$ after division converges locally
uniformly up to zero to a linear function $D y$, since the
logarithmic bound is integrable and $Z(0)=0$. If $b>0$,
\eqref{eq:innerprimitive} gives convergence also in $C^2$,
so $D=0$ by $Z'(0)=0$. If $b=0$, on $y>0$ the term with
$Z''$ disappears in distributions. Comparison of the linear
terms at zero gives $cD=0$ with $|c|=1$. In either case the
constant and quadratic terms on the right then vanish,
contradicting the normalization of the sum.

Consequently the functions $Z$ of \eqref{eq:innerprimitive}
have a subsequential limit, also denoted by $Z$, uniformly on
compact intervals and in $C^1$ away from zero. Here we use
\eqref{eq:Zestimate} for local $H^2$ bounds away from zero.
The limit satisfies
\begin{equation}\label{eq:innerlimit}
 b^2 Z^{(4)}+\big((c-\kappa y^2)Z\big)''+\eta\kappa Z=G,
 \qquad Z(0)=0,\quad Z(y)=O(y^{\sigma_*})\quad (y\to\infty)
\end{equation}
on the half-line, where $G=\lim G_*$. For $b>0$ this follows
in the classical sense from the limiting integrated equation.
We have $Z'(0)=Z'''(0)=0$ and the solution extends evenly.
For $b=0$ the limiting integrated equation is
\begin{equation}\label{eq:reducedinner}
 (c-\kappa y^2)Z=\tfrac12 G y^2
                 -\eta\kappa\int_0^y (y-z)Z(z)\dd z .
\end{equation}
Its constant term is zero by continuity at zero. In
particular $Z'(0)=0$ also in this case.

We distinguish the three possible types of inner limit.

\step{Case 1. Positive $b$}
The vector space of even solutions of \eqref{eq:innerlimit},
allowing $G$ to vary, has dimension at most one. To see this,
take the Fourier transform in tempered distributions with
kernel $\exp(-\ii y\xi)$. Off zero the transform $f_*$ is
a smooth solution of
\begin{equation}\label{eq:innerFourier}
 f_*''=\left(\frac{b^2}{\kappa}\xi^2-\frac{c}{\kappa}
                        +\frac{\eta}{\xi^2}\right)f_* .
\end{equation}
Smoothness follows by multiplying the distributional first order
system by the inverse of a fundamental matrix. On the positive
half-line at most one independent solution is tempered at
infinity. Otherwise a linear combination would vanish at a
large $R$ with derivative one there. Beyond $R$ the coefficient
in \eqref{eq:innerFourier} is at least one. This solution is
positive and at least $\sinh(\xi-R)$ by integration of
$f_*''-f_*\ge0$. Its integrals against translates of a fixed
nonnegative test function violate the polynomial bound for
a tempered distribution.

By evenness, a solution in the kernel of restriction of the
transform to $\xi>0$ has transform supported at zero. Such a
distribution is a finite sum of derivatives of a point mass.
Indeed take its order on a compact neighborhood of zero and
subtract the Taylor polynomial of a test function through
that order locally. The remainder times a smooth cutoff to
radius $r$ tends to zero in the corresponding norm as
$r\downarrow0$. Thus only that finite jet can contribute.
It follows that $Z$ is a polynomial. Evenness, $\sigma_*<2$
and $Z(0)=0$ imply $Z=0$. This proves the dimension bound.

In the limit the two choices in \eqref{eq:pins} give
$Z''(0)=0$ or $G=0$, respectively. A solution satisfying both
is zero by the initial conditions of \eqref{eq:innerlimit}.
Hence we can choose one of the two conditions, using just
$b,c,\eta,\kappa$ and \eqref{eq:nucontact}, for which only
the zero limit is possible.

\step{Case 2. $b=0$ and $c=1$}
Use $Y(0)=0$. On $0\le y<1/\sqrt\kappa$ the solution of
\eqref{eq:reducedinner} has a series $\sum_{n\ge1}d_n y^{2n}$
with
\[
 d_1=G/2,\qquad
 d_{n+1}=\kappa\left(1-\frac{\eta}{(2n+1)(2n+2)}\right)d_n .
\]
Indeed the series converges there and solves the regular
initial value problem. Since $\eta<12$, the product of the
factors in parentheses converges to a strictly positive
number. For $G\ne0$ the terms therefore have constant sign
and the sum is unbounded at $1/\sqrt\kappa$, contrary to
continuity. Thus $G=0$ and the solution vanishes up to this
point. Beyond the point apply \eqref{eq:reducedinner}. The
integral on a short interval of length $r$ starting there
is bounded at distance $d\le r$ by $d^2\|Z\|_\infty/2$,
whereas $|1-\kappa y^2|\ge2\sqrt\kappa\, d$. This gives zero
on the short interval and then by ordinary uniqueness everywhere.

\step{Case 3. $b=0$ and $c=-1$}
Again use $Y(0)=0$. The reduced equation is regular here, but
one must still show $G=0$. In \eqref{eq:innerprimitive} retain
$b_\epsilon^2 Z''+c_\epsilon Z$ on the left.
For $0<y<1$ the right side is
\[
 \tfrac12 G_* y^2+O\big(y^3(1+\sqrt{|\log y|})\big)
\]
since $|Z(y)|\le C y(1+\sqrt{|\log y|})$ and
$|a(\epsilon y)/\epsilon^2-c_\epsilon|\le C y^2$.
Test against $\exp(-\sqrt{-c_\epsilon}\,y/b_\epsilon)$
times a fixed smooth cutoff equal to one near zero and
supported in $[0,1)$. The integral on the left is exponentially
small by two integrations by parts using $Z(0)=Z'(0)=0$.
On the right the quadratic term integrates to
$G_* b_\epsilon^3/(-c_\epsilon)^{3/2}$ up to an exponentially
small error. The remainder is $o(b_\epsilon^3)$ by rescaling.
Hence $G=0$, and \eqref{eq:reducedinner} gives $Z=0$.

Choose the conditions just obtained independently for each
arc, and take the corresponding sequence in the contradiction
argument. All its rescaled limits vanish. In particular for
every fixed $K>0$,
\begin{equation}\label{eq:innerzero}
 Z'(K)\to0,\qquad
 \int_0^{K\epsilon} |W'|\,|U'|^2\dd s\to0 .
\end{equation}
For the integral use $2\sigma_*-2=\nu$, the logarithmic
bound for $Z'$ at zero, and dominated convergence.

\subsection{Identification of the outer limit}

The bounds used in \eqref{eq:Zestimate} give
\begin{equation}\label{eq:contactholder}
 |U'(s)|\le C
 \begin{cases}
  \epsilon^{\nu/2}\big(1+\sqrt{\log(\epsilon/s)}\big),
                          &0<s\le\epsilon,\\
  s^{\nu/2}, &\epsilon\le s\le s_0 .
 \end{cases}
\end{equation}
Thus any outer limit has $U(s)-U(0)=O(s^{\sigma_*})$.
We explain the convergence on the rest of the interval and
why this estimate determines the linearized initial passage.

First $V$ is precompact in $C^1$ by \eqref{eq:lincontact}.
On each compact subinterval of $0<s<1$ the limiting $a$ is
strictly negative. After passage to a subsequence, $U$ converges there
locally uniformly to $(-BV+P_d\dot d)/a$ with the limiting data.
Indeed approximate the continuous limiting quotient by a
smooth function on a slightly larger interval. Bound the
difference by its residual divided by $\inf |a|$ and exponential
barriers from the two endpoints, using the scalar maximum
principle. Estimate \eqref{eq:contactholder} extends convergence
to zero. Integration gives the limiting slow equation up to
both ends. We use the same letters for the limiting variations.

At the right end $U$ need not converge uniformly to its outer
value. In the variable $y=(1-s)/h$ defined with the base
length, boundedness and \eqref{eq:lincontact} give compactness
with one derivative on bounded $y$ intervals. The limit is the
bounded first variation of the layer of Definition~\ref{def:arc}.
To check the moving scale, if the base layer is $Y_1(y)$,
the limit equals
\[
 \dot Y_1(y)+(\dot\ell/\ell)yY_1'(y),
\]
where $\dot Y_1$ varies the frozen slow value, kinetics and
boundary datum. The second term accounts for
$2h^2 u''\dot\ell/\ell$ in $P_d\dot d$. This expression satisfies
the limiting equation and boundary condition. The bounded
homogeneous kernel is trivial by the argument following
Definition~\ref{def:arc}, as required in Section~\ref{sec:linear}.1.
On differentiating $hu'(1)$ the scale term cancels.
Thus all finite equations pass to the variations of their
reduced outputs.

At zero the algebraic variation gives
$V_p(0)=\psi_w V_w(0)+\psi_\lambda\dot\lambda$. Use the
variation of $u=\mathcal U$ to determine $\dot z$, hence
$\dot\beta=\dot z(0)$ and $\dot\omega=V_w(0)$.
We show that these data have $\dot\sigma=0$ and give exactly
the variation of Construction~\ref{con:contact}.
In normalized distance, its initial equations are
\[
 p''=\ell^2(P+\sigma),\qquad w''=\ell^2 R,\qquad
 p=\psi(w)-z^2 .
\]
The outer limit satisfies their linearization with no source
for $s>0$. In the algebraic variation
\[
 V_p=\psi_w V_w+\psi_\lambda\dot\lambda-2z\dot z
\]
the coefficient of $s^2$ uses only $\dot z(0)$ from the
last term, since $z=O(s^2)$. In the other terms this
coefficient uses the initial data and the slow accelerations
of $w$. It is therefore the same in both variations. Comparing
$p''(0)$ gives $\dot\sigma=0$.

It remains to prove uniqueness in the regularity just found.
Subtract the constructed smooth variation. The difference has
$U=O(s^{\sigma_*})$, $V(0)=V'(0)=0$ and satisfies
\[
 W_0:=a U=-BV,\qquad V''=C U+E V .
\]
If $N(r)=\sup_{0<s\le r}s^{-\sigma_*}|U(s)|$, integration
gives $|V|+s|V'|\le C_*N(r)s^{\sigma_*+2}$ for small $r$.
Using $B'=O(s)$ and differentiating $-BV$ twice we find,
with $\mathcal D=s\p_s$,
\begin{equation}\label{eq:indicial}
 \big(\mathcal D(\mathcal D-1)-\eta\big)W_0
                 =O(N(r)s^{\sigma_*+4}).
\end{equation}
Both roots of $\rho(\rho-1)=\eta$ have real parts less than
$\sigma_*+2$ by \eqref{eq:nucontact}. Also $W_0,\mathcal D W_0$
are $O(N(r)s^{\sigma_*+2})$. We can invert each factor
$\mathcal D-\rho$ by $f\mapsto\int_0^s(s/y)^\rho f(y)\dd y/y$.
Applying the two inverses in succession to \eqref{eq:indicial} gives
$W_0=O(N(r)s^{\sigma_*+4})$, including a repeated root.
Division by $a$ gives $N(r)\le C_* r^2 N(r)$. This proves
uniqueness up to and then beyond the initial section.

Thus the limits solve the homogeneous reduced test.
Nonsingularity implies that all the finite and outer variations
vanish. In fact $\|U\|_\infty\to0$ on the full interval. If
a nonvanishing maximum escaped to the right end, a bounded
distance in the $y$ coordinate would give the zero layer
variation. At unbounded $y$ the rescaled limit about the
maximum would be a nonzero bounded solution of the constant
saddle equation on the line, which is impossible.
On compact subintervals of $(0,1)$ convergence of $U$ to
zero holds through four derivatives. To see this, differentiate
the scalar equation successively. Derivatives of $V$ through
order four use at most $U''$ and $f''$. At each step the
right side tends to zero by the preceding estimates and the
barrier argument applies on a slightly smaller interval.
Polynomial bounds at the discarded endpoints suffice because
of exponential decay. Such bounds follow first for $U',U''$
by rescaling over length $h$, then from the differentiated
equations.

\subsection{The weighted curvature estimate}

We have excluded a nonzero limit of the profiles. To prove
\eqref{eq:contactestimate} we still have to exclude
concentration of $Y$ in \eqref{eq:weightscontact}. Differentiate
the first equation of \eqref{eq:lincontact} three times
and use the second. Then
\begin{equation}\label{eq:curvature}
 h^2Y'''+aY'+3a'Y+D_*U'=R_*,
 \qquad D_*=3a''+BC,\qquad |R_*|\le C_*s .
\end{equation}
Indeed the only term in $-(BV)'''$ with $U'$ is $-BC U'$.
All remaining terms contain a first or third derivative
of an even coefficient, $V'$, $f'$ or $r'''$, or have the
same vanishing by parity. The residual norms control the
last two terms by $O(s)$. We also have $D_*'=O(s)$.

Multiplication by $WY$ and integration over $[0,s_0]$ gives
\begin{equation}\label{eq:curvatureidentity}
\begin{split}
 [\mathcal E]_0^{s_0}
 &+\int_0^{s_0}\left(\tfrac32 h^2 W'Y'^2+
      \left(\tfrac52 a'W-\tfrac12 aW'-\tfrac12 h^2 W'''\right)Y^2
      -\tfrac12(WD_*)' U'^2\right)\dd s\\
 &=\int_0^{s_0} W R_*Y\dd s ,\\
 \mathcal E&=h^2\big(W(YY''-Y'^2/2)-W'YY'+W''Y^2/2\big)
             +W(aY^2+D_*U'^2)/2 .
\end{split}
\end{equation}
At $s_0$ the boundary term tends to zero by the interior
derivative estimates. At zero we have $Y'(0)=U'(0)=0$.
For $b=0$ we chose $Y(0)=0$. For $b>0$ we substitute
$h^2Y''(0)=g-a_0Y(0)$, $Y(0)=\epsilon^{\sigma_*-2}Z''(0)$
and $W''(0)/W(0)=-\nu/(M_*^2\epsilon^2)$.
Since $2\sigma_*-2-\nu=0$, the powers of $\epsilon$ cancel and
\[
 \mathcal E(0)=M_*^{-\nu}Z''(0)
 \left[G_*-\tfrac12\left(c_\epsilon+
                \nu b_\epsilon^2/M_*^2\right)Z''(0)\right]\longrightarrow0 .
\]
Indeed $G_*$ is bounded and $Z''(0)\to0$ by
\eqref{eq:innerprimitive} and the zero inner limit for the
chosen condition.
The integral on the right tends to zero by Cauchy--Schwarz
on $[0,r]$, with bound $C r^{1-\nu/2}N_0$, and convergence
away from zero. The term with $WD_*'$ tends to zero by
\eqref{eq:contactholder} and integrability of
$s^{1-\nu}(1+|\log s|)$.

The coefficient of $Y^2$ in \eqref{eq:curvatureidentity}
is at most $-c_* s W$ for some $c_*>0$. Indeed
\[
 \frac{a'}s=-2\kappa+O(s^2)+o(1),\quad
 -\frac{aW'}{s W}=\frac{\nu a}{s^2+M_*^2\epsilon^2},
 \qquad
 \frac{h^2|W'''|}{s W}\le C/M_*^4 .
\]
Use $a\le a_0\le\epsilon^2$ and take $M_*$ sufficiently large
and $s_0$ sufficiently small. The term with $W'Y'^2$ is
nonpositive. By \eqref{eq:innerzero} the remaining term
$-W'D_*U'^2/2$ contributes $o(1)$ up to $K\epsilon$ for
each fixed $K$. We need sharper constants on the rest of
the interval when $\eta>6$.

For any small $\chi>0$, by choosing $s_0$ small, $K$ large
compared with $M_*$ and the sequence far enough out, on
$[K\epsilon,s_0]$ we have
\begin{align*}
 \tfrac52a'W-\tfrac12 aW'-\tfrac12 h^2 W'''
      &\le -\big(\kappa(5+\nu/2)-\chi\big)s^{1-\nu},\\
 -\tfrac12 W'D_*&\le \tfrac\nu2
       \big(\kappa(\eta-6)_++\chi\big)s^{-1-\nu}.
\end{align*}
For the first bound use $a/s^2=-\kappa+O(s_0^2+K^{-2})+o(1)$
and $Ws^\nu=1+O(M_*^2/K^2)$. For the second,
$D_*=\kappa(\eta-6)+O(s_0^2)+o(1)$. On this same interval
put $I=\int s^{-1-\nu}U'^2\dd s$, $J=\int s^{1-\nu}Y^2\dd s$.
By integration by parts
\[
 I\le \nu^{-1}(K\epsilon)^{-\nu}U'(K\epsilon)^2+
            \tfrac2\nu\sqrt{I J},
 \qquad I\le \frac4{\nu^2}J+o(1),
\]
where $J$ is bounded and the first boundary term tends to
zero by \eqref{eq:innerzero}. The strict inequality
\[
 5+\nu/2>2(\eta-6)_+/\nu
\]
is precisely the needed consequence of \eqref{eq:nucontact}.
Taking $\chi$ small in \eqref{eq:curvatureidentity} now gives
$N_0\to0$. All choices of constants can be made at the
limiting contact before starting the contradiction sequence.
This contradicts the unit normalization and proves
\eqref{eq:contactestimate}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:contactinverse}]
For choices in \eqref{eq:pins} satisfying
\eqref{eq:contactestimate}, we obtain polynomial inverse bounds
for the square problem from $H^5\times H^3$ to $H^7\times H^5$,
with the parity restrictions and finite data of
Section~\ref{sub:linearcontact}. Indeed \eqref{eq:lincontact} first
bounds $U''$ with loss $O(h^{-2})$. Differentiating the two
equations alternately then gives the higher derivatives.
The coefficients and their derivatives have polynomial bounds
by Lemma~\ref{lem:contactapprox}. Dropping the extra conditions
therefore gives surjectivity with a polynomially bounded
right inverse at every point. For a smooth choice we use
\begin{equation}\label{eq:rightcontact}
 \mathcal R=\mathcal A^*(\mathcal A\mathcal A^*)^{-1}
\end{equation}
in the fixed Hilbert norms. A right inverse of norm $K$ gives
$\|\mathcal A^* y\|\ge\|y\|/K$ by duality, so $\mathcal A\mathcal A^*$
is invertible with inverse norm at
most $K^2$. Differentiation of \eqref{eq:rightcontact} gives
the asserted bounds, independently of any changes in the
successful choice of \eqref{eq:pins}.
\end{proof}

\subsection{Exact solutions}

We now remove all the residuals at once. The conditions
\eqref{eq:pins} served only in the linear estimate.

\begin{proof}[Proof of Theorem~\ref{thm:contact}]
Let $\mathcal F$ consist of the contact equations, the right
boundary conditions and the finite equations, acting on
$H^7\times H^5$ profiles and the finite variables of
Section~\ref{sub:linearcontact}. With the specified parity at the
left, the differential residuals lie in the corresponding
$H^5\times H^3$ space. The derivative at the approximate solution
$X^a$ is $\mathcal A$. In these norms the map is smooth and its derivatives
of each fixed order on a small ball about $X^a$ have at most
polynomial growth in $1/\delta$. This follows by the chain
and product rules, one-dimensional Sobolev embedding and the
positive lower bound for the lengths. For a right Neumann condition
we use the residual $hu'(1)$. We seek $X=X^a+\mathcal R y$.
The equation
\[
 y=-\mathcal F(X^a)-
    \big(\mathcal F(X^a+\mathcal R y)-\mathcal F(X^a)-y\big)
\]
is a contraction on a ball of radius $\delta^p$ for fixed
$p$ large, since its first term is flat and the derivative of
the parenthesis has norm at most $C\delta^{-q}\|y\|$ for some
fixed $q$. The unique fixed point there is flat. Differentiating
this equation and using the same inverse bound for the
linearized fixed point equation shows by induction that all
its parameter derivatives are flat. By \eqref{eq:lincontact}
or directly by subtracting the approximate differential
equations, the corrections are flat in every fixed higher
spatial norm as well. This proves the asserted expansions and
smoothness of the outputs. Finally $F_u$ is even and its
physical second derivative is close to $-2\kappa_x$ near zero.
Taylor's formula and strict decrease on the right give the
last assertions.
\end{proof}

\subsection{Rank on the side with separated crossings}

The contact calculation also yields the derivative test needed
to identify the outgoing branch in Theorem~\ref{thm:matching}.
Consider a reduced family given by
Definition~\ref{def:contacttest}, with all further equations
expressible in the ordinary matching data at $\delta=0$.
The following observation concerns one fixed separated member
at a time.

\begin{corollary}\label{cor:rankcontact}
For every sufficiently nearby parameter for which all
$\beta_i<0$, the corresponding reduced zero in
Construction~\ref{con:matching} is simple with the same
further equations. Here the $k$ residuals in
\eqref{eq:contactQ} are replaced by the $k$ ordinary crossing
residuals.
\end{corollary}

\begin{proof}
The initial coordinate change from $(\beta,\omega)$ to the
slow position is invertible for $\beta<0$ since
$\p_\beta p(0)=-2\beta$. Consider a kernel variation in
the ordinary problem. The variations of all coefficients
$\sigma_j$ of the fixed cutoffs in \eqref{eq:aux} vanish.
On each initial piece change to $z$ as independent variable.
This is regular away from the left end. At the left end use
$x^2$, since the solution and variation are even there and
$z_{xx}(0)>0$. Thus the variations at fixed $z$ of $L$ and
$J$ are smooth through the minimum and the crossing.
For $J$ one uses $z_x^2=0$ at the moving minimum before
division by $z-\beta$.

We can therefore vary the unforced equations.
Integrating $(z^2 S)_z=z(T+M[L,L]S)$ from zero leaves no
constant at the fold, even after differentiation in the data.
Thus $S=Q$ to first order. Since $S$ vanishes at the moving
minimum, the variation of the contact residual $2Q(\beta)$
is zero. Integration for $L$ starts at that minimum.
This gives the linearization of \eqref{eq:contactQ}. The
linearized integral equations uniquely determine the
variations on the physical interval from $\beta$ to the
fixed positive section in $z$. To check this restriction,
we rescale $z=e y$, $\beta=e b$ as in
Appendix~\ref{sec:contactoperator}, Step~2. We use $[b,b_1]$
in place of $[-1,1]$, with $b<0$ small in modulus and
$b_1>0$ fixed inside the initial piece. Both integration
segments lie in $[b,b_1]$, which also contains
$[-|b|,|b|]$ for $|b|\le b_1$. Thus the Taylor
projection at zero and the bounds of Step~3 for the derivative
of \eqref{eq:projectiterate} hold with the same constants.
In particular the derivative has norm less than one.
For a moving lower end the known terms from $\dot\beta$
cancel on subtracting two variations. Hence the kernel
variation agrees with the variation in the contact test
on the physical interval. Ordinary continuation gives the
same conclusion at the right endpoints. The finite derivative
remains invertible by continuity, proving triviality of
the kernel.
\end{proof}
% END paper/lift.tex
% BEGIN paper/connection.tex
\section{A path from onset to a prescribed return}\label{sec:connection}

We now join the local Turing branch to a long periodic canard.
Pulse opening and quadratic contact occur on different parts of
the path, as in Figure~\ref{fig:connect} for one contact per
half-period. We test the joins using frozen scalar potentials,
slow differential equations and finite-dimensional derivatives.

\subsection{How the reduced families are joined}\label{sub:join}

A path of waves means a continuous path of the kinetic
parameters, period $\mathcal P>0$ and the profiles
$(u,v)(\mathcal P\,\cdot)$ in $C^2(\R/\mathbb Z)$.
The constant bifurcation point is included only as a limit.
For even waves we take a fixed reflection as origin.
We specify the allowed kinetic parameters in advance.
For instance, we may allow just one coefficient to vary.

In a \emph{regular family} we apply Theorem~\ref{thm:matching}
with some variables free and a simple square system in the
others. The arcs satisfy Definition~\ref{def:arc} and may have
no crossings. A \emph{compact regular family} is a continuous path
of such reduced zeros over a compact interval, covered by finitely
many of these neighborhoods.

At a joint we require a common representation of the limiting
arcs, cuts, boundary conditions and physical matching
equations. The free coordinates may change. In the common
representation the nearby waves from both sides must satisfy
the same physical equations, with any conditions fixing
free coordinates released. The common free coordinates
range over a neighborhood in the allowed family. In a local
chart we can take a ball about their reference value.
We require a simple square derivative in the remaining
variables. One can for instance
use a common cut and change which length or kinetic parameter
is fixed. An odd quarter represents a half-period by odd
reflection when testing a joint with symmetric waves.

This overlap convention also applies at the ordinary ends of the
paths in Theorems~\ref{thm:opening} and \ref{thm:contact}. Consider
two regular shadows of the joint in this common description at
the same small $\delta>0$. Write $p$ for the free coordinates and
$z$ for the unknowns in the square system. The free data approach
their reference values and, by Theorem~\ref{thm:matching}(3),
$\zeta=o(1)$. By part~(4) both waves lie on one graph over
$(p,\zeta)$. In the common chart we use
\begin{equation*}\tag{J}\label{eq:join}
 M_\delta(z,p,\zeta)=0,\quad z=Z_\delta(p,\zeta),
 \qquad
 (p_s,\zeta_s)=(1-s)(p_0,\zeta_0)+s(p_1,\zeta_1),
 \quad 0\le s\le1 .
\end{equation*}
Here the subscripts $0,1$ index the two exact waves at this
$\delta$. The path uses $Z_\delta(p_s,\zeta_s)$, so all
physical residuals, including the auxiliary sources, vanish
along it. The free coordinates stay in the prescribed
family even when its original parametrization is nonlinear.

Reversing distance at a joint preserves the conditions
of Definition~\ref{def:shadow}. Transversality fixes any cut
through a front at the specified level. Nonconstancy is
preserved near a nonconstant limiting arc or layer.

\subsection{A continuation criterion}

The first two conditions specify the equilibrium branch and
the end at which the pulse opens. The last two connect this
opening to the prescribed return. At each ordinary joint we
use the common coordinates of Section~\ref{sub:join}. Once the
constraints fixing $p$ are released, the square derivative
$D_z M_0$ in the remaining variables must be invertible at
the reduced match to apply \eqref{eq:join}.

\begin{definition}\label{def:route}
Assume the following data for \eqref{eq:pde} in the allowed
kinetic parameter space.
\begin{enumerate}
\item There is a piecewise smooth curve of equilibria at
$\delta=0$, smooth near both ends. It starts at an
equilibrium satisfying \eqref{eq:hurwitz} at a simple fold
with $F_{uu}<0$ in the orientation used here. Along a smooth
extension of the initial kinetic curve through this point,
$F_u$ at equilibrium has nonzero derivative in the curve
parameter, as in Theorem~\ref{thm:turing}. It goes into
$a_e=F_u(u_e,v_e)<0$ and stays there up to and including
the far end. Along the saddle portion
\[
 H_v-H_u B/a_e\quad\text{is invertible}.
\]
Up to but excluding the far end there is a continuous family
of downward scalar homoclinics to $u_e$ at frozen $v_e$,
with simple turning point, starting with the small return
of \eqref{eq:pulseend}.
\item The far end is the $\theta=0$ point of
Definition~\ref{def:opening}. Near it the equilibrium curve
is the positive equilibrium with control $\mu$ on the side
$\mathcal M<0$. Its homoclinic turns on the side of $u_-$
facing the cut. The controls in Definition~\ref{def:opening}
are allowed.
\item There is a contact test of Definition~\ref{def:contacttest}
giving periodic closure, with a smooth reduced path of its
zeros through the contact. Just before contact the
$\beta_i$ are positive and there are no crossings. Just
afterwards the $\beta_i$ are negative. For arbitrarily
small incoming distances along this path and sufficiently
small fixed $L$ there is a compact regular family without
crossings joining the terminal reduced match of
Theorem~\ref{thm:opening} to the incoming point.
One may end the opening at a smaller positive fraction
covered by its test.
\item For arbitrarily small outgoing distances there is a
compact regular family joining that outgoing point to the
specified reduced periodic canard. All regular families
in (3) and (4) use simple zeros and the overlap convention
above. They give nonconstant periodic patterns and stay
within the allowed parameters.
\end{enumerate}
\end{definition}

We fix the distances in Definition~\ref{def:route}(3)--(4)
before choosing one small $\delta>0$ for the entire path.
A positive lower bound on crossing speeds is needed only
within each chosen compact regular family.

\begin{theorem}\label{thm:connect}
Under Definition~\ref{def:route}, for every sufficiently
small $\delta>0$ the nonconstant periodic stationary solutions
of \eqref{eq:pde} contain a path from the local branch at
the first Turing threshold of Theorem~\ref{thm:turing} to
the selected periodic spatial canard of
Theorem~\ref{thm:matching} at the prescribed reduced return.
More precisely the path issues from that threshold along
Theorem~\ref{thm:LS}, and the period and allowed parameters
may vary. The path can continue along any prescribed compact
regular family of terminal returns starting there, using the
selected solutions on each piece. Every regular shadow in its terminal
simple matching problem with the allowed free data converging
to the reference data is joined to the path for all
sufficiently small $\delta$ along the shadow.
\end{theorem}

\begin{proof}
We first apply Theorem~\ref{thm:pulse} on the initial kinetic
curve, extended slightly through the fold by transversality,
and fix $\alpha_0$. On the compact equilibrium curve from
$a_e=-\alpha_0$ to the Maxwell point the reduced constant
Neumann problem is nonsingular for sufficiently small
half-period $L$. Indeed the derivative of the terminal
normalized slow velocity in the initial position is
\[
 L^2(H_v-H_u B/a_e)+O(L^4)
\]
by integration on the saddle sheet. This test is independent
of the fast turning time. Fix incoming and outgoing points
inside the neighborhood of Theorem~\ref{thm:contact}, and
take $L$ sufficiently small also for the pulse, opening and
incoming family. Then take $T$ sufficiently large in
Theorem~\ref{thm:opening}. Its short-interval limit $\mu_T$
is strictly before the Maxwell point on the equilibrium
curve by \eqref{eq:finiteT}. The frozen homoclinic there is
the one in Definition~\ref{def:route}(1), by the energy integral and the simple inner
turn near $u_-$. Thus only a compact portion of the homoclinic
family, bounded away from the infinite opening time, is needed.

On that compact portion we apply Theorem~\ref{thm:matching} with no
crossings, one Neumann half homoclinic and one constant
Neumann layer. The endpoint in Theorem~\ref{thm:pulse}
is a regular shadow of its initial member. Indeed the uniform
approximation is \eqref{eq:pulseend}. Bounded slow acceleration
and convergence to the constant give convergence of the slow
derivatives. On compact interior intervals the fast derivative
tends to zero by differentiating the equation and using the
negative-coefficient barrier estimate as in
Section~\ref{sec:lift}.4. Indeed, on a slightly larger
interior interval
\[
 \delta^2 (u_x)_{xx}+F_u u_x=-F_v v_x=o(1),
 \qquad F_u\le-c<0 .
\]
At the two ends $u_x=O(1/\delta)$ by the equation and
boundedness on intervals of length $\delta$. Comparison
with the forcing bound divided by $c$ and two exponential
barriers bounds the contribution of the ends at fixed
distance $d>0$ by $O(\delta^{-1}\exp(-\sqrt{c}\,d/\delta))$. The kinetic coordinate of this wave
may differ slightly from the limiting one and is free here.
At the other end Step~3 in the proof of Theorem~\ref{thm:opening}
gives a regular shadow in the same Neumann description.
We therefore join the exact waves at both ends by \eqref{eq:join}.

We next follow Theorem~\ref{thm:opening} and the compact incoming
family to the side without crossings. Theorem~\ref{thm:contact}
gives a family through contact with regular shadows at the two
chosen ends. We use \eqref{eq:join} there and follow the outgoing
simple zeros. Finitely many neighborhoods suffice on each compact
family. At fixed $\delta>0$ the profiles and cut positions vary
continuously. Equality of physical Cauchy data and the differential
equations give continuity in $C^2$ across moving cuts. At the
terminal return we apply \eqref{eq:join} with one endpoint the
selected wave and the other the given regular shadow.
\end{proof}

In particular suppose there is just one kinetic parameter
$\lambda$. If the terminal reduced test is simple at fixed
$\lambda$ on a closed interval containing the initial fold
parameter in its interior, and the path reaches this family,
one can return to the exact Turing parameter. Indeed the
critical value $\lambda_T(\delta)$ converges to the fold
parameter by Theorem~\ref{thm:turing}, and the selected terminal
solutions exist over the entire interval for all small $\delta$.
The argument allows turns of $\lambda$ and of the period
during continuation.

\subsection{An obstruction despite onset and a pulse}

Even with monotone linear inhibitors, the equilibrium tests
alone cannot ensure a global connection.

\begin{proposition}\label{prop:globalno}
For every $m\ge1$, take positive $a_i$ and distinct positive
$d_i$ in
\begin{equation}\label{eq:quadratic}
 u_t=\delta^2 u_{xx}+u^2-\sum_{i=1}^m a_i v_i+\lambda,\qquad
 (v_i)_t=d_i^2(v_i)_{xx}+u-v_i .
\end{equation}
At zero the hypotheses of Theorems~\ref{thm:turing}
and \ref{thm:pulse} hold. For no $\lambda$ can the arcs of
Definition~\ref{def:arc} be glued according to
Section~\ref{sec:matching}.2 into a periodic reduced
concatenation containing a regular crossing.
\end{proposition}

\begin{proof}
Along the equilibrium branch
$\lambda=(\sum a_i)u-u^2$, so the fold is transverse.
An eigenvalue with $\Re z\ge0$ in \eqref{eq:hurwitz} would
satisfy
\[
 z=-\sum_i a_i/(z+1+d_i^2 r),
\]
which is impossible by real parts. All $m$ poles are present
in the stationary feedback.

There is at most one fast saddle at each slow position.
Consequently at each layer the two outer values of $u$
are equal. Remove the layers to get a continuous periodic
$u$ and $C^2$ slow positions satisfying
$d_i^2(v_i)_{xx}=v_i-u$ on the circle. A crossing would give
a negative minimum $u_*$ and a nonconstant $u$.
Each $v_i$ is strictly larger than $u_*$ everywhere. For
example $v_i$ is the convolution of the periodic extension
of $u$ on the line with $\exp(-|x|/d_i)/(2d_i)$, as is
checked by differentiation and uniqueness. At a point
where $u=u_*$ we would have
\[
 \left(\sum_i a_i v_i\right)_{xx}
           =\sum_i a_i(v_i-u_*)/d_i^2>0 .
\]
But $\sum a_i v_i=u^2+\lambda$ has a local maximum there.
\end{proof}

This excludes the long regular returns of
Definition~\ref{def:shadow}. It imposes no such exclusion
on a shrinking spatial pattern. We next give systems in
which both the local and the global tests succeed.
% END paper/connection.tex
% BEGIN paper/example.tex
\section{A family with several active slow species}\label{sec:example}

We apply Theorem~\ref{thm:matching} to the system of Brown, Derks,
van Heijster and Lloyd \cite[(1)]{Brown} and its extension by
further diffusing species. In the symmetric return a slow arc starts at a minimum on the elliptic
sheet, crosses the fold, and ends on the saddle sheet at the
root $u=1$. A fast front takes it to the other saddle root $u=-1$.
When the additional species feed back into the first equation,
the slow velocity at the fold need no longer vanish.

\subsection{The model and its periodic solutions}

Write $v$ for the first slow variable in this section and
$w=(w_2,\ldots,w_m)$ for the others. Consider
\begin{equation}\label{eq:Brown}
 \begin{split}
 u_t&=\delta^2 u_{xx}+f(u)-A v-\sum_{i=2}^m b_i w_i-C,
       \qquad f(u)=u-u^3,\\
 v_t&=v_{xx}+u-v,\\
 (w_i)_t&=d_i^2(w_i)_{xx}+u-w_i,\qquad 2\le i\le m .
 \end{split}
\end{equation}
For $m=2$ this is the three-component model of \cite[(1)]{Brown}
with both kinetic time constants one, their $B=b_2$ and $D=d_2$.
Set $r_f=1/\sqrt3$. The estimates in this section use distinct, sufficiently
large, fixed $d_i$. The connection in
Theorem~\ref{thm:cubicpath} uses a separate argument for
arbitrary fixed distinct $d_i>1$.
For nonzero $A,b_i$ all components feed back into $u$.
For instance the stationary response to a Fourier mode of squared
wavenumber $z$ has multiplier
\[
 \frac{A}{1+z}+\sum_{i=2}^m\frac{b_i}{1+d_i^2 z}.
\]
All $m$ poles are present. In particular a linear change of slow
coordinates cannot reduce the response to a single diffusing
inhibitor.

\begin{theorem}\label{thm:Brown}
Fix $m\ge2$ and a compact interval $I\subset(2/3,8/9)$.
For sufficiently large fixed $d_i$ and sufficiently small $|b|$,
independently of $\delta$, the following hold.
\begin{enumerate}
\item For $C=0$, $A\in I$ and every sufficiently small $\delta>0$
there are regular periodic spatial canards in \eqref{eq:Brown}.
The selected solution has least period $4\ell_\delta^*$ and
changes sign after half a period. There are four regular crossings
and two fast fronts per limiting period. The positive quarter,
from a reflection to a front, has length
$\ell_\delta^*=\ell(A,b)+O(\delta)$, with
\begin{equation}\label{eq:L0}
 \ell(A,0)=3\arcosh(1/\alpha),\qquad
 \alpha=\sqrt{4/3-3A/2}.
\end{equation}
The limiting velocity of every $w_i$ at the positive crossing
is strictly negative in this orientation, and
$A v_x+\sum b_i(w_i)_x=0$ there.
The family continues smoothly in $A,b$.
\item For $C=0$ and fixed sufficiently small $b_i<0$, the same
type of periodic canard exists on an open interval of $A$
about $A_0=2/3-\sum b_i$. This interval can be chosen
independently of $\delta$ and need not lie in $I$. For all
sufficiently small $\delta>0$ it contains the first Turing
threshold of the positive homogeneous state, given by
\begin{equation}\label{eq:AT}
 A_T=A_0+\tfrac23\delta
             \sqrt{A_0+\sum b_i/d_i^2}+O(\delta^2).
\end{equation}
At these negative secondary coefficients the extra feedback is
activating. Part (1) also allows all feedback coefficients positive.
\end{enumerate}
\end{theorem}

We first solve the reduced problem, including its dependence on
the minimum. This uniform calculation near a vanishing elliptic
interval is needed for part~(2). We apply
Theorem~\ref{thm:matching} only to compact families of
separated crossings.

\subsection{The explicit arc and the period beyond the outer sheets}

At $b=C=0$ the algebraic equation is $Av=f(u)$, and
$(f(u))_{xx}=f(u)-Au$. At a regular crossing $u=r_f$ one
has $(f(u))_x=0$. Multiplication by this derivative and integration
from the crossing give
\begin{equation}\label{eq:energyBrown}
 u_x^2=\frac{2}{f'(u)^2}\int_{r_f}^u f'(z)(f(z)-Az)\dd z
 =\frac{u^2-r_f^2}{9}+\frac{A-2/3}{6}
 =\frac{u^2-\alpha^2}{9}.
\end{equation}
The quotient extends smoothly across the fold. Thus from the
left Neumann point to $u=1$,
\begin{equation}\label{eq:arcBrown}
 u=\alpha\cosh(x/3),\quad v=f(u)/A,\quad
 x_f=3\arcosh(r_f/\alpha),\qquad 0\le x\le\ell(A,0).
\end{equation}
Each $w_i$ is uniquely determined by
$d_i^2(w_i)_{xx}=w_i-u$, $(w_i)_x(0)=w_i(\ell)=0$.
At the right end $v=w=0$. In inward fast distance the layer
is $Y(y)=\tanh(y/\sqrt2)$, reaching $1$ from $0$ with
$Y'(0)=1/\sqrt2$. The fast value at the cut is transverse.
Even reflection at zero and odd reflection at the cut give the
singular periodic concatenation in Figure~\ref{fig:arc}.
For the symmetric reference with zero secondary feedback
shown there, $A=3/4$ gives $\alpha^2=5/24$,
$x_f\simeq2.13813$ and $\ell\simeq4.26227$.
Dots mark the crossings and the two vertical strokes
represent limiting fronts. Between
them the elliptic pieces on either side of $2\ell$ each
have length $x_f$.

\begin{figure}[!htbp]
 \centering
% BEGIN paper/arc-figure.tex
\begin{tikzpicture}[x=3.02cm,y=1.82cm,font=\small,>=Stealth]
 \pgfmathsetmacro{\aMin}{sqrt(5/24)}
 \pgfmathsetmacro{\rFold}{sqrt(1/3)}
 \pgfmathsetmacro{\argEnd}{ln((1+sqrt(1-\aMin*\aMin))/\aMin)}
 \pgfmathsetmacro{\zFold}{ln((\rFold+sqrt(1/3-\aMin*\aMin))/\aMin)/\argEnd}
 \draw[black!40,densely dotted] (0,\rFold)--(4,\rFold) (0,-\rFold)--(4,-\rFold);
 \draw[->,black!70] (-.04,0)--(4.17,0) node[right] {$x$};
 \draw[->,black!70] (0,-1.15)--(0,1.19) node[above] {$u$};
 \foreach \v/\lab in {1/1,\rFold/r_f,-\rFold/-r_f,-1/-1}{
    \draw (-.02,\v) node[left] {$\lab$}--(.02,\v);
 }
 \foreach \xx/\lab in {0/0,1/\ell,2/2\ell,3/3\ell,4/4\ell}{
    \node[below] at (\xx,-1.08) {$\lab$};
 }
 \foreach \base/\dx/\dy in {0/1/1,2/-1/-1,2/1/-1,4/-1/1}{
    \draw[elliptic] plot[domain=0:\zFold,samples=41,variable=\t]
        ({\base+(\dx)*\t},{(\dy)*\aMin*cosh(\argEnd*\t)});
    \draw[saddle] plot[domain=\zFold:1,samples=51,variable=\t]
        ({\base+(\dx)*\t},{(\dy)*\aMin*cosh(\argEnd*\t)});
    \pic at ({\base+(\dx)*\zFold},{(\dy)*\rFold}) {slowturn};
 }
 \draw[fast] (1,1)--(1,-1) (3,-1)--(3,1);
 \draw[fast,->] (1,.37)--(1,.13);
 \draw[fast,->] (3,.13)--(3,.37);
 \draw[black!60,densely dotted] (\zFold,0)--(\zFold,\rFold);
 \node[below] at (\zFold,0) {$x_f$};
 \node[below right] at (0,\aMin) {$\alpha$};
 \draw[reflected] (2-\zFold,-\rFold)--(2-\zFold,.34)
                     (2+\zFold,-\rFold)--(2+\zFold,.34);
 \draw[decorate,decoration={brace,amplitude=4pt}]
            (2-\zFold,.35)--(2+\zFold,.35) node[midway,above=6pt,fill=white,inner sep=1.5pt] {$2x_f$};
\end{tikzpicture}%
% END paper/arc-figure.tex
 \caption{Singular profile at $A=3/4$, $b=C=0$, with
 the elliptic length $2x_f$ per half-period.}
 \label{fig:arc}
\end{figure}

There is a direct comparison with the half-period bound in
\cite[Theorem 3, (6)]{Brown}. In their notation the period is $2L$.
For $b=C=0$, substituting \eqref{eq:L0} into \eqref{eq:arcBrown}
gives
\begin{equation}\label{eq:Browncomparison}
 L_{\max}(A)=6\log\frac{\sqrt6+\sqrt{9A-2}}{\sqrt2+\sqrt{9A-6}}
          =2(\ell(A,0)-x_f),\qquad L=2\ell(A,0)
\end{equation}
in the limit of our construction. Indeed use
$\arcosh z=\log(z+\sqrt{z^2-1})$ in the difference.
The excess $L-L_{\max}(A)=2x_f>0$ is exactly the elliptic
part of the limiting half-period.
The outer-sheet hypothesis $|u|>r_f$ in their reduced equation
\cite[(7)]{Brown} is essential to this comparison. In \cite[Assumption~1]{Brown}, $B,C=O(\delta)$
in our notation.
The strict separation of lengths persists for small $b=O(\delta)$,
$C=0$, on compact subintervals. At fixed nonzero $b$ the
limiting equations themselves change.

\subsection{A uniform calculation with feedback}

We now derive quantitative bounds for existence and
coexistence. The explicit range in
Corollary~\ref{cor:box} does not specify the smallness
conditions for continuation in Section~\ref{sec:connectcubic}.

Choose a positive lower bound $\alpha_-<r_f$ smaller than the
minima specified by $I$ in \eqref{eq:L0}. For this calculation
let $\alpha_-\le\alpha\le r_f$ vary independently. We seek a
positive quarter with $u(0)=\alpha$, $u_x(0)=0$, $u(\ell)=1$,
zero initial slow velocities and $v(\ell)=w(\ell)=0$.
Eliminating $v$ yields
\begin{equation}\label{eq:effective}
 (f(u))_{xx}=f(u)-Au+\sum b_i R_i(u,w_i),
 \qquad R_i=(d_i^{-2}-1)w_i-d_i^{-2}u .
\end{equation}
We use $u$ as independent variable for the integral equations
below. Thus $w_i(u)$ denotes the slow value at that fast state.
Define
\begin{equation}\label{eq:Ki}
 K_i(u)=\frac{2}{f'(u)^2}\int_{r_f}^u f'(z)R_i(z,w_i(z))\dd z,
 \qquad K_i(r_f)=R_i(r_f,w_i(r_f))/f''(r_f).
\end{equation}
The substitution $z=r_f+t(u-r_f)$ cancels the two powers of
$u-r_f$. Consequently $K_i$ depends boundedly and affinely on
$w_i$ in every fixed $C^j$ norm, uniformly for the indicated
$\alpha$. Repeating \eqref{eq:energyBrown} and imposing
$u_x=0$ at $u=\alpha$ gives the two equations
\begin{align}
 A(\alpha,b)&=\tfrac23+\tfrac23(r_f^2-\alpha^2)
                  -6\sum b_i K_i(\alpha),\label{eq:Aalpha}\\
 u_x^2&=(u-\alpha)J(u),\quad
 J(u)=\frac{u+\alpha}{9}
       +\sum b_i\,\frac{K_i(u)-K_i(\alpha)}{u-\alpha}.
 \label{eq:speedBrown}
\end{align}

\begin{lemma}\label{lem:contractBrown}
For sufficiently large $d_i$ and small $|b|$,
\eqref{eq:Aalpha}--\eqref{eq:speedBrown} and the $w_i$ equations
determine a family with $J$ bounded above and bounded away from
zero uniformly for $\alpha_-\le\alpha\le r_f$. In particular
$A(\alpha,b)$ is continuous and strictly decreasing, with
$\p_\alpha A=-4\alpha/3+O(|b|)$ for $\alpha<r_f$.
For each $\alpha<r_f$ the reduced matching equations at fixed
$A,b$ have a simple zero in the $m$ initial positions and $\ell$.
\end{lemma}

\begin{proof}
We first solve for the slow components in the $u$ coordinate.
After recovering the crossing in $x$, we use the differentiated
integral equations to test the rank.

\step{Step 1. A contraction on the slow components}
Here derivatives of functions of $u$ are denoted by subscripts.
The following two integral formulas avoid small denominators.
In \eqref{eq:Ki} use $z^2=r_f^2+t(u^2-r_f^2)$. This gives
\begin{equation}\label{eq:Kavg}
 K_i(u)=\frac13\int_0^1 t\left(d_i^{-2}
                  +(1-d_i^{-2})\,\frac{w_i(z)}{z}\right)\dd t .
\end{equation}
By \eqref{eq:speedBrown}, the equation $d_i^2(w_i)_{xx}=w_i-u$
with $(w_i)_x(0)=w_i(\ell)=0$ is equivalent in the $u$ coordinate
to $w_i(1)=0$ together with
\begin{equation}\label{eq:woperator}
 (w_i)_u(u)=\frac{1}{d_i^2\sqrt{J(u)}}
       \int_0^1\frac{w_i(y)-y}{\sqrt{t J(y)}}\dd t ,
 \qquad y=\alpha+t(u-\alpha).
\end{equation}
Indeed integrate the acceleration from $x=0$, then use
$\dd x/\dd u=((u-\alpha)J(u))^{-1/2}$.

We compute $K_i,J$ from the input functions and integrate
\eqref{eq:woperator} from $1$ to obtain new functions.
We use the maximum of the component uniform norms through one
derivative. On a ball with $|w_i|\le\alpha_-/2$, $|(w_i)_u|\le1$,
the $C^1$ norms of $K_i$ are bounded by \eqref{eq:Kavg}. Each
divided difference of $K_i$ in \eqref{eq:speedBrown} is the
average of $(K_i)_u$ over the corresponding segment. It is
uniformly bounded and Lipschitz in this norm. For small $\sum|b_i|$
we have $J\ge\alpha_-/9$. Thus the map has norm and Lipschitz
constant bounded by $C/\min d_i^2$, using
$\int_0^1 t^{-1/2}\dd t=2$. It is a contraction for large $d_i$.
Its iterates from zero also have uniformly bounded second
derivatives. Indeed \eqref{eq:Kavg} gives
$\|(K_i)_{uu}\|_\infty\le C(1+\|(w_i)_{uu}\|_\infty)$.
Differentiating \eqref{eq:woperator} gives a bound
$C(1+\max_i\|(w_i)_{uu}\|_\infty)/\min d_i^2$ for the new
second derivatives, so we can keep them bounded by one.

The fixed points and their first derivatives depend continuously
on $\alpha$, including $\alpha=r_f$, after identifying intervals
by $u=\alpha+(1-\alpha)s$. For example, each iterate is continuous
in this sense by the integral formulas, and convergence is uniform.
The first derivatives are Lipschitz with the bound just proved.

\step{Step 2. Recovery of the crossing}
Quadrature of \eqref{eq:speedBrown} gives a finite length and
$u_x>0$ for $x>0$. The coordinate $\sqrt{u-\alpha}$ is regular
at the left endpoint. The integral equation gives the slow
equations for $w_i$. For $v=(f(u)-\sum b_i w_i)/A$ the identity
$v_{xx}=v-u$ follows by differentiating the energy identity away
from the minimum and fold. Both $v$ and $v_x$ are continuous
there, so this equation extends across them by integration.
For $\alpha<r_f$ the crossing is regular and smooth by
Proposition~\ref{prop:germs}. At zero the ordinary reduced solution
is even, and $u_{xx}(0)=J(\alpha)/2>0$. It follows that the
$w_i$ are smooth in $u$ up to the ends. To see this at the
minimum, first use $x^2$ as coordinate. Smooth even functions
are smooth one-sided functions of $x^2$, by Taylor expansion
with differentiated remainders. In particular the second
derivative bound from the iterates holds at the solution.
The choices above give $|w_i|<\alpha$ and hence $(w_i)_{xx}<0$.

\step{Step 3. Rank and dependence on the minimum}
For $\alpha<r_f$ we first regard $A$ as an unknown and impose
$A v(0)+\sum b_i w_i(0)=f(\alpha)$ at $x=0$. This fixes the
minimum locally since $f'(\alpha)>0$. In the kernel of this
square matching system the total variation of each auxiliary
coefficient in \eqref{eq:aux} is $\Sigma_j=\dot\sigma_j=0$. Also $\dot u(\ell)=0$ at the moving end
by the terminal conditions and $f'(1)\ne0$. We return to
$u$ as independent variable as in Step~2. The varied energy identity has zero integration
constant at the crossing since $(f(u))_x=0$ there. Thus at
$\dot\alpha=0$ we have the homogeneous linearization of the
contraction, giving $\dot w_i=0$. Equation \eqref{eq:Aalpha}
and the quadrature then give $\dot A=\dot\ell=0$ and all
variations vanish. By Lemma~\ref{lem:outer} and the implicit
function theorem the reduced family is smooth for $\alpha<r_f$.
It agrees with the constructed one by local uniqueness and
continuity.

Differentiate at fixed $u$ with respect to $\alpha$. The unknown
$\dot w$ satisfies the linearized contraction with a source bounded
in $C^1$ uniformly in $\alpha$. Indeed, in \eqref{eq:woperator}
the change of $y$ costs at most one derivative and the explicit
change of the lower endpoint of the divided difference in $J$
costs at most $\|(K_i)_{uu}\|_\infty/2$. The terminal value is
fixed. Hence $\|\dot w\|_{C^1}\le C$, and \eqref{eq:Aalpha} gives
$\p_\alpha A=-4\alpha/3+O(\sum |b_i|)$. Shrinking the feedback
bound if needed gives strict decrease. Replacing the minimum
constraint by fixed $A$ now preserves nonsingularity.
\end{proof}

\subsection{An explicit parameter range}\label{sub:box}

The estimates give a range of feedback coefficients uniform
in the number of terms for the reduced calculation. The box
about $A=3/4$ applies to part~(1) of Theorem~\ref{thm:Brown}.
Part~(2) uses a separate interval about $A_0$ at $C=0$.

\begin{corollary}\label{cor:box}
For any fixed $m\ge2$, take distinct $d_i\ge10$,
$\sum |b_i|\le 1/50$ and $|A-3/4|\le 3/1000$.
Then the existence conclusion of Theorem~\ref{thm:Brown}(1)
holds for $C=0$ and all sufficiently small $\delta>0$.
For these diffusion lengths and strictly negative secondary
coefficients with the same sum bound, part (2) also holds.
\end{corollary}

\begin{proof}
Take $\alpha_-=0.43$. Use the bounds $1/4,1/2,1$ on the
functions and their first and second derivatives in $u$.
In \eqref{eq:Kavg}, $|z_u|\le1$ and $|z_{uu}|\le1/\alpha_-$.
With $l=0.43$ put
\[
 M_1=\frac{1}{2l}+\frac{1}{4l^2},\qquad
 M_2=\frac1l+\frac1{l^2}+\frac1{2l^3}.
\]
These bound the first two derivatives of $w_i(z)/z$ in $z$.
Thus $|K_i|<0.1$, $|(K_i)_u|\le M_1/6<0.42$ and
$|(K_i)_{uu}|\le (M_2+M_1/l)/6<3.32$.
The Lipschitz constant of $(K_i)_u$ in the input $C^1$ norm
is at most $(1/l+1/l^2)/6<1.29$. Consequently
\[
 J\ge j_0=0.086,\qquad |J_u|<0.145,\qquad
 \operatorname{Lip}(J)<0.026
\]
where the last bound is for changes of input in $C^1$.
The right side of \eqref{eq:woperator} is bounded by
$0.02(1.25)/j_0<0.30$ so the function bound follows by
integration over length at most $0.57$. Its derivative and the
Lipschitz constant of the map are bounded respectively by
\[
 .02\left(\frac{1.5}{j_0}+\frac{1.25\cdot .145}{j_0^2}\right)<.85,
 \qquad
 .02\left(\frac1{j_0}+\frac{1.25\cdot .026}{j_0^2}\right)<.33 .
\]
For the explicit $\alpha$ derivative, the variation of $J$ at
fixed input and argument is at most $1/9+.02(3.32)/2<.145$.
Including the movement of $y$, the source for $\dot w$ in
Step~3 of the proof of Lemma~\ref{lem:contractBrown} is bounded by
$.02(1.5/j_0+1.25\cdot .290/j_0^2)<1.33$. Hence
$\|\dot w\|_{C^1}<2$. The change from $-4\alpha/3$ in
$\p_\alpha A$ is bounded by
$.12(.42+2/(6l))<.15$, proving strict decrease.
Finally $A(.43,b)>.753$ and $A(.49,b)<.747$ by \eqref{eq:Aalpha}.
The proof of Theorem~\ref{thm:Brown} below applies with these
bounds. For the second assertion use also $A_0\le 2/3+.02$.
\end{proof}

\subsection{Persistence and the Turing locus}

The uniformly monotone relation between $A$ and $\alpha$ gives
an open interval of admissible $A$ at every fixed separated
crossing. Its end at $\alpha=r_f$ is sensitive to the additional
species.

\begin{proof}[Proof of Theorem~\ref{thm:Brown}]
\partproof{1}
For $A\in I$, small $b$ gives a unique interior minimum in the
range of Lemma~\ref{lem:contractBrown}, uniformly away from $r_f$.
The simple zero persists by Theorem~\ref{thm:matching}. Impose
a left reflection and the right value $u=v=w=0$.
The frozen half front is unchanged at this right end. Oddness
gives a smooth odd reflection across it, then an even reflection
at the opposite extremum. All constructed solutions at zero
observation displacement have exactly one zero of $u$ at the cut
on this quarter. Indeed $u$ is uniformly positive away from the
front and on the tail of the layer by \eqref{eq:shadow}, while the
fast derivative is nonzero near the cut by the layer expansion.
Thus the distance between consecutive zeros is $2\ell_\delta^*$
and the sign changes after that distance, proving minimality.
At the fold $(w_i)_x<0$ by the strict concavity proved in Step 2
of Lemma~\ref{lem:contractBrown}. Differentiation of $F=0$
gives the stated linear relation. This verifies a nonzero tangent
velocity in the actual reduced problem with all $b_i\ne0$.

\partproof{2}
At $C=0$ the positive equilibrium has all components equal to
$\sqrt{1-A-\sum b_i}$ and $a=3(A+\sum b_i)-2$.
At $A=A_0$, $\delta=0$, a putative eigenvalue with
$\Re z\ge0$ must satisfy
\[
 z=-\frac{A_0}{1+r+z}-\sum_i\frac{b_i}{1+d_i^2 r+z}.
\]
Taking imaginary parts gives
$|\Im z|\le(A_0+\sum|b_i|)|\Im z|$, hence $z$ is real.
The right side is then negative since $d_i\ge1$ and
$A_0>\sum|b_i|$. These inequalities hold also under
Corollary~\ref{cor:box}. Thus \eqref{eq:hurwitz} holds with
$\gamma=A_0+\sum b_i/d_i^2>0$. Theorem~\ref{thm:turing}
gives \eqref{eq:AT}.

At $\alpha=r_f$ we evaluate \eqref{eq:Aalpha} using
$f''(r_f)=-6r_f$ in \eqref{eq:Ki}. We obtain
\begin{equation}\label{eq:thresholdBrown}
 A(r_f,b)-A_0=
 \sum_i b_i(1-d_i^{-2})\left(1-\frac{w_i(0)}{r_f}\right),
\end{equation}
where $w_i(0)$ denotes the value at $x=0$ and thus at $u=r_f$.
Each coefficient of $b_i$ on the right is strictly positive. For fixed small negative $b_i$
the difference is negative, whereas $A(\alpha_-,b)-A_0>0$.
Hence $A_0$ lies in the interior range with a separated crossing.
Apply part (1)'s matching argument on a compact neighborhood
inside this range. This proves the assertion uniformly in $A$
on a smaller open interval. No uniform limit as $b\to0$ at
$\alpha=r_f$ was used.
\end{proof}

At $A=A_T(\delta)$ the canard of Theorem~\ref{thm:Brown}(2) has
positive limiting period. The critical linear mode has period
of order $\sqrt\delta$. The nonconstant waves of
Theorem~\ref{thm:LS} issue from the constant state with the
parameter displacement \eqref{eq:localsign}.
% END paper/example.tex
% BEGIN paper/connect-cubic.tex
\section{Connected branches with several feedback terms}
\label{sec:connectcubic}

We now verify the hypotheses of Theorem~\ref{thm:connect}
for \eqref{eq:Brown}. A fixed negative bias separates the
contacts at the two reflections. The slow arc at the negative
reflection stays on a saddle sheet and the two arcs of a
half-period can have unequal lengths. At zero bias both
reflections can reach folds at once. We first vary $A$ and the
period, then allow a second kinetic control.

\subsection{One kinetic coefficient and the period}

In Sections~\ref{sec:connectcubic}.1--\ref{sec:connectcubic}.6
we fix $b=(b_2,\ldots,b_m)$, $C$ and the diffusivities along
each path. We choose the smallness bound on $|b|$ after
fixing $C$, independently of $\delta$.

\begin{theorem}\label{thm:cubicpath}
Fix $m\ge2$, distinct $d_i>1$ and a compact interval
$I\subset(2/3,8/9)$. For every sufficiently small fixed
$C\le0$ and then all sufficiently small $|b|$, the following
hold for \eqref{eq:Brown}.
\begin{enumerate}
\item For every sufficiently small $\delta>0$ the branch
from the first Turing threshold of the positive homogeneous
state is joined, by nonconstant even waves varying $A$ and
the period, to a selected family of periodic spatial canards
covering $A\in I$. They have two fronts per least period.
There are two regular crossings per limiting period if
$C<0$ and four if $C=0$. In the latter case the family has
the odd symmetry of Theorem~\ref{thm:Brown} and one can reach
the selected family there wherever its hypotheses hold.
In the orientation from the positive reflection to the cut,
every $(w_i)_x$ is strictly negative at the positive crossing.
\item For fixed sufficiently small $b_i<0$ the path also
reaches a regular periodic canard at the very same kinetic
parameters as the Turing point, for every sufficiently
small $\delta>0$. In fact it reaches a family over a fixed
neighborhood of the limiting threshold. One can keep
$A>0$ throughout. For fixed $C<0$ one can keep $A>0$
in (1) for either sign of the small $b_i$.
\item For $C<0$ the connection in (1) persists for sufficiently
small smooth changes of the reactions as functions of the
states, $A$ and $\delta$, without a symmetry condition.
For $C=0$ it persists under odd changes. The same persistence
holds for the return to the threshold in (2) with $b$ fixed
as there. The threshold is taken for the perturbed system.
\end{enumerate}
\end{theorem}

In particular all $m$ poles in the feedback can be present
throughout a path with a single kinetic control.
We first compute the tests at $b=0$, retaining all the slow
equations in the rank calculations. We use the auxiliary limit
$C\uparrow0$ in Section~\ref{sec:connectcubic}.5 to determine
a velocity sign.

\subsection{From the positive equilibrium to small intervals with a front}

Write $r=r_f=1/\sqrt3$ and denote the positive equilibrium
by $q$. With $b=0$ we have
\begin{equation}\label{eq:eqcurve}
 A=1-q^2-C/q,\qquad A_c=2/3-C/r .
\end{equation}
Increasing $q$ from $r$ to $1$ decreases $A$ from $A_c$ to
$-C$. The equilibrium fold at $q=r$ is transverse. At the
fold the first inhibitor gives a stable two by two matrix
for every finite squared wavenumber, since its trace is
$-1-z$ and determinant is $A_c$ at squared wavenumber $z$.
The other diagonal entries are $-1-d_i^2 z$. The derivative
of the slow acceleration on the saddle sheet is triangular
with entries $1-A/f'(q)$ and $1/d_i^2$, hence invertible.
In the frozen problem the reaction is $f(u)-f(q)$.
For $r<q<1$ its potential at the positive saddle is lower
than at the negative one. Indeed the difference of potentials
has derivative $u_--u_+<0$ in the subtracted constant and
is zero at constant zero. There is one intervening minimum,
so a simple turn gives the homoclinic of
Definition~\ref{def:route}(1). Its height tends to zero
as $q\downarrow r$. Its turning point tends to $-1$ as
$q\uparrow1$.

For \eqref{eq:opening} the common slow vector consists of $m$
copies of $1-2\theta$, and
\begin{equation}\label{eq:thetaA}
 A(1-2\theta)+C=0 .
\end{equation}
Indeed at equality of potentials the frozen saddles are
$\pm1$ with subtracted constant $A v+C=0$, where $v$ is the
first slow coordinate. The derivative of $N$ in the full
slow vector has determinant $(1+A/2)\prod_{i=2}^m d_i^{-2}$.
After solving $N=0$ the derivative of $\mathcal M$ in $A$
is $-2(1-2\theta)/(1+A/2)$ at these zeros, since the two
root derivatives in the subtracted constant are $-1/2$.
Thus for $C<0$ we may stop at any fixed
$A_s>|C|$ in a bounded range, using
$\theta_*=(1+C/A_s)/2$. For $C=0$ take $A=0$ along
\eqref{eq:thetaA} and divide by $1-2\theta$. The limiting
derivative is then $-2$ even at equal lengths. These
calculations verify the first two tests of
Definition~\ref{def:route}.

\subsection{Reflection points and the terminal slow velocities}

In Figure~\ref{fig:opening} both intervals start at the cut.
For the contact test we measure distances from the reflections
towards the cut. Let $Y=(u,v,w)$ denote the positions in physical
order over a half-period $l=\ell_++\ell_-$. We negate all
positions on the arc of length $\ell_-$ and reverse its direction.
With subscripts on the cut data denoting traces at $x=\ell_\pm$,
our convention and the exact matching conditions are
\begin{equation*}\tag{S}\label{eq:signedcut}
 \begin{aligned}
  Y_+(x)&=Y(x) &&(0\le x\le\ell_+),\\
  Y_-(x)&=-Y(l-x) &&(0\le x\le\ell_-),\\
  u_+&=u_-=0,\qquad (v,w)_+=-(v,w)_- ,
     &&(\delta u_x,v_x,w_x)_+=(\delta u_x,v_x,w_x)_- .
 \end{aligned}
\end{equation*}
Indeed $(Y_-)_x(x)=Y_x(l-x)$. Both signed arcs start on
the positive side and have biases $c=C$ and $c=-C$,
respectively. At zero diffusion the fast cut data in
\eqref{eq:signedcut} are supplied by the layers.

Still at $b=0$, write $n=f(u)=A v+c$ on a reduced slow arc.
Then $n_{xx}=n-Au-c$. For $A>0$ the first slow value condition
at the cut gives $n_+=-n_-$, and conversely. The difference of
the squared half-front slopes divided by two has derivative $-2$
in $n_+$ at zero. Thus locally the fast match together with
this slow condition is equivalent to $n_+=n_-=0$.
Both signed outer end roots are $1$.

For $u$ increasing from the minimum $\alpha$ to $1$, the
terminal value of $n_x$ is negative. Its square and the
speed at a regular crossing satisfy the following identities
by integration.
\begin{align}
 W_c(\alpha)&=2\int_\alpha^1 f'(u)(f(u)-Au-c)\dd u,
 \qquad n_x(\ell)^2=W_c(\alpha),\label{eq:Wc}\\
 S_c(u)&=\frac{2}{f'(u)^2}\int_r^u f'(y)(f(y)-Ay-c)\dd y
       \notag\\
   &=\frac{u^2-r^2}{9}+\frac{A-2/3}{6}-c K(u),
       \label{eq:Sc}\\
 K(u)&=\frac{2(f(u)-f(r))}{f'(u)^2},\qquad
       K(r)=1/f''(r).\notag
\end{align}
The quotient $K$ is smooth on positive compact intervals.
On an arc through the fold $u_x^2=S_c(u)$ and
$S_c(\alpha)=0$. We also use this equation to continue
through contact onto the saddle side. In the contact
coordinates $p=v$ and $z^2=(f(r)-f(u))/A$ with $z$ signed.
The function $\psi=(f(r)-c)/A$ is independent of $w$ and
$T=u-v$. At contact $T=0$ and $T_z=\mathcal U_z>0$ since $\mathcal U$
is independent of $w$ and $v_z=0$. To identify the curvature
in Proposition~\ref{prop:contactroot}, expand \eqref{eq:Sc}
at $\alpha=r$, where $f(r)=Ar+c$. We have
\[
 \mathcal U_z(0)^2=-2A/f''(r),\qquad
 2u_{xx}(0)=S_c'(r)=-2A/(3f''(r))=\mathcal U_z(0)^2/3 .
\]
Thus $j=2z_{xx}(0)=S_c'(r)/\mathcal U_z(0)=T_z/3$ and
$\eta=6$. The squared-speed formula also agrees with the
extension to $z<\beta$ in \eqref{eq:Scontact} with $\sigma=0$.

Choose $\alpha_{\min}>0$ below all the minima in
\eqref{eq:L0} for $I$. For $C$ small, $S_C'(u)>0$ on
$[\alpha_{\min},1]$, with derivative taken in $u$. The
equation $S_C(\alpha)=0$ on the positive arc gives
\begin{equation}\label{eq:contactA}
 A=8/9-2\alpha^2/3+6C K(\alpha).
\end{equation}
It decreases strictly in $\alpha$ there, equals $A_c$
at $\alpha=r$, and covers $I$ with $\alpha<r$.
For this family $W_C(\alpha)=W_C(r)$, including its
extension slightly beyond $r$. On the physical interval
$x=\int_\alpha^u S_C(y)^{-1/2}\dd y$. Thus this is a
smooth family through contact with $u_{xx}(0)>0$.

For $C=0$ reflect the positive quarter oddly at $u=v=w=0$.
For $C<0$ the other arc can stay strictly on the saddle
sheet. Indeed
\begin{equation}\label{eq:fluxgap}
 W_{-C}(r)-W_C(r)=-4 C f(r)>0 .
\end{equation}
For $A\ge A_c$ and also slightly below $A_c$, the function
$Au-C-f(u)$ is strictly positive on $[r,1]$.
Consequently $W_{-C}$ is strictly decreasing on $(r,1)$,
from $W_{-C}(r)$ to zero. There is a unique
$\alpha_-\in(r,1)$ with
$W_{-C}(\alpha_-)=W_C(r)>0$. Its ordinary saddle arc starts
at rest and reaches $1$ with positive speed, by integration
from $\alpha_-$ as in \eqref{eq:Wc}. The matched half-period
is the sum of the two lengths. The passive $w_i$ solve
the linear Neumann problem on this whole interval in the
original signs. Uniqueness follows by testing the homogeneous
equations against $w_i$.

We verify the rank with $A$ prescribed. In the asymmetric
problem the two sets of $m$ initial positions and two lengths
satisfy the $2m+1$ cut conditions and one crossing or contact
condition. At contact replace the first initial positions by
$(\beta,\omega)$. In a kernel variation the moving end roots
stay at $1$ by the fast match. On the positive arc the
integration constant for \eqref{eq:Sc} has zero variation.
For a crossing this follows by differentiating at $u=r$,
where $n_x=0$. At contact use \eqref{eq:Scontact} with
$\dot\sigma=0$ on the smooth extended arc. The change from
$z$ to $u$ is regular, and $f'(u)^2 u_x^2$ and its variation
at fixed $u$ vanish at $r$. Hence
$S_C'(\alpha)\dot\alpha=0$. By \eqref{eq:Wc} and $W_{-C}'(\alpha_-)\ne0$, the minimum
$\alpha_-$ of $u_-$ also has zero variation. This minimum
corresponds to a maximum of the original negative slow arc.
The lengths now have zero variation by quadrature and
transversality at $u=1$. All passive variations vanish by
the homogeneous Neumann problem. For $C=0$ the $m$ initial
positions and one length on the quarter satisfy the $m$
zero terminal slow conditions and one crossing or contact
condition. The same argument on the positive arc applies,
and the passive end conditions are Neumann and Dirichlet.
This proves simplicity at contact and at every fixed member
on the crossing side.

\subsection{Reaching the incoming side of contact}

Take $\alpha_s$ slightly larger than $r$ in
\eqref{eq:contactA} and fix $A_s=A(\alpha_s)$, so
$|C|<A_s<A_c$. When $C<0$ choose the point close enough
that $A_s>2/3+C/r$. From this point at fixed $A_s$ we can
increase the positive saddle minimum $\alpha$ from $\alpha_s$
towards $1$. Indeed $A_s u+C-f(u)>0$ at $\alpha_s$ by
$u_{xx}(0)=S_C'(\alpha_s)/2>0$ and $f'(\alpha_s)<0$.
It stays positive for larger $u$. Thus $W_C(\alpha)$
decreases strictly to zero. For $C<0$ it stays in the range
of $W_{-C}$ by \eqref{eq:fluxgap}. The minimum $\alpha_-$ of $u_-$
also increases to $1$. For $C=0$ use the odd quarter. The
lengths tend to zero, since the acceleration of $n$ is
bounded strictly below zero near $u=1$ on both sides.
On these arcs the positive minimum and $A$ are free local
coordinates. The kernel calculation for \eqref{eq:Wc}
applies with the positive minimum fixed and the crossing
condition omitted. One may prescribe the initial first slow
position instead of the minimum since $f'(\alpha)\ne0$.

For $C<0$ the opening ends at the fraction in
\eqref{eq:thetaA} corresponding to $A_s$. Its reduced solution
for small fixed $L$ has both minima near $1$ and control
$A_s+O(L^2)$. The same two coordinates give a short connection
to $A_s$ at the actual positive minimum. To see that the
coordinate range in $A$ does not shrink here, both
$W_c'(1)$ are strictly negative at $A_s$. An ordinary
implicit solution for the second minimum therefore extends
to $\alpha=1$ for $A$ in a fixed neighborhood, with both
minima less than one for $\alpha<1$. This identifies the
small-length matches by uniqueness. For $C=0$ the opening
ends at equal lengths with odd reflection. At that joint
we use the last wave of Theorem~\ref{thm:opening} and the
next odd quarter in the same quarter problem.
Keeping the small quarter length $L/2$ fixed, increase $A$ from the
value at this end to $A_s$. The reduced mixed problem from
the cut with slow value zero is nonsingular throughout for
small $L$ by \eqref{eq:openingV} and Step~2 in the proof
of Theorem~\ref{thm:opening}. The construction is regular also
at $A=0$, using the slow positions themselves. At $A_s$ it
agrees with the quarter just constructed. Following these
saddle arcs in the direction of decreasing minimum reaches
the incoming point in both cases.

\subsection{Motion of the additional species at a crossing}

We give the sign calculation for all fixed $d_i>1$.
This also supplies the strict sign in the comparison of
contact and onset. First take $b=C=0$. Write $d=d_i$,
$X=x_f$, $a_*=\ell-X$ in \eqref{eq:arcBrown}, and
$p_*=u_x(X)$. At the point $X$ split the equation for $w_i$,
imposing a temporary Neumann condition there on each side.
Let $w_L,w_R$ be the two values at $X$. Keep the left
Neumann condition and the zero value at the cut.
Then the sign of the actual derivative at $X$ equals the
sign of $w_R-w_L$. Indeed a common derivative $s$ at $X$
adds $d\coth(X/d)s$ to the left value and
$-d\tanh(a_*/d)s$ to the right one.

For $X>0$, $d\ne3$, a particular solution is
$u/(1-d^2/9)$. Adding the homogeneous terms gives
\begin{equation}\label{eq:passivegap}
 w_R-w_L=
 \frac{d p_*\big(\tanh(a_*/d)+\coth(X/d)\big)
                       -1/\cosh(a_*/d)}
      {1-d^2/9}.
\end{equation}
Multiplication of the numerator by $\cosh(a_*/d)$ gives
$p_*/Q(1/d)-1$ for
\[
 Q(t)=t\sinh(Xt)/\cosh(\ell t).
\]
By \eqref{eq:arcBrown}, $Q(1/3)=p_*$. Also $Q(1)=p_*$
because $v_x(X)=0$ for the first inhibitor. Now
\[
 (\log Q)''=-t^{-2}-X^2/\sinh^2(Xt)-\ell^2/\cosh^2(\ell t)<0 .
\]
Hence $Q(t)>p_*$ for $1/3<t<1$ and $Q(t)<p_*$ for
$0<t<1/3$. In \eqref{eq:passivegap} the numerator and
denominator have opposite signs for $d>1$, $d\ne3$. At $d=3$
each has a simple zero, so the continuous quotient is strictly
negative there too.
At contact $X=0$ use $w_L=r$ by continuity. On the quarter
$v-u<0$ except at zero. Since
\[
 (1-d^2\p_x^2)(w_i-v)=(d^2-1)(v-u),
\]
the mixed problem gives $w_R=w_i(0)<v(0)=r$ by the strict
maximum principle, also at the Neumann end by reflection.

Now let $C\uparrow0$ along the asymmetric reduced solutions
at $b=0$, with the positive minimum converging in
$[\alpha_{\min},r]$. Write $X,\ell$ for the crossing position
and length of the limiting positive quarter, allowing $X=0$.
We claim that the opposite saddle arc approaches the reflection
with reversed sign of just the part from $X$ to $\ell$.
Thus $\ell_+\to\ell$ and $\ell_-\to\ell-X$.
In Figure~\ref{fig:signed} the arrows indicate the signed
coordinates \eqref{eq:signedcut}. The profile is given by
\eqref{eq:arcBrown} up to the cut, followed by its odd reflection
only up to $2\ell-X$. The bars below the curve indicate the
intervals for the temporary Neumann problems.

\begin{figure}[!htbp]
 \centering
% BEGIN paper/signed-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,inner sep=1.5pt]
 % Physical positions in the limit of the asymmetric reduced construction.
 % Source from (15.5) at A=3/4, on 0 <= x <= 2 ell-X.
 \pgfmathsetmacro{\aval}{sqrt(5/24)}
 \pgfmathsetmacro{\rf}{sqrt(1/3)}
 \pgfmathsetmacro{\arch}{ln((1+sqrt(1-\aval*\aval))/\aval)}
 \pgfmathsetmacro{\xf}{ln((\rf+sqrt(1/3-\aval*\aval))/\aval)/\arch}
 \pgfmathsetmacro{\cx}{6.6*\xf}
 \pgfmathsetmacro{\rx}{13.2-\cx}
 \node[anchor=west] at (-.12,2.58) {\textbf{Limiting source for $w_i$}\qquad $A=3/4$\qquad
   $x$ increases to the right};
 \draw[->,thick] (0,1.67)--(6.52,1.67) node[midway,above] {$Y_+$\quad $\ell_+\to\ell$};
 \draw[->,thick] (\rx,1.67)--(6.68,1.67) node[midway,above] {$Y_-$\quad $\ell_-\to\ell-X$};
 \draw[black!68,->,thin] (0,0)--(13.64,0) node[right] {$x$};
 \draw[black!68,->,thin] (0,-1.28)--(0,1.40) node[left] {$u$};
 \draw[reflected] (\cx,1.32)--(\cx,-1.93) (\rx,1.48)--(\rx,-1.93);
 \draw[foldlevel] (0,{1.23*\rf}) node[left,black] {$r$}--(\cx,{1.23*\rf});
 \draw[foldlevel] (6.6,{-1.23*\rf})--(\rx,{-1.23*\rf}) node[right,black] {$-r$};
 \draw[elliptic] plot[domain=0:36,samples=37,variable=\t]
     ({6.6*(\xf*(\t/36))},{1.23*\aval*cosh(\arch*(\xf*(\t/36)))});
 \draw[saddle] plot[domain=0:40,samples=41,variable=\t]
     ({6.6*(\xf+(1-\xf)*(\t/40))},{1.23*\aval*cosh(\arch*(\xf+(1-\xf)*(\t/40)))});
 \draw[saddle] plot[domain=0:40,samples=41,variable=\t]
     ({13.2-6.6*(\xf+(1-\xf)*(\t/40))},{-1.23*\aval*cosh(\arch*(\xf+(1-\xf)*(\t/40)))});
 \pic at (\cx,{1.23*\rf}) {slowturn};
 \draw[fast] (6.6,1.23)--(6.6,-1.23);
 \draw[fast,->] (6.6,.55)--(6.6,.29);
 \pic at (6.6,0) {cutmark};
 \node[below left] at (6.58,-.01) {cut};
 \node[above,fill=white] at (\cx,1.04) {crossing};
 \node[above,fill=white] at (\rx,.45) {end};
 \draw[reflected] (13.2,.12)--(13.2,-.12);
 \foreach \xx/\lab in {0/0,\cx/X,6.6/\ell,\rx/{2\ell-X},13.2/{2\ell}} {
    \node[fill=white] at (\xx,-1.56) {$\lab$};}
 \draw[dimline] (0,-2.0)--(\cx-.04,-2.0)
        node[midway,below=2pt] {$w_L$ at $X$};
 \draw[dimline] (\cx+.04,-2.0)--(\rx,-2.0)
        node[midway,below=2pt] {$w_R$ at $X$, zero at $\ell$};
 \draw[decorate,decoration={brace,amplitude=4pt}] (\rx,.30)--(13.2,.30)
    node[midway,above=6pt,align=center] {length $X$\\odd case only};
\end{tikzpicture}%
% END paper/signed-figure.tex
 \caption{Signed distances and the two Neumann problems
 in the limit $C\uparrow0$ at $b=0$.}\label{fig:signed}
\end{figure}

By \eqref{eq:fluxgap} the opposite minimum tends to $r$.
For the speed on that arc,
\[
 u_x^2=\frac{2}{f'(u)^2}\int_{\alpha_-}^u
                 (-f'(y))(Ay-C-f(y))\dd y\ \ge c_0(u-\alpha_-)
\]
with a uniform $c_0>0$. Indeed $-f'(y)\asymp y-r$ and
$Ay-C-f(y)\ge c_1(y-r)$ for $A\ge A_c$.
The integrable bound in the length quadrature gives convergence
to the asserted outer portion by \eqref{eq:Sc}, also at
$\alpha=r$. Profiles converge in normalized distance by
monotonicity and convergence of the quadratures. The positive
arc converges by \eqref{eq:contactA} and $S_C'>0$.
In physical order the limiting source for $w_i$ on
$[X,2\ell-X]$ is odd about the cut at $\ell$. In fact the two
outer portions agree up to reflection and sign. By uniqueness,
the solution with temporary Neumann data at $X$ and $2\ell-X$
is also odd about $\ell$. Its restriction to $[X,\ell]$ thus
has value zero at $\ell$ and value $w_R$ at $X$, just as in
the mixed problem used for \eqref{eq:passivegap}.
The zero at $\ell$ belongs to this split solution.
For the actual $w_i$ we must match the two values at $X$ by
restoring a common derivative there.

The separated Neumann problems depend continuously on the
lengths and sources. On a vanishing left interval the value
converges to the source at the reflection by comparison
with its maximum and minimum. By compactness the strict
gap persists for all small negative $C$, including contact.
At fixed $C\le0$ it also persists under the small feedback
perturbations below. In particular at contact $w_i(0)<r$.

\subsection{Persistence and return to the original kinetic value}

We complete the proof, keeping the order of the small
parameters explicit. Smooth perturbations below mean changes
in the $C^\infty$ topology on compact neighborhoods of the
states and parameters used, up to $\delta=0$.

\begin{proof}[Proof of Theorem~\ref{thm:cubicpath}]
\partproof{1}
At fixed $C\le0$ the calculations at $b=0$ give all tests in
Definition~\ref{def:route}. The initial equilibrium calculation
extends to small $b$ by replacing $A$ by $A+\sum b_i$ in
\eqref{eq:eqcurve}. Condition \eqref{eq:hurwitz} follows
as in the proof of Theorem~\ref{thm:Brown}(2), with
$A_0=2/3-C/r-\sum b_i$. The equal-potential calculation
likewise replaces $A$ in \eqref{eq:thetaA} by $A+\sum b_i$.
In particular the derivative after division at $C=0$
remains nonzero. The nonsingularity of the slow acceleration
on the saddle equilibria also follows directly, since its
matrix is
\[
 \diag(1,d_2^{-2},\ldots,d_m^{-2})
          \big(I-\mathbf 1 (A,b_2,\ldots,b_m)/f'(q)\big)
\]
with $A+\sum b_i\ge0$ and $\mathbf 1$ the column of ones.

The simple contact test at prescribed $A$ persists by
Lemma~\ref{lem:contactsolve} and the implicit function theorem.
The initial $\beta$ decreases through zero with increasing
$A$ by \eqref{eq:contactA}. Write $A_c(b,C)$ for the continued
zero of $\beta$. For some fixed small $\varepsilon>0$,
Theorem~\ref{thm:contact} applies across
$|A-A_c(b,C)|\le\varepsilon$ for small $b$. On the
crossing side its reduced zeros are simple in the ordinary
matching problem by Corollary~\ref{cor:rankcontact}.
From a fixed overlap there up to the top of $I$, the compact
family of simple separated zeros persists by
Theorem~\ref{thm:matching}. The sign of $(w_i)_x$ follows
from $w_R-w_L<0$ in Section~\ref{sec:connectcubic}.5. On the incoming side take
a fixed $A_s$ inside the contact neighborhood below contact.
The compact saddle paths persist by the same simple-zero
argument. For the small-length connections we use $W_c'(1)<0$ for
$c=\pm C$ in Section~\ref{sec:connectcubic}.4 when $C<0$,
and the mixed problem there when $C=0$. More explicitly, at small lengths
the mixed problems with prescribed cut value have outputs
smooth in the two lengths down to zero at $\delta=0$.
The mean and momentum equations at fixed $A_s$ for $C<0$
have invertible derivative in the slow cut value and
$\theta$ by \eqref{eq:thetaA}, since $A_s>0$. Thus the
small-length path continues at fixed $A_s$ to a fixed
positive length where it overlaps the compact saddle path.
At the opening end one can vary $A$ near $A_s$ in these
same equations. This avoids any requirement that a small
perturbation be chosen after $L$.

Applying Theorem~\ref{thm:connect} joins the asserted
families. Each terminal half-period has just one zero of
$u$, at a transverse cut. This follows from the strict
signs on the slow arcs and the monotone limiting half
fronts with their layer expansions. Even extension has
two simple zeros in a period with opposite derivatives,
so this period is least. The symmetric reduced family
coincides with that in Theorem~\ref{thm:Brown} on $I$
by continuation of the same simple zeros. We can use its observation convention or interpolate
by \eqref{eq:join} at the terminal return to reach its
selected waves.

\partproof{2}
The reduced contact value $A_c(b,C)$ and the limiting
positive-state Turing threshold $A_0$ agree in
\eqref{eq:eqcurve} at $b=0$.
At contact $u(0)=r$ and $(f(u))_{xx}(0)=0$. By
\eqref{eq:effective} with the additional term $-C$,
\begin{equation}\label{eq:gapcontact}
 A_c(b,C)-A_0=
     \sum_i b_i(1-d_i^{-2})\big(1-w_i(0)/r\big),
 \qquad A_0=2/3-C/r-\sum_i b_i .
\end{equation}
Every multiplier of $b_i$ is positive, including on the
asymmetric branch. For negative $b_i$ there is a strict
gap $A_c(b,C)<A_0$. Keep these $b_i$ fixed. Theorem~\ref{thm:turing}
gives $A_T(\delta)\to A_0$ since the crossing in
\eqref{eq:eqcurve} is transverse. A closed neighborhood of
$A_0$ in the open gap between $A_c(b,C)$ and $\min I$
has simple separated matching. We may use a compact
outgoing family starting below this neighborhood,
by Corollary~\ref{cor:rankcontact}. Thus the path can
reach the precise value $A_T(\delta)$ for each small
$\delta$. On the equilibrium and opening curves
$A\ge -C-\sum b_i>0$. Take $L$ small, $T$ large and
then $\delta$ small to preserve this sign. The remaining
compact paths also have $A>0$. For $C<0$ the same argument
applies in (1) for either sign if $|b|$ is sufficiently
small compared with $|C|$.

\partproof{3}
The strict inequalities, transversalities and compact
simple-zero paths used above persist under small smooth
perturbations, as we detail here. At the equilibrium fold
$\gamma>0$ and the compact finite-mode conditions persist.
For the unbounded range of squared wavenumbers $r'$,
\eqref{eq:disp} at $a=\delta=0$ first gives $z=O(1/r')$
for any root with $\Re z\ge0$ and then
$z=-\gamma/r'+O(1/(r')^2)$, uniformly. The small frozen
return near the fold follows by the scaling in the proof of
Theorem~\ref{thm:pulse}. The simple turning point persists
on compact interior portions of the equilibrium curve.
Near equality of potentials the strict saddle maxima,
transverse equality and strict potential inequalities
between the saddles give the same returning orbit on
the required side. The perturbed opening begins on this
equilibrium curve by uniqueness of \eqref{eq:opening}
at zero fraction. In the odd case the quotient is smooth
for the perturbed data because the numerator is still
zero at equal lengths.

For clarity about uniform neighborhoods, consider any
sequence of smooth perturbations converging to the data
just tested. The contraction and derivative estimates in
Lemma~\ref{lem:contactsolve} hold on common small intervals.
The coefficients in Lemma~\ref{lem:contactapprox} have
uniform bounds at each fixed order, so we may use common
cutoffs. If the inverse estimate failed on every common
neighborhood along a subsequence, the proof of
Proposition~\ref{prop:contactinverse} with the converging
coefficients would give the same contradiction at the
limiting contact. We may therefore choose fixed ordinary
overlap points on both sides. The compact saddle and
crossing families between overlap points persist with
their derivatives, and near zero length the mixed problem
and the derivative in $\theta$ used in (1) are uniform.
The regular families can be joined at slightly changed
end data by \eqref{eq:join} in the common free coordinates. This proves
persistence in the stated topology. For the last assertion
in (3) the strict gap for the fixed coefficients persists
by continuity of both contact and equilibrium fold.
\end{proof}

\par\noindent\textbf{Profiles and velocities near the terminal return.}\enspace
Two linear combinations of the slow variables distinguish
tangency from zero velocity. Fix small $C<0$ and then sufficiently
small $b_i<0$ as in Theorem~\ref{thm:cubicpath}(2). In the
direction from the positive reflection to the cut put
\[
 W=\sum_{i=2}^m b_i w_i,\qquad M=A v+W+C .
\]
At the positive crossing of the reduced return $M=f(u)$
and
\[
 W_x>0,\qquad M_x=0,\qquad M_{xx}=-6r u_x^2<0 .
\]
Indeed each $(w_i)_x<0$ there, and $u_x\ne0$ by regularity.
Thus the curve in $(W,M)$ has a nonzero tangent along
the fold line $M=f(r)$. The horizontal motion would be
lost in a plot of $M$ alone.

Figures~\ref{fig:profiles} and \ref{fig:projection} illustrate
the distinction between this reduced geometry and the
diffusive equations. Take $m=2$, $d_2=5$, $C=-0.025$,
$b_2=-0.018$ and $\delta=1/320$. Solving the stationary
dispersion and its wavenumber derivative at the positive
equilibrium gives $A_T\simeq0.72985943$. For each of
$10^3(A-A_T)=-24,-12,0,25$ we solved the two signed
problems by cubic collocation with both lengths free, using
\eqref{eq:signedcut} at the cut and zero derivatives at the
two reflections.
To choose one observation we used the additional numerical
condition, with $a_*=u_+(0)$,
\[
 F(0)=-\delta^2
 \left(\frac{a_*}{9}
       -\frac{C(a_*+3r)}{9(a_*+r)^3}\right)
\]
at the positive reflection. This choice of curvature
need not agree with the selected solution of
Theorem~\ref{thm:matching}.

For these profiles and the contact comparison in
Section~\ref{sec:boundary} we used SciPy's \texttt{solve\_bvp}
on $0\le s\le1$. For refinement index $k=1,2$ we combined
$k\max(135,\lceil1.6 L_*/\delta\rceil)$ uniform subintervals
with $160k$ uniform subintervals in the last $25\delta/L_*$
of the domain, where $L_*=3\arcosh(1/r)$. We merged knots
within $10^{-11}$. The residual and boundary tolerances
were $10^{-6}/k^2$ and $2\cdot10^{-12}$, respectively.

% BEGIN paper/profile-points.tex
% Positive-diffusion samples from checks/profile_points.py.
\def\plotCircleSample{%
(-24.0000000,0.5947641)}
\def\plotCircleProfile{%
(-1.3400000,0.6592001) (-1.3132000,0.6566044) (-1.2864000,0.6540644)
(-1.2596000,0.6515798) (-1.2328000,0.6491505) (-1.2060000,0.6467764)
(-1.1792000,0.6444572) (-1.1524000,0.6421927) (-1.1256000,0.6399829)
(-1.0988000,0.6378276) (-1.0720000,0.6357265) (-1.0452000,0.6336795)
(-1.0184000,0.6316866) (-0.9916000,0.6297474) (-0.9648000,0.6278620)
(-0.9380000,0.6260301) (-0.9112000,0.6242516) (-0.8844000,0.6225264)
(-0.8576000,0.6208543) (-0.8308000,0.6192352) (-0.8040000,0.6176691)
(-0.7772000,0.6161557) (-0.7504000,0.6146950) (-0.7236000,0.6132868)
(-0.6968000,0.6119310) (-0.6700000,0.6106276) (-0.6432000,0.6093764)
(-0.6164000,0.6081772) (-0.5896000,0.6070301) (-0.5628000,0.6059349)
(-0.5360000,0.6048915) (-0.5092000,0.6038998) (-0.4824000,0.6029597)
(-0.4556000,0.6020711) (-0.4288000,0.6012339) (-0.4020000,0.6004481)
(-0.3752000,0.5997135) (-0.3484000,0.5990300) (-0.3216000,0.5983977)
(-0.2948000,0.5978162) (-0.2680000,0.5972857) (-0.2412000,0.5968060)
(-0.2144000,0.5963770) (-0.1876000,0.5959987) (-0.1608000,0.5956709)
(-0.1340000,0.5953937) (-0.1072000,0.5951670) (-0.0804000,0.5949907)
(-0.0536000,0.5948648) (-0.0268000,0.5947893) (0.0000000,0.5947641)
(0.0268000,0.5947893) (0.0536000,0.5948648) (0.0804000,0.5949907)
(0.1072000,0.5951670) (0.1340000,0.5953937) (0.1608000,0.5956709)
(0.1876000,0.5959987) (0.2144000,0.5963770) (0.2412000,0.5968060)
(0.2680000,0.5972857) (0.2948000,0.5978162) (0.3216000,0.5983977)
(0.3484000,0.5990300) (0.3752000,0.5997135) (0.4020000,0.6004481)
(0.4288000,0.6012339) (0.4556000,0.6020711) (0.4824000,0.6029597)
(0.5092000,0.6038998) (0.5360000,0.6048915) (0.5628000,0.6059349)
(0.5896000,0.6070301) (0.6164000,0.6081772) (0.6432000,0.6093764)
(0.6700000,0.6106276) (0.6968000,0.6119310) (0.7236000,0.6132868)
(0.7504000,0.6146950) (0.7772000,0.6161557) (0.8040000,0.6176691)
(0.8308000,0.6192352) (0.8576000,0.6208543) (0.8844000,0.6225264)
(0.9112000,0.6242516) (0.9380000,0.6260301) (0.9648000,0.6278620)
(0.9916000,0.6297474) (1.0184000,0.6316866) (1.0452000,0.6336795)
(1.0720000,0.6357265) (1.0988000,0.6378276) (1.1256000,0.6399829)
(1.1524000,0.6421927) (1.1792000,0.6444572) (1.2060000,0.6467764)
(1.2328000,0.6491505) (1.2596000,0.6515798) (1.2864000,0.6540644)
(1.3132000,0.6566044) (1.3400000,0.6592001)}
\def\plotCircleMarks{%
(-0.9648000,0.6278620) (0.0000000,0.5947641) (0.9648000,0.6278620)}
\def\plotSquareSample{%
(-12.0000000,0.5806845)}
\def\plotSquareProfile{%
(-1.3400000,0.6440602) (-1.3132000,0.6415097) (-1.2864000,0.6390137)
(-1.2596000,0.6365721) (-1.2328000,0.6341847) (-1.2060000,0.6318513)
(-1.1792000,0.6295718) (-1.1524000,0.6273460) (-1.1256000,0.6251738)
(-1.0988000,0.6230549) (-1.0720000,0.6209892) (-1.0452000,0.6189767)
(-1.0184000,0.6170170) (-0.9916000,0.6151101) (-0.9648000,0.6132559)
(-0.9380000,0.6114542) (-0.9112000,0.6097049) (-0.8844000,0.6080078)
(-0.8576000,0.6063629) (-0.8308000,0.6047699) (-0.8040000,0.6032289)
(-0.7772000,0.6017397) (-0.7504000,0.6003021) (-0.7236000,0.5989161)
(-0.6968000,0.5975816) (-0.6700000,0.5962985) (-0.6432000,0.5950667)
(-0.6164000,0.5938860) (-0.5896000,0.5927565) (-0.5628000,0.5916780)
(-0.5360000,0.5906504) (-0.5092000,0.5896737) (-0.4824000,0.5887478)
(-0.4556000,0.5878726) (-0.4288000,0.5870481) (-0.4020000,0.5862741)
(-0.3752000,0.5855507) (-0.3484000,0.5848778) (-0.3216000,0.5842552)
(-0.2948000,0.5836830) (-0.2680000,0.5831610) (-0.2412000,0.5826891)
(-0.2144000,0.5822674) (-0.1876000,0.5818956) (-0.1608000,0.5815738)
(-0.1340000,0.5813017) (-0.1072000,0.5810793) (-0.0804000,0.5809065)
(-0.0536000,0.5807831) (-0.0268000,0.5807091) (0.0000000,0.5806845)
(0.0268000,0.5807091) (0.0536000,0.5807831) (0.0804000,0.5809065)
(0.1072000,0.5810793) (0.1340000,0.5813017) (0.1608000,0.5815738)
(0.1876000,0.5818956) (0.2144000,0.5822674) (0.2412000,0.5826891)
(0.2680000,0.5831610) (0.2948000,0.5836830) (0.3216000,0.5842552)
(0.3484000,0.5848778) (0.3752000,0.5855507) (0.4020000,0.5862741)
(0.4288000,0.5870481) (0.4556000,0.5878726) (0.4824000,0.5887478)
(0.5092000,0.5896737) (0.5360000,0.5906504) (0.5628000,0.5916780)
(0.5896000,0.5927565) (0.6164000,0.5938860) (0.6432000,0.5950667)
(0.6700000,0.5962985) (0.6968000,0.5975816) (0.7236000,0.5989161)
(0.7504000,0.6003021) (0.7772000,0.6017397) (0.8040000,0.6032289)
(0.8308000,0.6047699) (0.8576000,0.6063629) (0.8844000,0.6080078)
(0.9112000,0.6097049) (0.9380000,0.6114542) (0.9648000,0.6132559)
(0.9916000,0.6151101) (1.0184000,0.6170170) (1.0452000,0.6189767)
(1.0720000,0.6209892) (1.0988000,0.6230549) (1.1256000,0.6251738)
(1.1524000,0.6273460) (1.1792000,0.6295718) (1.2060000,0.6318513)
(1.2328000,0.6341847) (1.2596000,0.6365721) (1.2864000,0.6390137)
(1.3132000,0.6415097) (1.3400000,0.6440602)}
\def\plotSquareMarks{%
(-0.9648000,0.6132559) (0.0000000,0.5806845) (0.9648000,0.6132559)}
\def\plotTriangleSample{%
(0.0000000,0.5662172)}
\def\plotTriangleProfile{%
(-1.3400000,0.6285443) (-1.3132000,0.6260407) (-1.2864000,0.6235905)
(-1.2596000,0.6211937) (-1.2328000,0.6188499) (-1.2060000,0.6165590)
(-1.1792000,0.6143208) (-1.1524000,0.6121353) (-1.1256000,0.6100022)
(-1.0988000,0.6079213) (-1.0720000,0.6058926) (-1.0452000,0.6039158)
(-1.0184000,0.6019909) (-0.9916000,0.6001177) (-0.9648000,0.5982960)
(-0.9380000,0.5965257) (-0.9112000,0.5948068) (-0.8844000,0.5931390)
(-0.8576000,0.5915223) (-0.8308000,0.5899565) (-0.8040000,0.5884415)
(-0.7772000,0.5869773) (-0.7504000,0.5855636) (-0.7236000,0.5842005)
(-0.6968000,0.5828878) (-0.6700000,0.5816254) (-0.6432000,0.5804132)
(-0.6164000,0.5792511) (-0.5896000,0.5781391) (-0.5628000,0.5770771)
(-0.5360000,0.5760651) (-0.5092000,0.5751031) (-0.4824000,0.5741909)
(-0.4556000,0.5733282) (-0.4288000,0.5725147) (-0.4020000,0.5717507)
(-0.3752000,0.5710365) (-0.3484000,0.5703722) (-0.3216000,0.5697573)
(-0.2948000,0.5691912) (-0.2680000,0.5686743) (-0.2412000,0.5682073)
(-0.2144000,0.5677898) (-0.1876000,0.5674210) (-0.1608000,0.5671011)
(-0.1340000,0.5668309) (-0.1072000,0.5666102) (-0.0804000,0.5664381)
(-0.0536000,0.5663149) (-0.0268000,0.5662414) (0.0000000,0.5662172)
(0.0268000,0.5662414) (0.0536000,0.5663149) (0.0804000,0.5664381)
(0.1072000,0.5666102) (0.1340000,0.5668309) (0.1608000,0.5671011)
(0.1876000,0.5674210) (0.2144000,0.5677898) (0.2412000,0.5682073)
(0.2680000,0.5686743) (0.2948000,0.5691912) (0.3216000,0.5697573)
(0.3484000,0.5703722) (0.3752000,0.5710365) (0.4020000,0.5717507)
(0.4288000,0.5725147) (0.4556000,0.5733282) (0.4824000,0.5741909)
(0.5092000,0.5751031) (0.5360000,0.5760651) (0.5628000,0.5770771)
(0.5896000,0.5781391) (0.6164000,0.5792511) (0.6432000,0.5804132)
(0.6700000,0.5816254) (0.6968000,0.5828878) (0.7236000,0.5842005)
(0.7504000,0.5855636) (0.7772000,0.5869773) (0.8040000,0.5884415)
(0.8308000,0.5899565) (0.8576000,0.5915223) (0.8844000,0.5931390)
(0.9112000,0.5948068) (0.9380000,0.5965257) (0.9648000,0.5982960)
(0.9916000,0.6001177) (1.0184000,0.6019909) (1.0452000,0.6039158)
(1.0720000,0.6058926) (1.0988000,0.6079213) (1.1256000,0.6100022)
(1.1524000,0.6121353) (1.1792000,0.6143208) (1.2060000,0.6165590)
(1.2328000,0.6188499) (1.2596000,0.6211937) (1.2864000,0.6235905)
(1.3132000,0.6260407) (1.3400000,0.6285443)}
\def\plotTriangleMarks{%
(-0.9648000,0.5982960) (0.0000000,0.5662172) (0.9648000,0.5982960)}
\def\plotFullTrace{%
(-4.5862364,-0.8037423) (-4.5475227,-0.8040062) (-4.5088090,-0.8047965)
(-4.4700953,-0.8061090) (-4.4313817,-0.8079367) (-4.3926680,-0.8102703)
(-4.3539543,-0.8130981) (-4.3152406,-0.8164069) (-4.2765269,-0.8201819)
(-4.2378133,-0.8244073) (-4.1990996,-0.8290667) (-4.1603859,-0.8341432)
(-4.1216722,-0.8396201) (-4.0829585,-0.8454808) (-4.0442449,-0.8517091)
(-4.0055312,-0.8582895) (-3.9668175,-0.8652073) (-3.9281038,-0.8724485)
(-3.8893901,-0.8800002) (-3.8506764,-0.8878501) (-3.8119628,-0.8959871)
(-3.7732491,-0.9044010) (-3.7345354,-0.9130824) (-3.6958217,-0.9220228)
(-3.6571080,-0.9312145) (-3.6183944,-0.9406507) (-3.5796807,-0.9503251)
(-3.5409670,-0.9602324) (-3.5022533,-0.9703677) (-3.4635396,-0.9807267)
(-3.4248260,-0.9913041) (-3.4242010,-0.9914762) (-3.4235760,-0.9916481)
(-3.4229510,-0.9918199) (-3.4223260,-0.9919915) (-3.4217010,-0.9921627)
(-3.4210760,-0.9923335) (-3.4204510,-0.9925037) (-3.4198260,-0.9926730)
(-3.4192010,-0.9928412) (-3.4185760,-0.9930079) (-3.4179510,-0.9931726)
(-3.4173260,-0.9933347) (-3.4167010,-0.9934932) (-3.4160760,-0.9936470)
(-3.4154510,-0.9937945) (-3.4148260,-0.9939337) (-3.4142010,-0.9940619)
(-3.4135760,-0.9941754) (-3.4129510,-0.9942697) (-3.4123260,-0.9943382)
(-3.4117010,-0.9943728) (-3.4110760,-0.9943624) (-3.4104510,-0.9942923)
(-3.4098260,-0.9941433) (-3.4092010,-0.9938897) (-3.4085760,-0.9934976)
(-3.4079510,-0.9929223) (-3.4073260,-0.9921045) (-3.4067010,-0.9909661)
(-3.4060760,-0.9894038) (-3.4054510,-0.9872816) (-3.4048260,-0.9844209)
(-3.4042010,-0.9805873) (-3.4035760,-0.9754745) (-3.4029510,-0.9686844)
(-3.4023260,-0.9597023) (-3.4017010,-0.9478691) (-3.4010760,-0.9323497)
(-3.4004510,-0.9121031) (-3.3998260,-0.8858580) (-3.3992010,-0.8521069)
(-3.3985760,-0.8091340) (-3.3979510,-0.7550992) (-3.3973260,-0.6882042)
(-3.3967010,-0.6069579) (-3.3960760,-0.5105374) (-3.3954510,-0.3991950)
(-3.3948260,-0.2746054) (-3.3942010,-0.1400060) (-3.3935760,0.0000000)
(-3.3929510,0.1400060) (-3.3923260,0.2746053) (-3.3917010,0.3991949)
(-3.3910760,0.5105373) (-3.3904510,0.6069577) (-3.3898260,0.6882039)
(-3.3892010,0.7550988) (-3.3885760,0.8091335) (-3.3879510,0.8521063)
(-3.3873260,0.8858573) (-3.3867010,0.9121023) (-3.3860760,0.9323488)
(-3.3854510,0.9478681) (-3.3848260,0.9597012) (-3.3842010,0.9686831)
(-3.3835760,0.9754730) (-3.3829510,0.9805856) (-3.3823260,0.9844190)
(-3.3817010,0.9872795) (-3.3810760,0.9894014) (-3.3804510,0.9909635)
(-3.3798260,0.9921018) (-3.3792010,0.9929193) (-3.3785760,0.9934943)
(-3.3779510,0.9938861) (-3.3773260,0.9941394) (-3.3767010,0.9942881)
(-3.3760760,0.9943579) (-3.3754510,0.9943680) (-3.3748260,0.9943330)
(-3.3742010,0.9942641) (-3.3735760,0.9941695) (-3.3729510,0.9940556)
(-3.3723260,0.9939270) (-3.3717010,0.9937874) (-3.3710760,0.9936394)
(-3.3704510,0.9934852) (-3.3698260,0.9933263) (-3.3692010,0.9931638)
(-3.3685760,0.9929986) (-3.3679510,0.9928314) (-3.3673260,0.9926627)
(-3.3667010,0.9924928) (-3.3660760,0.9923222) (-3.3654510,0.9921508)
(-3.3648260,0.9919791) (-3.3642010,0.9918070) (-3.3635760,0.9916346)
(-3.3629510,0.9914621) (-3.3623260,0.9912894) (-3.3174949,0.9789839)
(-3.2726639,0.9669007) (-3.2278329,0.9550387) (-3.1830019,0.9433955)
(-3.1381709,0.9319684) (-3.0933399,0.9207551) (-3.0485089,0.9097532)
(-3.0036778,0.8989603) (-2.9588468,0.8883740) (-2.9140158,0.8779922)
(-2.8691848,0.8678126) (-2.8243538,0.8578330) (-2.7795228,0.8480514)
(-2.7346918,0.8384655) (-2.6898608,0.8290735) (-2.6450297,0.8198733)
(-2.6001987,0.8108630) (-2.5553677,0.8020406) (-2.5105367,0.7934044)
(-2.4657057,0.7849524) (-2.4208747,0.7766828) (-2.3760437,0.7685941)
(-2.3312127,0.7606843) (-2.2863816,0.7529520) (-2.2415506,0.7453954)
(-2.1967196,0.7380130) (-2.1518886,0.7308033) (-2.1070576,0.7237647)
(-2.0622266,0.7168958) (-2.0173956,0.7101951) (-1.9725646,0.7036612)
(-1.9277335,0.6972929) (-1.8829025,0.6910887) (-1.8380715,0.6850474)
(-1.7932405,0.6791677) (-1.7484095,0.6734484) (-1.7035785,0.6678884)
(-1.6587475,0.6624865) (-1.6139165,0.6572416) (-1.5690854,0.6521526)
(-1.5242544,0.6472184) (-1.4794234,0.6424381) (-1.4345924,0.6378107)
(-1.3897614,0.6333352) (-1.3449304,0.6290107) (-1.3000994,0.6248363)
(-1.2552684,0.6208112) (-1.2104373,0.6169346) (-1.1656063,0.6132057)
(-1.1207753,0.6096237) (-1.0759443,0.6061879) (-1.0311133,0.6028976)
(-0.9862823,0.5997521) (-0.9414513,0.5967508) (-0.8966203,0.5938931)
(-0.8517892,0.5911785) (-0.8069582,0.5886063) (-0.7621272,0.5861760)
(-0.7172962,0.5838872) (-0.6724652,0.5817394) (-0.6276342,0.5797321)
(-0.5828032,0.5778650) (-0.5379722,0.5761379) (-0.4931411,0.5745505)
(-0.4483101,0.5731020) (-0.4034791,0.5717915) (-0.3586481,0.5706203)
(-0.3138171,0.5695879) (-0.2689861,0.5686925) (-0.2241551,0.5679361)
(-0.1793241,0.5673169) (-0.1344930,0.5668355) (-0.0896620,0.5664921)
(-0.0448310,0.5662854) (0.0000000,0.5662172) (0.0448310,0.5662854)
(0.0896620,0.5664921) (0.1344930,0.5668355) (0.1793241,0.5673169)
(0.2241551,0.5679361) (0.2689861,0.5686925) (0.3138171,0.5695879)
(0.3586481,0.5706203) (0.4034791,0.5717915) (0.4483101,0.5731020)
(0.4931411,0.5745505) (0.5379722,0.5761379) (0.5828032,0.5778650)
(0.6276342,0.5797321) (0.6724652,0.5817394) (0.7172962,0.5838872)
(0.7621272,0.5861760) (0.8069582,0.5886063) (0.8517892,0.5911785)
(0.8966203,0.5938931) (0.9414513,0.5967508) (0.9862823,0.5997521)
(1.0311133,0.6028976) (1.0759443,0.6061879) (1.1207753,0.6096237)
(1.1656063,0.6132057) (1.2104373,0.6169346) (1.2552684,0.6208112)
(1.3000994,0.6248363) (1.3449304,0.6290107) (1.3897614,0.6333352)
(1.4345924,0.6378107) (1.4794234,0.6424381) (1.5242544,0.6472184)
(1.5690854,0.6521526) (1.6139165,0.6572416) (1.6587475,0.6624865)
(1.7035785,0.6678884) (1.7484095,0.6734484) (1.7932405,0.6791677)
(1.8380715,0.6850474) (1.8829025,0.6910887) (1.9277335,0.6972929)
(1.9725646,0.7036612) (2.0173956,0.7101951) (2.0622266,0.7168958)
(2.1070576,0.7237647) (2.1518886,0.7308033) (2.1967196,0.7380130)
(2.2415506,0.7453954) (2.2863816,0.7529520) (2.3312127,0.7606843)
(2.3760437,0.7685941) (2.4208747,0.7766828) (2.4657057,0.7849524)
(2.5105367,0.7934044) (2.5553677,0.8020406) (2.6001987,0.8108630)
(2.6450297,0.8198733) (2.6898608,0.8290735) (2.7346918,0.8384655)
(2.7795228,0.8480514) (2.8243538,0.8578330) (2.8691848,0.8678126)
(2.9140158,0.8779922) (2.9588468,0.8883740) (3.0036778,0.8989603)
(3.0485089,0.9097532) (3.0933399,0.9207551) (3.1381709,0.9319684)
(3.1830019,0.9433955) (3.2278329,0.9550387) (3.2726639,0.9669007)
(3.3174949,0.9789839) (3.3623260,0.9912894) (3.3629510,0.9914621)
(3.3635760,0.9916346) (3.3642010,0.9918070) (3.3648260,0.9919791)
(3.3654510,0.9921508) (3.3660760,0.9923222) (3.3667010,0.9924928)
(3.3673260,0.9926627) (3.3679510,0.9928314) (3.3685760,0.9929986)
(3.3692010,0.9931638) (3.3698260,0.9933263) (3.3704510,0.9934852)
(3.3710760,0.9936394) (3.3717010,0.9937874) (3.3723260,0.9939270)
(3.3729510,0.9940556) (3.3735760,0.9941695) (3.3742010,0.9942641)
(3.3748260,0.9943330) (3.3754510,0.9943680) (3.3760760,0.9943579)
(3.3767010,0.9942881) (3.3773260,0.9941394) (3.3779510,0.9938861)
(3.3785760,0.9934943) (3.3792010,0.9929193) (3.3798260,0.9921018)
(3.3804510,0.9909635) (3.3810760,0.9894014) (3.3817010,0.9872795)
(3.3823260,0.9844190) (3.3829510,0.9805856) (3.3835760,0.9754730)
(3.3842010,0.9686831) (3.3848260,0.9597012) (3.3854510,0.9478681)
(3.3860760,0.9323488) (3.3867010,0.9121023) (3.3873260,0.8858573)
(3.3879510,0.8521063) (3.3885760,0.8091335) (3.3892010,0.7550988)
(3.3898260,0.6882039) (3.3904510,0.6069577) (3.3910760,0.5105373)
(3.3917010,0.3991949) (3.3923260,0.2746053) (3.3929510,0.1400060)
(3.3935760,0.0000000) (3.3942010,-0.1400060) (3.3948260,-0.2746054)
(3.3954510,-0.3991950) (3.3960760,-0.5105374) (3.3967010,-0.6069579)
(3.3973260,-0.6882042) (3.3979510,-0.7550992) (3.3985760,-0.8091340)
(3.3992010,-0.8521069) (3.3998260,-0.8858580) (3.4004510,-0.9121031)
(3.4010760,-0.9323497) (3.4017010,-0.9478691) (3.4023260,-0.9597023)
(3.4029510,-0.9686844) (3.4035760,-0.9754745) (3.4042010,-0.9805873)
(3.4048260,-0.9844209) (3.4054510,-0.9872816) (3.4060760,-0.9894038)
(3.4067010,-0.9909661) (3.4073260,-0.9921045) (3.4079510,-0.9929223)
(3.4085760,-0.9934976) (3.4092010,-0.9938897) (3.4098260,-0.9941433)
(3.4104510,-0.9942923) (3.4110760,-0.9943624) (3.4117010,-0.9943728)
(3.4123260,-0.9943382) (3.4129510,-0.9942697) (3.4135760,-0.9941754)
(3.4142010,-0.9940619) (3.4148260,-0.9939337) (3.4154510,-0.9937945)
(3.4160760,-0.9936470) (3.4167010,-0.9934932) (3.4173260,-0.9933347)
(3.4179510,-0.9931726) (3.4185760,-0.9930079) (3.4192010,-0.9928412)
(3.4198260,-0.9926730) (3.4204510,-0.9925037) (3.4210760,-0.9923335)
(3.4217010,-0.9921627) (3.4223260,-0.9919915) (3.4229510,-0.9918199)
(3.4235760,-0.9916481) (3.4242010,-0.9914762) (3.4248260,-0.9913041)
(3.4635396,-0.9807267) (3.5022533,-0.9703677) (3.5409670,-0.9602324)
(3.5796807,-0.9503251) (3.6183944,-0.9406507) (3.6571080,-0.9312145)
(3.6958217,-0.9220228) (3.7345354,-0.9130824) (3.7732491,-0.9044010)
(3.8119628,-0.8959871) (3.8506764,-0.8878501) (3.8893901,-0.8800002)
(3.9281038,-0.8724485) (3.9668175,-0.8652073) (4.0055312,-0.8582895)
(4.0442449,-0.8517091) (4.0829585,-0.8454808) (4.1216722,-0.8396201)
(4.1603859,-0.8341432) (4.1990996,-0.8290667) (4.2378133,-0.8244073)
(4.2765269,-0.8201819) (4.3152406,-0.8164069) (4.3539543,-0.8130981)
(4.3926680,-0.8102703) (4.4313817,-0.8079367) (4.4700953,-0.8061090)
(4.5088090,-0.8047965) (4.5475227,-0.8040062) (4.5862364,-0.8037423)}
\def\plotCutMarks{%
(-3.3935760,0.0000000) (3.3935760,0.0000000)}
\def\plotCenterMark{%
(0.0000000,0.5662172)}
\def\plotLayerState{%
(-5.0000000,0.9938861) (-4.9000000,0.9937100) (-4.8000000,0.9934943)
(-4.7000000,0.9932330) (-4.6000000,0.9929193) (-4.5000000,0.9925452)
(-4.4000000,0.9921018) (-4.3000000,0.9915785) (-4.2000000,0.9909635)
(-4.1000000,0.9902431) (-4.0000000,0.9894014) (-3.9000000,0.9884205)
(-3.8000000,0.9872795) (-3.7000000,0.9859548) (-3.6000000,0.9844190)
(-3.5000000,0.9826412) (-3.4000000,0.9805856) (-3.3000000,0.9782117)
(-3.2000000,0.9754730) (-3.1000000,0.9723168) (-3.0000000,0.9686831)
(-2.9000000,0.9645036) (-2.8000000,0.9597012) (-2.7000000,0.9541887)
(-2.6000000,0.9478681) (-2.5000000,0.9406291) (-2.4000000,0.9323488)
(-2.3000000,0.9228904) (-2.2000000,0.9121023) (-2.1000000,0.8998184)
(-2.0000000,0.8858573) (-1.9000000,0.8700231) (-1.8000000,0.8521063)
(-1.7000000,0.8318862) (-1.6000000,0.8091335) (-1.5000000,0.7836149)
(-1.4000000,0.7550988) (-1.3000000,0.7233631) (-1.2000000,0.6882039)
(-1.1000000,0.6494466) (-1.0000000,0.6069577) (-0.9000000,0.5606584)
(-0.8000000,0.5105373) (-0.7000000,0.4566630) (-0.6000000,0.3991949)
(-0.5000000,0.3383898) (-0.4000000,0.2746053) (-0.3000000,0.2082962)
(-0.2000000,0.1400060) (-0.1000000,0.0703510) (0.0000000,0.0000000)
(0.1000000,-0.0703510) (0.2000000,-0.1400060) (0.3000000,-0.2082963)
(0.4000000,-0.2746054) (0.5000000,-0.3383899) (0.6000000,-0.3991950)
(0.7000000,-0.4566631) (0.8000000,-0.5105374) (0.9000000,-0.5606586)
(1.0000000,-0.6069579) (1.1000000,-0.6494468) (1.2000000,-0.6882042)
(1.3000000,-0.7233635) (1.4000000,-0.7550992) (1.5000000,-0.7836153)
(1.6000000,-0.8091340) (1.7000000,-0.8318867) (1.8000000,-0.8521069)
(1.9000000,-0.8700237) (2.0000000,-0.8858580) (2.1000000,-0.8998191)
(2.2000000,-0.9121031) (2.3000000,-0.9228912) (2.4000000,-0.9323497)
(2.5000000,-0.9406301) (2.6000000,-0.9478691) (2.7000000,-0.9541898)
(2.8000000,-0.9597023) (2.9000000,-0.9645048) (3.0000000,-0.9686844)
(3.1000000,-0.9723183) (3.2000000,-0.9754745) (3.3000000,-0.9782133)
(3.4000000,-0.9805873) (3.5000000,-0.9826430) (3.6000000,-0.9844209)
(3.7000000,-0.9859567) (3.8000000,-0.9872816) (3.9000000,-0.9884227)
(4.0000000,-0.9894038) (4.1000000,-0.9902455) (4.2000000,-0.9909661)
(4.3000000,-0.9915812) (4.4000000,-0.9921045) (4.5000000,-0.9925481)
(4.6000000,-0.9929223) (4.7000000,-0.9932362) (4.8000000,-0.9934976)
(4.9000000,-0.9937135) (5.0000000,-0.9938897)}
\def\plotLayerMomentum{%
(-5.0000000,-0.0015804) (-4.9000000,-0.0019496) (-4.8000000,-0.0023743)
(-4.7000000,-0.0028629) (-4.6000000,-0.0034250) (-4.5000000,-0.0040714)
(-4.4000000,-0.0048149) (-4.3000000,-0.0056697) (-4.2000000,-0.0066526)
(-4.1000000,-0.0077824) (-4.0000000,-0.0090808) (-3.9000000,-0.0105727)
(-3.8000000,-0.0122863) (-3.7000000,-0.0142540) (-3.6000000,-0.0165125)
(-3.5000000,-0.0191038) (-3.4000000,-0.0220752) (-3.3000000,-0.0254805)
(-3.2000000,-0.0293804) (-3.1000000,-0.0338433) (-3.0000000,-0.0389456)
(-2.9000000,-0.0447729) (-2.8000000,-0.0514202) (-2.7000000,-0.0589923)
(-2.6000000,-0.0676039) (-2.5000000,-0.0773798) (-2.4000000,-0.0884539)
(-2.3000000,-0.1009680) (-2.2000000,-0.1150700) (-2.1000000,-0.1309105)
(-2.0000000,-0.1486384) (-1.9000000,-0.1683955) (-1.8000000,-0.1903079)
(-1.7000000,-0.2144769) (-1.6000000,-0.2409672) (-1.5000000,-0.2697925)
(-1.4000000,-0.3009004) (-1.3000000,-0.3341553) (-1.2000000,-0.3693219)
(-1.1000000,-0.4060497) (-1.0000000,-0.4438612) (-0.9000000,-0.4821461)
(-0.8000000,-0.5201638) (-0.7000000,-0.5570570) (-0.6000000,-0.5918778)
(-0.5000000,-0.6236267) (-0.4000000,-0.6513040) (-0.3000000,-0.6739694)
(-0.2000000,-0.6908051) (-0.1000000,-0.7011760) (0.0000000,-0.7046791)
(0.1000000,-0.7011761) (0.2000000,-0.6908052) (0.3000000,-0.6739695)
(0.4000000,-0.6513042) (0.5000000,-0.6236269) (0.6000000,-0.5918780)
(0.7000000,-0.5570573) (0.8000000,-0.5201641) (0.9000000,-0.4821465)
(1.0000000,-0.4438616) (1.1000000,-0.4060501) (1.2000000,-0.3693223)
(1.3000000,-0.3341557) (1.4000000,-0.3009008) (1.5000000,-0.2697929)
(1.6000000,-0.2409676) (1.7000000,-0.2144774) (1.8000000,-0.1903084)
(1.9000000,-0.1683960) (2.0000000,-0.1486390) (2.1000000,-0.1309110)
(2.2000000,-0.1150706) (2.3000000,-0.1009686) (2.4000000,-0.0884545)
(2.5000000,-0.0773805) (2.6000000,-0.0676046) (2.7000000,-0.0589930)
(2.8000000,-0.0514210) (2.9000000,-0.0447737) (3.0000000,-0.0389464)
(3.1000000,-0.0338441) (3.2000000,-0.0293813) (3.3000000,-0.0254814)
(3.4000000,-0.0220761) (3.5000000,-0.0191047) (3.6000000,-0.0165135)
(3.7000000,-0.0142550) (3.8000000,-0.0122874) (3.9000000,-0.0105738)
(4.0000000,-0.0090820) (4.1000000,-0.0077836) (4.2000000,-0.0066538)
(4.3000000,-0.0056710) (4.4000000,-0.0048161) (4.5000000,-0.0040727)
(4.6000000,-0.0034263) (4.7000000,-0.0028643) (4.8000000,-0.0023757)
(4.9000000,-0.0019510) (5.0000000,-0.0015819)}
\def\plotLayerCenter{%
(0.0000000,-0.7046791)}
\def\plotFastComputed{%
(-4.6251129,-1.8720600) (-4.5148201,-1.8273780) (-4.4042544,-1.7825875)
(-4.2934158,-1.7376884) (-4.1823043,-1.6926807) (-4.0709198,-1.6475644)
(-3.9592621,-1.6023395) (-3.8473314,-1.5570060) (-3.7351274,-1.5115639)
(-3.6226502,-1.4660130) (-3.5098997,-1.4203536) (-3.3968758,-1.3745854)
(-3.2835785,-1.3287085) (-3.1700077,-1.2827230) (-3.0561633,-1.2366287)
(-2.9420454,-1.1904257) (-2.8276537,-1.1441140) (-2.7129884,-1.0976936)
(-2.5980493,-1.0511644) (-2.4828363,-1.0045264) (-2.3673495,-0.9577797)
(-2.2515886,-0.9109242) (-2.1355538,-0.8639600) (-2.0192449,-0.8168869)
(-1.9026618,-0.7697051) (-1.7858046,-0.7224145) (-1.6686730,-0.6750152)
(-1.5512672,-0.6275070) (-1.4335870,-0.5798901) (-1.3156323,-0.5321643)
(-1.1974031,-0.4843298) (-1.0788994,-0.4363864) (-0.9601210,-0.3883342)
(-0.8410679,-0.3401733) (-0.7217401,-0.2919035) (-0.6021375,-0.2435250)
(-0.4822600,-0.1950376) (-0.3621075,-0.1464414) (-0.2416801,-0.0977364)
(-0.1209776,-0.0489226) (0.0000000,0.0000000) (0.1212528,0.0490314)
(0.2427809,0.0981717) (0.3645842,0.1474207) (0.4866630,0.1967786)
(0.6090171,0.2462452) (0.7316468,0.2958207) (0.8545521,0.3455050)
(0.9777329,0.3952981) (1.1011895,0.4452001) (1.2249218,0.4952108)
(1.3489299,0.5453304) (1.4732140,0.5955588) (1.5977739,0.6458960)
(1.7226099,0.6963420) (1.8477220,0.7468968) (1.9731102,0.7975605)
(2.0987746,0.8483330) (2.2247153,0.8992143) (2.3509323,0.9502045)
(2.4774257,1.0013035) (2.6041956,1.0525113) (2.7312420,1.1038280)
(2.8585650,1.1552535) (2.9861647,1.2067878) (3.1140411,1.2584310)
(3.2421943,1.3101830) (3.3706244,1.3620439) (3.4993314,1.4140136)
(3.6283153,1.4660922) (3.7575764,1.5182797) (3.8871146,1.5705760)
(4.0169300,1.6229812) (4.1470226,1.6754952) (4.2773926,1.7281182)
(4.4080399,1.7808500) (4.5389648,1.8336907) (4.6701671,1.8866403)
(4.8016471,1.9396988) (4.9334047,1.9928663) (5.0654401,2.0461426)}
\def\plotFastMarker{%
(0.0000000,0.0000000)}
\def\plotSlowComputed{%
(-4.6251129,-5.3853183) (-4.5148201,-5.0993519) (-4.4042544,-4.8196156)
(-4.2934158,-4.5461602) (-4.1823043,-4.2790365) (-4.0709198,-4.0182956)
(-3.9592621,-3.7639887) (-3.8473314,-3.5161670) (-3.7351274,-3.2748819)
(-3.6226502,-3.0401851) (-3.5098997,-2.8121281) (-3.3968758,-2.5907630)
(-3.2835785,-2.3761415) (-3.1700077,-2.1683159) (-3.0561633,-1.9673383)
(-2.9420454,-1.7732612) (-2.8276537,-1.5861370) (-2.7129884,-1.4060184)
(-2.5980493,-1.2329581) (-2.4828363,-1.0670091) (-2.3673495,-0.9082244)
(-2.2515886,-0.7566572) (-2.1355538,-0.6123608) (-2.0192449,-0.4753886)
(-1.9026618,-0.3457944) (-1.7858046,-0.2236317) (-1.6686730,-0.1089544)
(-1.5512672,-0.0018166) (-1.4335870,0.0977276) (-1.3156323,0.1896240)
(-1.1974031,0.2738182) (-1.0788994,0.3502555) (-0.9601210,0.4188814)
(-0.8410679,0.4796410) (-0.7217401,0.5324793) (-0.6021375,0.5773413)
(-0.4822600,0.6141718) (-0.3621075,0.6429153) (-0.2416801,0.6635164)
(-0.1209776,0.6759195) (0.0000000,0.6800687) (0.1212528,0.6759082)
(0.2427809,0.6633819) (0.3645842,0.6424336) (0.4866630,0.6130070)
(0.6090171,0.5750457) (0.7316468,0.5284930) (0.8545521,0.4732922)
(0.9777329,0.4093864) (1.1011895,0.3367186) (1.2249218,0.2552317)
(1.3489299,0.1648683) (1.4732140,0.0655711) (1.5977739,-0.0427175)
(1.7226099,-0.1600552) (1.8477220,-0.2864999) (1.9731102,-0.4221096)
(2.0987746,-0.5669423) (2.2247153,-0.7210564) (2.3509323,-0.8845102)
(2.4774257,-1.0573622) (2.6041956,-1.2396712) (2.7312420,-1.4314959)
(2.8585650,-1.6328954) (2.9861647,-1.8439286) (3.1140411,-2.0646549)
(3.2421943,-2.2951336) (3.3706244,-2.5354242) (3.4993314,-2.7855864)
(3.6283153,-3.0456800) (3.7575764,-3.3157648) (3.8871146,-3.5959010)
(4.0169300,-3.8861488) (4.1470226,-4.1865686) (4.2773926,-4.4972207)
(4.4080399,-4.8181659) (4.5389648,-5.1494650) (4.6701671,-5.4911788)
(4.8016471,-5.8433684) (4.9334047,-6.2060950) (5.0654401,-6.5794199)}
\def\plotSlowAlgebraic{%
(-4.6251129,-6.0635993) (-4.5148201,-5.7777530) (-4.4042544,-5.4981315)
(-4.2934158,-5.2247857) (-4.1823043,-4.9577665) (-4.0709198,-4.6971251)
(-3.9592621,-4.4429125) (-3.8473314,-4.1951802) (-3.7351274,-3.9539798)
(-3.6226502,-3.7193629) (-3.5098997,-3.4913812) (-3.3968758,-3.2700868)
(-3.2835785,-3.0555317) (-3.1700077,-2.8477682) (-3.0561633,-2.6468486)
(-2.9420454,-2.4528255) (-2.8276537,-2.2657515) (-2.7129884,-2.0856793)
(-2.5980493,-1.9126620) (-2.4828363,-1.7467526) (-2.3673495,-1.5880042)
(-2.2515886,-1.4364703) (-2.1355538,-1.2922043) (-2.0192449,-1.1552598)
(-1.9026618,-1.0256906) (-1.7858046,-0.9035505) (-1.6686730,-0.7888936)
(-1.5512672,-0.6817740) (-1.4335870,-0.5822460) (-1.3156323,-0.4903641)
(-1.1974031,-0.4061827) (-1.0788994,-0.3297567) (-0.9601210,-0.2611407)
(-0.8410679,-0.2003899) (-0.7217401,-0.1475591) (-0.6021375,-0.1027038)
(-0.4822600,-0.0658792) (-0.3621075,-0.0371408) (-0.2416801,-0.0165443)
(-0.1209776,-0.0041454) (0.0000000,0.0000000) (0.1212528,-0.0041641)
(0.2427809,-0.0166939) (0.3645842,-0.0376456) (0.4866630,-0.0670757)
(0.6090171,-0.1050408) (0.7316468,-0.1515975) (0.8545521,-0.2068026)
(0.9777329,-0.2707131) (1.1011895,-0.3433861) (1.2249218,-0.4248788)
(1.3489299,-0.5152485) (1.4732140,-0.6145528) (1.5977739,-0.7228492)
(1.7226099,-0.8401955) (1.8477220,-0.9666497) (1.9731102,-1.1022697)
(2.0987746,-1.2471136) (2.2247153,-1.4012399) (2.3509323,-1.5647068)
(2.4774257,-1.7375731) (2.6041956,-1.9198973) (2.7312420,-2.1117383)
(2.8585650,-2.3131551) (2.9861647,-2.5242068) (3.1140411,-2.7449526)
(3.2421943,-2.9754520) (3.3706244,-3.2157643) (3.4993314,-3.4659494)
(3.6283153,-3.7260669) (3.7575764,-3.9961769) (3.8871146,-4.2763393)
(4.0169300,-4.5666145) (4.1470226,-4.8670626) (4.2773926,-5.1777443)
(4.4080399,-5.4987201) (4.5389648,-5.8300508) (4.6701671,-6.1717974)
(4.8016471,-6.5240207) (4.9334047,-6.8867821) (5.0654401,-7.2601428)}
\def\plotSlowMarker{%
(0.0000000,0.6800687)}
\def\plotPlusSample{%
(25.0000000,0.5349561)}
\def\plotPlusProfile{%
(-1.3400000,0.5944408) (-1.3132000,0.5920518) (-1.2864000,0.5897137)
(-1.2596000,0.5874264) (-1.2328000,0.5851898) (-1.2060000,0.5830036)
(-1.1792000,0.5808678) (-1.1524000,0.5787821) (-1.1256000,0.5767465)
(-1.0988000,0.5747607) (-1.0720000,0.5728246) (-1.0452000,0.5709379)
(-1.0184000,0.5691007) (-0.9916000,0.5673131) (-0.9648000,0.5655746)
(-0.9380000,0.5638849) (-0.9112000,0.5622443) (-0.8844000,0.5606528)
(-0.8576000,0.5591096) (-0.8308000,0.5576151) (-0.8040000,0.5561694)
(-0.7772000,0.5547717) (-0.7504000,0.5534225) (-0.7236000,0.5521215)
(-0.6968000,0.5508684) (-0.6700000,0.5496637) (-0.6432000,0.5485066)
(-0.6164000,0.5473975) (-0.5896000,0.5463361) (-0.5628000,0.5453224)
(-0.5360000,0.5443565) (-0.5092000,0.5434378) (-0.4824000,0.5425670)
(-0.4556000,0.5417433) (-0.4288000,0.5409673) (-0.4020000,0.5402382)
(-0.3752000,0.5395568) (-0.3484000,0.5389222) (-0.3216000,0.5383351)
(-0.2948000,0.5377949) (-0.2680000,0.5373020) (-0.2412000,0.5368559)
(-0.2144000,0.5364572) (-0.1876000,0.5361051) (-0.1608000,0.5358003)
(-0.1340000,0.5355421) (-0.1072000,0.5353312) (-0.0804000,0.5351669)
(-0.0536000,0.5350499) (-0.0268000,0.5349793) (0.0000000,0.5349561)
(0.0268000,0.5349793) (0.0536000,0.5350499) (0.0804000,0.5351669)
(0.1072000,0.5353312) (0.1340000,0.5355421) (0.1608000,0.5358003)
(0.1876000,0.5361051) (0.2144000,0.5364572) (0.2412000,0.5368559)
(0.2680000,0.5373020) (0.2948000,0.5377949) (0.3216000,0.5383351)
(0.3484000,0.5389222) (0.3752000,0.5395568) (0.4020000,0.5402382)
(0.4288000,0.5409673) (0.4556000,0.5417433) (0.4824000,0.5425670)
(0.5092000,0.5434378) (0.5360000,0.5443565) (0.5628000,0.5453224)
(0.5896000,0.5463361) (0.6164000,0.5473975) (0.6432000,0.5485066)
(0.6700000,0.5496637) (0.6968000,0.5508684) (0.7236000,0.5521215)
(0.7504000,0.5534225) (0.7772000,0.5547717) (0.8040000,0.5561694)
(0.8308000,0.5576151) (0.8576000,0.5591096) (0.8844000,0.5606528)
(0.9112000,0.5622443) (0.9380000,0.5638849) (0.9648000,0.5655746)
(0.9916000,0.5673131) (1.0184000,0.5691007) (1.0452000,0.5709379)
(1.0720000,0.5728246) (1.0988000,0.5747607) (1.1256000,0.5767465)
(1.1524000,0.5787821) (1.1792000,0.5808678) (1.2060000,0.5830036)
(1.2328000,0.5851898) (1.2596000,0.5874264) (1.2864000,0.5897137)
(1.3132000,0.5920518) (1.3400000,0.5944408)}
\def\plotPlusMarks{%
(-0.9648000,0.5655746) (0.0000000,0.5349561) (0.9648000,0.5655746)}
% END paper/profile-points.tex
\begin{figure}[!htbp]
 \centering
% BEGIN paper/profiles-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,inner sep=1.45pt,
 sampleA/.style={draw=ink,line width=.85pt},
 sampleB/.style={draw=plum,dash pattern=on 5pt off 1.8pt,line width=.95pt},
 sampleC/.style={draw=blue,line width=1.22pt},
 sampleD/.style={draw=ink,dash pattern=on 1pt off 1.45pt,line width=1.06pt},
 ring/.style={mark=*,mark size=2pt,mark options={solid,fill=white}},
 boxpt/.style={mark=square*,mark size=1.96pt,mark options={solid,fill=white}},
 tript/.style={mark=triangle*,mark size=2.65pt,mark options={solid,fill=blue}},
 pluspt/.style={mark=+,mark size=2.8pt,mark options={solid,line width=1pt}}]
 \node[font=\small\bfseries] at (2.33,4.30) {Reflection data};
 \node[font=\small\bfseries] at (10.03,4.30) {Profiles near the reflection};
 \pgfmathsetmacro{\rstar}{1/sqrt(3)}
 \begin{scope}[shift={(2.33,0)},x=.082cm,y=26cm]
  \begin{scope}[shift={(0,-.522)}]
   \draw[black!65,thin,->] (-28,.525)--(-28,.670) node[above] {$u(0)$};
   \draw[black!65,thin,->] (-28,.525)--(31,.525);
   \foreach \u in {.54,.60,.66}
      \draw (-29,\u) node[left] {$0\u$}--(-28,\u);
   \foreach \i in {-24,-12,0,25}
       \draw (\i,.525)--(\i,.522) node[below] {$\i$};
   \draw[foldlevel] (-28,\rstar) node[left,black] {$r$}--(29,\rstar);
   \draw[reflected] (0,.525)--(0,.658);
   \draw[sampleA] plot[only marks,ring] coordinates {\plotCircleSample};
   \draw[sampleB] plot[only marks,boxpt] coordinates {\plotSquareSample};
   \draw[sampleC] plot[only marks,tript] coordinates {\plotTriangleSample};
   \draw[sampleD] plot[only marks,pluspt] coordinates {\plotPlusSample};
   \node[below] at (0,.505) {$10^3(A-A_T)$};
  \end{scope}
 \end{scope}
 \begin{scope}[shift={(9.93,0)},x=2.58cm,y=26cm]
  \begin{scope}[shift={(0,-.522)}]
   \draw[black!65,thin,->] (-1.4,.525)--(-1.4,.670) node[above] {$u$};
   \draw[black!65,thin,->] (-1.4,.525)--(1.47,.525);
   \foreach \u in {.54,.60,.66}
      \draw (-1.433,\u) node[left] {$0\u$}--(-1.4,\u);
   \foreach \i in {-1,0,1}
       \draw (\i,.525)--(\i,.522) node[below] {$\i$};
   \draw[foldlevel] (-1.40,\rstar) node[left,black] {$r$}--(1.38,\rstar);
   \draw[reflected] (0,.525)--(0,.659);
   \draw[sampleA] plot coordinates {\plotCircleProfile};
   \draw[sampleB] plot coordinates {\plotSquareProfile};
   \draw[sampleC] plot coordinates {\plotTriangleProfile};
   \draw[sampleD] plot coordinates {\plotPlusProfile};
   \draw[sampleA] plot[only marks,ring] coordinates {\plotCircleMarks};
   \draw[sampleB] plot[only marks,boxpt] coordinates {\plotSquareMarks};
   \draw[sampleC] plot[only marks,tript] coordinates {\plotTriangleMarks};
   \draw[sampleD] plot[only marks,pluspt] coordinates {\plotPlusMarks};
   \node[below] at (0,.505) {$x$};
  \end{scope}
 \end{scope}
 \node[font=\small\bfseries] at (3.85,-1.22) {One period at $A=A_T$};
 \node[font=\small\bfseries] at (11.48,-1.22) {Right front at $A=A_T$};
 \begin{scope}[shift={(3.80,-3.40)},x=.808cm,y=1.48cm]
   \draw[black!65,thin,->] (-4.60,0)--(4.95,0) node[right] {$x$};
   \draw[reflected] (0,-1.12)--(0,1.10);
   \draw[foldlevel] (-3.08,\rstar) --(3.08,\rstar);
   \foreach \s in {-1,1}{
     \draw[reflected] (\s*4.586236,-1.12)--(\s*4.586236,1.05);
     \node[below] at (\s*4.586236,-1.16) {$\ifnum\s=-1 -\fi \mathcal P/2$};
     \node[below] at (\s*3.393576,-1.16) {$\ifnum\s=-1 -\fi\ell_+$};}
   \node[below] at (0,-1.16) {$0$};
   \node[above left] at (0,1.00) {$u$};
   \node[above] at (0,-.80) {$\ell_+\simeq3.394,\quad \ell_-\simeq1.193$};
   \draw[sampleC] plot coordinates {\plotFullTrace};
   \draw[sampleC] plot[only marks,tript] coordinates {\plotCenterMark};
   \draw[ink] plot[only marks,mark=diamond*,mark size=2.8pt,
           mark options={fill=white,line width=.65pt}] coordinates {\plotCutMarks};
 \end{scope}
 \begin{scope}[shift={(11.53,-3.40)},x=.432cm,y=1.48cm]
   \draw[black!65,thin,->] (-5.18,0)--(5.59,0);
   \draw[reflected] (0,-1.10)--(0,1.1);
   \foreach \u in {-1,1}{
     \draw (-5.16,\u) node[left] {$\u$}--(-4.98,\u);
     \draw[reflected] (-4.98,\u)--(4.98,\u);}
   \foreach \i in {-5,0,5}
       \node[below] at (\i,-1.16) {$\i$};
   \draw[sampleC] plot coordinates {\plotLayerState};
   \draw[plum,line width=1pt,densely dashed] plot coordinates {\plotLayerMomentum};
   \draw[ink] plot[only marks,mark=diamond*,mark size=2.8pt,
           mark options={fill=white,line width=.65pt}] coordinates {(0,0)};
   \draw[plum] plot[only marks,mark=*,mark size=1.6pt] coordinates {\plotLayerCenter};
   \node[blue] at (-3.03,.62) {$u$};
   \node[plum] at (-3.31,-.48) {$\delta u_x$};
   \node[below] at (0,-1.49) {$(x-\ell_+)/\delta$};
 \end{scope}
\end{tikzpicture}%
% END paper/profiles-figure.tex
 \caption{Four collocation profiles at $d_2=5$, $C=-0.025$,
 $b_2=-0.018$, $\delta=1/320$, with the right front of the
 triangle sample enlarged.}\label{fig:profiles}
\end{figure}

In Figure~\ref{fig:profiles} the symbols link initial
values to profiles, in order of increasing $A$. The circle
and square samples start above $r$. The triangle and plus
samples reach $r$ on the slow portion near $x=0.570$ and
$1.134$, respectively. The triangle also marks the positive
reflection of the threshold sample, with $\mathcal P\simeq9.17247$.
The right diamond on the full profile marks the cut enlarged
in the last panel. There the diamond is at $u=0$ and the dot
at $\delta u_x\simeq-0.70468$. The passages through $r$
inside a front are distinct from those near the positive
reflection.

\begin{figure}[!htbp]
 \centering
% BEGIN paper/projection-figure.tex
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,inner sep=1.5pt,>=Stealth]
 \draw[blue,line width=1.1pt] (.05,1.87)--(.89,1.87);
 \node[anchor=west] at (.99,1.87) {computed};
 \draw[elliptic] (3.50,1.87)--(4.31,1.87);
 \draw[saddle] (4.31,1.87)--(5.12,1.87);
 \node[anchor=west] at (5.24,1.87) {$M=f(u)$ at the sampled $u$};
 \draw[blue] plot[only marks,mark=triangle*,mark size=2.65pt] coordinates {(10.54,1.87)};
 \node[anchor=west] at (10.75,1.87) {$x=X,\ u=r$};
 \foreach \shift/\title in {2.96/Passage through $u=r$,10.98/Tangency on $F=0$}{
  \begin{scope}[shift={(\shift,0)}]
   \node[font=\small\bfseries] at (0,1.18) {\title};
   \draw[black!70,thin,->] (-2.83,-3.20)--(-2.83,.76);
   \draw[black!70,thin,->] (-2.83,-3.20)--(2.99,-3.20);
   \draw[reflected] (0,-3.20)--(0,.57);
   \foreach \t in {-4,-2,0,2,4}{\draw (\t*.535,-3.20)--(\t*.535,-3.27) node[below] {$\t$};}
   \node[below] at (0,-3.74) {$10^6(W-W(X))$};
  \end{scope}}
 \node[rotate=90] at (-.73,-1.27) {$10^3(u-r)$};
 \node[rotate=90] at (7.25,-1.27) {$10^6(M-f(r))$};
 \begin{scope}[shift={(2.96,-1.28)},x=.535cm,y=.827cm]
   \foreach \t in {-2,-1,0,1,2}{\draw[thin] (-5.40,\t) node[left] {$\t$}--(-5.29,\t);}
   \draw[foldlevel] (-5.29,0)--(5.1,0);
   \draw[blue,line width=1.05pt] plot coordinates {\plotFastComputed};
   \draw[blue] plot[only marks,mark=triangle*,mark size=2.65pt] coordinates {\plotFastMarker};
   \node[anchor=west] at (-5.10,.51) {$F_u<0$};
   \node[anchor=west] at (-5.10,-.48) {$F_u>0$};
 \end{scope}
 \begin{scope}[shift={(10.98,0)},x=.535cm,y=.416cm]
   \foreach \t in {-6,-4,-2,0}{\draw[thin] (-5.40,\t) node[left] {$\t$}--(-5.29,\t);}
   \draw[foldlevel] (-5.29,0)--(5.16,0);
   \begin{scope}
    \clip (-5.17,-7.6) rectangle (0,1.4);
    \draw[elliptic] plot coordinates {\plotSlowAlgebraic};
   \end{scope}
   \begin{scope}
    \clip (0,-7.6) rectangle (5.17,1.4);
    \draw[saddle] plot coordinates {\plotSlowAlgebraic};
   \end{scope}
   \draw[ink,fill=white,line width=.65pt] (0,0) circle[radius=1.85pt];
   \draw[blue,line width=1.05pt] plot coordinates {\plotSlowComputed};
   \draw[blue] plot[only marks,mark=triangle*,mark size=2.65pt] coordinates {\plotSlowMarker};
 \end{scope}
\end{tikzpicture}%
% END paper/projection-figure.tex
 \caption{The threshold sample of Figure~\ref{fig:profiles} near
 $u=r$ and its projection onto $F=0$ at the same $u,W$.}\label{fig:projection}
\end{figure}

In Figure~\ref{fig:projection} we use $|x-X|\le0.05$ around
the first positive $X\simeq0.569815$ with $u(X)=r$ on the
threshold sample. The common abscissa increases with $x$.
On the left $u$ passes through $r$ with $u_x\simeq0.03918$.
The signs of $F_u=1-3u^2$ refer to the ordinate.
On the right the lower curve replaces $M$ by $f(u)$
at the same $u,W$. It shows the algebraic constraint,
without solving a reduced boundary problem. The open
circle is the projection of the triangle. On the computed
wave (upper curve) $M-f(u)=\delta^2u_{xx}$. At $X$ we find
\[
 W_x\simeq9.69\cdot10^{-5},\qquad
 M_x\simeq2.95\cdot10^{-9},\qquad
 M-f(r)\simeq6.80\cdot10^{-7}.
\]
Changing from $k=1$ to $k=2$ changed the sampled coordinates
by less than $10^{-6}$ in the displayed units. The two terms
in $M_x(X)=Av_x(X)+b_2(w_2)_x(X)$ nearly cancel.
We computed four individual profiles.
We did not follow the connecting path numerically or
verify the smallness hypotheses at these parameter values.

\subsection{Two contacts without imposing odd symmetry}

With $A,C$ both free one can reach two crossing arcs even
when a perturbation separates the contacts. Both cases of
the next theorem concern every sufficiently small $\delta>0$.
We use the signed distances and cut conditions \eqref{eq:signedcut}.
At a symmetric return with separated crossings we shall use the
same homogeneous test in Section~\ref{sec:selection}, where the
inhomogeneous variations determine period and bias.

\begin{theorem}\label{thm:twocontacts}
Fix $m,d_i,I$ as in Theorem~\ref{thm:cubicpath}. For all
sufficiently small $|b|$ the path from the positive-state
Turing point at $C=0$ can reach the symmetric canards over
$I$ with $A>0$ throughout, allowing $A,C$ and period to
vary. For each sufficiently small smooth perturbation of
the two-parameter reactions, for all sufficiently small
$\delta>0$, there is such a path from the perturbed onset
at $C=0$ to a selected family over $I$ with $C$ determined
by matching. These canards have four regular crossings
and two fronts per limiting period. In both cases every
regular shadow in the corresponding two-interval matching
problem over $I$ is joined to the path for sufficiently
small $\delta$ along the shadow.
\end{theorem}

\begin{proof}
We check the modifications of the equilibrium, opening,
contact and saddle tests at $b=0$. Choose
$A_s<2/3$ close to $2/3$. Follow \eqref{eq:eqcurve} at
$C=0$ until $A=A_s$, then increase $q$ to one with
$C=f(q)-A_s q$. The derivative in $q$ on this last part
is strictly negative. The frozen returns are the same
as before. With control $C$, \eqref{eq:thetaA} gives
$C=-A_s(1-2\theta)$ up to $\theta=1/2$. The derivative
in $C$ of the reduced potential difference after solving
$N=0$ is $-2/(1+A_s/2)$, so no division at symmetry is
needed.

For contact take $(\beta_+,\omega_+)$ and $(\beta_-,\omega_-)$
on the two signed arcs, both lengths and $C$ as variables at
fixed $A$. There are $2m+1$ cut
conditions and two initial residuals. At $C=0$, $A=2/3$
both contacts have $\eta=6$. In the kernel calculation
of \eqref{eq:Sc}, now with a varying bias, the variations
of the two squared terminal fluxes equal the variations
of $W_C(r)$ and $W_{-C}(r)$, respectively. This follows
by integration from $r$, since the varied integration
constants there vanish. Equality of the flux variations
and \eqref{eq:fluxgap} give $\dot C=0$. Then
$S_0'(r)\ne0$ determines both minima, and the length
and passive equations give zero as before. This proves
the contact test. The identical argument applies to
two separated crossing arcs at $C=0$, using the same
positive root of $S_0(\alpha)=0$ in the signed coordinates
on each arc. Both initial coordinates $\beta_+,\beta_-$ pass
through zero with strictly negative derivative in $A$.

It remains to check the incoming saddle matches with
$C$ free. Keep $A=A_s$ and prescribe equal lengths,
starting at $L/2$. At $C=0$ increase the lengths along
the symmetric saddle arcs up to the incoming point of
\eqref{eq:contactA}. These are the $C=0$ saddle arcs parametrized by
their minima in Section~\ref{sec:connectcubic}.4. For fixed
lengths the cut conditions give $n=0$ on both sides.
The first variation $p$ of $n$ on a side of bias $c$
satisfies in physical distance
\[
 p_{xx}=(1-A_s/f'(u))p-\dot c,\qquad
 p_x(0)=0,\quad p(\ell)=0 .
\]
The homogeneous mixed problem is invertible since the
coefficient exceeds one. For $\dot c=1$ the solution is
positive before the cut by the maximum principle and
$p_x(\ell)<0$ by the equation at the end. Thus the
opposite bias variations yield equal terminal derivatives
only if $\dot C=0$. The passive matching is invertible.
This proves the required rank, including the joint with
the opening at small fixed $L$.

At $b=0$ these calculations verify Definition~\ref{def:route},
so Theorem~\ref{thm:connect} applies.
For the continuation under changes of $b$ and of the
reactions, choose the incoming and outgoing points within
the common interval in the proof of
Theorem~\ref{thm:cubicpath}(3). The implicit function theorem
and the uniform estimates there apply near the original
simultaneous contact with $\beta_+,\beta_-$ both unknown. They
give a family over this interval even if $\beta_+$ and $\beta_-$
vanish at different values of $A$. Both coordinates are positive
at one end and negative at the other.

At the incoming joint the perturbed lengths may differ.
The fixed-length rank calculation permits both lengths
to vary independently in a neighborhood of this saddle
match. Hence one can join the continued equal-length path
to the incoming end by varying the two lengths there.
On the outgoing side the simple test at fixed $A$ continues
to hold over the compact interval to the top of $I$.
The beginning of the path uses the continued equilibrium
curve, first with $C=0$ and then with $A=A_s$. The
transverse equation in $C$ keeps its Maxwell point on
this curve. Thus \eqref{eq:join} applies at each ordinary
joint, with $A$ bounded away from zero.

At the unperturbed symmetric
matches the selected waves have $C=0$ if we use identical
observation conventions on the two sides, by uniqueness.
At the terminal match we use \eqref{eq:join} with two
free observations. This gives the last assertion, by
compactness also for varying $A\in I$.
\end{proof}
% END paper/connect-cubic.tex
% BEGIN paper/threshold.tex
\section{Restrictions on returning to the Turing parameter}\label{sec:boundary}

The sign assumption in Theorem~\ref{thm:cubicpath}(2)
matters even when the secondary coefficients are small.
We give a global inequality for positive coefficients, and
then study what happens at the threshold when these coefficients
tend to zero with the diffusion ratio.

\subsection{A maximum principle for the sum of diffusive responses}

Let $v_i$ be the periodic slow positions with
$d_i^2(v_i)_{xx}=v_i-u$ and put
\[
 n=\sum_{i=1}^m a_i v_i,\qquad S=\sum_i a_i,\qquad
 \gamma=\sum_i a_i/d_i^2 ,
\]
where $a_i,d_i>0$. The following bound also applies when the
fast state has jumps at fronts of a reduced concatenation.

\begin{proposition}\label{prop:filters}
Suppose $u$ is piecewise continuous with one-sided limits
and the periodic $v_i$ are $C^1$ and piecewise $C^2$.
At any global maximum of $n$ one has
\begin{equation}\label{eq:filterbound}
 u\ \ge\ n/S-n_{xx}/\gamma
\end{equation}
in both one-sided limits. The inequality reverses at a
global minimum. It is strict if $n$ is nonconstant and at
least two diffusion lengths are different.
\end{proposition}

\begin{proof}
We combine equal lengths. For the squared wavenumber $z$ let
$K(z)=\sum_i a_i/(1+d_i^2z)$. The simple negative poles
of $K$ have positive residues. Between consecutive poles
$K$ decreases strictly from $+\infty$ to $-\infty$.
This accounts for all zeros by degree. Writing them as
$-\tau_j$, partial fractions give
\begin{equation}\label{eq:filterinv}
 \frac{1}{K(z)}
    =\frac1S+\frac z\gamma+\sum_j \rho_j\frac{z}{z+\tau_j},
 \qquad
 \rho_j=-\frac{1}{\tau_j K'(-\tau_j)}>0 .
\end{equation}
Indeed the slope at infinity is $1/\gamma$ and the constant
at zero is $1/S$. Let $P_\tau$ be convolution on periodic
extensions with $\sqrt\tau\exp(-\sqrt\tau |x|)/2$. Its
multiplier is $\tau/(z+\tau)$. Since the Fourier coefficients satisfy
$\widehat n=K(z)\widehat u$, \eqref{eq:filterinv} gives
\[
 u=n/S-n_{xx}/\gamma+\sum_j \rho_j(n-P_{\tau_j}n).
\]
This identity holds in $L^2$ by Fourier coefficients and
hence in each one-sided limit. There is no derivative
mass since $n$ is $C^1$. Positivity and unit integral of
the convolution kernels give all assertions.
\end{proof}

For the cubic problem let $a_1=A$, $d_1=1$, $a_i=b_i$
for $i>1$ and keep $r=r_f$. The bound controls the
crossing speed without requiring a particular arrangement
of fronts or reflections.

\begin{corollary}\label{cor:positiveno}
In \eqref{eq:Brown} suppose $A,b_i>0$ and $|C|<f(r)$.
At every regular crossing of $u=\epsilon r$,
$\epsilon\in\{1,-1\}$, on a periodic reduced concatenation,
\begin{equation}\label{eq:crossbound}
 0<\frac{6r}{\gamma}u_x^2
       \le r-\frac{f(r)-\epsilon C}{S}.
\end{equation}
In particular $S>2/3-\epsilon C/r$.
For $C=0$ and fixed small positive secondary coefficients
there is no regular periodic spatial canard at the first
Turing threshold of the positive state in the sense of
Definition~\ref{def:shadow}.
\end{corollary}

\begin{proof}
For a positive crossing, $\max n\ge f(r)-C>0$ since
$n=f(u)-C$ on every arc. At a maximum the one-sided
second derivatives are nonpositive by $C^1$ regularity.
By \eqref{eq:filterbound}, both adjacent values of $u$ are
positive there. Hence $\max n\le f(r)-C$ because $f(r)$
is the maximum of $f$ on $u>0$. Every positive crossing
therefore attains the global maximum of $n$. There
$n_{xx}=f''(r)u_x^2=-6r u_x^2$. Applying
\eqref{eq:filterbound} proves \eqref{eq:crossbound}.
Negating all states and $C$ gives the negative crossing.
At $C=0$ we have $S=A_0+\sum_i b_i=2/3$ at the limiting
threshold by \eqref{eq:gapcontact}. This excludes either sign
of regular crossing.
\end{proof}

\subsection{The position of the diffusive contact}

Corollary~\ref{cor:positiveno} concerns crossings of a fixed
limiting arc. At positive diffusion a wave at the Turing
parameter can have two zeros of $F_u$ approaching the same
reflection. On the odd contact family the sign of the gap in
\eqref{eq:gapdelta} determines the number of zeros near each
reflection. The fast fronts also pass through $F_u=0$.

\begin{proposition}\label{prop:contactthreshold}
Take $C=0$, distinct fixed $d_i>1$, and the odd family of
Theorem~\ref{thm:cubicpath} in a fixed neighborhood of
$A=2/3$, $b=0$ on the contact portion of the path. It may
be chosen jointly for small $b,\delta$, with a connection
to the Turing branch for every such pair with $\delta>0$.
Let $A_{\rm t}(b,\delta)$
be the value of $A$ at which $F_u=0$ at the positive
reflection on this family. It is smooth up to $\delta=0$.
Use $w_i^c$ for the reduced value of $w_i(0)$ at contact
and put
\[
 k_i(b)=(1-d_i^{-2})(1-w_i^c/r),\qquad
 \gamma_0=2/3-\sum_i b_i(1-d_i^{-2}).
\]
Then $k_i(b)>0$ and the first Turing parameter satisfies
\begin{equation}\label{eq:gapdelta}
 A_T(b,\delta)-A_{\rm t}(b,\delta)
   =-\sum_i b_i k_i(b)+\tfrac23\sqrt{\gamma_0}\,\delta
                     +O(\delta^2).
\end{equation}
The two parameters coincide on a smooth hypersurface in
$(b,\delta)$ up to $\delta=0$. At the Turing parameter the
wave has two simple zeros of $F_u$ near each reflection
for positive gap, a double zero for zero gap, and no local
zeros for negative gap.

In particular if $b_i=\delta \widehat b_i$ with fixed
$\widehat b_i$ and
$D_*=\tfrac23\sqrt{2/3}-\sum_i\widehat b_i k_i(0)>0$,
the distances to these zeros in physical space are
$9\sqrt{D_*\delta/2}\,(1+o(1))$. The limiting reflections
are quadratic contacts.
\end{proposition}

\begin{proof}
We include $b$ among the finite external parameters of
Theorem~\ref{thm:contact}. The compact families joining its
incoming end to the opening in Theorem~\ref{thm:cubicpath}(1)
persist on a common neighborhood in $b$, as does the divided
test at equal lengths. The constants at onset and in the pulse
proof can also be chosen uniformly there. Indeed $\gamma_0$
stays bounded away from zero, so only the first balance with
$k=1$ is used. The scalar oscillator is unchanged in the limit,
and all finite derivatives and inverse bounds in the mean
equations are uniform by compactness. Thus the path can be
taken for all such pairs.

At zero feedback and diffusion
the initial value of $F_u$ equals $1-3\alpha^2=9A/2-3$
by \eqref{eq:L0}. Its positive derivative in $A$ persists,
so the contact parameter exists smoothly. At fixed $b,A$
the first outer correction vanishes. Indeed the reactions
are independent of $\delta$, the fast diffusion first occurs
at order two, and the right slow values are prescribed with
no velocity condition. The slow inner displacement begins at
order two. Thus the first finite equations and the initial
construction in Lemma~\ref{lem:contactapprox} have no
inhomogeneous term at order one. This gives
$A_{\rm t}(b,\delta)=A_c(b,0)+O(\delta^2)$.

For the threshold put $s=\delta$ times the squared
wavenumber. At stationarity the neutral equation is
\[
 \frac{A-A_0}{\delta}
 =\frac{s+A_0/(s+\delta)+\sum_i b_i/(d_i^2s+\delta)}
             {3-\delta/(s+\delta)},\qquad A_0=2/3-\sum_i b_i .
\]
Its minimum near $\sqrt{\gamma_0}$ is smooth by
nondegeneracy, and gives the first threshold by
Theorem~\ref{thm:turing}. Together with \eqref{eq:gapcontact}
this proves \eqref{eq:gapdelta}. The gradient in $b$ of the
gap at the origin is $-(k_i(0))_i\ne0$. The assertions on
zeros follow by evenness and the strict curvature in
Theorem~\ref{thm:contact}. For $b=\delta\widehat b$ the
initial value of $F_u$ at threshold is
$(9/2)D_*\delta+O(\delta^2)$ and the limiting $\kappa_x$
is $1/9$ by \eqref{eq:arcBrown}, proving the distance formula.
\end{proof}

At $b=0$ there is also an all-orders check on the contact
parameter. Set $k=1+\delta^2/9$. The functions
\[
 u=\alpha\cosh(x/3),\qquad v=(ku-u^3)/A,\qquad
 \alpha^2=4k/3-3A/2
\]
solve the differential equations for $u,v$ exactly on
the slow portion. Indeed $u_{xx}=u/9$, and after dividing
$u$ by $\sqrt k$ the slow equation reduces to
\eqref{eq:arcBrown} with $A$ replaced by $A/k$.
They give the outer coefficients at the reflection to all
orders. In \eqref{eq:modifyF} the added term is exactly
$\delta^2 u/9$ on this graph. The first slow terminal value
determines the length at each order since $v_x(\ell)\ne0$,
and the other slow variables are passive. By uniqueness of
the coefficient recursion,
\[
 A_{\rm t}(0,\delta)=2/3+8\delta^2/81+O(\delta^n)
 \qquad\text{for every fixed }n .
\]
This calculation requires no uniqueness among all solutions
near contact.

\subsection{A finite comparison near the change of sign}

To illustrate the two signs in \eqref{eq:gapdelta}, we took
$m=2$, $d_2=5$, $C=0$, $b_2/\delta=0.5,1.2$ and
$\delta^{-1}=80,160,320,640$. We solved \eqref{eq:Brown}
by cubic collocation with the grids and tolerances of
Section~\ref{sec:connectcubic}.6, on a quarter with unknown length,
Neumann conditions on the left and zero positions on the
right. We used the extra condition $F(0)=-\delta^2 u(0)/9$
suggested by the zero-feedback calculation. We first imposed
$u(0)=r$ with $A$ unknown, giving a numerical contact value,
then solved at the minimum of the neutral curve with $u(0)$
free. The extra condition is an approximation to the smooth
choice in the proof.

For $b_2/\delta=0.5$ the computed gap divided by $\delta$
increased from $0.16462$ to $0.16904$, compared with the
limit $0.16967$. The distance to the first $u=r$ divided
by $\sqrt\delta$ increased from $2.59878$ to $2.61863$,
compared with $2.62137$. For $b_2/\delta=1.2$ the computed
gap divided by $\delta$ was negative at all four values,
ending at $-0.35578$ compared with $-0.35486$. Changing
from the first grid and tolerance to the second changed the
contact values by less than $10^{-8}$ and the positive scaled
distances by less than $10^{-6}$. These differences give no bound
on the error from the extra condition.
% END paper/threshold.tex
% BEGIN paper/selection.tex
\section{Selection of period and bias in the coupled system}\label{sec:selection}

A nonzero bias $C$ in \eqref{eq:Brown} breaks odd symmetry.
Theorem~\ref{thm:twocontacts} connects the Turing branch to
two reflected arcs with a front between them. We now compute
the size of the allowed bias and find sequences of diffusivities
on which its leading range vanishes.

\subsection{The two matching intervals}

We first use Theorem~\ref{thm:Brown}(1) at fixed $A\in I$ with
sufficiently large $d_i$. Corollary~\ref{cor:widthpath} below
uses Theorem~\ref{thm:twocontacts} to treat any fixed distinct
$d_i>1$. For the two intervals of lengths $\ell_+,\ell_-$
we use \eqref{eq:signedcut} and identical auxiliary and
observation conventions in the signed coordinates.
Each interval runs from a Neumann end towards the cut $u=0$.
The biases are $C,-C$ and $\mathcal P=2(\ell_++\ell_-)$.
We consider regular shadows with these reflections and this
transverse cut. Varying $C$ balances the extra matching condition.

At a reflection the observation in \eqref{eq:obs} is the signed
reaction value $\mathcal O_\pm=F_\pm(0)$. Let $\mathcal O_{\pm,*}$
be its value on the starred solution at the \emph{same} interval
data, including the length $\ell_\pm$ and signed bias. By
\eqref{eq:station} the normalized increments $\zeta_\pm$ and
their rescalings $\eta_\pm$ satisfy
\[
 \mathcal O_\pm-\mathcal O_{\pm,*}=h_\pm\zeta_\pm
      =h_\pm h_0\eta_\pm,\qquad
 h_\pm=\delta/\ell_\pm,\qquad h_0=\delta/\ell(A,b).
\]
Here $\ell(A,b)$ is the limiting quarter length.

\begin{theorem}\label{thm:width}
For fixed $A\in I$, distinct sufficiently large $d_i$, and
sufficiently small fixed $|b|$, the two-interval equations
have a simple reduced zero at $C=0$. Write $\ell=\ell(A,b)$,
$h_0=\delta/\ell$ and $\mathcal P_\delta^*=4\ell_\delta^*$.
There are two linearly independent real first harmonics
$H_C,H_L$ of one angle and constants $S>0$, $\theta$ such that
the nearby solutions, with $\zeta_\pm=h_0\eta_\pm$, satisfy
\begin{equation}\label{eq:width}
 \begin{pmatrix} C\\ \mathcal P-\mathcal P_\delta^*\end{pmatrix}
 = h_0^{5/2}
 \begin{pmatrix}
 H_C(S/\delta+\theta)(\eta_+-\eta_-)\\
 H_L(S/\delta+\theta)(\eta_++\eta_-)
 \end{pmatrix}+o(h_0^{5/2})
\end{equation}
in $C^1$ on every fixed bounded set of $\eta$. All bounded-curvature
shadows in this class have bounded $\eta$. Every regular shadow,
even without the curvature bound, satisfies
\begin{equation}\label{eq:excl}
 |C|+|\mathcal P-\mathcal P_\delta^*|=o(\delta^{3/2}).
\end{equation}

Fix $K>0$ and a closed angle interval $J$ on which $H_C H_L$
never vanishes. For every sufficiently small $\delta>0$ with
$\varphi_\delta=(S/\delta+\theta)\bmod 2\pi\in J$, every pair
of offsets satisfying
$|C|+|\mathcal P-\mathcal P_\delta^*|\le K h_0^{5/2}$ is realized.
If $\delta\downarrow0$ along a sequence for which $\varphi_\delta$
tends to a zero of $H_C$, every bounded-curvature shadow has
$C=o(h_0^{5/2})$. The analogous conclusion holds for $H_L$
and the period offset. The two losses occur at different angles.
\end{theorem}

\begin{proof}
We first linearize the front match. At $b=0$ a Wronskian
then separates the effects of the two inputs. The rank and
independence calculations will allow us to solve for prescribed
offsets when $|b|$ is small.

\step{Step 1. The front condition}
In the singular problem write $M=A v+\sum b_i w_i+C$ on the
positive side of the cut. On the opposite signed side the
corresponding value is $-M$ by \eqref{eq:signedcut}. The squared fast slope divided by two for the
positive half front equals
\[
 \int_0^{u_s(M)}(f(u)-M)\dd u,\qquad
 f(u_s(M))=M,\qquad u_s(0)=1.
\]
Its derivative at zero is $-1$. Both oriented slopes are negative,
so their equality requires $M=0$ locally. The linearized end root
also stays at $1$.

\step{Step 2. A Wronskian when $b=0$}
On one signed interval let $c$ be the bias variation
($\dot C$ or $-\dot C$) and $p,d$ the two inputs in
\eqref{eq:pd}. In physical distance $x\in[0,\ell]$ set
\[
 q=(f(u))_x,\quad a=f'(u),\quad R_f=f(r_f)-Ar_f,\quad
 P=A\dot v+c .
\]
Here the dot denotes variation at fixed $x$. To pass from
fixed $s$ to fixed $x$ we subtract $s\dot\ell$ times the
physical derivative. This cancels the length terms in the
variation of \eqref{eq:edge}. It leaves $P(x_f)$ unchanged
since $A v_x(x_f)=q(x_f)=0$. A unit mass in $s$ becomes
$\ell$ times a unit mass in $x$. In the matched problem
$\Sigma_j=\dot\sigma_j=0$ after including the free-data
variations. Hence \eqref{eq:linearreturn} and Step~1 give
\begin{equation}\label{eq:physP}
 \begin{aligned}
 P''&=P-c-A\,\pv(P/a)-A\ell d\,\delta_{x_f},&
 P'(0)&=0,\qquad P(x_f)=p,\\
 P(\ell)+q(\ell)\dot\ell&=0,&
 \dot q_{\rm end}&=P'(\ell)+q'(\ell)\dot\ell ,
 \end{aligned}
\end{equation}
where primes in this proof are physical derivatives and
$\dot q_{\rm end}$ denotes variation of the outgoing slow flux
$A v_x$ at the moving end. Since $q''=q-Aq/a$ off $x_f$,
\[
 (qP'-q'P)'=-c q .
\]
At $x_f$ the Wronskian has common limiting value $-R_f p$,
because $q(x_f)=0$, $q'(x_f)=R_f$ and $P'$ grows at most
logarithmically. Integrating to the end gives
\begin{equation}\label{eq:wronskian}
 q(\ell)\dot q_{\rm end}=-R_f p+f(r_f)c .
\end{equation}
Matching the two fluxes, with $c=\dot C,-\dot C$, yields
\begin{equation}\label{eq:biascoeff}
 \dot C=\frac{R_f}{2 f(r_f)}(p_+-p_-).
\end{equation}

For $p=c=0$ the Wronskian vanishes to the left. Since
$q(0)=0$ and $q'(0)=f(\alpha)-A\alpha\ne0$, we have
$P(0)=0$ and the left variation vanishes. On the right
the jump in $P'$ is $-A\ell d$. As $q'(x_f)=R_f$, the
function $P=-A\ell d\,q/R_f$ has the required right data.
Uniqueness follows from the local transmission calculation in
Lemma~\ref{lem:transmit} applied to \eqref{eq:physP} with
$p=0$. Therefore
\begin{equation}\label{eq:lengthcoeff}
 \dot\ell=\ell d/v_{xx}(x_f),\qquad
 v_{xx}(x_f)=R_f/A\ne0 .
\end{equation}

\step{Step 3. Rank and independence}
We first identify the separated homogeneous problem of
Section~\ref{sec:connectcubic}.7 at $b=0$ in these coordinates.
With all $p,d$ zero, \eqref{eq:biascoeff} gives $\dot C=0$.
The calculation of \eqref{eq:lengthcoeff} then gives a zero
variation of $v,u$ and both lengths. Each remaining slow
component satisfies the homogeneous equation $d_i^2 W''=W$
on the full interval between reflections, with continuous
position and derivative in the original orientation. Its
Neumann conditions give zero by integration against $W$.
This proves injectivity. There are $2m+3$ equations
(two crossing conditions, $2m$ slow matches and one fast match)
and as many variables (two sets of initial positions, two lengths
and $C$). The simple zero continues for small $b$ and is the
symmetric one by uniqueness. The selected solutions at positive
$\delta$ also have $C=0$ and period $\mathcal P_\delta^*$ by
the identical conventions on both intervals.

We use \eqref{eq:globalphase} with the two equal selected angles.
Exchange of the two intervals negates $C$ and preserves
$\mathcal P$. Thus the first row acts on $\zeta_+-\zeta_-$
and the second on $\zeta_++\zeta_-$. At $b=0$ the coefficients
in \eqref{eq:rotate} and \eqref{eq:pd} per unit normalized
increment on one interval are
\begin{equation}\label{eq:phasepair}
 \begin{split}
 p(\Theta)&=a(0)^{-3/4}\sqrt{\kappa/(2\pi)}
                       (\sin\Theta-\cos\Theta),\\
 d(\Theta)&=a(0)^{-3/4}\sqrt{\pi/(2\kappa)}
                       (\sin\Theta+\cos\Theta),
 \end{split}
\end{equation}
where $\kappa$ uses $s=x/\ell$. By \eqref{eq:biascoeff} the
first harmonic for $C$ is a nonzero multiple of $p$.
By \eqref{eq:lengthcoeff} that for the period has coefficient
$2\ell/v_{xx}(x_f)\ne0$ on $d$. These are independent harmonics.
Continuity of the reduced derivative and of
Construction~\ref{con:transmission} preserves independence for
small $b$, uniformly on $I$. Formula \eqref{eq:theta} gives
\eqref{eq:width}. The bounds for arbitrary shadows follow from
Theorem~\ref{thm:matching}.

\step{Step 4. Attainable offsets}
After division by $h_0^{5/2}$ the leading linear map in
\eqref{eq:width} has determinant
$2H_C(\varphi_\delta)H_L(\varphi_\delta)$.
On $J$ its absolute value is bounded away from zero.
Let $B_J$ bound the inverse in the $\ell^1$ norm there.
For each scaled target of norm at most $K$, we apply the inverse
to the target minus the scaled error on $\norm{\eta}_1\le 2B_J K$.
Since the error tends to zero in $C^1$ on this fixed ball,
we obtain a contraction of the ball into itself for all
sufficiently small $\delta$ with $\varphi_\delta\in J$. The resulting waves have bounded
curvature by Theorem~\ref{thm:matching}(3). If $\varphi_\delta$
approaches a zero of either harmonic, the corresponding scaled
offset tends to zero for bounded $\eta$ by \eqref{eq:width}.
Both types of sequences occur, since $S>0$ and
$S/\delta+\theta$ passes through every angle modulo $2\pi$
infinitely often.
\end{proof}

In particular a prescribed bias of order $\delta$ with nonzero
leading coefficient cannot preserve these regular crossings
and the two specified reflections. This restriction concerns
the continuation of a given slow geometry. Other periodic
solutions can have different slow arcs or lose regularity at
the fold.

We now extend the range of diffusion lengths and connect
the waves to onset. We test the angle at the target and keep
that $\delta$ fixed along the path, allowing $A,C$ and the
period to vary.

\begin{corollary}\label{cor:widthpath}
For every fixed set of distinct $d_i>1$, every compact
interval $I\subset(2/3,8/9)$ and sufficiently small $|b|$,
the conclusions of Theorem~\ref{thm:width} hold on the
symmetric family of Theorem~\ref{thm:twocontacts}. Fix $A\in I$, $K>0$
and a closed angle interval on which $H_C H_L$ never
vanishes. For every sufficiently small $\delta>0$ with
$S/\delta+\theta$ in that interval modulo $2\pi$, every
target at this $A$ with
\[
 |C|+|\mathcal P-\mathcal P_\delta^*|\le K h_0^{5/2}
\]
is attained by a wave joined to the first positive-state
Turing threshold at $C=0$ by a path on which $A,C$ and
the period may vary.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:twocontacts} supplies the symmetric reference
and its rank for these diffusion lengths. At $b=0$ the
passive Neumann problems in Step~3 of the proof of
Theorem~\ref{thm:width} are invertible for each
$d_i>1$. The coefficients in \eqref{eq:biascoeff} and
\eqref{eq:lengthcoeff} are independent of those lengths.
Thus Steps~3 and~4 of that proof give independence
and attainability for the present diffusion lengths. The resulting waves
have bounded $\eta_\pm$, so $\zeta_\pm=O(\delta)$. At fixed
$A$ we can interpolate $(\zeta_+,\zeta_-)$ to zero in the simple
matching problem by \eqref{eq:join}. This joins each wave to the selected
one on the path of Theorem~\ref{thm:twocontacts}.
\end{proof}

\subsection{Explicit harmonics and a numerical comparison}\label{sub:harmonics}

We compute both harmonics at $b=0$. First consider the phase
shift on the selected symmetric quarter at fixed $A,b$.
The kinetics in \eqref{eq:Brown} are independent of $\delta$.
In the recursion of Lemma~\ref{lem:approx} there is no left
layer and the right slow displacement starts at order two.
The quarter prescribes the slow positions at the cut, with
no condition on their velocities. Hence the order-$h$ equations
are homogeneous. At fixed $A,b$ the reduced derivative for
the quarter is invertible by Lemma~\ref{lem:contractBrown}
for large $d_i$. For the range of Corollary~\ref{cor:widthpath},
any kernel vector would give one for the two intervals by
taking identical signed variations and $\dot C=0$. The slow
values at the cut have zero variation and the signed
derivatives agree. Step~3 in the proof of
Theorem~\ref{thm:width} gives a trivial kernel in this case
as well. Thus the first outer and length corrections vanish.
By \eqref{eq:theta} we have
$\ell_\delta^*=\ell+O(\delta^2)$ and $\theta=0$ in
\eqref{eq:width}. At $b=0$ the action is
\[
 S=\int_0^{x_f}\sqrt{1-3\alpha^2\cosh^2(x/3)}\dd x .
\]
For $(\eta_+,\eta_-)=(1,-1)$ the leading scaled bias in
\eqref{eq:width} is $B_1=2H_C$. For $(1,1)$ the leading scaled
quarter-length response is $L_1=H_L/2$, since the full period
is four times the common length. In the notation of Step~2
of the proof of Theorem~\ref{thm:width}, \eqref{eq:biascoeff}
and \eqref{eq:physP} give
\begin{equation}\label{eq:explicitH}
 B_1(\varphi)=\frac{R_f}{f(r_f)}p(\varphi),\qquad
 L_1(\varphi)=R_f\,\mathcal J\,p(\varphi)+
                    \frac{A\ell}{R_f}d(\varphi),
\end{equation}
where $p,d$ are given in \eqref{eq:phasepair}.
To compute $\mathcal J$, put $k^2=1-3\alpha^2$, $k>0$,
$t=\tanh(x/3)$, and set
\[
 D_0=k^{-4},\qquad D_1=k^{-4}-1,\qquad D_2=(1-k^2)^2/k^2 .
\]
Then $\mathcal J=J(\sqrt{1-\alpha^2})$ for the primitive
\begin{equation}\label{eq:J}
 J(t)=\frac{27}{\alpha^2}
 \left(-\frac{D_0}t+
 \frac{D_1+D_2/(2k^2)}{2k}\log\left|\frac{k+t}{k-t}\right|
 +\frac{D_2 t}{2k^2(k^2-t^2)}\right).
\end{equation}
In fact $\dd x/q^2=(27/\alpha^2)(1-t^2)^2
\dd t/(t^2(k^2-t^2)^2)=\dd J$. For zero bias variation $c=\dot C=0$,
$(P/q)'=-R_f p/q^2$ off the fold. The primitive \eqref{eq:J}
has zero constant term at $x=0$, giving $P'(0)=0$ for
$P=-R_f p q J$. It has the same regular constant on both sides
of $x_f$ after the simple pole and the logarithm are removed.
Thus the corresponding $P'$ has no jump after subtraction of
its logarithm. For the mass we add the right-hand solution
$-A\ell d\,q/R_f$ from Step~2 of the proof of
Theorem~\ref{thm:width}. The moving endpoint condition in
\eqref{eq:physP} now gives \eqref{eq:explicitH}.

Figure~\ref{fig:phase} compares \eqref{eq:explicitH} with
collocation at $A=3/4$, $b=C=0$ and
$\delta=S/(62\pi+\varphi)$. We divide the bias response
to opposite inputs and the quarter-length response to equal
inputs by their own analytic amplitudes, respectively
$0.194131$ and $186.394727$ to six decimals.

\begin{figure}[!htbp]
 \centering
% BEGIN paper/phase-figure.tex
\begin{tikzpicture}[x=.714cm,y=1.72cm,>=Stealth,font=\small]
% BEGIN paper/phase-points.tex
% Generated by checks/experiments.py for n=31.
\def\biasCos{0.70710678}
\def\biasSin{-0.70710678}
\def\biasData{0/0.71681497,
1/0.39544151,
2/0.01385552,
3/-0.36984222,
4/-0.69722869,
5/-0.91845433,
6/-0.99983390,
7/-0.92897593,
8/-0.71666983,
9/-0.39524266,
10/-0.01363655,
11/0.37004400,
12/0.69737970,
13/0.91853101,
14/0.99982615,
15/0.92888744}
\def\lengthCos{-0.72929042}
\def\lengthSin{-0.68420427}
\def\lengthData{0/-0.71984585,
1/-0.93081250,
2/-1.00005215,
3/-0.91702155,
4/-0.69436254,
5/-0.36597759,
6/0.01813219,
7/0.39948041,
8/0.72000131,
9/0.93089165,
10/1.00004161,
11/0.91692366,
12/0.69419490,
13/0.36576901,
14/-0.01834779,
15/-0.39967021}
% END paper/phase-points.tex
\draw[black!27,densely dotted] (0,-1)--(16,-1) (0,1)--(16,1);
\draw[black!65,->] (0,0)--(16.55,0);
\draw[black!65,->] (0,-1.04)--(0,1.22);
\foreach \x/\lbl in {0/0,4/{\pi/2},8/\pi,12/{3\pi/2},16/2\pi}{
    \draw[black!40] (\x,-1.04)--(\x,-1);
    \node[below] at (\x,-1.06) {$\lbl$};
}
\foreach \h in {-1,1}{\node[left] at (0,\h) {$\h$};}
\draw[very thick,blue] plot[domain=0:16,variable=\x,samples=120] (\x,{\biasCos*cos(22.5*\x)+\biasSin*sin(22.5*\x)});
\draw[very thick,plum,dashed] plot[domain=0:16,variable=\x,samples=120] (\x,{\lengthCos*cos(22.5*\x)+\lengthSin*sin(22.5*\x)});
\foreach \xx/\yy in \biasData {\draw[thick,blue,fill=white] (\xx,\yy) circle (2.6pt);}
\foreach \xx/\yy in \lengthData {\draw[thick,plum,fill=white] (\xx-.075,\yy-.031) rectangle (\xx+.075,\yy+.031);}
\node[above] at (16.29,.02) {$\varphi$};
\draw[very thick,blue] (1.3,1.37)--(2.6,1.37);
\draw[thick,blue,fill=white] (1.95,1.37) circle (2.6pt);
\node[right] at (2.75,1.37) {$B_1$, opposite inputs};
\draw[very thick,plum,dashed] (8.3,1.37)--(9.6,1.37);
\draw[thick,plum,fill=white] (8.875,1.339) rectangle (9.025,1.401);
\node[right] at (9.75,1.37) {$L_1$, equal inputs};
\end{tikzpicture}%
% END paper/phase-figure.tex
 \caption{Bias and quarter-length harmonics (curves) with
 finite-diffusion estimates (markers), each response scaled
 by its own analytic amplitude.}
 \label{fig:phase}
\end{figure}

At $\varphi=j\pi/8$, $0\le j<16$, we used cubic collocation
for the stationary quarter and its first variations with
$d_2=10$. The variables were $(u,\delta u_x,v,v_x,w_2,(w_2)_x)$
and the length. At the Neumann end we used
$F(0)=-\delta^2\alpha/9$ with $\alpha=\sqrt{5/24}$.
This agrees with the selected observation through order
$\delta^2$ by \eqref{eq:arcBrown}. For equal increments of
this datum on the signed intervals we fixed all terminal
positions. For opposite increments we fixed the fast terminal
value and all terminal momenta to first order, with bias free.
We used physical increments $h_0^2(1,\pm1)$ and divided the
responses by $h_0^{5/2}$. Thus the linear solves use input
$h_0^{-1/2}$ on the positive interval.

To compare these increments with \eqref{eq:width}, note that
$h_\pm/h_0=\ell/\ell_\pm\to1$. Also, at the reflection
$\mathcal O_{\pm,*}=-h_\pm^2 u_{\pm,*}''(0)$ in normalized
distance, so $D_z\mathcal O_{\pm,*}=O(\delta^2)$ by
\eqref{eq:series}. On the matching graph, for bounded $\eta$ we have
$D_\eta z=O(h_0^{5/2})$ by \eqref{eq:globalphase}. Hence the
variation of the reference and of the lengths in $h_\pm h_0\eta_\pm$
contributes only $o(h_0^2)$ to the linearized data. Thus
$D_\eta(\mathcal O_+,\mathcal O_-)^{\mathsf T}=h_0^2(I_2+o(1))$,
giving the limiting responses \eqref{eq:explicitH}.

For these runs and Section~\ref{sec:gain} we used
\texttt{solve\_bvp} with refinement index $k=1,2$. We combined
$k\max(240,\lceil3/\delta\rceil)$ uniform subintervals of
$[0,1]$ with $191k$ equally spaced points including both ends
of $[1-24\delta/\ell,1]$, using $\ell=\ell(3/4,0)$ for the mesh.
Residual tolerances were $2\cdot10^{-6}/k^2$ for the stationary
quarter and $2\cdot10^{-5}/k^2$ for each variation. The corresponding
boundary tolerances were $10^{-12}$ and $2\cdot10^{-10}$.
The two grids gave differences below $10^{-5}$ for the bias
and $0.01$ for the quarter length after division by $h_0^{5/2}$
and before division by the respective amplitudes.

As a check with feedback, take $A=3/4$, $d_2=10$, $b_2=0.015$
and $C=0$, within Corollary~\ref{cor:box}. We kept
$F(0)=-\delta^2\sqrt{5/24}/9$ and used residual tolerance
$4\cdot10^{-7}/k^2$ and boundary tolerance $10^{-12}$.
At $\delta=1/320$ the computed quarter length was $4.28816$.
At the first $u=r_f$ the two computed velocities were about
$0.00019623$ and $-0.00980246$. Their weighted sum
$A v_x+b_2(w_2)_x$ was about $1.4\cdot10^{-7}$, compared with
$8.3\cdot10^{-6}$ at $\delta=1/40$. These finite comparisons
illustrate the limiting tangency.
% END paper/selection.tex
% BEGIN paper/gain.tex
\section{Many local returns at fixed kinetics}\label{sec:gain}

The phase in \eqref{eq:foldwindow} can separate branches even
when all reaction coefficients are fixed. We give a family in
which a diffusing species controls the gain of an inhibitor. Its
mean equation supplies the critical point of the reduced return.
The choice of a quartic in that equation will cancel the
first-order shift due to the front.

\subsection{A polynomial system}

Write the $m\ge2$ slow components as $v=v_1,v_2,\ldots,v_{m-1},w$.
Keep $f(u)=u-u^3$ and set $\Psi(u)=u^4-4u^2/3$.
Here $A_c=3/4$ denotes a reference gain, distinct from the
contact value in \eqref{eq:gapcontact}. For $A$ near $A_c$ use the arc \eqref{eq:arcBrown} with
length $\ell(A,0)$ and define
\begin{equation}\label{eq:meanpsi}
 M(A)=\frac1{\ell(A,0)}\int_0^{\ell(A,0)}
                \Psi(\alpha\cosh(x/3))\dd x,\qquad
 g(w)=(w-A_c)^2-\sum_{j=0}^2\frac{M^{(j)}(A_c)}{j!}(w-A_c)^j .
\end{equation}
Only the three constant Taylor coefficients enter the kinetics.
For fixed $\mu>0$ consider
\begin{equation}\label{eq:gain}
 \begin{split}
 u_t&=\delta^2 u_{xx}+f(u)-w v-\sum_{i=2}^{m-1}b_i v_i,\\
 (v_i)_t&=d_i^2(v_i)_{xx}+u-v_i,\qquad 1\le i\le m-1,\quad d_1=1,\\
 w_t&=\mu^{-1}w_{xx}+\tau-g(w)-\Psi(u).
 \end{split}
\end{equation}
When $m=2$ the sum is empty. We impose a reflection at $x=0$
and $u=v_i=w_x=0$ at $x=\ell$. Reflection at this cut reverses
the signs of $u,v_i$ and preserves $w$. We use $A=w(0)$ as a
coordinate in the matching problem. In particular $A$ is now
part of the solution.

\begin{theorem}\label{thm:gain}
Fix distinct $d_i>1$ for $2\le i\le m-1$. For each sufficiently
small fixed $\mu>0$ and then all sufficiently small fixed $|b|$,
there is a value $\tau_0=\tau_0(\mu,b)=O(\mu+|b|)$ independent
of $\delta$ with the following property. For every positive
$E(\delta)\to0$ with $E/\sqrt\delta\to\infty$, at $\tau=\tau_0$
and every sufficiently small $\delta>0$, system \eqref{eq:gain}
has at least
\begin{equation}\label{eq:count}
 c\,\delta^{-1/4}\sqrt{E(\delta)}
\end{equation}
periodic solutions of different least periods. They form regular
shadows of the same limiting canard, with four crossings and
two fronts. The limiting slow velocity is nonzero at each crossing.
The solutions can all be required to have
$F(u(0),v(0),\ldots,w(0))=\delta E(\delta)/\ell_c$,
where $\ell_c$ is the common limiting quarter length and $F$
denotes the first reaction in \eqref{eq:gain}. They lie on
different connected components in the local matching set of
Theorem~\ref{thm:split}. All the coefficients $b_i$ may be nonzero.
\end{theorem}

\begin{proof}
We locate the minimum of the reduced mean and compute its
response to a mass at the crossing. After estimating the shift
of the minimum due to the front, we transfer the count of
Theorem~\ref{thm:split} from a fixed observation coordinate
to a prescribed value of $F$ at the reflection.

\step{Step 1. A fold supplied by the mean}
On the positive quarter we divide the terminal velocity condition
for $w$ by $\mu\ell$. The residual is then
\begin{equation}\label{eq:gainmean}
 \frac{w_x(\ell)}{\mu\ell}
  =\frac1\ell\int_0^\ell (g(w)+\Psi(u)-\tau)\dd x ,
\end{equation}
since $w_x(0)=0$. This expression extends smoothly to $\mu=0$
for the reduced arcs of Lemma~\ref{lem:outer}. At $\mu=b=0$
we have $w\equiv A$. For fixed $A$ the reduced equations
$\sigma=0$, $v(\ell)=0$ have a simple solution in $v(0),\ell$
by \eqref{eq:energyBrown}--\eqref{eq:arcBrown} and the rank
calculation of Lemma~\ref{lem:contractBrown} with the sums
empty. Each additional equation for $v_i$ with $(v_i)_x(0)=0$,
$v_i(\ell)=0$ is uniquely solvable. Finally
\eqref{eq:gainmean} gives $\tau=g(A)+M(A)$ with derivative
$-1$ of the residual in $\tau$. Thus the graph over $A$ has
a nondegenerate minimum at $A_c$, with value zero.

For small $\mu,b$ the graph persists by the implicit function
theorem, as does its minimum. Define $\tau_0$ to be this reduced
minimum, $A_f$ its location and $\ell_c$ the corresponding length.
The simple system at fixed $A$ and the nonzero second derivative
at $A_f$ imply the rank and two nonvanishing conditions of
Corollary~\ref{cor:loss}. Indeed the remaining variables and
$\tau$ are local coordinates for the equations at fixed $A$.
The derivative of length along the graph is strictly positive
at the minimum since $\p_A\ell(A,0)>0$. The action derivative
there is also strictly positive. At $\mu=b=0$ its value is
\[
 \frac94\int_0^{x_f}\frac{\cosh^2(x/3)}
                  {\sqrt{1-3\alpha^2\cosh^2(x/3)}}\dd x>0 .
\]
The moving endpoint gives no boundary term, and the integrable
singularity follows from the simple zero.
Both derivatives persist by smooth dependence.

\step{Step 2. Nonzero transmission}
We compute the coefficient of a mass $d$ with $p=0$ in the
variation of $\tau$ at fixed $A$ and $\mu=b=0$. To pass to this limit we vary the residual
$w_x(\ell)/(\mu\ell)$ in \eqref{eq:gainmean}. The equation
for the variation of $w$ has right side $\mu$ times the
variation of the integrand, including the principal value and
mass in \eqref{eq:linearreturn}. After integration, the factor
$\mu$ cancels in the divided residual. Its variation extends
smoothly to $\mu=0$ by \eqref{eq:log}, integrating the
subtracted pole explicitly. The variation of $w$ itself
vanishes at $\mu=0$ since its initial position is fixed.

By \eqref{eq:lengthcoeff} we have $\dot\ell=A\ell d/R_f$.
The variation of $u$ at fixed physical $x$ vanishes before
$x_f$, equals $-\dot\ell u_x$ after $x_f$, and includes
$\ell d$ times unit mass at $x_f$. Indeed, $p=0$ and the bias
variation $c$ is zero. Step~2 of the proof of
Theorem~\ref{thm:width} gives $P=-A\ell d\,q/R_f$ to the
right of $x_f$ in \eqref{eq:physP}.
Consequently \eqref{eq:gainmean} gives
\begin{equation}\label{eq:gaincoef}
 \dot\tau=\left(\Psi'(r_f)+
         \frac{A}{R_f}\big(\Psi(r_f)-M(A)\big)\right)d .
\end{equation}
Indeed the integral on the right arc contributes
$-\dot\ell(\Psi(1)-\Psi(r_f))$ before division by $\ell$,
the moving endpoint contributes $\dot\ell\Psi(1)$, and the
variation of $1/\ell$ contributes $-M(A)\dot\ell/\ell$ to
the mean of $\Psi$.

To check the sign put $a_2=\alpha^2=5/24$ and
$T=\arcosh(1/\alpha)$ at $A_c$. Integrating the squares and
fourth powers of $\cosh$ gives
\begin{equation}\label{eq:Mexplicit}
 M(A_c)=\frac{3a_2^2}{8}-\frac{2a_2}3+
  \left(\frac{2+3a_2}{8}-\frac23\right)\frac{\sqrt{1-a_2}}{T}
  <-\frac{8}{25}.
\end{equation}
Here $T<3/2$ by the first three nonzero Taylor terms of $\cosh$
and $\sqrt{1-a_2}>0.88$. Since $\Psi(r_f)=-1/3$,
$\Psi'(r_f)=-4r_f/3$ and $A_c/R_f=-9\sqrt3$, the coefficient
in \eqref{eq:gaincoef} is strictly negative. Thus the harmonic
$L$ in \eqref{eq:foldconstants} is nonzero by the independent
sine and cosine combinations in \eqref{eq:phasepair}, also for
small $\mu,b$ by continuity.

The inequality $M(A_c)<-8/25$ in \eqref{eq:Mexplicit} also
gives tangency with nonzero velocity.
For $0\le x\le x_f/2$ in the unperturbed arc,
$u^2\le(a_2+\alpha r_f)/2<0.24$, so $\Psi(u)>-0.27$.
For $x_f/2\le x\le x_f$ we have $\Psi(u)\ge-1/3$.
Therefore
\[
 \lim_{(\mu,b)\to0}\frac{w_x(x_f(\mu,b))}{\mu}
      =\int_0^{x_f}\big(\Psi(u)-M(A_c)\big)\dd x>0 ,
\]
where $x_f(\mu,b)$ is the continued crossing at the reduced
minimum. The other crossings follow by symmetry.

\step{Step 3. Cancellation of the front correction}
For every fixed small $\mu>0,b$ the selected graph over $A$
differs in $C^2$ from the reduced graph by $O(\delta^2)$.
Indeed all reactions are independent of $\delta$ and there is
no layer at the initial end. In \eqref{eq:series} a terminal
slow value has no first-order contribution from the layer.
For the derivative of $w$ the possible first-order contribution
is proportional to
\[
 \int_0^\infty\left(\Psi(\tanh(y/\sqrt2))-\Psi(1)\right)\dd y
 =\sqrt2\int_0^1(1/3-t^2)\dd t=0 .
\]
The half front is exactly the frozen one used here since
$v_i(\ell)=0$ for every $i$. Thus the first-order system at fixed
$A$ is homogeneous and invertible. This proves the estimate,
including the derivatives, by Theorem~\ref{thm:matching}(1).
In particular $\tau_c(\delta)=\tau_0+O(\delta^2)$.

\step{Step 4. Counting solutions at the same physical observation}
Let $t$ be the displacement of $A$ from the critical point
of the selected graph. With
$R=\delta^{3/4}\sqrt E$ we have $\delta^2=o(R^2)$.
Hence Theorem~\ref{thm:split} applies with the fixed target
$\tau_0$. The count is unchanged if we require the stated common
value of $F$ in place of $\zeta=E$. In fact the observed value is
\[
 F_*(0)+\frac{\delta}{\ell}\zeta,\qquad
 F_*(0)=-h^2u_*''(0)=O(\delta^2)
\]
with the latter bound also for data derivatives. The data on
the graph have $\zeta$ derivatives of order $\delta^{3/2}$
by \eqref{eq:globalphase}. The observation is therefore strictly
increasing in $\zeta$, and for $t=O(R)$ the required value is
attained at a continuous $\zeta=E(1+o(1))$. Indeed
$\ell\to\ell_c$ and $\delta^2=o(\delta E)$.
By \eqref{eq:foldwindow} the strict signs at the vertical
boundaries and midpoints in Step~3 of the proof of
Theorem~\ref{thm:split} persist. Intersecting with this
continuous choice of $\zeta$ therefore gives the same count
of separated components.

The selected length has $t$ derivative bounded below by a positive
constant. Its perturbation at these points is $O(R^2)=o(\delta)$
by \eqref{eq:zbound}. Thus points separated as in
Theorem~\ref{thm:split} have distinct lengths. The reflected
extension has least period $4\ell$ since the only zeros of $u$
are the transverse cuts and its sign reverses after $2\ell$,
as in Theorem~\ref{thm:Brown}. All the solutions are regular
shadows since $\zeta\to0$ and the data approach the same reduced
minimum. This proves \eqref{eq:count}.
\end{proof}

For example, $E=\delta^\beta$ with $0<\beta<1/2$ gives at least
$c\delta^{-1/4+\beta/2}$ distinct periods at a common value of
the reaction at the reflection. The curvatures there grow like
$E/\delta$. The separation is within a fixed local description
of the return. A path leaving that neighborhood could connect
different components.

\subsection{A fixed-parameter comparison}\label{sub:gainnumeric}

To illustrate the effect of the observation, take $m=2$,
$\mu=10^{-3}$ and $\delta=1/160$ in \eqref{eq:gain}. In
Figure~\ref{fig:gain} we prescribed either $F(0)=0$ or
$F(0)=F_0=\delta^{5/4}/\ell(A_c,0)$. The curves join collocation
values of $\tau$ at initial gains $w(0)=3/4+j/8000$,
$-48\le j\le48$, using every fourth point for the zero observation.
We solved for the length and $\tau$ on the quarter with unknowns
$(u,\delta u_x,v,v_x,w,w_x/\mu)$. We used the grids of
Section~\ref{sub:harmonics} and the same collocation solver,
with residual tolerance $2\cdot10^{-6}/k^2$ and boundary
tolerance $10^{-11}$ for both sets of problems.

\begin{figure}[!htbp]
 \centering
% BEGIN paper/gain-figure.tex
\begin{tikzpicture}[x=.91cm,y=3.15cm,font=\small,>=Stealth]
% BEGIN paper/gain-points.tex
% Generated by checks/gain.py. Coordinates are scaled in the source.
\def\gainObserved{(-6.000,-1.2064681)
(-5.875,-1.0717878)
(-5.750,-0.9424924)
(-5.625,-0.8486560)
(-5.500,-0.8169625)
(-5.375,-0.8514943)
(-5.250,-0.9355346)
(-5.125,-1.0480903)
(-5.000,-1.1728961)
(-4.875,-1.2990643)
(-4.750,-1.4194301)
(-4.625,-1.5290843)
(-4.500,-1.6244334)
(-4.375,-1.7026459)
(-4.250,-1.7613340)
(-4.125,-1.7983796)
(-4.000,-1.8118599)
(-3.875,-1.8000653)
(-3.750,-1.7616367)
(-3.625,-1.6959057)
(-3.500,-1.6036153)
(-3.375,-1.4883503)
(-3.250,-1.3591096)
(-3.125,-1.2337147)
(-3.000,-1.1391365)
(-2.875,-1.1006130)
(-2.750,-1.1242054)
(-2.625,-1.1959197)
(-2.500,-1.2960653)
(-2.375,-1.4086657)
(-2.250,-1.5228096)
(-2.125,-1.6312769)
(-2.000,-1.7291354)
(-1.875,-1.8128054)
(-1.750,-1.8795004)
(-1.625,-1.9269077)
(-1.500,-1.9530169)
(-1.375,-1.9560557)
(-1.250,-1.9345258)
(-1.125,-1.8873729)
(-1.000,-1.8143806)
(-0.875,-1.7169747)
(-0.750,-1.5997550)
(-0.625,-1.4730499)
(-0.500,-1.3556878)
(-0.375,-1.2733895)
(-0.250,-1.2465069)
(-0.125,-1.2760161)
(0.000,-1.3467033)
(0.125,-1.4403530)
(0.250,-1.5427595)
(0.375,-1.6442709)
(0.500,-1.7384529)
(0.625,-1.8208599)
(0.750,-1.8882293)
(0.875,-1.9380044)
(1.000,-1.9680665)
(1.125,-1.9766052)
(1.250,-1.9620966)
(1.375,-1.9233977)
(1.500,-1.8600113)
(1.625,-1.7726435)
(1.750,-1.6642778)
(1.875,-1.5420623)
(2.000,-1.4198965)
(2.125,-1.3194454)
(2.250,-1.2637405)
(2.375,-1.2630090)
(2.500,-1.3089182)
(2.625,-1.3843276)
(2.750,-1.4734963)
(2.875,-1.5651198)
(3.000,-1.6516278)
(3.125,-1.7278990)
(3.250,-1.7903004)
(3.375,-1.8360926)
(3.500,-1.8630897)
(3.625,-1.8694844)
(3.750,-1.8537961)
(3.875,-1.8149364)
(4.000,-1.7524312)
(4.125,-1.6668973)
(4.250,-1.5609573)
(4.375,-1.4408409)
(4.500,-1.3186483)
(4.625,-1.2136531)
(4.750,-1.1478344)
(4.875,-1.1335115)
(5.000,-1.1655239)
(5.125,-1.2282302)
(5.250,-1.3059151)
(5.375,-1.3868858)
(5.500,-1.4632425)
(5.625,-1.5296705)
(5.750,-1.5824523)
(5.875,-1.6188387)
(6.000,-1.6366872)}
\def\gainZero{(-6.000,-1.1559291)
(-5.500,-1.2174155)
(-5.000,-1.2768719)
(-4.500,-1.3330119)
(-4.000,-1.3829274)
(-3.500,-1.4256936)
(-3.000,-1.4634516)
(-2.500,-1.4986316)
(-2.000,-1.5308102)
(-1.500,-1.5572648)
(-1.000,-1.5764508)
(-0.500,-1.5899151)
(0.000,-1.6002194)
(0.500,-1.6075368)
(1.000,-1.6094205)
(1.500,-1.6040158)
(2.000,-1.5924391)
(2.500,-1.5772193)
(3.000,-1.5588469)
(3.500,-1.5350958)
(4.000,-1.5040208)
(4.500,-1.4665256)
(5.000,-1.4250540)
(5.500,-1.3801629)
(6.000,-1.3297263)}
\def\gainRoots{-4.6596330,-3.3867756,-2.2752696,-0.6515904,0.1982391,1.9170781,2.7859674,4.3146548,5.5663436}
% END paper/gain-points.tex
\node at (0,-.38) {$m=2,\quad \mu=10^{-3},\quad \delta=1/160,\quad
                   F_0=\delta^{5/4}/\ell(A_c,0)$};
\foreach \y in {-2,-1.5,-1}{
   \draw[black!27,densely dotted] (-6,\y)--(6,\y);
   \draw (-6.08,\y) node[left] {$\y$}--(-6,\y);
}
\draw[black!70,->] (-6,-2.06)--(-6,-.71) node[left] {$10^4\tau$};
\draw[black!70,->] (-6,-2.06)--(6.3,-2.06);
\foreach \xx in {-6,-4,...,6}{
  \draw (\xx,-2.06)--(\xx,-2.085) node[below] {$\xx$};
}
\node[below] at (0,-2.22) {$10^3(w(0)-3/4)$};
\draw[ink,densely dotted,thick] (-6,-1.5)--(6,-1.5);
\draw[plum,dashed,thick] plot coordinates {\gainZero};
\draw[blue,very thick] plot coordinates {\gainObserved};
\foreach \xx in \gainRoots {\draw[ink,thick,fill=white] (\xx,-1.5) circle (2.1pt);}
\draw[blue,very thick] (-5.75,-.592)--(-4.85,-.592);
\node[right] at (-4.77,-.592) {$F(0)=F_0$};
\draw[plum,dashed,thick] (-2.03,-.592)--(-1.13,-.592);
\node[right] at (-1.05,-.592) {$F(0)=0$};
\draw[ink,densely dotted,thick] (1.42,-.592)--(2.32,-.592);
\draw[ink,thick,fill=white] (1.87,-.592) circle (2.1pt);
\node[right] at (2.4,-.592) {Fixed $\tau$, $F(0)=F_0$};
\end{tikzpicture}%
% END paper/gain-figure.tex
 \caption{Joined samples for \eqref{eq:gain} and nine
 separate solves (circles) at $\tau=-1.5\cdot10^{-4}$.}\label{fig:gain}
\end{figure}

We then prescribed $\tau=-1.5\cdot10^{-4}$ and $F(0)=F_0$,
leaving $w(0)$ free. Each sign change of the sampled residual
gave initial data for a new solve. The nine resulting values
of $4\ell$ ranged from $16.80546$ to $17.30461$ with consecutive
differences greater than $0.04$. Changing from $k=1$ to $k=2$
changed these periods by less than $3\cdot10^{-7}$. The
computations neither identify the illustrative level with
the reduced minimum $\tau_0$ nor give an exhaustive count.
% END paper/gain.tex
% BEGIN paper/discussion.tex
\section{Scope and open questions}\label{sec:discussion}

The slope test in Proposition~\ref{prop:germs} uses the
acceleration at one point. The return in
Theorem~\ref{thm:matching} depends on entire slow arcs
and their fast end orbits. To connect that return to
a bifurcation we used additional global information in
Definition~\ref{def:route}. Proposition~\ref{prop:globalno}
shows why the local tests for the threshold and pulse
cannot replace it.

For the question raised in \cite[\S12.3]{VDK}, the cubic
system exhibits crossings with several active slow species
and a connection from onset. The pulse of
Theorem~\ref{thm:pulse} forms on a nearly constant saddle
background before any regular slow crossing. The initiation
of an additional spike on an existing large cycle, as
in \cite[\S8.2]{VDK}, remains a separate problem. Activating
secondary feedback gives the exact return in
Theorem~\ref{thm:cubicpath}(2). Small inhibitory weights
also allow a path to regular canards at other values of $A$.

The path in Theorem~\ref{thm:connect} allows the period to
vary. It leaves open the behavior under continuation on
a prescribed domain or at a fixed Fourier mode.

A second question concerns the other root of
\eqref{eq:rootcontact} when it is positive. At a repeated root
the derivative $6j-T_z$ in the curvature variable
$j=2z_{xx}(0)$ vanishes. For the smaller simple root
there is no exponent satisfying \eqref{eq:nucontact}. The proof
also relies on a reflection and gives no classification
of all diffusive solutions close to a quadratic contact.

Finally, the co-periodic instability near onset in
Theorem~\ref{thm:LS} leaves the temporal spectra of the
long canards undetermined.

% END paper/discussion.tex
\appendix
% BEGIN paper/airy.tex
\section{The two real coefficients of the inhomogeneous Airy equation}
\label{sec:airy}

The normalization matters because the coefficient of the point
mass in \eqref{eq:distlim} enters the slow velocity directly.
We give the calculation for the signed coordinate used in
\eqref{eq:Airy}. The oscillatory integrals are the classical
Airy and Scorer integrals \cite[\S\S9.5, 9.12]{DLMF}.

\begin{lemma}\label{lem:airy}
For $\kappa>0$ and real $c_1,c_2$ there is exactly one pair
$(Y,p)$ with $Y$ bounded on $\R$, $Y''+\kappa T Y=p$, and
\eqref{eq:Ytail} at $+\infty$. The number $p$ and the symmetric
integral $d=\lim_{R\to\infty}\int_{-R}^R Y(T)\dd T$ are given by
\eqref{eq:pd}.
\end{lemma}

\begin{proof}
We prove uniqueness by an energy estimate. We then construct
a solution whose oscillatory tail determines $p$ and $d$, and
verify that its symmetric integral equals $d$.

\step{Step 1. Uniqueness}
For a difference with zero oscillatory data, \eqref{eq:Ytail}
gives $Y=O(T^{-1})$, $Y'=O(T^{-1/2})$ at $+\infty$.
At the negative end every bounded solution has these respective
bounds in $|T|$. Indeed on $[-3R/2,-R/2]$ comparison with a
constant $2|p|/(\kappa R)$ and decaying exponentials of rate
$\sqrt{\kappa R/2}$ from the ends gives the value bound at $-R$.
The equation and a difference quotient of length $R^{-1/2}$
give the derivative bound. Hence the energy
\[
 \mathcal{E}(T)=\tfrac12 Y'^2+\tfrac12\kappa T Y^2-pY,
 \qquad \mathcal{E}'(T)=\tfrac12\kappa Y^2
\]
has zero limits at both ends, proving uniqueness of $Y$ and $p$.

\step{Step 2. An integral solution}
For real $d,p$ set
\begin{equation}\label{eq:airyint}
 I(T)=\int_0^\infty \exp\!\left(\ii(Tz-z^3/(3\kappa))\right)\dd z,
 \qquad
 Y=\pi^{-1}\Re\big((d-\ii\pi p/\kappa) I\big).
\end{equation}
The ray of angle $-\pi/6$ gives the same integral and permits
differentiation. In rotating the contour the modulus on the
connecting arc of radius $r$ and angle $-\theta$ is bounded by
$\exp(-c r^3\theta+|T|r\theta)$, $0\le\theta\le\pi/6$,
so the arc integral vanishes also with a factor $z$.
Integration of the $z$ derivative on the ray gives
$I''+\kappa T I=\ii\kappa$. For $T<0$ the ray immediately gives
$|I|=O(1/|T|)$ and $|I'|=O(|T|^{-2})$ at infinity.

For $T>0$ we substitute $z=\sqrt{\kappa T}\,t$. The phase is
$\Lambda(t-t^3/3)$ with $\Lambda=\sqrt{\kappa}\,T^{3/2}$.
For amplitudes $1,t$ the integral in $t$ has leading term
$\sqrt{\pi/\Lambda}\exp(\ii(2\Lambda/3-\pi/4))$
with error $O(\Lambda^{-1})$. 
Off a fixed neighborhood of $1$ we integrate by parts using
$1/(\ii\Lambda(1-t^2))$. The differentiated quotient is
integrable at infinity for both amplitudes. With a smooth cutoff
near $1$ we set $r=(t-1)\sqrt{(t+2)/3}$, so the phase is
$\Lambda(2/3-r^2)$ and the transformed amplitude at zero is one.
We subtract a smooth cutoff equal to one at zero. The remaining
amplitude is $r$ times a smooth compactly supported function and
one integration by parts suffices. Extending the cutoff Gaussian
to the whole line costs $O(\Lambda^{-1})$ by the same integration
away from zero. Its value follows by letting $\eps\downarrow0$
in $\sqrt{\pi/(\eps+\ii\Lambda)}$, with the tails controlled by
integration by parts.

Consequently, with $\phi=\frac23\sqrt{\kappa}T^{3/2}$,
\[
 I(T)=\sqrt{\pi\kappa}(\kappa T)^{-1/4}
            \e^{\ii(\phi-\pi/4)}+O(T^{-1}),
\quad
 I'(T)=\ii\sqrt{\pi\kappa}(\kappa T)^{1/4}
            \e^{\ii(\phi-\pi/4)}+O(T^{-1/2}).
\]
In \eqref{eq:airyint} this gives \eqref{eq:Ytail} with
\[
 (c_1,c_2)=\sqrt{\kappa/(2\pi)}
       (d-\pi p/\kappa,\,d+\pi p/\kappa).
\]
The map is invertible with inverse \eqref{eq:pd}.

\step{Step 3. The symmetric integral}
Truncating the real integral and using the uniform tail estimate
on bounded $T$ intervals gives
\[
 \int_{-R}^R I(T)\dd T
 =2\int_0^\infty\frac{\sin(Rz)}{z}
                         \e^{-\ii z^3/(3\kappa)}\dd z .
\]
A smooth cutoff equal to one near zero contributes $\pi+o(1)$.
Indeed the difference after replacing the exponential by one
there is $o(1)$ by integration by parts. For the remaining
sine integral one may insert $\e^{-\eps z}$, integrate the
cosine integral in $R$ to get $\arctan(R/\eps)$, and then remove
the damping using the uniform tail bound $C/(Rz)$.
On the complement of the cutoff we split the sine into exponentials.
For the negative sign the phase derivative has modulus
$R+z^2/\kappa$ and integration by parts gives $O(R^{-1})$.
For the positive sign use a smooth cutoff on
$1/2<z/\sqrt{\kappa R}<3/2$ about the stationary point.
Here we set $t=z/\sqrt{\kappa R}$ and
$r=(t-1)\sqrt{(t+2)/3}$ as in Step~2. Since
$\dd z/z=\dd t/t$, the contribution is $O(R^{-3/4})$.
Off that neighborhood the derivative is bounded below in modulus
by $c(R+z^2/\kappa)$, so integration by parts again gives
$O(R^{-1})$. Thus the integral of $I$ tends to $\pi$ and that
of $Y$ to $d$.
\end{proof}
% END paper/airy.tex
% BEGIN paper/contact-operator.tex
\section{Regularity of the equations for the squared speed}
\label{sec:contactoperator}

We prove Lemma~\ref{lem:contactsolve}. A divided difference at
the reflection could cost a derivative of the unknown $L$.
The integral starting at the fold compensates for this loss,
even when the two points coincide.

\begin{proof}[Proof of Lemma~\ref{lem:contactsolve}]
We first bound the integral operators. We then solve for the
low Taylor coefficients and estimate the remaining derivatives
on a rescaled interval.

\step{Step 1. Estimates independent of the division point}
On $[-1,1]$, for $|b|\le1/2$, put
\[
 I f(y)=\int_0^1 t f(ty)\dd t,\qquad
 D_b g(y)=\frac{g(y)-g(b)}{y-b},\qquad
 A_b f=D_b I\big((y-b)f\big).
\]
For every $n\ge0$,
with a numerical $C$ independent of $n,b$,
\begin{equation}\label{eq:operatorbound}
 \|(D_b I f)^{(n)}\|_\infty
 \le\frac{\|f^{(n+1)}\|_\infty}{(n+1)(n+3)},\qquad
 \|(A_b f)^{(n)}\|_\infty
 \le\frac{C}{n+1}\|f^{(n)}\|_\infty .
\end{equation}
The first bound follows by integrating the derivative over
the segment from $b$ to $y$. For the second we take smooth $f$
and write $g=I((y-b)f)$. Then
\[
 g^{(n)}(q)=\int_0^1 t^{n+1}\big((tq-b)f^{(n)}(tq)
                         +n f^{(n-1)}(tq)\big)\dd t ,
\]
omitting the last term for $n=0$. When $|y-b|\ge |b|/2$
and $y\ne b$, use for $n\ge1$
\[
 (y-b)(D_b g)^{(n)}(y)=g^{(n)}(y)
       -n\int_0^1 r^{n-1}g^{(n)}(b+r(y-b))\dd r .
\]
On this segment $|tq-b|\le3|y-b|$. The two contributions
with $f^{(n)}$ cost at most $6|y-b|\|f^{(n)}\|_\infty/(n+2)$.
In the difference of the terms with $n f^{(n-1)}$ the change
in argument is $t(1-r)|y-b|$. The multiplier is bounded using
$n^2\int_0^1 r^{n-1}(1-r)\dd r/(n+3)\le1/(n+1)$.
For $n=0$ we estimate $g(y)-g(b)$ directly.

When $|y-b|<|b|/2$, every $q$ on the segment has
$|q|\ge |b|/2$. Differentiating $qg'+2g=(q-b)f$ gives
\[
 qg^{(n+1)}=(q-b)f^{(n)}+n f^{(n-1)}-(n+2)g^{(n)}.
\]
Here $|tq-b|\le3|q|$ and the terms involving $f^{(n-1)}$
together are bounded by
\[
 n(n+2)\int_0^1 t^{n+1}(1-t)\dd t\ |q|\|f^{(n)}\|_\infty
   \le |q|\|f^{(n)}\|_\infty .
\]
Thus $|g^{(n+1)}(q)|\le C\|f^{(n)}\|_\infty$ there.
Averaging with weight $r^n$ proves \eqref{eq:operatorbound}.
Continuity covers the remaining point $y=b=0$. Approximation
by polynomials gives the second estimate on $C^n$, including
the extension at $y=b$. It also gives continuity in $b$ for
each fixed input. Parameter derivatives of order $l$ are
continuous into $C^n$ from inputs in $C^{n+l+1}$ by the
undivided integral for $D_b$ as an average of a derivative.

\step{Step 2. Invertibility on finite Taylor polynomials}
We rescale by $z=e y$, $\beta=e b$ with $e>0$ small. In this proof
$J,L$ denote the rescaled functions, $W=\omega+e\int_b^y L$,
and coefficients are evaluated at $(e y,W)$ unless specified.
The right side for $J$ in \eqref{eq:contactQ} becomes
\begin{equation}\label{eq:rescaleJ}
 D_b I\left(\frac{T(e y,W)-T(0,\omega)}e\right)
   + A_b\big(M[L,L]J\big).
\end{equation}
The difference quotient inside $I$ has a smooth extension at
$e=0$ by the integral of the differential. Its $y$ derivative
is $T_z+T_w L$. The right side for $L$ is as in
\eqref{eq:contactQ} with rescaled argument $b+t(y-b)$.
Denote the two right sides together by $\Phi$.

At $e=b=0$ and the contact data the constant functions
$j,l=2R/j$ solve the equations by \eqref{eq:rootcontact}.
The derivative of $\Phi$ acts separately on each monomial
$y^n$. With $m_0=M[l,l]$, the fixed vector equations on its
coefficients are
\[
\begin{aligned}
 (n+3)\dot J_n&=m_0\dot J_n+
    \big(T_w/(n+1)+2j M[l,\cdot]\big)\dot L_n,\\
 \dot L_n&=-\frac{l}{j}\frac{n+1}{2n+1}\dot J_n .
\end{aligned}
\]
The second formula uses $\int_0^1 t^{n-1/2}\dd t=2/(2n+1)$.
After elimination the coefficient of $\dot J_n$ is
\[
 n+3+\frac{m_0+T_w l/j}{2n+1}
       = n+3+\frac{3-\eta/2}{2n+1}>0 .
\]
Thus $1-D\Phi$ is invertible on polynomials of any fixed degree
at these data. Here $D\Phi$ denotes the derivative in $(J,L)$.

\step{Step 3. A contraction in a fixed differentiability space}
For $n\ge1$ the $n$th derivatives of the two outputs satisfy
\begin{equation}\label{eq:highcontract}
 \begin{split}
 \|\Phi_J^{(n)}\|_\infty
   &\le \frac{C}{n+1}(\|J^{(n)}\|_\infty+\|L^{(n)}\|_\infty)+C_n,\\
 \|\Phi_L^{(n)}\|_\infty
   &\le C\|J^{(n)}\|_\infty+C_n .
 \end{split}
\end{equation}
Here $C$ is uniform on a fixed small uniform neighborhood of
the constants. The $C_n$ depend on lower derivatives and on
the smooth data. Indeed in \eqref{eq:rescaleJ} we use
\eqref{eq:operatorbound} and $W'=e L$. In $\Phi_L$ a derivative
of order $n$ on $J$ has bounded coefficient both outside and
inside the integral. Inside it also has the factor $t^n$.
These calculations give the same estimates for variations,
with the lower terms bounded by $C_n$ times the $C^{n-1}$ norm
of the variation at smooth bounded base functions.

We choose a small fixed $a_*>0$, then $N$ large, so the top
derivatives in \eqref{eq:highcontract} have operator bound
less than $1/4$ in the norm
$\max(\|J^{(n)}\|_\infty,a_*\|L^{(n)}\|_\infty)$ for $n\ge N$.
On $C^N$ let $\Pi$ be Taylor projection through degree $N-1$
at zero. Use the maximum of a fixed norm of these coefficients
and the indicated norm of the $N$th derivatives. Denote by
$D_0$ the inverse of $1-D\Phi$ on the projected space in
Step 2. For $X=(J,L)$ iterate
\begin{equation}\label{eq:projectiterate}
 \Pi X-D_0\Pi(X-\Phi(X))+(1-\Pi)\Phi(X).
\end{equation}
We justify contraction also for moving $b$. At $e=0$ and the
constant input the derivative of $\Phi$ maps polynomials of
degree $<N$ into themselves for all $b$. Its $N$th derivative
bound on variations has no lower terms, by
\eqref{eq:operatorbound} and constant coefficients. On the
kernel of $\Pi$ the variation and its derivatives through
$N-1$ on $[-|b|,|b|]$ are bounded by $C_N |b|$ times the
norm. Only this interval is used for the projected output.
Applying the estimates of Step 1 on this interval gives a
bound $C_N|b|$ for that block. The polynomial block in
\eqref{eq:projectiterate} tends to zero as $b\to0$ by Step 2.
Finally at fixed $b$ the derivative changes by $o(1)$ in
operator norm as $e$, the changes in data and the $C^N$
distance to the constants tend to zero, uniformly in $b$.
This follows from the product rule, \eqref{eq:operatorbound}
and the integral for $\Phi_L$. These bounds give a contraction
on a fixed small ball. The displacement of its center tends
to zero. A fixed point solves the original equations since
$D_0$ is invertible.

\step{Step 4. Higher derivatives}
We start the iteration at the constants. For $n>N$ the projection correction
has zero $n$th derivative. Induction in \eqref{eq:highcontract}
gives uniform bounds on all spatial derivatives of the iterates.
We now differentiate the iteration in the finite parameters. At each order the term with the highest parameter
derivative of the input is the linearized iteration on that
derivative. The other terms are bounded in every fixed spatial
norm by induction on parameter order, using Step 1 for
derivatives in $b$. Thus the contraction bound first controls
the parameter derivative in $C^N$. The linearized estimates of
Step 3 then bound it in increasing spatial norms. Compactness
on smaller closed parameter sets and uniqueness of the
$C^N$ limit give joint smoothness. The same argument with
finite derivative bounds gives continuity in the reactions
for any prescribed finite output order, by compactness one
order higher. Fixing $e$ and undoing the scaling proves the
lemma.
\end{proof}
% END paper/contact-operator.tex
% BEGIN paper/bibliography.tex
\subsection*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials; a separate Antigravity editing pass contributed suggestions on exposition, proof organization and figures. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

% END paper/bibliography.tex

\begin{thebibliography}{99}

\bibitem{Brown}
C. Brown, G. Derks, P. van Heijster and D. J. B. Lloyd,
\emph{Analysing transitions from a Turing instability to large
periodic patterns in a reaction-diffusion system},
Nonlinearity \textbf{36} (2023), 6839--6878.
\href{https://doi.org/10.1088/1361-6544/ad043c}{doi:10.1088/1361-6544/ad043c}.
Numbering here follows
\href{https://arxiv.org/html/2301.08075v2}{arXiv:2301.08075v2}.

\bibitem{JDKV}
R. Jencks, A. Doelman, T. J. Kaper and T. Vo,
\emph{Stable and unstable spatially-periodic canards created in
singular subcritical Turing bifurcations in the Brusselator system},
J. Nonlinear Sci. \textbf{36} (2026), article 55.
\href{https://doi.org/10.1007/s00332-026-10268-6}{doi:10.1007/s00332-026-10268-6}.

\bibitem{JKV}
R. Jencks, T. J. Kaper and T. Vo,
\emph{Singular Turing bifurcations and spatial canard solutions
in nonlinear reaction-diffusion systems}, preprint (2026).
\href{https://arxiv.org/html/2609.08969v1}{arXiv:2609.08969v1}.

\bibitem{Lu}
H. Lu, \emph{Bloch stability of periodic spatial canards in the
Brusselator}, unpublished manuscript, version of 28 December
2026, 476~pp., Proposition~16.1 and \S16.3, pp.~106--109.

\bibitem{DLMF}
F. W. J. Olver, \emph{Airy and related functions}, Chapter 9 of
the NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/9.5}{\S9.5} and
\href{https://dlmf.nist.gov/9.12}{\S9.12}.

\bibitem{VC}
E. Villar-Sep\'ulveda and A. R. Champneys,
\emph{General conditions for Turing and wave instabilities in
reaction--diffusion systems}, J. Math. Biol. \textbf{86} (2023),
article 39.
\href{https://doi.org/10.1007/s00285-023-01870-3}{doi:10.1007/s00285-023-01870-3}.

\bibitem{VCnf}
E. Villar-Sep\'ulveda and A. Champneys,
\emph{Computation of Turing bifurcation normal form for
$n$-component reaction-diffusion systems}, ACM Trans. Math.
Softw. \textbf{49} (2023), article 35.
\href{https://doi.org/10.1145/3625560}{doi:10.1145/3625560}.
Also \href{https://arxiv.org/pdf/2609.28039}{arXiv:2609.28039v1}.

\bibitem{VDK}
T. Vo, A. Doelman and T. J. Kaper,
\emph{Les Canards de Turing}, SIAM J. Appl. Dyn. Syst.
\textbf{24} (2025), 2618--2684.
\href{https://doi.org/10.1137/24M1690722}{doi:10.1137/24M1690722}.

\bibitem{W}
M. Wechselberger, \emph{\`A propos de canards (Apropos canards)},
Trans. Amer. Math. Soc. \textbf{364} (2012), 3289--3309.
\href{https://doi.org/10.1090/S0002-9947-2012-05575-9}{doi:10.1090/S0002-9947-2012-05575-9}.

\end{thebibliography}
\end{document}